\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{array}
\DeclareFontFamily{U}{msb}{}
\DeclareFontShape{U}{msb}{m}{n}{<-> msbm10}{}
\DeclareFontFamily{U}{msa}{}
\DeclareFontShape{U}{msa}{m}{n}{<-> msam10}{}
\DeclareMathSizes{10.95}{10.95}{8}{6}
\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{9}{9}{8}{6}
\DeclareMathSizes{8}{8}{6}{6}
\calclayout
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Period doubling over the p-adic numbers}}
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\newtheorem{example}[lemma]{Example}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\Cp}{\mathbb C_p}
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\Zp}{\mathbb Z_p}

\title[Period doubling over the $p$-adic numbers]{Period doubling over the $p$-adic numbers}

\author{Sean Litsey}
\email{sean.litsey.math@gmail.com}

\date{December 21, 2026}

\begin{document}
\begin{abstract}
Fix a prime \(p\) and an integer \(d\ge2\).
We study the period-doubling renormalization equation \(f(f(a^dt)^d)=-af(t)\), \(f(0)=1\), \(f(1)=-a\), for analytic functions on the closed unit disc of \(\mathbb C_p\).
For even \(d\) it is the \(p\)-adic Cvitanovi\'c--Feigenbaum equation for the spatial map \(f(z^d)\), and for odd \(d\) it describes a spatial map folded by a sign.
Under a natural normalization, equivalent to \(\|f(a^dt)^d-1\|\le|a|\) for the Gauss norm, fixed points exist exactly when \(p\) divides \(d\).
There are then \(p-1\) of them, permuted simply transitively by the Galois group of \(\mathbb Q_p(\zeta_p)\), and each scale \(a\) has valuation \(v_p(d)+1/(p-1)\).
The scalar series in \(a\) obtained by leaving the scale free then has a sharp linear lower bound for the valuations of its coefficients, radius of convergence \(p^{-v_p(d)-p/(p^2-1)}\), and value \(a^{d-1}\) at each of these fixed points.
For each primitive period \(m\ge3\), each prime \(p\ge m\) and each sufficiently large multiple \(d\) of \(p\), we classify the simple fixed points in an explicit residue chart.
For period doubling we classify all fixed points outside the normalized class, for both signs of the equation.
They are countably infinite and indexed by finite combinatorial labels, and each label gives one Galois orbit, with totally ramified coefficient fields of degree equal to the orbit size.
The fixed points with given norm invariants form a finite, computable union of Galois orbits, and membership in the set of scale valuations is decidable.
At a normalized fixed point the derivative of renormalization has exactly two expanding eigenvalues \(\delta\) and \(\lambda\), of valuations \(-d\,v_p(a)\) and \(-v_p(d)\), with \(\lambda^m\ne\delta\) for all \(m\ge2\), and the scale and both eigenvalues generate \(\mathbb Q_p(\zeta_p)\).
In the family \(f+ct\) the eigenvalue \(\delta\) governs a cascade of superstable parameters of periods \(2^{n+1}\), converging at the rate \(\delta\).
Outside the normalized class we determine the expanding spectrum and the cascades when the reduced profile has no critical point, and we exhibit fixed points whose closest superstable parameters have no limiting gap ratio.
For a normalized fixed point the closure of the critical orbit is a binary adding machine, with sharp H\"older exponent \(v_p(a)\log_2p\).
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{se:intro}

\subsection{The problem and the results}\label{su:results}

Period doubling in one-dimensional dynamics is governed by the Cvitanovi\'c--Feigenbaum equation
\begin{equation}\label{eq:cf}
 g(0)=1,\qquad g(g(qz))=q\,g(z),\qquad q=g(1),
\end{equation}
for an even map \(g\) with a critical point at zero \cite{F78,F79,CT,CEL}.
For a critical point of order \(d\) one writes \(g(z)=f(z^d)\).
Over the real numbers the solution, its spatial scale \(q\) and the expanding eigenvalue \(\delta\) of the renormalization operator are the objects of the universality theory.
In this paper we solve the same equation over the \(p\)-adic numbers.

Fix a prime \(p\), with the valuation \(v\) normalized by \(v(p)=1\), and an integer \(d\ge2\) with \(e=v(d)\).
A \emph{profile} is an analytic function \(F\) on the closed unit disc of \(\mathbb C_p\), that is, an element of the Tate algebra \(\mathbb C_p\langle t\rangle\), with \(F(0)=1\).
Put \(A=-F(1)\) and
\begin{equation}\label{eq:Rintro}
 R(F)(t)=-A^{-1}F\big(F(A^dt)^d\big),
\end{equation}
which is defined when \(A\ne0\) and \(F(A^dt)\) maps the closed unit disc into itself.
A fixed point \(f\) of \(R\) with \(a=-f(1)\ne0\), \(f'(0)\ne0\) and \(\|f(a^dt)\|\le1\) solves \(f(f(a^dt)^d)=-af(t)\).
For even \(d\) this is the literal spatial equation \eqref{eq:cf} for \(g(z)=f(z^d)\) and \(q=-a\).
Even \(d\) is therefore the dynamically natural case: \(g\) is an even analytic map with a critical point of order \(d\), as in the real theory, and \(R\) corresponds to the second iterate of \(g\).
Odd \(d\) is an algebraic extension.
The operator \(R\) is defined for every \(d\), but for odd \(d\) its spatial meaning needs a sign fold of the variable, and the folded map is not analytic at the critical point (Section~\ref{se:cascade}, Lemma~\ref{le:fold}).
Even orders divisible by \(p\), such as \(d=2p\), exist for every prime \(p\).
We call \(f\) \emph{normalized} if \(G=-f/f'(0)\) has integral coefficients and \(G'(1)\) is a unit. Definition~\ref{de:normalized} states this precisely.
Let \(K=\mathbb Q_p(\zeta_p)\) and \(N=p-1\).
The normalization is intrinsic.
By Theorem~\ref{th:A}(3) below, \(f\) is normalized exactly when its inner map \(S=f(a^dt)^d\) satisfies \(\|S-1\|\le|a|\), a condition that does not mention \(G\).
For a normalized \(f\), moreover, \(G\equiv t^p-t\) modulo the uniformizer \(\theta\) of \(K\) fixed in Section~\ref{su:roots} (Remark~\ref{re:Gmodtheta}).
So the derivative normalization reduces to the Artin--Schreier polynomial.

\begin{maintheorem}[Fixed points]\label{th:A}
Let \(d\ge2\).
Here fixed points satisfy \(f'(0)\ne0\), \(f(0)=1\), and the domain conditions for \(R\) above.
\begin{enumerate}
\item Normalized fixed points of \(R\) over \(\mathbb C_p\) exist if and only if \(p\mid d\).
There are then exactly \(p-1\) of them.
They are permuted simply transitively by \(\operatorname{Gal}(K/\mathbb Q_p)\), their coefficients lie in \(K\), and each scale has \(v(a)=e+1/N\) and generates \(K\).
\item For a normalized fixed point, the spatial series \(f(z^d)\) has radius of convergence \(p^{1/(N(d-1))}\) and diverges on the boundary circle.
\item A fixed point is normalized if and only if \(\|S-1\|\le|a|\), where \(S=f(a^dt)^d\) is its inner map and the norm is the Gauss norm.
This is equivalent to two strict inequalities, and each is sharp separately. One of the witnesses is a quadratic fixed point over \(\mathbb Q_2\) that fails both normalization conditions.
\item All fixed points with \(\|S-1\|^2<|a|\) are classified: there is one for each primitive \(p^j\)-th root of unity, for the indices \(1\le j\le e\) singled out by an explicit inequality, and \(j=1\) is retained when \(p\mid d\). Its coefficient field and its scale field are \(\mathbb Q_p(\zeta_{p^j})\).
\item For every \(p\) and every \(d\) there are infinitely many fixed points, with scale valuations accumulating at a finite value and coefficient fields of unbounded degree.
Every fixed point is an \(m\)-th power of a fixed point of order \(md\) with a simple zero at the fixed point of its inner map.
\item All fixed points are classified.
They correspond bijectively to pairs of a finite label and a zero of an explicit scalar equation on a circle.
The label records the multiplicity \(m\), the cycles of critical points of the reduced inner series under return maps with their orders, and a cyclotomic tie.
Each label gives one Galois orbit of fixed points, whose coefficient fields are totally ramified of degree equal to the size of the orbit.
The set of fixed points is countably infinite, every coefficient field is finite over \(\Qp\), and reduced profiles with critical points occur for every multiplicity.
Each fixed point is determined by finitely many coefficients and its scale.
The fixed points with prescribed norm invariants form a finite, computable union of Galois orbits, and it is decidable whether a given rational number is the valuation of a scale.
\end{enumerate}
\end{maintheorem}

Parts (1) and (2) are Theorems~\ref{th:class} and~\ref{th:spatial}, parts (3)--(5) are Theorems~\ref{th:test}, \ref{th:strict} and~\ref{th:extract} and Corollary~\ref{co:infinite}, and part (6) is Theorems~\ref{th:tables}, \ref{th:rows}, \ref{th:rowdecide} and~\ref{th:membership} and Corollary~\ref{co:countable}.
Sections~\ref{se:outside} and~\ref{se:rows} treat both signs in \eqref{eq:cf}.
Within the normalized class the classification is Theorem~\ref{th:class}.
The same method classifies fixed points with returns of any primitive period \(m\ge3\) for \(p\ge m\), \(p\mid d\), and \((d-1)(v_p(d)+1/(p-1))/(m-1)>2v_p(d)+1/(p-1)\).
In each of the specified residue charts there are \((p-1)(m-1)d^{m-2}\) fixed points, all simple, with coefficient fields given by explicit radicals over \(\Qp(\zeta_p)\) (Theorem~\ref{th:primitive} below).
Outside the normalized class for period doubling, closed formulas cover the range of part (4) and the fixed points whose reduced root has no critical point (Theorem~\ref{th:zerofree}).
For the others, the reduced inner series factors through centered powers at its cycles of critical points, separated by analytic isometries (Theorem~\ref{th:normalform}).
The six norm invariants of every fixed point, its reduced degree and its radius are given by explicit rational formulas in the label (Theorem~\ref{th:rowdata}).
Critical points are located by finite addresses, but the scale valuation does not determine these addresses (Theorem~\ref{th:membership}).
Section~\ref{se:radii} also computes the radius of the scale-free solution of the equation, which is \(p^{-e-1/N}\) if \(p\mid d\) and \(1\) otherwise (Theorem~\ref{th:free}).
It diverges at the branches, which is the first difficulty listed in Section~\ref{su:needed}.
The same section studies the arithmetic of the free scalar \(E=C/(du)\): for \(p\mid d\) its coefficients satisfy \(v([a^n]E)\ge-e-1/(p+1)-(e+p/(p^2-1))n\), with equality exactly on an explicit infinite set of indices (Theorem~\ref{th:scalar} below).
So \(E\) has radius \(p^{-e-p/(p^2-1)}\), diverges on its boundary circle, and takes the value \(a^{d-1}\) at every branch.
This is the one place where the paper studies a scalar series rather than branches, fields and fixed points.
For \(p\nmid d\) we determine the exact order modulo \(p\) of the discrepancy between the full and separately normalized truncated scalars for infinitely many spatial cutoffs (Theorem~\ref{th:cutoff} below).

From now on \(p\mid d\) and \(f\) is a normalized fixed point, called a \emph{branch}.
Write \(x=a^d\) and \(C=-1/f'(0)\).

\begin{maintheorem}[Two expanding directions]\label{th:B}
The derivative \(L\) of \(R\) at a branch, acting on \(t\,\mathbb C_p\langle t\rangle\), has exactly two eigenvalues \(\delta,\lambda\) outside the closed unit disc.
They are simple, lie in \(K\), and satisfy
\[
 v(\delta)=-dk,\quad v(\lambda)=-e,\quad
 \delta x=1-a^{d-1}-\frac xd+O\Big(\frac{ax}d\Big),\quad
 d\lambda=1+d+a^{d-1}+\frac xd+O(C),
\]
where \(k=v(a)\).
The rest of the spectrum has radius at most \(p^{-1/(2N)}\).
For every integer \(m\ge2\), \(\lambda^m\ne\delta\).
There are local analytic stable and unstable graphs of codimension and dimension two, and an analytic curve through \(f\) along each expanding line on which \(R\) acts as \(s\mapsto\delta s\), respectively \(s\mapsto\lambda s\).
\end{maintheorem}

This combines Theorems~\ref{th:spectrum}, \ref{th:jets}, \ref{th:nonres} and~\ref{th:graphs}.
For \(d=p=2\) the valuations are \(v(a)=2\), \(v(\delta)=-4\) and \(v(\lambda)=-1\).

\begin{maintheorem}[Superstable cascade]\label{th:C}
In the family \(f+ct\), for every \(n\ge0\) the disc \(|c|\le|a||\delta|^{-n}\) contains exactly one parameter \(c_n\) at which the critical point of the spatial map is periodic of exact period \(2^{n+1}\).
The cycle is superattracting, \(v(c_n)=k(1+dn)\), and
\[
 \left|\frac{c_n-c_{n+1}}{\delta(c_{n+1}-c_{n+2})}-1\right|\le|d\delta|^{-n}.
\]
The parameters \(c_n\) are the unique solutions of a scalar equation that is analytic over \(\mathbb C_p\), in every complete extension of \(K\).
The spatial statements concern the map over \(K\), or over a finite extension of \(K\) with a fixed sign section.
For odd \(d\) the spatial map is the folded map \(F(r(z)^d)\) with a fixed sign retraction \(r(z)=\pm z\) over \(K\).
The folded map \(F(r(z)^d)\) is strictly differentiable at \(0\) with derivative \(0\), and it is not analytic at \(0\) when \([t]F\ne0\).
The unfolded map \(f(z^d)\) sends its critical point out of the closed unit disc at the fourth iterate.
\end{maintheorem}

This is Theorem~\ref{th:cascade}, with Lemma~\ref{le:fold} and Proposition~\ref{pr:unfolded}.
The slow eigenvalue is observable too, after tuning along its eigen-curve (Proposition~\ref{pr:slowobservable}).
For the polynomial family \(z^d+c\) with \(p\mid d\), superstable parameters with different periods are at distance one, and no rate of convergence exists (Proposition~\ref{pr:polynomial}).

\begin{maintheorem}[Arithmetic]\label{th:D}
Let \(p\) be odd.
Each of the following generates \(K\):
\begin{itemize}
\item every nonzero integral power of \(a\), and the eigenvalues \(\delta\) and \(\lambda\);
\item every \(c_n\), the branch, and the normalized profiles \(R^j(f+c_nt)\) for \(0\le j\le n\);
\item every marked return \(q^j\) with \(j\ge1\);
\item every marked repelling point \(q^jz_*\) of period \(2^j\), \(j\ge0\), and its multiplier, where \(z_*\) is the repelling fixed point of the spatial map near \(1\);
\item every point of the critical orbit at an odd time greater than one;
\item every point of the superattracting cycle of \(c_n\) at an odd time \(2l+1\) with \(1\le l<2^n\).
\end{itemize}
The critical orbit selects a primitive \(p\)-th root of unity \(\zeta\), and
\[
 \frac ad=\zeta^{-1}-1+\zeta^{-1}x_0+O(\theta^2x_0),\qquad x_0=\big(d(\zeta^{-1}-1)\big)^d,
\]
where \(\theta^{p-1}=-p\).
The conjugates of \(a/d\) form a \(\mathbb Z_p\)-basis of the maximal ideal of \(K\), while \(\mathbb Z_p[a]\) has index \(p^{eN(N-1)/2}\) in the ring of integers.
The field of every individual nonzero marked point is given by an explicit formula.
There is no integral conjugacy of the centered return to Lubin--Tate multiplication by \(q\), and no analytic affine formal-group semiconjugacy along the marked orbit with nonconstant critical germ.
\end{maintheorem}

These are Theorems~\ref{th:marker}, \ref{th:lattice}, \ref{th:generation}, \ref{th:markedfields} and~\ref{th:fieldformula} and Proposition~\ref{pr:formal}.
The generation statements are the main content.
The field formula for individual points (Theorem~\ref{th:fieldformula}) refines them.
For \(p\ge7\), and for \(p=5\) with \(d\) odd, every nonzero point of the critical orbit other than \(1\), every point of a marked repelling cycle, and every point of a center cycle at a time whose odd part exceeds one, generates \(K\) (Theorem~\ref{th:fullfield}).
In general the exceptional prefixes, at which a marked point lies in a proper subfield, are sparse (Theorem~\ref{th:fullfield}(6)).
For a fixed prefix, at most one length of a run of zero digits in the address can give a proper field (Proposition~\ref{pr:longgaps}).
For \(p=3\) and \(d=6\), a tail with such a run gives a proper field at some prefix exactly when a computed \(3\)-adic quotient is a positive even integer (Theorem~\ref{th:ternarydescent} and Proposition~\ref{pr:ternaryquotient}).
For \(p=2\) all these objects lie in \(\mathbb Q_2\).

\begin{maintheorem}[Addresses]\label{th:E}
The closure of the critical orbit of the spatial map of a branch is conjugate to addition of \(1\) on \(\mathbb Z_2\), at every prime \(p\mid d\).
The address map is H\"older with the sharp exponent \(k\log_2p\).
For odd \(p\) its forward differences at \(0\) are units. For \(p=2\) its Mahler coefficients are \(O(n^{-k})\) and not \(o(n^{-k})\).
\end{maintheorem}

This is Theorem~\ref{th:addresses}.

The last theorem returns to the fixed points outside the normalized class.
Write \(f=F^m\) as in Theorem~\ref{th:A}(5), with \(\mu\) the scale of \(F\), \(q=\mu^m\) and \(r=\sigma q^d\).

\begin{maintheorem}[Outside the normalized class]\label{th:F}
Let \(f\) be a fixed point of either sign outside the normalized class.
\begin{enumerate}
\item The Fredholm determinant of the derivative of renormalization at \(f\) is an explicit convergent sum of minors, and passing from \(F\) to \(f=F^m\) adds exactly the eigenvalues \(\mu^{i-m}\), \(0\le i\le m-2\).
\item If \(F\) has no critical point, with label \((m,\upsilon,j)\), where \(\upsilon\) is the time of the tie, the derivative has exactly \(\upsilon+m+1\) eigenvalues outside the closed unit disc, with explicit norms, and none on its boundary.
In the family \(f+ct\) in the signed shell chart, for every \(n\ge1\) the disc \(|c|\le|q||m||r|^n\) contains exactly \(m\) simple superstable parameters of period \(2^{n+1}\), all on the boundary.
At depth zero the unique period-two parameter is \(-q\).
For any selection of one center at each positive depth, the ratios of consecutive gaps tend to the eigenvalue of norm \(1/|r|\).
\item For every fixed point, the closest superstable parameters of period \(2^n\) lie on circles of strictly decreasing radii, computable at each depth, and these radii tend to zero for \(m>1\) and in several critical sectors.
For the \(14\) ternary fixed points of sign \(\sigma=-1\) in Example~\ref{ex:ternary} the closest parameter is unique at each depth, and the valuations of the ratios of consecutive gaps alternate between \(-36/7\) and \(-33/7\).
\item For a zero-free label, the exact powered scale-field degree is given by Theorem~\ref{th:powerfields}.
At \(\upsilon=0\) every positive power has full scale field.
At odd \(p\) the support rule is applied after raising to the \(p\)-part of \(m\); the degree stays full if the prime-to-\(p\) part of \(m\) is coprime to \([\Qp(\mu):\Qp]\).
\end{enumerate}
\end{maintheorem}

These are Theorems~\ref{th:fredout}, \ref{th:spectrumout}, \ref{th:cascadeout}, \ref{th:critcascade}, \ref{th:gapcounter} and~\ref{th:powerfields}.
Part (3) contrasts with Theorem~\ref{th:C} and part (2): at a critical fixed point the gap ratios of the closest superstable parameters need not converge.

Nothing in this paper bears on the arithmetic of the real Feigenbaum constants \(\delta\) and \(\alpha\).
The \(p\)-adic fixed points share the functional equation with the real one, not its solution.
A comparison between the real and the \(p\)-adic fixed points would need a common specialization with simultaneous control of degrees, heights and nonvanishing on the same objects, and no such specialization is known.

\paragraph{Why \(p\)-adic period doubling.}
Four features of the results make the \(p\)-adic equation worth solving.
First, the two families have different superstable-parameter behavior.
For \(z^d+c\) with \(p\mid d\), superstable parameters of different periods are at distance one, and along a sequence with pairwise distinct periods the ratios of consecutive gaps do not converge (Proposition~\ref{pr:polynomial}).
For \(f+ct\) at a normalized fixed point, in the normalized fold of Theorem~\ref{th:C}, the superstable centers form a cascade whose consecutive gap ratios converge to \(\delta\); the signed shell chart is reserved for the general \(\sigma\)-fixed case (Theorem~\ref{th:F}).
Second, the solutions are arithmetic objects of a recognizable kind.
At a branch \(G\equiv t^p-t\) modulo \(\theta\) (Remark~\ref{re:Gmodtheta}).
The branch field \(K=\Qp(\zeta_p)\) from Theorem~\ref{th:class} is the first Lubin--Tate division field for the uniformizer \(p\) (Section~\ref{su:formal}, \cite{LubinTate}).
Third, the time coordinate stays binary at odd primes.
For polynomials over \(\Zp\) and for convergent power series with integral coefficients acting on the ring of integers of a finite extension of \(\Qp\), the infinite minimal components found by Fan and Liao are adding machines whose structure sequences, after finitely many terms, grow by a factor \(1\) or \(p\) at each step and by \(p\) infinitely often \cite{FanLiao,FanLiao15}.
So addition of \(1\) on \(\mathbb Z_2\) cannot occur there at odd \(p\).
At a branch, the closure of the critical orbit is a binary adding machine at every prime \(p\mid d\) (Theorem~\ref{th:E}).
For even \(d\), the spatial series has a nonintegral \(z^d\) coefficient, and for odd \(d\) the folded map is nonanalytic at \(0\).
In both cases the spatial map expands a pair of points of the orbit closure (Section~\ref{se:addresses}).
Fourth, some features have no real counterpart.
At a branch there are two expanding directions, with \(v(\lambda)=-v(d)\) for the slower one (Theorem~\ref{th:B}).
Lanford's real quadratic fixed point has a one-dimensional expanding subspace in his normalized even analytic space \cite{Lanford}.
Normalized solutions exist exactly when \(p\mid d\), and there are countably infinitely many unnormalized solutions for every \(p\) and \(d\), classified by finite labels (Theorems~\ref{th:class}, \ref{th:powers} and~\ref{th:rows}).

\subsection{Earlier work}\label{su:history}

Feigenbaum \cite{F78,F79} and, independently, Coullet and Tresser \cite{CT} discovered universality in period doubling.
Collet, Eckmann and Lanford \cite{CEL} studied maps of the interval with this behavior, and Lanford \cite{Lanford} gave a computer-assisted proof of the existence and hyperbolicity of the quadratic fixed point.
Epstein \cite{Epstein} gave proofs of existence for all even orders.
Sullivan \cite{Sullivan}, McMullen \cite{McMullen} and Lyubich \cite{Lyubich} developed the conceptual theory, and Avila and Lyubich \cite{AL11} treated all even orders.
The author's companion papers concern real period doubling: its hypertranscendence \cite{Hyper}, the poles of the resolvent of its linearization \cite{Resolvent}, how many renormalization levels determine it \cite{Inverse}, and the behavior of the fixed point near the two ends of the critical-order range \cite{TwoEnds}.
The physical specialization \(E=a^{d-1}\) of the free-scale equation in \cite[Section~8]{Hyper} is the equation studied here, in the corresponding coordinates. That paper studies the free-scale germ and its derivatives in Theorems~3--6, including the local-prime argument in Section~9. The classification of fixed profiles over \(\mathbb C_p\) for integer \(d\ge2\) is the subject of the present paper.

Dynamics over nonarchimedean fields is a large subject.
We mention the books of Silverman \cite{Silverman}, Baker and Rumely \cite{BakerRumely} and Benedetto \cite{Benedetto}.
The monographs of Khrennikov and Nilsson \cite{KhrennikovNilsson} and of Anashin and Khrennikov \cite{AnashinKhrennikov} treat \(p\)-adic dynamical systems and their ergodic theory.
Rivera-Letelier studied the dynamics of rational maps over local fields \cite{RL03}, constructed wild recurrent critical points \cite{RL05}, and located critical points attracted to attracting cycles \cite{RL26}.
Benedetto, Ingram, Jones and Levy \cite{BIJL} proved a nonarchimedean version of Fatou's theorem that attracting cycles attract critical points, and used it to bound the heights of postcritically finite maps.
Kiwi \cite{Kiwi06} described the dynamics of cubic polynomials over the completed field of Puiseux series and related it to complex cubic polynomials.
Kiwi \cite{Kiwi15} and Nie \cite{Nie} studied rescaling limits, which link complex families with nonarchimedean dynamics.
Favre and Gong organize the non-Archimedean rescaling limits of sequences of complex rational maps in a tree, using periodic type-II points of local degree at least two in the construction \cite[Theorem~A]{FavreGong}.
In our setting the return words belong to the given fixed profile, and Theorem~\ref{th:normalform} factors its inner series through the centered powers at its critical cycles.
Kiwi \cite{Kiwi25} computed the Euler characteristic of the moduli space of quadratic rational maps with a marked periodic critical point of given period, using nonarchimedean dynamics to control the scales near its punctures.
Thiran, Verstegen and Weyers \cite{TVW} studied the quadratic map over the \(p\)-adic numbers.
They proved that near almost all indifferent fixed points it is topologically conjugate to a quasiperiodic linear map, and they described its chaotic behavior by symbolic dynamics.
Dremov, Shabat and Vytnova \cite{DSV06} also studied quadratic maps over \(p\)-adic fields, and Anderson, Stacy and Tobin \cite{AST} studied a slice of the cubic \(2\)-adic Mandelbrot set.
Albeverio, Tirozzi, Khrennikov and de Smedt \cite{ATKS} studied attractors, Siegel discs and cycles of \(p\)-adic dynamical systems.
Dragovich, Khrennikov and Mihajlovi\'c \cite{DKM} studied the fixed points of linear fractional \(p\)-adic and adelic systems.
Anashin \cite{Anashin} characterized the ergodic \(1\)-Lipschitz maps of \(\mathbb Z_p\) as those that induce a single cycle at every residue level.
Fan and Liao \cite{FanLiao} decomposed polynomial dynamics on \(\mathbb Z_p\) into minimal components.
For a polynomial of degree at least two over \(\mathbb Z_p\), the restriction to each minimal clopen invariant set is conjugate to the adding machine on an odometer with structure sequence \((k,kl,klp,klp^2,\ldots)\), where \(1\le k\le p\) and \(l\mid p-1\) \cite[Theorem~C]{FanLiao}.
These odometers are \(2\)-adic only for \(p=2\).
Fan and Liao \cite{FanLiao15} extended the decomposition to convergent power series with integral coefficients acting on the ring of integers of a finite extension of \(\Qp\).
Chabert, Fan and Fares \cite{CFF} characterized the minimal isometric systems on Legendre sets of a discrete valuation domain and identified the adding machines to which they are conjugate.
These works give precedents for \(p\)-adic cycles, linearization and adding machines.
Renormalization in a different sense has a longer \(p\)-adic history.
Lerner and Missarov \cite{LM89} formulated scalar quantum field theories on the \(p\)-adic line and connected them with hierarchical models.
Missarov \cite{Missarov12} compared Wilson's renormalization groups over Euclidean and \(p\)-adic spaces, using an exact renormalization-group solution of a fermionic \(p\)-adic model.
Gubser, Jepsen, Parikh and Trundy \cite{GJPT} found a Wilson--Fisher fixed point of the \(O(N)\) model over the \(p\)-adic numbers in an \(\epsilon\) expansion.
In a preprint, Abdesselam, Chandra and Guadagni \cite{ACG} constructed a non-Gaussian fixed point of a hierarchical field-theory renormalization group over \(p\)-adic space.
That renormalization acts on random fields, not on one-dimensional maps.
Lubin \cite{Lubin94} studied commuting families of power series over local rings and asked when they come from formal groups.
This question has been developed by Berger \cite{Berger16}, Poyeton \cite{Poyeton} and Debaisieux \cite{Debaisieux}.
Lubin and Tate \cite{LubinTate} constructed the formal groups whose division points generate the abelian extensions of a local field.
Invariant manifolds for analytic maps over ultrametric fields were constructed by Gl\"ockner \cite{Glockner}, and Lindahl and Zieve \cite{LindahlZieve} studied hyperbolic fixed points.
Serre's theory of completely continuous operators \cite{Serre62} is the spectral tool.
Buescu and Stewart \cite{BuescuStewart} showed that a Liapunov stable compact transitive set with infinitely many components is a Cantor set on which the map is conjugate to an adding machine.
Binary time on the critical orbit of real infinitely renormalizable maps appears in McMullen \cite{McMullen} and in Buescu \cite{Buescu}, and Dremov, Shabat and Vytnova \cite{DSV09} studied real dynamical systems with \(2\)-adic time.
Mahler's theorem \cite{Mahler} characterizes the continuous functions on \(\mathbb Z_p\).

We located no earlier statement of a \(p\)-adic fixed point of the period-doubling operator \(R\), of its derivative and eigenvalues, or of a \(p\)-adic cascade of critical parameters of exact doubled periods for it.
Our search covered the sources above and recent preprint servers. It cannot exclude unindexed work.

\subsection{What is needed beyond the existing methods}\label{su:needed}

The real theory rests on real and complex analysis: the interval, a priori bounds, and quasiconformal deformations.
None of this exists over \(\mathbb C_p\).
On the other hand, \(p\)-adic dynamics usually studies rational maps with good or controlled reduction, while the fixed point of \(R\) has coefficients of norm \(1/|C|\), which is large.
The problem has its own difficulties.
\begin{enumerate}
\item The equation has no small parameter, and its natural Taylor series in the scale diverges at the fixed points.
\item The derivative of \(R\) is an infinite-rank operator whose spectrum must be found without numerical diagonalization, uniformly in \(p\) and \(d\).
\item For odd \(d\) the operator \(R\) does not correspond to iterating a single analytic map.
\item The Galois action on the branches is visible only in corrections far below the leading digits.
\item Outside the normalized class the reduced inner series may have critical points, which travel along infinitely many return maps, so the contraction and the counting on a circle of the zero-free case do not apply directly.
\end{enumerate}

\subsection{The new ideas}\label{su:ideas}

\begin{enumerate}
\item \emph{A balance of two binomial terms.}
In the expansion of the inner power, the linear term and the term of degree \(p\) compete.
For a normalized fixed point only \(v(a/d)=1/(p-1)\) balances them, which is why \(p\) must divide \(d\) for normalized fixed points.
\item \emph{A contraction whose square contracts.}
In the two-variable Tate algebra of the scale and the variable, the renormalization update is only \(1\)-Lipschitz.
Its output differences have derivatives at \(1\) that gain the factor \(|\theta|\), where \(\theta^{p-1}=-p\), so the second iterate contracts.
\item \emph{A sharp normalization test from the inner map.}
The norms of \(S-1\) and of \(f(a^dt)-1\) decide normalization.
In the range \(\|S-1\|^2<|a|\), the roots of unity of order \(p^j\) near \(f(a^d)\) label the profiles outside the normalized class.
\item \emph{Roots and delayed returns.}
Extracting the root at the attracting fixed point of the inner map reduces every fixed point to one with a simple zero.
Following the increments of the orbit of the critical value until they meet a circle of roots of unity gives explicit profiles whose fields are totally ramified of any degree \(\varphi(p^j)(1+P+\cdots+P^k)\).
\item \emph{Two rows of a Fredholm determinant.}
The derivative is an operator of Gauss norm at most one plus a rank-one term of norm \(|\tau|^{-1}\), where \(\tau=aC\).
The scaled determinant \(\tau P\) reduces to \(z^2\), and two coefficients give both expanding eigenvalues and a bound for all the others.
\item \emph{A sign fold.}
A sign retraction chosen by valuation and angular component makes \(R\) the second iterate of one map for odd \(d\), at the price of analyticity at the critical point.
\item \emph{A torsion marker.}
The value \(f(a^d)\) is close to a unique primitive \(p\)-th root of unity, and the exact projection to it gives two digits of the scale.
The second digit is what separates the inversion automorphism.
\item \emph{Logarithms of conjugate ratios.}
Field generation for the marked repelling points and their multipliers reduces to nonvanishing of logarithms of Galois ratios, decided at the first digit where the critical correction is visible.
The formula for the field of an individual point combines such logarithms with a tame contribution, from the power of \(\theta\), and a torsion contribution, from the \(p\)-th root of unity digit.
\item \emph{Charts at critical cycles.}
The cyclic critical points of the reduced inner series form finitely many cycles of return maps.
The remaining critical points have finite incoming addresses.
The images of return words of equal length are disjoint.
Koenigs charts at these cycles turn the expansion of the inner series along return words into a composition of centered powers and analytic isometries.
\item \emph{A forced cyclotomic tie.}
Comparing the image of a return disc with the distance between two orbits shows that a shell of roots of unity must be met after the last critical stage.
This fixes the norm of the remaining parameter as \(p^{-1/L}\), where \(L\) is the size of the resulting Galois orbit.
\item \emph{Updating only the isometries.}
Keeping the powers exact and updating the isometries by normalized divided differences gives a contraction.
The remaining scalar has reduction of width \(L\) on its circle, which forces a single simple Galois orbit.
\item \emph{An identity for the scale valuation.}
The scale valuation is an identity in the increments of integer stage exponents, and a pruned backward search, together with the realization of records by cyclic words through a finite graph, decides the set of valuations.
\item \emph{A single winning perturbation.}
In the ternary square-mark example, on the parameter line of the critical fixed point, a unique largest perturbation along the return words determines the closest superstable parameter, which gives the alternating gap ratios.
\end{enumerate}

\subsection{What is new and what is known}\label{su:new}

Several ingredients are standard, and we use them as such.
The local stable and unstable graphs follow the usual sequence-space proof of the stable manifold theorem, in the ultrametric form of Gl\"ockner \cite{Glockner}. What is new is the spectral input that fixes their dimensions.
The branch field is the first Lubin--Tate division field \cite{LubinTate}, and the inner power is multiplication by \(d\) in the multiplicative formal group. What is new is the marked scale correction, the field of \(\delta\) and \(\lambda\), the lattices of the actual scale, and the obstruction to a formal-group model of the critical dynamics.
Binary time on critical orbits is classical in real dynamics \cite{BuescuStewart,McMullen,Buescu,DSV09}, and Mahler's theorem \cite{Mahler} gives the continuity criterion. What is new is the conjugacy for the \(p\)-adic branches, the exact exponent, and the sharp decay of the Mahler coefficients.
The Koenigs linearization at attracting fixed points is classical, and we include the short proof we need.
The classification, the radii, the spectral split, the absence of resonance, the cascade, the fold and the results on profiles outside the normalized class are new as far as we know.

No step of the proofs uses a computer.
One exact finite computation is quoted in Section~\ref{se:open}, and no proof uses it.

\subsection{Organization and notation}\label{su:org}

Section~\ref{se:setup} collects facts on Tate algebras and roots of unity and defines the normalized class.
The paper has two parts.
Sections~\ref{se:setup}--\ref{se:addresses} treat the normalized class and its branches.
Section~\ref{se:class} classifies the normalized fixed points and the fixed points with primitive returns of period \(m\ge3\) in a residue chart, and Section~\ref{se:radii} computes the spatial and free-profile radii and studies the free scalar.
Section~\ref{se:spectrum} proves hyperbolicity and computes the corrections of the eigenvalues.
Section~\ref{se:arith} studies the branch field and proves the absence of resonance.
Section~\ref{se:graphs} constructs the invariant graphs and the eigen-curves.
Section~\ref{se:cascade} proves the cascade theorem.
Section~\ref{se:fields} determines the fields of the marked points, decides them effectively for restricted addresses, proves generation of the branch field by marked points, and compares the dynamics with formal groups.
Section~\ref{se:addresses} treats the binary addresses.
Sections~\ref{se:outside}--\ref{se:arithout} treat all fixed profiles.
Section~\ref{se:outside} treats the profiles outside the normalized class: the normalization test, the strict range, root extraction, delayed returns and finite determination.
Section~\ref{se:rows} classifies all fixed profiles and proves the finite decisions, Section~\ref{se:dynout} studies the derivative and the cascades outside the normalized class, and Section~\ref{se:arithout} treats the scale fields of powers.
Section~\ref{se:open} lists open problems.

Throughout, \(|x|=p^{-v(x)}\), norms of series are Gauss norms on the closed unit disc unless a radius is named, and \(O(y)\) denotes a quantity of norm at most \(|y|\), also for operators.
We write \(h=1/(p-1)\), \(N=p-1\), \(e=v(d)\), \(k=v(a)\), \(q=-a\), \(x=a^d\), \(b_*=a^{d-1}\), \(C=-1/f'(0)\), \(G=Cf\), \(u=-G'(1)\), \(U(t)=f(xt)\) and \(S=U^d\).
The table collects the symbols used in several sections.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{>{$}l<{$}p{12.2cm}}
\hline
v,\ |\cdot|,\ \|\cdot\| & valuation with \(v(p)=1\), absolute value \(p^{-v}\), Gauss norm on the closed unit disc\\
K,\ \zeta_p,\ \theta & \(K=\Qp(\zeta_p)\), with uniformizer \(\theta\), \(\theta^{p-1}=-p\) (Section~\ref{su:roots})\\
\sigma_j & the automorphism of \(K\) with \(\sigma_j(\zeta_p)=\zeta_p^j\), \(j\in\mathbb F_p^\times\)\\
N,\ h,\ e & \(N=p-1\), \(h=1/N\), \(e=v(d)\)\\
a,\ q,\ k,\ x,\ b_* & the scale \(a=-f(1)\), \(q=-a\), \(k=v(a)\), \(x=a^d\), \(b_*=a^{d-1}\)\\
C,\ G,\ u,\ \tau & \(C=-1/f'(0)\), \(G=Cf\), \(u=-G'(1)\), \(\tau=aC\)\\
U,\ S & the inner series \(U(t)=f(xt)\) and the inner map \(S=U^d\)\\
R,\ L & the renormalization operator \eqref{eq:Rintro} and its derivative at a branch\\
\delta,\ \lambda & the fast and slow expanding eigenvalues of \(L\) (Theorem~\ref{th:B})\\
\mathsf H,\ z_* & the spatial map of a branch (Section~\ref{se:cascade}) and its repelling fixed point near \(1\)\\
c_n & the superstable parameters of the family \(f+ct\) (Theorem~\ref{th:C})\\
\hline
\end{tabular}
\end{center}

A few letters also have a local meaning, fixed where it is introduced.
In Section~\ref{su:primitive}, \(f\), \(q\), \(C\) and \(G\) refer to the operator \(R_m\) of primitive period \(m\), and \(s\), \(b\), \(D\) and \(y_i\) are local.
In Section~\ref{se:outside}, \(\sigma\in\{1,-1\}\) is the sign of the equation, \(r=\sigma q^d\) is the inner argument, and \(E=v(D)\) for the order \(D=md\) of an extracted root.
In Theorem~\ref{th:zerofree} the letter \(k\) is the delay and \(L\) is the number of profiles in an orbit.
In Theorem~\ref{th:F} and Section~\ref{se:dynout} the delay is written \(\upsilon\); it is the time of the tie, denoted \(k\) in Definition~\ref{de:label} and Theorem~\ref{th:zerofree}.
In Section~\ref{su:tables}, \(K'\) is an arbitrary finite extension of \(\Qp\) and \(T\) is a radius of convergence.
The letter \(\beta\) is the residue label of a branch in Sections~\ref{se:class} and~\ref{se:arith}, and a contraction ratio in the proof of Theorem~\ref{th:cascade}.
The letter \(T\) is the update map in Section~\ref{se:class}, and \(T=\zeta^{-1}\) in Sections~\ref{se:arith} and~\ref{se:fields}.
The letter \(r\) is a radius in Section~\ref{se:spectrum}, and \(r(z)\) is the sign retraction of Section~\ref{se:cascade}.
In Section~\ref{se:radii}, \(E\) is the free scalar.
Sections~\ref{se:rows}--\ref{se:arithout} fix further local notation at their beginnings.
In particular \(\mathsf T_i\) are return maps, \(\beta_l\) are norms attached to critical cycles, and \(L\) is the size of a Galois orbit in Section~\ref{se:rows}, while \(L(w)\) is a logarithm in Sections~\ref{su:fieldformula}--\ref{su:ternarysextic}.
In Theorem~\ref{th:addresses}(4), \(c_n\) are Mahler coefficients.
\section{The local renormalization problem}\label{se:setup}

This section fixes notation, collects the standard facts on Tate algebras and roots of unity that the proofs use, and defines the renormalization operator and the normalized class.

\subsection{Valuations, Gauss norms and reduction}\label{su:gauss}

Fix a prime \(p\) and the completion \(\Cp\) of an algebraic closure of \(\Qp\).
The valuation \(v\) is normalized by \(v(p)=1\) and \(|x|=p^{-v(x)}\).
We write \(\mathbf m\) for the maximal ideal of the valuation ring \(\mathcal O_{\Cp}\) and \(\overline{\mathbb F}_p\) for its residue field.
For a closed subfield \(L\subset\Cp\) we write \(\mathcal O_L\) for its valuation ring.

The Tate algebra \(L\langle t\rangle\) consists of the power series \(F=\sum_{n\ge0}F_nt^n\) with \(F_n\in L\) and \(F_n\to0\).
These are the analytic functions on the closed unit disc.
The Gauss norm \(\|F\|=\max_n|F_n|\) is multiplicative, \(\|FG\|=\|F\|\,\|G\|\) \cite[Ch.~VI]{Robert}.
For a radius \(r>0\) we write \(\|F\|_r=\sup_n|F_n|r^n\) when this is finite.
Unless a radius is named, norms are Gauss norms on the closed unit disc.
A series is \emph{integral} if \(\|F\|\le1\).
If \(F\ne0\), choose \(c\in\Cp\) with \(|c|=\|F\|\).
The reduction of \(F/c\) modulo \(\mathbf m\) is a nonzero polynomial in \(\overline{\mathbb F}_p[t]\).
It is determined up to a nonzero scalar.
We call it the \emph{normalized reduction} of \(F\) and its degree the \emph{reduced degree}.
The same definitions apply on a closed disc of radius \(r\in|\Cp^\times|\) after the substitution \(t\mapsto ct\) with \(|c|=r\).

The following facts are elementary and are used throughout.

\begin{lemma}\label{le:compose}
Let \(F,V\in\Cp\langle t\rangle\) with \(\|V\|\le1\).
\begin{enumerate}
\item The composite \(F\circ V\) lies in \(\Cp\langle t\rangle\) and \(\|F\circ V\|\le\|F\|\).
\item If \(\|V\|=1\) and \(V\) has nonconstant reduction \(\overline V\), then \(\|F\circ V\|=\|F\|\).
The normalized reduction of \(F\circ V\) is that of \(F\) composed with \(\overline V\), and its degree is the product of the two reduced degrees.
\item For \(|c|\le1\) the Taylor coefficients \(F^{[m]}(c)=\sum_n\binom nm F_nc^{n-m}\) satisfy \(|F^{[m]}(c)|\le\|F\|\), and \(F(c+s)=\sum_mF^{[m]}(c)s^m\) on the closed unit disc in \(s\).
In particular \(\|F(t)-F(t')\|\le\|F\|\,\|t-t'\|\) for \(t'\in\Cp\langle t\rangle\) integral, and \(|F(z)-F(w)|\le\|F\|\,|z-w|\) for \(|z|,|w|\le1\).
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), the powers \(V^n\) are integral, so \(\sum F_nV^n\) converges in the Gauss norm and is bounded by \(\|F\|\).
For (2), divide \(F\) by a scalar of norm \(\|F\|\).
Reduction modulo \(\mathbf m\) is a ring homomorphism from the integral series to \(\overline{\mathbb F}_p[t]\), continuous for the Gauss norm, so it commutes with the convergent composition.
A nonzero polynomial composed with a nonconstant polynomial is nonzero, and degrees multiply.
For (3), the binomial coefficients are integers and \(F_n\to0\).
The difference estimate follows from \(t^n-t'^n=(t-t')\sum_{i<n}t^it'^{n-1-i}\).
\end{proof}

\begin{lemma}\label{le:units}
Let \(F\in\Cp\langle t\rangle\).
If \(|F_0|>|F_n|\) for all \(n\ge1\), then \(F\) is a unit of \(\Cp\langle t\rangle\), so it has no zero on the closed unit disc, and \(\|F^{-1}\|=|F_0|^{-1}\).
Conversely, if \(F\ne0\) and the constant term does not strictly dominate, then \(F\) has a zero on the closed unit disc.
More precisely the number of zeros of \(F\) on the closed unit disc, counted with multiplicity, equals the largest index \(n\) with \(|F_n|=\|F\|\).
\end{lemma}

\begin{proof}
If the constant term strictly dominates, write \(F=F_0(1+h)\) with \(\|h\|<1\) and invert by the geometric series.
The count of zeros is the Weierstrass preparation theorem for \(\Cp\langle t\rangle\) \cite[Ch.~VI, \S2]{Robert}.
If the constant term does not strictly dominate, that index is positive.
\end{proof}

Zeros of entire series, and of series on discs of other radii, are counted by the Newton polygon \cite[Ch.~VI, \S\S1.6, 2.1--2.3]{Robert}.
For a series \(P(z)=\sum c_iz^i\), entire or convergent on a closed disc, the number of zeros with valuation \(\nu\), counted with multiplicity, equals the horizontal length of the segment of slope \(-\nu\) of the lower convex hull of the points \((i,v(c_i))\).
On a closed disc of radius \(r\) this count applies to the nonzero zeros lying in the disc, that is, to \(\nu\ge-\log_pr\).
The zero at the origin is counted by its order of vanishing.

\subsection{Roots of unity and the cyclotomic field}\label{su:roots}

For \(j\ge1\) put
\[
 h_j=\frac1{p^{j-1}(p-1)},\qquad \rho_j=p^{-h_j},\qquad h=h_1=\frac1{p-1},\qquad N=p-1 .
\]
If \(\xi\) is a root of unity of exact order \(p^j\) then \(|\xi-1|=\rho_j\).
Indeed \(\xi-1\) is a root of the Eisenstein polynomial \(\Phi_{p^j}(1+X)\) of degree \(\varphi(p^j)\) and constant term \(p\).
If the order of \(\xi\) is not a power of \(p\), then \(|\xi-1|=1\), since then \(\xi\) reduces to a nontrivial root of unity in \(\overline{\mathbb F}_p\).
Consequently, for \(d\ge2\) with \(e=v(d)\), every \(d\)-th root of unity \(\xi\ne1\) at distance less than one from \(1\) has order \(p^i\) with \(1\le i\le e\).
Since \(Z^d-1=\prod_{\xi^d=1}(Z-\xi)\), we obtain for every \(z\) with \(|z|\le1\)
\begin{equation}\label{eq:rootproduct}
 |z^d-1|=\prod_{\xi^d=1}|z-\xi|.
\end{equation}
We use \eqref{eq:rootproduct} together with the separations \(|\xi-\xi'|=|1-\xi'/\xi|\).

Choose \(\theta\in\Cp\) with \(\theta^{p-1}=-p\) if \(p\) is odd, and \(\theta=2\) if \(p=2\).
Put \(K=\Qp(\theta)\).

\begin{lemma}\label{le:cyclo}
Let \(\zeta\) be a primitive \(p\)-th root of unity.
Then \(K=\Qp(\zeta)\).
The extension \(K/\Qp\) is Galois, totally and tamely ramified of degree \(N=p-1\), with residue field \(\mathbb F_p\) and uniformizer \(\theta\).
Its Galois group consists of the automorphisms \(\sigma_j\), \(j\in\mathbb F_p^\times\), with \(\sigma_j(\zeta)=\zeta^j\), and \(\sigma_j(\theta)=\omega(j)\theta\), where \(\omega(j)\in\Zp\) is the Teichm\"uller lift of \(j\).
\end{lemma}

\begin{proof}
For \(p=2\) all assertions are trivial.
Let \(p\) be odd and \(\varpi=\zeta-1\).
The polynomial \(((1+X)^p-1)/X=p+\binom p2X+\cdots+X^{p-1}\) vanishes at \(\varpi\).
Hence \(\varpi^{p-1}=-p\,w\) with \(w\equiv1\) modulo \(\varpi\).
Since \(p-1\) is prime to \(p\), Hensel's lemma gives \(w=w_1^{p-1}\) with \(w_1\in\Qp(\zeta)\) and \(w_1\equiv1\).
Then \(\theta'=\varpi/w_1\) satisfies \(\theta'^{p-1}=-p\).
The roots of \(X^{p-1}=-p\) are \(\omega\theta'\) with \(\omega\in\mu_{p-1}\subset\Zp\), so \(\theta\in\Qp(\zeta)\).
The polynomial \(X^{p-1}+p\) is Eisenstein, so \([K:\Qp]=p-1=[\Qp(\zeta):\Qp]\) and the fields agree.
All roots of \(X^{p-1}+p\) lie in \(K\), so \(K/\Qp\) is Galois.
An automorphism sends \(\theta\) to \(\omega\theta\) for some \(\omega\in\mu_{p-1}\).
Since \(\theta\equiv\varpi=\zeta-1\) modulo \(\varpi^2\) for the choice \(\theta=\theta'\), and \((\zeta^j-1)/(\zeta-1)\equiv j\) modulo \(\varpi\), the automorphism \(\sigma_j\) multiplies \(\theta'\) by a root of unity with residue \(j\), namely \(\omega(j)\).
The same holds for every root \(\omega\theta'\), since \(\sigma_j\) fixes \(\omega\).
\end{proof}

We use the following estimates for the logarithm and the exponential.
The series \(\log(1+y)\) converges for \(v(y)>0\), and \(\log\) and \(\exp\) are mutually inverse isometries between \(\{v(y)>h\}\) and \(\{v(y)>h\}\) with \(v(\log(1+y))=v(y)\) there.
This follows from \(v(n)\le(n-1)h\) and \(v(n!)\le(n-1)h\), with equality in the first only for \(n=1\) and \(n=p\).
The binomial coefficients satisfy
\begin{equation}\label{eq:binom}
 \binom dj=\frac dj\binom{d-1}{j-1},\qquad v\binom dj\ge e-v(j)\ge e-(j-1)h .
\end{equation}
Equality \(v(j)=(j-1)h\) holds exactly for \(j=1\) and \(j=p\).
If \(p\mid d\), then \(\binom{d-1}{p-1}\equiv1\) modulo \(p\) by Lucas's theorem, since \(d-1\equiv p-1\) modulo \(p\).

\subsection{Renormalization and the normalized class}\label{su:normalized}

Fix an integer \(d\ge2\) and put \(e=v(d)\).
A \emph{profile} is an element \(F\in1+t\Cp\langle t\rangle\).
Put \(A=A(F)=-F(1)\).
When \(A\ne0\) and \(\|F(A^dt)\|\le1\) the composite below is defined by Lemma~\ref{le:compose}, and we set
\begin{equation}\label{eq:R}
 R(F)(t)=-A^{-1}F\big(F(A^dt)^d\big).
\end{equation}
Then \(R(F)(0)=1\).
A \emph{fixed profile} is a profile \(f\) with \(a=-f(1)\ne0\), \(f'(0)\ne0\), \(\|f(a^dt)\|\le1\) and \(R(f)=f\), that is,
\begin{equation}\label{eq:fixed}
 f(0)=1,\qquad f(1)=-a,\qquad f\big(f(a^dt)^d\big)=-a\,f(t).
\end{equation}
For a fixed profile we use throughout
\begin{equation}\label{eq:notation}
\begin{gathered}
 q=-a,\quad x=a^d,\quad b_*=a^{d-1},\quad U(t)=f(xt),\quad S=U^d,\\
 C=-\frac1{f'(0)},\quad G=Cf,\quad u=-G'(1),\quad \tau=aC,\quad k=v(a).
\end{gathered}
\end{equation}
Then \(G(0)=C\), \(G'(0)=-1\), \(G(1)=-aC\) and \(G(S)=-aG\).

\begin{definition}\label{de:normalized}
A fixed profile is \emph{normalized} if \(\|G\|\le1\) and \(|u|=1\).
\end{definition}

The two conditions concern the derivative normalization \(G\) only.
Section~\ref{se:outside} shows that they are not automatic: there are fixed profiles that are not normalized.
The class has two intrinsic descriptions.
First, a fixed profile is normalized if and only if \(\|S-1\|\le|a|\) (Theorem~\ref{th:test}, with \(\sigma=(-1)^d\) and \(q=-a\)).
This is a condition on the inner map alone.
Second, a normalized fixed profile has \(G\equiv t^p-t\) modulo the uniformizer \(\theta\) of \(K\) (Remark~\ref{re:Gmodtheta}).
Within the family of Theorem~\ref{th:strict}, labeled by roots of unity of order \(p^j\), the normalized profiles are exactly those of level \(j=1\).

For even \(d\) put \(g(z)=f(z^d)\).
Then \(q^d=a^d\) and \eqref{eq:fixed} reads
\begin{equation}\label{eq:spatial}
 g(0)=1,\qquad g(1)=q,\qquad g(g(qz))=q\,g(z),
\end{equation}
which is the Cvitanovi\'c--Feigenbaum equation for a map with a critical point of order \(d\) at zero.
For odd \(d\) one has \(q^d=-a^d\), and \eqref{eq:fixed} is not the literal equation \eqref{eq:spatial} for \(f(z^d)\).
Section~\ref{se:cascade} explains what \eqref{eq:fixed} means dynamically for odd \(d\).
The operator \(R\) itself, its fixed points and its derivative are the same for all \(d\).
Section~\ref{se:outside} treats the literal equation with an arbitrary fixed sign.

Galois conjugation acts on everything above.
If \(\sigma\) is a continuous automorphism of \(\Cp\) and \(f\) is a fixed profile, then the coefficientwise conjugate \(f^\sigma\) is a fixed profile with scale \(\sigma(a)\), and it is normalized if \(f\) is.
\section{Normalized profiles: existence and classification}\label{se:class}

This section proves the classification of normalized fixed profiles.
The proof has three steps.
A reduction argument excludes scales of norm at least one, for every fixed profile.
A comparison of two binomial terms pins down the valuation of the scale.
A contraction in a restricted power series ring in two variables, followed by one scalar equation, constructs the profiles and proves uniqueness.

\begin{theorem}\label{th:class}
Let \(d\ge2\) and \(e=v(d)\).
\begin{enumerate}
\item Every fixed profile over \(\Cp\) has \(|a|<1\).
\item Normalized fixed profiles over \(\Cp\) exist if and only if \(p\mid d\).
\item If \(p\mid d\), there are exactly \(p-1\) normalized fixed profiles.
For each \(\beta\in\mathbb F_p^\times\) exactly one of them has \(a/(d\theta)\) congruent to \(\beta\) modulo \(\mathbf m\).
Each has \(k=v(a)=e+h\), its coefficients lie in \(K=\Qp(\zeta_p)\), and \(a\) generates \(K\) over \(\Qp\).
\end{enumerate}
\end{theorem}

The \emph{branches} are these \(p-1\) profiles.
From now on until the end of Section~\ref{se:addresses}, \(f\) denotes a branch, and \eqref{eq:notation} is in force.
Write \(b=a/(d\theta)\), a unit.
For \(p=2\) there is one branch and \(K=\mathbb Q_2\).

\subsection{Scales of norm at least one}\label{su:unitscale}

\begin{lemma}\label{le:derivative}
For every fixed profile, \(d\,a^{d-1}f'(1)=-1\).
Consequently \(C=d\,a^{d-1}u\).
\end{lemma}

\begin{proof}
Differentiate \eqref{eq:fixed} at \(t=0\).
Since \(U(0)=1\) and \(U'(0)=xf'(0)\), the left side gives \(f'(1)\,d\,xf'(0)\) and the right side gives \(-af'(0)\).
Divide by \(af'(0)\ne0\).
Then \(u=-Cf'(1)=C/(da^{d-1})\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:class}(1)]
Suppose \(|a|\ge1\).
Then \(a^{-d}\) lies in the closed unit disc and \(U(a^{-d})=f(1)=-a\), so \(\|U\|\ge|a|\ge1\).
The hypothesis \(\|U\|\le1\) forces \(|a|=1\) and \(\|U\|=1\).
Since \(|x|=1\), the substitution \(t\mapsto xt\) preserves the Gauss norm, so \(\|f\|=1\).
Let \(\overline f\in\overline{\mathbb F}_p[t]\) be the reduction, with \(\overline f(0)=1\).
If \(\overline f\) is constant, every coefficient \(f_n\) with \(n\ge1\) has \(|f_n|<1\), so \(|f'(1)|<1\).
Lemma~\ref{le:derivative} gives \(|f'(1)|=1/|d|\ge1\), a contradiction.
Otherwise \(\overline f\) has degree \(n\ge1\), and so does \(\overline U(t)=\overline f(\overline xt)\).
By Lemma~\ref{le:compose}, the left side of \eqref{eq:fixed} reduces to a polynomial of degree \(n\cdot dn\), and the right side to one of degree \(n\).
Since \(dn^2\ne n\), this is impossible.
\end{proof}

The argument uses neither condition of Definition~\ref{de:normalized}.

\subsection{The valuation of the scale}\label{su:valuation}

Let \(f\) be a normalized fixed profile.
By Theorem~\ref{th:class}(1), \(k=v(a)>0\).
Lemma~\ref{le:derivative} gives \(v(C)=e+(d-1)k>0\).
Write \(G=C-t+D\) with \(D=\sum_{i\ge2}D_it^i\), so \(\|D\|\le1\).
Since \(f=G/C\),
\begin{equation}\label{eq:Ucoeff}
 U(t)=1+\sum_{i\ge1}\gamma_it^i,\qquad \gamma_1=-\frac a{du},\qquad
 \gamma_i=D_i\,C^{i-1}\Big(\frac a{du}\Big)^i\ (i\ge2),
\end{equation}
because \(x/C=a/(du)\) by Lemma~\ref{le:derivative}.
Expanding \(G\) by Taylor's formula at \(1\) and using \(G(1)=-aC\), \(G'(1)=-u\) and \(G^{[m]}=D^{[m]}\) for \(m\ge2\), the equation \(G(S)=-aG\) becomes, after division by \(-a\),
\begin{equation}\label{eq:Gexp}
 G=C-uQ-\sum_{m\ge2}(-1)^m a^{m-1}D^{[m]}(1)\,Q^m,\qquad Q=\frac{1-S}a .
\end{equation}

\begin{proposition}\label{pr:valuation}
A normalized fixed profile has \(p\mid d\) and \(k=e+h\).
\end{proposition}

\begin{proof}
The condition \(\|U\|\le1\) gives \(|\gamma_1|\le1\), that is \(k\ge e\).

Suppose \(k=e\).
Then \(\gamma_1\) is a unit and \(\gamma_i\in\mathbf m\) for \(i\ge2\), so \(\overline U=1+\overline{\gamma_1}t\) and \(\overline S=(1+\overline{\gamma_1}t)^d\) is nonconstant.
The reduction \(\overline G=-t+\overline D\) is nonzero and vanishes at \(0\), so it is nonconstant.
By Lemma~\ref{le:compose}, \(G(S)\) has nonzero reduction, while \(-aG\) reduces to zero.
This is a contradiction, so \(\beta':=k-e>0\).

Then \(v(\gamma_1)=\beta'\) and \(v(\gamma_i)\ge(i-1)v(C)+i\beta'>i\beta'\) for \(i\ge2\).
The coefficient of \(t^i\) in \(S-1=\sum_{j=1}^d\binom dj(U-1)^j\) is a sum of terms \(\binom dj[t^i](U-1)^j\) with \(j\le i\).
By \eqref{eq:binom} such a term has valuation at least \(e-v(j)+i\beta'\), and at least \(i\beta'\) since \(\binom dj\) is an integer.

\emph{Case \(p\nmid d\), or \(\beta'>h\).}
We claim \(S-1=-(a/u)t+aY\) with \(\|Y\|<1\).
The term \(j=1\) contributes \(d\gamma_1t=-(a/u)t\) and \(d\gamma_it^i\) with \(v(d\gamma_i)>e+i\beta'\ge k\) for \(i\ge2\).
For \(j\ge2\) and \(i\ge j\), if \(\beta'>h\) the valuation is at least \(e-(j-1)h+i\beta'\ge e+\beta'+(j-1)(\beta'-h)>k\).
If \(e=0\), it is at least \(i\beta'\ge2\beta'>\beta'=k\).
Since the coefficients tend to zero, the maximum of their norms is attained, which proves \(\|Y\|<1\).
Thus \(Q=t/u-Y\) is integral with reduction \(t/\overline u\).
In \eqref{eq:Gexp} the sum over \(m\) is divisible by \(a\), and \(C\in\mathbf m\).
Hence \(\overline G=-t\), so \(\overline{G(1)}=-1\).
But \(G(1)=-aC\) reduces to zero.
This contradiction excludes \(p\nmid d\), and it excludes \(\beta'>h\) when \(p\mid d\).

\emph{Case \(p\mid d\) and \(\beta'<h\).}
Consider the coefficient of \(t^p\) in \(S-1\).
The term \(j=p\) contributes \(\binom dp\gamma_1^p\), of valuation exactly \(e-1+p\beta'\) because \(\binom{d-1}{p-1}\) is a unit.
The term \(j=1\) contributes \(d\gamma_p\), of valuation greater than \(e+p\beta'\).
For \(1<j<p\) we have \(v(j)=0\), so these terms have valuation at least \(e+p\beta'\).
Hence \([t^p](S-1)\) has valuation exactly \(e-1+p\beta'\), which is less than \(e+\beta'+(p-1)h-1=k\).
For \(i<p\) the same count gives \(v([t^i](S-1))\ge e+i\beta'\).
Now compare the coefficients of \(t^p\) in \(G(S)=G(1)+G'(1)(S-1)+\sum_{m\ge2}G^{[m]}(1)(S-1)^m\).
The linear term contributes \(-u[t^p](S-1)\), of valuation \(e-1+p\beta'\).
A term with \(m\ge2\) contributes products of \(m\) coefficients of degrees \(i_1+\cdots+i_m=p\) with all \(i_l<p\).
Its valuation is at least \(me+p\beta'\ge2e+p\beta'>e-1+p\beta'\), because \(|G^{[m]}(1)|\le1\).
So \([t^p]G(S)\) has valuation \(e-1+p\beta'<k\).
But \([t^p](-aG)\) has valuation at least \(k\).
This is a contradiction.

The remaining possibility is \(p\mid d\) and \(\beta'=h\), that is \(k=e+h\).
\end{proof}

\subsection{The two-variable lift}\label{su:lift}

Assume \(p\mid d\).
Put \(\epsilon=\theta^{p-1}/p\), so \(\epsilon=-1\) for odd \(p\) and \(\epsilon=1\) for \(p=2\).
We now let the scale vary.
Write \(a=d\theta b\) with \(b\) a variable, and impose the relation between \(x\) and \(C\) only at the end.
Let \(\mathcal A=\mathcal O_K\langle b,t\rangle\) be the ring of power series in \(b,t\) with coefficients in \(\mathcal O_K\) tending to zero, with the Gauss norm.
Let \(\mathcal B\subset\mathcal A\) be the set of \(D\) divisible by \(t^2\) with
\[
 \|D-D_0\|\le|\theta|,\qquad D_0=-\epsilon b^{p-1}t^p .
\]
For \(D\in\mathcal B\) define
\begin{equation}\label{eq:liftdefs}
\begin{gathered}
 C=\frac{1-D(b,1)}{1+a},\qquad u=1-\partial_tD(b,1),\qquad
 J=-\frac tu+\sum_{i\ge2}D_i\,(C\theta b)^{i-1}\frac{t^i}{u^i},\\
 Q=-\sum_{j=1}^d\kappa_j\,b^{j-1}J^j,\qquad \kappa_j=\frac1d\binom dj\theta^{j-1},
\end{gathered}
\end{equation}
where \(D_i\in\mathcal O_K\langle b\rangle\) is the coefficient of \(t^i\).
The element \(u\) is a unit of \(\mathcal A\), because \(\partial_tD(b,1)\equiv-p\epsilon b^{p-1}\equiv0\) modulo \(\theta\).
Put \(U=1+\theta bJ\), so that \(Q=(1-U^d)/a\).
Finally set
\begin{equation}\label{eq:T}
 T(D)=t-uQ-\sum_{m\ge2}(-1)^ma^{m-1}D^{[m]}(1)\,Q^m ,
\end{equation}
where \(D^{[m]}(1)\in\mathcal O_K\langle b\rangle\) is the \(m\)-th Taylor coefficient in \(t\) at \(t=1\).

By \eqref{eq:binom}, \(\kappa_j=j^{-1}\binom{d-1}{j-1}\theta^{j-1}\) and \(v(\kappa_j)\ge-v(j)+(j-1)h\ge0\).
Moreover \(\kappa_1=1\) and \(\kappa_p=\epsilon\binom{d-1}{p-1}\equiv\epsilon\) modulo \(p\), since \(\binom{d-1}{p-1}\) is a unit.
Hence \(v(\kappa_j)=0\) exactly for \(j=1\) and \(j=p\).
For other \(j\) the first inequality can be strict.
For example, at \(p=3\), \(d=12\) and \(j=5\) the coefficient \(\binom{11}{4}=330\) is divisible by \(3\).
Since \(|C\theta b|\le|\theta|\), we have \(J=-t/u+\theta J'\) with \(J'\) integral.

The local-prime linear/degree-\(p\) balance for this map occurs in \cite[Sections~8--9]{Hyper}.

\begin{lemma}\label{le:Tmap}
The map \(T\) sends \(\mathcal B\) into \(\mathcal B\).
There is a constant \(c_0\in\mathcal O_K\) with \(c_0\equiv-\epsilon\) modulo \(\theta\) and, for \(D\in\mathcal B\),
\[
 T(D)=c_0\,b^{p-1}u^{1-p}t^p+\theta\,V(D),
\]
where \(V(D)\in\mathcal A\) and \(\|\theta V(D_1)-\theta V(D_2)\|\le|\theta|\,\|D_1-D_2\|\) for \(D_1,D_2\in\mathcal B\).
\end{lemma}

\begin{proof}
First, \(T(D)\) is divisible by \(t^2\).
Its constant term vanishes because \(Q(0)=0\).
Its linear coefficient is \(1-u[t]Q\), and \([t]Q=-[t]J=1/u\).

Next we isolate the terms without a factor \(\theta\).
The quantities \(C\), \(u\), \(u^{-1}\), \(D^{[m]}(1)\) and \(J\) are integral and depend on \(D\) with Lipschitz constant at most \(1\).
For \(C\) and \(D^{[m]}(1)\) this is Lemma~\ref{le:compose}(3), for \(u\) it is the bound on Taylor coefficients, and \(|u_1^{-1}-u_2^{-1}|\le|u_1-u_2|\) for units.
The tail of \(J\) carries the factor \((C\theta b)^{i-1}\) with \(i\ge2\), so \(\theta J'\) has Lipschitz constant at most \(|\theta|\).
The feedback sum in \eqref{eq:T} carries \(a^{m-1}\), of norm at most \(|\theta|\), times integral Lipschitz factors.
In \(uQ\) the terms with \(j\ne1,p\) carry \(\kappa_j\in\theta\mathcal O_K\).
The term \(j=1\) gives \(-uJ=t-u\theta J'\).
The term \(j=p\) gives
\[
 -u\kappa_pb^{p-1}J^p=-u\kappa_pb^{p-1}\Big(-\frac tu\Big)^p+\theta(\cdots)
 =-(-1)^p\kappa_p\,b^{p-1}u^{1-p}t^p+\theta(\cdots),
\]
where the omitted terms involve at least one factor \(\theta J'\).
Substituting in \(T=t-uQ-\cdots\), the term \(t\) cancels, and we obtain the stated form with \(c_0=(-1)^p\kappa_p\).
For odd \(p\), \(c_0=-\kappa_p\equiv-\epsilon\).
For \(p=2\), \(c_0=\kappa_2=d-1\), which is odd, so \(c_0\equiv1=\epsilon\equiv-\epsilon\) modulo \(2\).
Every omitted term is \(\theta\) times a product of integral factors with Lipschitz constant at most one, which gives the bound on \(\theta V\).
Finally, \(u\equiv1\) modulo \(\theta\) on \(\mathcal B\), so \(T(D)\equiv c_0b^{p-1}t^p\equiv D_0\) modulo \(\theta\), and \(T(D)\in\mathcal B\).
\end{proof}

\begin{proposition}\label{pr:contract}
The map \(T\) has a unique fixed point \(D_*\) in \(\mathcal B\).
For every \(b_0\in\Cp\) with \(|b_0|\le1\), the specialization \(D_*(b_0,t)\) is the unique fixed point in the corresponding ball of \(\mathcal O_{\Cp}\langle t\rangle\) of the specialized map \(T_{b_0}\).
\end{proposition}

\begin{proof}
Let \(D_1,D_2\in\mathcal B\) and \(\Delta=D_1-D_2\).
By Lemma~\ref{le:Tmap},
\[
 T(D_1)-T(D_2)=c_0b^{p-1}\big(u_1^{1-p}-u_2^{1-p}\big)t^p+\theta\big(V(D_1)-V(D_2)\big).
\]
Since \(|u_1^{1-p}-u_2^{1-p}|\le|u_1-u_2|\le\|\Delta\|\), the map \(T\) is \(1\)-Lipschitz.
The key point is that the output difference \(\Delta'=T(D_1)-T(D_2)\) has a derivative at \(t=1\) that gains a factor \(\theta\).
Indeed \(\partial_t\Delta'(1)=pc_0b^{p-1}(u_1^{1-p}-u_2^{1-p})+\theta\,\partial_t(V(D_1)-V(D_2))(1)\), and \(|p|\le|\theta|\).
Hence \(|u(T(D_1))-u(T(D_2))|\le|\theta|\,\|\Delta\|\).
Applying Lemma~\ref{le:Tmap} to \(T(D_1)\) and \(T(D_2)\), the leading terms differ by at most \(|\theta|\,\|\Delta\|\) and the remainders by at most \(|\theta|\,\|\Delta'\|\le|\theta|\,\|\Delta\|\).
Therefore \(\|T^2(D_1)-T^2(D_2)\|\le|\theta|\,\|\Delta\|\).
The set \(\mathcal B\) is closed in the complete space \(\mathcal A\).
So \(T^2\) has a unique fixed point \(D_*\).
Since \(T(D_*)\) is also fixed by \(T^2\), it equals \(D_*\).
Uniqueness for \(T\) follows from uniqueness for \(T^2\).

The formulas \eqref{eq:liftdefs} and \eqref{eq:T} commute with the specialization \(b\mapsto b_0\).
All estimates above hold verbatim in \(\mathcal O_{\Cp}\langle t\rangle\), with the ball \(\|D-D_0(b_0,t)\|\le|\theta|\).
This space is not discretely valued, but the contraction argument only uses completeness.
\end{proof}

\subsection{The scalar equation and the proof of the classification}\label{su:scalar}

Let \(C(b),u(b)\in\mathcal O_K\langle b\rangle\) be the quantities \eqref{eq:liftdefs} at \(D_*\), and define the residual
\[
 \mathcal R(b)=C(b)-d\,(d\theta b)^{d-1}u(b)\in\mathcal O_K\langle b\rangle .
\]
Modulo \(\theta\) we have \(D_*(b,1)\equiv-\epsilon b^{p-1}\), \(u\equiv1\) and \(d\in\theta\mathcal O_K\), so
\begin{equation}\label{eq:residual}
 \mathcal R(b)\equiv1+\epsilon b^{p-1}\pmod\theta .
\end{equation}
For odd \(p\) this is \(1-b^{p-1}\), whose roots are the \(p-1\) elements of \(\mathbb F_p^\times\), all simple.
For \(p=2\) it is \(1+b\), with the simple root \(1\).

\begin{lemma}\label{le:scalarroots}
In the closed unit disc of \(\Cp\), the zeros of \(\mathcal R\) are exactly \(p-1\) points \(b_\beta\), one in each residue class \(\beta\in\mathbb F_p^\times\).
They lie in \(\mathcal O_K\).
\end{lemma}

\begin{proof}
If \(\overline{b_0}\) is not a root of \eqref{eq:residual}, then \(|\mathcal R(b_0)|=1\).
Fix \(\beta\in\mathbb F_p^\times\) and its Teichm\"uller lift \(\omega\in\Zp\).
Then \(|\mathcal R(\omega)|\le|\theta|\) and \(|\mathcal R'(\omega)|=1\).
Taylor expansion at \(\omega\) gives \(\mathcal R(b)-\mathcal R(b')=(b-b')(\mathcal R'(\omega)+y)\) with \(|y|\le\max(|b-\omega|,|b'-\omega|)\).
For \(|\theta|\le r<1\), the map \(b\mapsto b-\mathcal R(b)/\mathcal R'(\omega)\) therefore maps the closed disc \(|b-\omega|\le r\) into itself and contracts it by the factor \(r\).
It has a unique fixed point there, which is the unique zero of \(\mathcal R\) in that disc.
These discs exhaust the residue class as \(r\to1\), so the zero is unique in the class.
Starting the iteration at \(\omega\in K\) shows that the zero lies in \(\mathcal O_K\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:class}(2) and (3)]
\emph{Existence.}
Let \(b_\beta\) be as in Lemma~\ref{le:scalarroots}, \(a=d\theta b_\beta\), and let \(D=D_*(b_\beta,t)\), \(C=C(b_\beta)\), \(u=u(b_\beta)\).
Since \(\mathcal R(b_\beta)=0\) and \(a\ne0\), we have \(C=da^{d-1}u\ne0\).
Put \(G=C-t+D\) and \(f=G/C\in K\langle t\rangle\).
Then \(f(0)=1\) and \(f'(0)=-1/C\ne0\).
The definition of \(C\) gives \(C(1+a)=1-D(1)\), hence \(G(1)=-aC\) and \(f(1)=-a\).
Also \(u=1-D'(1)=-G'(1)\), a unit.
The relation \(C=da^{d-1}u\) gives \(x/C=a/(du)=\theta b_\beta/u\), and comparing with \eqref{eq:Ucoeff} shows \(f(xt)=1+\theta b_\beta J=U\).
So \(\|f(xt)\|\le1\).
Since \(D=T(D)\), the identity \eqref{eq:Gexp} holds, and it is equivalent to \(G(S)=-aG\), that is, to \eqref{eq:fixed}.
Thus \(f\) is a normalized fixed profile with \(a/(d\theta)=b_\beta\equiv\beta\).
Its coefficients lie in \(K\), because \(D_*\) and \(b_\beta\) do.

\emph{Uniqueness.}
Let \(f\) be any normalized fixed profile.
By Proposition~\ref{pr:valuation}, \(p\mid d\) and \(b=a/(d\theta)\) is a unit.
Define \(D=G-C+t\).
By Lemma~\ref{le:derivative} and the identities after \eqref{eq:notation}, the quantities \(C,u\) and \(U\) of \(f\) are given by \eqref{eq:liftdefs} specialized at \(b\), and \eqref{eq:Gexp} says \(D=T_b(D)\).
The argument of Lemma~\ref{le:Tmap} applies to any integral \(D\) with \(|C|\le1\) and \(u\) a unit, and gives \(T_b(D)\equiv c_0b^{p-1}u^{1-p}t^p\) modulo \(\theta\).
Hence \(D\equiv c_0b^{p-1}u^{1-p}t^p\), so \(u=1-D'(1)\equiv1\), and \(D\) lies in the ball of Proposition~\ref{pr:contract}.
By that proposition \(D=D_*(b,t)\).
The relation \(C=da^{d-1}u\) of Lemma~\ref{le:derivative} says \(\mathcal R(b)=0\).
By Lemma~\ref{le:scalarroots}, \(b=b_\beta\) for some \(\beta\), and then \(f\) is the profile constructed above.
Together with Proposition~\ref{pr:valuation} this proves (2) and the count in (3).

\emph{The field.}
We have \(v(a)=e+1/(p-1)\), whose denominator is \(p-1\).
So the ramification index of \(\Qp(a)/\Qp\) is at least \(p-1=[K:\Qp]\), and \(\Qp(a)=K\).
Lemma~\ref{le:cyclo} identifies \(K\) with \(\Qp(\zeta_p)\).
\end{proof}

\begin{remark}\label{re:Gmodtheta}
At a branch, \(b^{p-1}\equiv1\) modulo \(\theta\) for odd \(p\), so \(D\equiv t^p\) and
\[
 G\equiv t^p-t,\qquad Q\equiv t-t^p\pmod\theta .
\]
The same congruences hold for \(p=2\), where signs are immaterial modulo \(2\).
These two reductions are used repeatedly below.
For \(p=2\) and \(d=2\) the branch is defined over \(\mathbb Q_2\) and has \(v_2(a)=2\).
\end{remark}

\subsection{Returns of primitive period \texorpdfstring{\(m\ge3\)}{m>=3}}\label{su:primitive}

Period doubling is the case \(m=2\) of renormalization equations in which the critical orbit comes back near the critical point after \(m\) steps.
This subsection shows that the balance of two binomial terms and the lift of Section~\ref{su:lift} extend to every primitive period \(m\ge3\), in an explicit chart.
The new difficulty is that the intermediate points of the critical orbit are unknowns, and their \(d\)-th powers must be lifted before the points themselves.
In this subsection only, \(f\), \(q\), \(C\) and \(G\) have the meaning given here, and the branch notation \eqref{eq:notation} is suspended.

Let \(m\ge3\) and \(d\ge2\).
For a profile \(F\) put \(g(z)=F(z^d)\) and \(Q=g^{\circ m}(0)\).
When \(Q\ne0\) and the composites are defined on the closed unit disc, \(g^{\circ m}(Qz)\) is a series in \(z^d\), and we define the profile \(R_m(F)\) by \(R_m(F)(z^d)=Q^{-1}g^{\circ m}(Qz)\).
A \emph{fixed point of \(R_m\)} is a profile \(f\) with \(f'(0)\ne0\) and
\begin{equation}\label{eq:primfixed}
 g^{\circ m}(qz)=q\,g(z),\qquad q=g^{\circ m}(0)\ne0,\qquad g(z)=f(z^d).
\end{equation}
For \(m=2\) and even \(d\) this is \eqref{eq:spatial}.
For a fixed point we put \(C=-1/f'(0)\), \(G=Cf\), \(z_i=g^{\circ i}(0)\) and \(y_i=z_i^d\).
Thus \(z_1=1\), \(z_m=q\) and \(z_{i+1}=G(y_i)/C\).

\begin{definition}\label{de:primchart}
Let \(m\ge3\), \(l=m-1\), let \(p\ge m\) be a prime and \(d\) a multiple of \(p\), and put \(k=e+h\) and \(s=(d-1)k/l\).
Assume \(s>2e+h\).
Fix distinct integers \(n_1=1,n_2,\ldots,n_l\) in \(\{1,\ldots,p-1\}\).
A fixed point \(f\) of \(R_m\) lies in the \emph{chart} \((n_i)\) if
\begin{enumerate}
\item \(\|G\|\le1\), \(v(C)=e+s\) and \(v(q)=k\);
\item for \(1\le i\le l\), \(z_i\) is a unit, \(y_i\equiv n_i\) modulo \(\mathbf m\), and \(G'(y_i)\) is a unit;
\item for \(1\le i\le l\), the series \(g^{\circ i}(qz)\) maps the closed unit disc into the open unit disc about \(z_i\).
\end{enumerate}
\end{definition}

Since \(s\) grows linearly with \(d\), the inequality \(s>2e+h\) holds for every sufficiently large multiple \(d\) of \(p\).
Condition (3) makes all the composites defined, by Lemma~\ref{le:compose}(1).
For a primitive \(p\)-th root of unity \(\zeta\) put
\[
 b_0=\zeta-1,\qquad y_i^0=\frac{\zeta^{n_i}-1}{\zeta-1}\quad(1\le i\le l),
\]
so that \(y_1^0=1\) and \(y_i^0\equiv n_i\) modulo \(\mathbf m\).

\begin{theorem}\label{th:primitive}
Let \(m\), \(p\), \(d\) and \((n_i)\) be as in Definition~\ref{de:primchart}.
\begin{enumerate}
\item The fixed points of \(R_m\) in the chart \((n_i)\) correspond bijectively to the tuples \((\zeta,Z_2,\ldots,Z_l,C_0)\), where \(\zeta\) is a primitive \(p\)-th root of unity, \(Z_i^d=y_i^0\), and, with \(Z_1=1\),
\begin{equation}\label{eq:primradical}
 C_0^{\,l}=(d\,b_0\,y_l^0)^{d-1}\prod_{i=1}^l\big(-d\,Z_i^{d-1}\big).
\end{equation}
The fixed point attached to the tuple has \(|z_i-Z_i|\le p^{e-s}\), \(C/C_0\equiv1\) and \(q/(d\,b_0\,y_l^0)\equiv1\) modulo \(\mathbf m\).
There are exactly \((p-1)\,l\,d^{\,l-1}\) of them.
\item Each of them is simple: the derivative at \(f\) of \(F\mapsto R_m(F)-F\) is invertible on \(t\,\Cp\langle t\rangle\).
\item The closed field generated by the coefficients of \(f\) is \(\Qp(\zeta,Z_2,\ldots,Z_l,C_0)\).
\item The points \(z_1,\ldots,z_l\) lie in pairwise distinct residue discs of units, and the first return of \(0\) to the disc \(|z|\le|q|\) occurs at time \(m\).
\end{enumerate}
\end{theorem}

Part (3) describes the field by radicals and asserts no linear disjointness of the radicals.
Write \(\mathbb D\) for the closed unit disc.
The image of \(q\mathbb D\) under \(g^{\circ m}\) has supremum norm
\(\|g^{\circ m}(q\,\cdot)\|=|q|\,\|G\|/|C|=|q|/|C|>|q|\).
The distinct residues in Definition~\ref{de:primchart}(2) separate the intermediate unit discs.
If two of the \(n_i\) coincide, the equations below may still lift, but the conclusion of part (4) fails.
For \(l=1\) the same normalization gives \(v(C)=e+(d-1)k\) and the same binomial tie in degree \(p\), which is the mechanism of Proposition~\ref{pr:valuation}.

\begin{proof}
\emph{The equations.}
Let \(f\) lie in the chart.
Put \(A_i=d\,z_i^{d-1}G'(y_i)\), \(B_1=-q^d/C\) and \(B_{i+1}=A_iB_i/C\), and write \(w_i=B_i/z_i\) for \(1\le i\le l\).
Let \(P_w(X)=((1+wX)^d-1)/(dw)\), and define
\[
 V_1(t)=\frac{G(q^dt)-C}{-q^d},\qquad
 V_{i+1}(t)=\frac{G\big(y_i(1+w_iV_i(t))^d\big)-G(y_i)}{A_iB_i}\quad(1\le i\le l).
\]
Each \(V_i\) has constant term \(0\) and linear coefficient \(1\).
By induction, \(g^{\circ i}(qz)=z_i+B_iV_i(z^d)\) for \(1\le i\le l+1\).
For \(i=1\) this is \(g(qz)=G(q^dz^d)/C\), and the inductive step is \(g(z_i(1+w_iV_i))=G(y_i(1+w_iV_i)^d)/C\).
Comparing linear coefficients in \eqref{eq:primfixed} gives
\begin{equation}\label{eq:primderiv}
 C^{\,l}=q^{d-1}\prod_{i=1}^lA_i .
\end{equation}
Hence \(B_{l+1}=-q^d\prod_iA_i/C^{l+1}=-q/C\).
Since \(z_{l+1}=q\), the fixed point equation reads \(q-(q/C)V_{l+1}=qG/C\), that is,
\begin{equation}\label{eq:primshape}
 G=C-V_{l+1},\qquad G(y_i)=C\,z_{i+1}\quad(1\le i\le l),\qquad z_{l+1}=q .
\end{equation}
Conversely, let \(G\) with \(G(0)=C\) and \(G'(0)=-1\), units \(z_i\) with \(z_1=1\), \(y_i=z_i^d\) and \(q\) satisfy \eqref{eq:primderiv} and \eqref{eq:primshape}, with integral \(V_i\).
Then \(z_{i+1}=g(z_i)\), the induction reconstructs \(g^{\circ i}(qz)\), and \(q-(q/C)V_{l+1}=qG/C\) is \eqref{eq:primfixed}.

Since \(v(A_i)=e\) and \(dk=k+ls\), we have \(v(B_1)=dk-e-s=h+(l-1)s\), and each step lowers the valuation by \(s\).
So \(v(w_i)=h+(l-i)s\) for \(i\le l\).
Write \(w_l=\theta b\) with \(b\) a unit.
From \(B_{l+1}=A_lB_l/C=-q/C\),
\begin{equation}\label{eq:primq}
 q=-A_lB_l=-d\,\theta b\,y_l\,G'(y_l).
\end{equation}

\emph{The transports.}
The coefficient of \(X^j\) in \(P_w\) is \(\binom dj w^{j-1}/d\), of valuation at least \((j-1)v(w)-v(j)\ge(j-1)(v(w)-h)\) by \eqref{eq:binom}.
So \(P_w\) is integral when \(v(w)\ge h\), and its nonlinear coefficients have valuation at least \(v(w)-h\).
Taylor expansion at \(y_i\) with the increment \(d\,w_iy_iP_{w_i}(V_i)\) gives
\begin{equation}\label{eq:primtransport}
 V_{i+1}=P_{w_i}(V_i)+\sum_{a\ge2}\frac{G^{[a]}(y_i)}{G'(y_i)}\,(d\,w_iy_i)^{a-1}P_{w_i}(V_i)^a ,
\end{equation}
with \(G^{[a]}(y_i)\) integral by Lemma~\ref{le:compose}(3).
The outer terms have valuation at least \(e+v(w_i)\ge e+h\).
Writing \(G=C-t+D\) with \(D\in t^2\mathcal O_{\Cp}\langle t\rangle\), we have \(V_1=t-\sum_{j\ge2}D_jq^{d(j-1)}t^j\), with error of valuation at least \(dk>s\).
For \(i<l\) every nonlinear term of \eqref{eq:primtransport} has valuation at least \(s\).
By induction all \(V_i\) are integral and \(\|V_l-t\|\le p^{-s}\).
At \(w_l=\theta b\) only the degrees \(1\) and \(p\) of \(P_{\theta b}\) survive reduction, since \(v(j)<(j-1)h\) for other \(j\ge2\).
The coefficient of degree \(p\) is \(\binom{d-1}{p-1}\theta^{p-1}b^{p-1}/p\equiv-b^{p-1}\), by Lucas's theorem.
Hence
\begin{equation}\label{eq:primred}
 \overline{V_{l+1}}=t-\bar b^{\,p-1}t^p .
\end{equation}

\emph{Separation of the orbit variables.}
Fix residue classes for \(z_2,\ldots,z_l\) and treat these as unit parameters.
Treat \(y_2,\ldots,y_l\) as independent unknowns in the classes \(n_i\), with \(y_1=1\).
The other unknowns are \(D\in t^2\mathcal O_{\Cp}\langle t\rangle\), the unit \(b\), and \(c=C/\gamma\), where \(\gamma\) is a fixed scalar of valuation \(e+s\).
Define \(B_l=\theta bz_l\), then \(B_i=CB_{i+1}/A_i\) for \(i<l\), then \(q\) by \eqref{eq:primq}, and the \(V_i\) by \eqref{eq:primtransport} with the given \(V_1\).
Given \(y_i=z_i^d\), the relation \(B_1=-q^d/C\) is equivalent to \eqref{eq:primderiv}, so these definitions agree with the previous ones.
The unknowns satisfy the shape equation \(G=C-V_{l+1}\) in \(t^2\mathcal O_{\Cp}\langle t\rangle\), the \(l\) orbit equations of \eqref{eq:primshape}, and \eqref{eq:primderiv} divided by \(\gamma^l\).
All of them are integral analytic in the unknowns and the parameters on the box where the \(G'(y_i)\) are units, and the bounds of the previous paragraph hold coefficientwise, also for differences.

By \eqref{eq:primred} the reduced shape equation gives \(\overline D=\bar b^{\,p-1}t^p\).
The orbit equation at \(y_1=1\) reduces to \(\bar b^{\,p-1}=1\), because \(C\in\mathbf m\).
The other orbit equations reduce to \(-\bar y_i+\bar b^{\,p-1}\bar y_i^{\,p}=0\), whose roots \(n_i\) are simple.
On this reduction \(\overline{G'}=-1\).
The right side of \eqref{eq:primderiv} divided by \(\gamma^l\) has valuation zero and, by \eqref{eq:primq}, a reduction independent of \(c\).
So \(\bar c\) is one of \(l\) simple roots, since \(p\nmid l\).
Eliminate the reduced shape equation first, using its identity pivot on the entire Tate tail.
The remaining reduced Jacobian in \(b,y,c\) is triangular with pivots
\((p-1)\bar b^{\,p-2}\), the entries \(-1\), and \(l\bar c^{\,l-1}\).
Lift the inverse by the same elimination to the inverse of an integral operator \(M\), with \(\|M^{-1}\|\le1\).
On a closed ball of radius \(\rho<1\) about the initial lift, write \(\mathbf v\) for the vector of unknowns.
The map \(\mathbf v\mapsto\mathbf v-M^{-1}\mathrm{Res}(\mathbf v,z)\) has Lipschitz constant at most the maximum of \(\rho\) and the norm of the error of the lifted Jacobian.
The normalized terms of positive valuation in the transports have uniformly small integral analytic remainders, and the other nonlinear Taylor differences on this ball have the factor \(\rho\), by the Hasse expansion and the geometric series for unit inverses.
Choosing \(\rho\) to contain the initial residual gives a unique lift of each reduced solution.
Enlarging \(\rho\) proves uniqueness on the open residue ball, and every solution reduces as above.
Comparing the maps and absorbing the contracted unknown difference proves that the solution is \(1\)-Lipschitz in \(z\) within its residue class.
On a sufficiently small closed parameter polydisc about any given \(z\), the same estimates hold in the Gauss norm of the parameter Tate algebra, so uniform iteration makes the solution analytic in \(z\).

\emph{The gain on the powers.}
Let \(\zeta=1+b_0\) be the primitive \(p\)-th root of unity with \(b_0/\theta\equiv b\).
We claim that \(v(b-b_0/\theta)\ge s\) and \(v(y_i-y_i^0)\ge s\), and that these differences are \(p^{-s}\)-Lipschitz in \(z\).
Put \(W_i=P_{\theta b}(V_l(y_i))\).
By \eqref{eq:primshape}, \(V_{l+1}(y_i)=C(1-z_{i+1})\), of valuation at least \(e+s\).
By \eqref{eq:primtransport} with \(i=l\), \(V_{l+1}(y_i)=W_i+H(W_i)\), where \(H\) is a series starting in degree two with coefficients of norm at most \(p^{-e-h}\).
Hence \(v(W_i)\ge e+s\).
Comparing two parameter values, the variation of \(H\) at fixed \(W\) carries the factor \(W_i^2\), and the variation in \(W\) has constant at most \(p^{-e-h}\).
Absorption gives the Lipschitz constant \(p^{-e-s}\) for \(W_i\).
Since \(\|V_l-t\|\le p^{-s}\), with the same bound on differences, and \(P_{\theta b}\) is integral, \(P_{\theta b}(y_i)\) has valuation at least \(s\) and is \(p^{-s}\)-Lipschitz.
For \(i=1\), \(P_{\theta b}(1)\) is an integral polynomial in \(b\) with reduction \(1-\bar b^{\,p-1}\).
It vanishes at \(b=b_0'/\theta\) for each of the \(p-1\) values \(b_0'=\zeta'-1\), because \(p\mid d\), and these values have distinct residues.
So \(P_{\theta b}(1)=(b-b_0/\theta)\,\Psi(b)\) with \(\Psi\) a unit on the residue class, which proves the claim for \(b\).
For \(i\ge2\), \(P_{\theta b}(y)-P_{b_0}(y)\) is divisible by \(b-b_0/\theta\), so \(P_{b_0}(y_i)\) has valuation at least \(s\).
Now \(P_{b_0}(y_i^0)=(\zeta^{n_id}-1)/(db_0)=0\), and \(P_{b_0}(y)\equiv y-y^p\) because \((b_0/\theta)^{p-1}\equiv1\).
Factoring by \(y-y_i^0\) leaves a unit quotient, whose reduction is the derivative \(1\) of \(y-y^p\).
This proves the claim for \(y_i\).

\emph{The roots.}
Choose roots \(Z_i\) of \(Z_i^d=y_i^0\) for \(2\le i\le l\), and put
\[
 \Phi_i(z)=Z_i\exp\big(d^{-1}\log(y_i(z)/y_i^0)\big).
\]
The logarithm has valuation at least \(s\), and \(s-e>h\), so the exponential converges and is an isometry, and \(\Phi_i(z)^d=y_i(z)\).
By the previous paragraph \(\Phi\) maps the closed ball \(|z_i-Z_i|\le p^{e-s}\) into itself and contracts with constant \(p^{e-s}<1\).
Its unique fixed point solves \(y_i=z_i^d\), and with it all the equations.
The resulting profile lies in the chart: \(G\) is integral, \(v(C)=e+s\), \(v(q)=k\) by \eqref{eq:primq}, the \(G'(y_i)\) are units, and condition (3) holds because \(|B_i|<1\) and the \(V_i\) are integral.
Conversely, for a fixed point in the chart, \(z_i\exp(-d^{-1}\log(y_i/y_i^0))\) is a root of \(y_i^0\), and \(z\) is the fixed point of \(\Phi\) for these roots.
Two distinct roots of \(y_i^0\) are at distance at least \(p^{-h}>p^{e-s}\), so distinct root tuples give distinct fixed points.

\emph{Count and field.}
Take \(\gamma=C_0\).
Then \(q/(d\,b_0\,y_l^0)\), \(A_i/(-dZ_i^{d-1})\) and \(z_i/Z_i\) reduce to \(1\), so the right side of \eqref{eq:primderiv} divided by \(C_0^l\) reduces to \(1\).
The \(l\) roots \(\bar c\) are the residues of the \(l\)-th roots of unity, which correspond to the \(l\) choices of \(C_0\) in \eqref{eq:primradical}.
This gives the bijection of part (1), the congruences and the count \((p-1)\,l\,d^{\,l-1}\).
Put \(F_0=\Qp(\zeta,Z_2,\ldots,Z_l,C_0)\), a finite extension of \(\Qp\) containing \(\theta\) by Lemma~\ref{le:cyclo}.
The equations have coefficients in \(F_0\), and the initial lifts \(b=b_0/\theta\), \(D=t^p\), \(y=y^0\), \(c=1\), \(z=Z\) lie in \(F_0\).
So all contractions run in \(F_0\), and \(f\) has coefficients in \(F_0\).
Conversely, let \(E\) be the closed field generated by the coefficients of \(f\).
It contains \(C\), the orbit \(z_i\), the \(y_i\), \(q\) and, by \eqref{eq:primq}, \(\theta b\).
The polynomial \(((1+\theta bY)^p-1)/(p\theta b)\) reduces to \(Y-Y^p\), so its root \(Y\equiv1\) is simple and lies in \(E\).
This root is \(b_0/(\theta b)\), so \(\zeta\in E\), hence \(y_i^0\in E\) and \(Z_i=z_i\exp(-d^{-1}\log(y_i/y_i^0))\in E\).
Finally \(C_0/C\) is the simple root near \(1\) of \(Y^l=C_0^l/C^l\), whose right side lies in \(E\), so \(C_0\in E\).
Thus \(E=F_0\), which is part (3).
The field generated by the coefficients is already closed, as a \(\Qp\)-subspace of the finite extension \(F_0\).

\emph{Simplicity.}
The intermediate composites have strict Gauss distance less than one from their unit centers, so the return operator is analytic in a neighborhood of \(f\).
For a nearby profile \(F\), define \(C,G\), the actual orbit and the forward transports as above, and put \(\Lambda=q^{d-1}\prod_iA_i/C^l\).
The residual is \((C-G-\Lambda V_{l+1})/C\), with linear numerator coefficient \(1-\Lambda\).
Adjoin the actual orbit variables and \(q\) by successive evaluation equations, whose linearization in these variables has identity diagonal.
Adjoin \(y_i=z_i^d\) and use \eqref{eq:primq} to introduce \(b\), with nonzero pivot \(-d\theta y_lG'(y_l)\).
On the power and orbit equations the forward \(B_i\) are \(\Lambda\) times the backward \(B_i\), since both satisfy the same recurrence and their last values are related by \eqref{eq:primq}.
The higher residuals computed with \(\Lambda V_{l+1}\) for the forward transports and with \(V_{l+1}\) for the backward transports therefore differ by analytic multiples of \(1-\Lambda\), by Taylor expansion in the common scale factor of the \(w_i\).
Eliminating the linear equation thus gives the backward shape equation as well as \eqref{eq:primderiv}, the latter up to a nonzero scalar factor.
After the first lift the power equations \(y_i=z_i^d\) become \(z_i-\Phi_i(z)=0\) by division by the divided differences of the \(d\)-th power, whose values at the solution are \(dz_i^{d-1}\ne0\).
The derivative of \(\Phi\) has norm less than one, so the identity minus it is invertible by the geometric series.
Together with the invertible reduced linearization of the first lift, these eliminations give an invertible derivative on \(t\,\Cp\langle t\rangle\).

\emph{The return time.}
By Definition~\ref{de:primchart}(2), \(\bar z_i^{\,d}=n_i\) are distinct, so the \(z_i\), \(1\le i\le l\), lie in distinct residue discs of units.
They are outside the disc \(|z|\le|q|\), while \(z_m=q\) is in it.
\end{proof}
\section{Three discs of convergence}\label{se:radii}

Three different power series attach to the problem, and their discs of convergence are different.
The spatial map \(g(z)=f(z^d)\) of a branch is a series in the spatial variable.
The free profile is a series in the scale \(a\), with values in a Tate algebra, obtained by solving the renormalization equation with the scale left free.
The free scalar \(E=C/(du)\) attached to the free profile is a scalar series in \(a\).
We call \(p\) \emph{wild} if \(p\mid d\) and \emph{tame} otherwise.
We determine the spatial and free-profile radii, and the free-scalar radius at every wild prime.
At tame primes the scalar is integral, and its radius and boundary behavior are investigated below.
Sections~\ref{su:wildscalar} and~\ref{su:tamescalar} study the arithmetic of the free scalar.
They are the one place in the paper where the object is a scalar series, rather than a branch, a field or a fixed point.

\subsection{The spatial radius}

\begin{theorem}\label{th:spatial}
Let \(p\mid d\) and let \(f\) be a branch.
The Taylor series of \(f\) at \(0\) has radius of convergence \(R_*=p^{dh/(d-1)}\), and that of \(g(z)=f(z^d)\) has radius \(p^{h/(d-1)}\).
Neither series converges at any point of its boundary circle.
For \(d=p=2\) the spatial radius is \(2\).
\end{theorem}

\begin{proof}
By \eqref{eq:Ucoeff}, \(|\gamma_1|=|\theta|\) and \(|\gamma_i|\le|C|^{i-1}|\theta|^i\) for \(i\ge2\), since \(|a/(du)|=|\theta|\) and \(|D_i|\le1\).
Here \(|C\theta|=p^{-(e+(d-1)k+h)}=p^{-dk}\).
For \(1\le r<p^{dk}\) the ratio of the \(i\)-th term to the linear term of \(U-1\) on radius \(r\) is at most \((|C\theta|r)^{i-1}\le|C\theta|r<1\).
Hence \(\|U-1\|_r=|\theta|r\), and by multiplicativity of \(\|\cdot\|_r\),
\begin{equation}\label{eq:Snorm}
 \|S\|_r=\max(1,|\theta|r)^d\qquad(1\le r<p^{dk}).
\end{equation}
The identity \(G=-a^{-1}G\circ S\) holds as power series near \(0\).
If \(G\) converges on the closed disc of radius \(\rho\ge1\) and \(\max(1,|\theta|r)^d\le\rho\), then \(G\circ S\) converges on the closed disc of radius \(r\) by Lemma~\ref{le:compose} after rescaling.
So the power series of \(G\) converges there.
Starting from \(\rho_0=1\) and putting \(\rho_{n+1}=p^h\rho_n^{1/d}\), this shows convergence on every closed disc of radius \(\rho_n\).
The sequence increases to the fixed point \(R_*=p^{dh/(d-1)}\) of \(\rho\mapsto p^h\rho^{1/d}\).
Note \(R_*<p^{dk}\).

Suppose the series converged at one point of the circle \(|t|=R_*\).
Then its terms tend to zero there, so \(M=\|G\|_{R_*}<\infty\) and \(G\) converges on the closed disc of radius \(R_*\).
By \eqref{eq:Snorm}, \(\|S\|_{R_*}=(|\theta|R_*)^d=R_*\), and the normalized reduction of \(S\) on radius \(R_*\) is a nonzero multiple of \(t^d\), because the linear term of \(U-1\) strictly dominates there.
By Lemma~\ref{le:compose}(2) after rescaling both discs to the unit disc, \(\|G\circ S\|_{R_*}=\|G\|_{R_*}=M\).
But \(\|G\circ S\|_{R_*}=|a|\,\|G\|_{R_*}=|a|M\) with \(|a|<1\).
This is a contradiction.
Taking \(d\)-th roots of radii gives the statement for \(g\).
For \(d=p=2\), \(p^{h/(d-1)}=2\).
\end{proof}

The proof shows more: the reduced degree of \(G\) on radius \(R_*\) would be multiplied by \(d\) under composition with \(S\), while the right side \(-aG\) has the same reduced degree as \(G\).

\subsection{The free profile}

We now leave the scale free.
Let \(a\) be an indeterminate, and consider unknowns \(D=\sum_{n\ge0}D^{(n)}(t)a^n\) with \(D^{(n)}\in t^2K[t]\).
Define \(C,u,U,Q\) and \(T_a(D)\) by the formulas
\[
\begin{gathered}
 C=\frac{1-D(1)}{1+a},\quad u=1-D'(1),\quad
 U=1-\frac a{du}t+\sum_{i\ge2}D_iC^{i-1}\Big(\frac a{du}\Big)^it^i,\quad Q=\frac{1-U^d}a,\\
 T_a(D)=t-uQ-\sum_{m\ge2}(-1)^ma^{m-1}D^{[m]}(1)Q^m .
\end{gathered}
\]
These are formal power series in \(a\) whose coefficients are polynomials in \(t\): the \(i\)-th term of \(U-1\) is divisible by \(a^i\), so each coefficient of \(a^n\) involves only finitely many terms.

\begin{lemma}\label{le:formal}
There is a unique \(D\) as above with \(D=T_a(D)\).
It satisfies \(D\equiv0\) modulo \(a\).
\end{lemma}

\begin{proof}
Write \(Q=-\sum_{j=1}^d\binom dj a^{j-1}Y^j/d^j\) with
\[
 Y=\frac{d(U-1)}a=-\frac tu+\sum_{i\ge2}dD_iC^{i-1}a^{i-1}\frac{t^i}{(du)^i}.
\]
This is the binomial expansion of \(1-U^d\) with \(U-1=aY/d\).
The term \(j=1\) of \(-uQ\) is \(uY=-t+a(\cdots)\).
Every other term of \(T_a(D)-t-uY\) carries a positive power of \(a\).
Hence \(T_a(D)=a\Psi(D)\), where \(\Psi(D)\) modulo \(a^n\) depends only on \(D\) modulo \(a^n\).
The equation \(D=a\Psi(D)\) therefore determines the coefficients \(D^{(n)}\) recursively and uniquely, starting from \(D^{(0)}=0\).
\end{proof}

\begin{definition}\label{de:free}
The \emph{free profile} is \(f^{\rm fr}=(C-t+D)/C=\sum_nF_n(t)a^n\), with \(D\) from Lemma~\ref{le:formal}.
Its \emph{radius} is \(\big(\limsup_n\|F_n\|^{1/n}\big)^{-1}\).
The \emph{free scalar} is \(E=C/(du)\in K[[a]]\).
\end{definition}

The free profile satisfies \(f^{\rm fr}(a,aEt)=U\) and \(f^{\rm fr}\big(a,f^{\rm fr}(a,aEt)^d\big)=-af^{\rm fr}(a,t)\) as formal series in \(a\).
Indeed \(aE\cdot(-1/C)=-a/(du)\) and \((aE)^i/C=C^{i-1}(a/(du))^i\), which gives the first identity.
The second is the Taylor expansion at \(1\) that turned \eqref{eq:fixed} into \eqref{eq:Gexp}.
Also \(E=-1/(d\,\partial_tf^{\rm fr}(a,1))\), since \(\partial_tf^{\rm fr}(a,1)=-u/C\).
A branch is a fixed profile whose scale satisfies \(aE=a^d\).
But the free profile need not converge at the scale of a branch, as the next theorem shows.

The two-parameter germ and the local-prime linear/degree-\(p\) balance occur in \cite[Sections~8--9]{Hyper}.
Here we determine its exact \(p\)-adic profile radius and construct the fixed branches at the normalized scales.

\begin{theorem}\label{th:free}
The free profile has radius \(p^{-k}=|d\theta|\) if \(p\mid d\), and radius \(1\) if \(p\nmid d\).
In both cases it diverges at every point of the boundary circle, in the sense that \(\|F_n\|\rho^n\not\to0\) for the radius \(\rho\).
\end{theorem}

\begin{proof}
\emph{The case \(p\mid d\).}
Let \(D_*\in\mathcal O_K\langle b,t\rangle\) be the fixed point of Proposition~\ref{pr:contract}.
At \(b=0\) the map \(T\) is identically zero, because then \(a=0\) and \(Q=-J=t/u\).
So \(D_*(0,t)=0\).
Substituting \(b=a/(d\theta)\) turns \eqref{eq:liftdefs} and \eqref{eq:T} into the formulas defining \(T_a\).
Hence \(D_*(a/(d\theta),t)\) is a formal solution, and by Lemma~\ref{le:formal} it is the free solution.
Since \(C(0)=1\), we may write \(C(b)=1+bc_1(b)\) with \(c_1\) integral, and \(1/C=\sum_n(-bc_1)^n\in\mathcal O_K[[b]]\).
So every coefficient of \(b^n\) in \(f^{\rm fr}=1-t/C+D/C\) has Gauss norm at most \(1\), and \(\|F_n\|\le|d\theta|^{-n}\).
This gives radius at least \(|d\theta|\).
The coefficient of \(t\) in \(f^{\rm fr}\) is \(-1/C\).
By \eqref{eq:residual} and \(D_*(b,1)\equiv-\epsilon b^{p-1}\), the series \(C\) reduces to \(1+\epsilon b^{p-1}\), so \(-1/C\) reduces to \(-\sum_n(-\epsilon)^nb^{n(p-1)}\) in \(\mathbb F_p[[b]]\).
Infinitely many coefficients of \(b\) in \(-1/C\) are therefore units.
For those \(n\), \(\|F_n\|=|d\theta|^{-n}\), so \(\|F_n\||d\theta|^n\not\to0\).

\emph{The case \(p\nmid d\).}
Now \(1/d\) is a unit and the binomial coefficients are integers.
By induction on the order in \(a\), the free solution \(D\), the series \(C\) and \(u\), and hence \(1/u\), \(1/C\), \(E\) and \(f^{\rm fr}\), have coefficients in \(\Zp[t]\).
So \(\|F_n\|\le1\) and the radius is at least \(1\).
Suppose \(\|F_n\|\to0\).
Then \(f^{\rm fr}\) is a restricted series in \((a,t)\) with integral coefficients, and its reduction \(\overline f\) is a polynomial in \(\mathbb F_p[a,t]\).
Since \(D\equiv0\) modulo \(a\) and \(C(0)=1\), we have \(\overline f(0,t)=1-t\).
So \(\overline f\) has positive degree \(n\) in \(t\), with leading coefficient \(\ell(a)\ne0\).
The reduction \(\overline E=-1/(d\,\partial_t\overline f(a,1))\) is a rational function with \(\overline E(0)=1/d\ne0\).
Reducing the formal identity \(f^{\rm fr}(f^{\rm fr}(aEt)^d)=-af^{\rm fr}(t)\) gives an identity of polynomials in \(t\) over the field \(\mathbb F_p((a))\).
The left side has degree \(dn^2\), since \(a\overline E\ne0\), and the right side has degree \(n\).
This contradiction shows \(\|F_n\|\not\to0\).
\end{proof}

\begin{remark}\label{re:branchboundary}
For \(p\mid d\) the branches lie on the boundary circle \(|a|=p^{-k}\) of the free profile.
At a branch the profile is still given by the restricted series \(D_*(b,t)\), which converges for \(|b|=1\).
The divergence comes only from the factor \(1/C\), and \(C\) is small exactly in the residue classes of the branches.
In particular the Taylor series of the free profile cannot be evaluated at a branch.
For \(p\nmid d\) the free profile converges on the open unit disc in \(a\), and \(E\) is a unit there, so \(aE=a^d\) has no solution with \(0<|a|<1\).
This is consistent with Theorem~\ref{th:class}.
\end{remark}

\subsection{The wild free scalar}\label{su:wildscalar}

In this subsection \(p\mid d\).
The free profile diverges on the circle \(|a|=|d\theta|\) through the branches, and by Remark~\ref{re:branchboundary} the divergence comes from the factor \(1/C\).
The free scalar \(E=C/(du)\) has no such factor.
Its coefficients satisfy a sharp valuation bound, and the equality indices are governed by an equation of Fuss--Catalan type over \(\mathbb F_p\).

\begin{theorem}\label{th:scalar}
Let \(p\mid d\).
For every \(n\ge0\),
\[
 v\big([a^n]E\big)\ge-e-\frac1{p+1}-\Big(e+\frac p{p^2-1}\Big)n ,
\]
with equality exactly when \(n=p-1+(p^3-p)r\) for an integer \(r\ge0\) such that
\[
 p\nmid\frac1{(p^2-p-1)r+1}\binom{(p^2-p)r}{r}.
\]
Equality holds for infinitely many \(n\).
So \(E\) has radius of convergence \(p^{-e-p/(p^2-1)}\), and it diverges at every point of the boundary circle.
At the scale \(a_0\) of every branch the series \(E\) converges, and \(E(a_0)=a_0^{d-1}\).
For \(d=p=2\) the bound reads \(v_2([a^n]E)\ge-(4+5n)/3\), equality holds exactly for \(n=6\cdot2^j-5\) with \(j\ge0\), the radius is \(2^{-5/3}\), and \(E(a_0)=a_0\).
\end{theorem}

The integers in the theorem are Fuss--Catalan numbers.
They equal \(1\) for \(r=0\) and \(r=1\), and \(p^2-p\) for \(r=2\).
So the first two indices of equality are \(p-1\) and \(p^3-1\), and the next candidate \(2p^3-p-1\) fails.
Every branch has \(v(a_0)=e+1/(p-1)\), and \(1/(p-1)-p/(p^2-1)=1/(p^2-1)>0\).
So the branches lie strictly inside the disc of convergence of \(E\), while they lie on the boundary circle of the free profile.
The scalar can be evaluated at a branch although the free profile cannot.
Lagrange inversion and the Fuss--Catalan numbers are classical.
The new input is the equation \(\mathsf F=1+X\mathsf F^{p(p-1)}\) over \(\mathbb F_p\) that the renormalization recursion imposes on the extremal coefficients.

\begin{proof}
\emph{Coordinates.}
Let \(\pi\) be a root of the Eisenstein polynomial \(X^{p^2-1}-p\), and put \(L=\Qp(\pi)\), a totally ramified extension with uniformizer \(\pi\) and residue field \(\mathbb F_p\).
Put \(s=\pi^p\) and \(c=\pi^{p-1}\).
Then \(v(s)=p/(p^2-1)\), \(v(c)=1/(p+1)\), \(s/c=\pi\) and \(cs^{p-1}=p\).
The recursion of Lemma~\ref{le:formal} has rational coefficients, so the free solution has \(D^{(n)}\in t^2\mathbb Q[t]\).
We substitute \(a=dsz\).
All series below are formal series in \(z\) whose coefficients are polynomials in \(t\) over \(L\), or scalar series in \(z\).
Such a series is \emph{integral} if all its coefficients lie in \(\mathcal O_L\).
Congruences are taken coefficientwise modulo \(\pi\), and reduction modulo \(\pi\) is a ring homomorphism from integral series to \(\mathbb F_p[t][[z]]\).

Let \(\mathcal S\) be the set of series \(D=\sum_{i\ge2}D_it^i\) of this kind such that \(cD_i\) is integral when \(p\mid i\) and \(D_i\equiv0\) when \(p\nmid i\).
We show below that the formulas defining \(T_a\) make sense on \(\mathcal S\) and that \(T_a\) maps \(\mathcal S\) into itself.
By the proof of Lemma~\ref{le:formal}, the iterate \(T_a^n(0)\) agrees with the free solution modulo \(a^n\), that is, modulo \(z^n\).
The conditions defining \(\mathcal S\) concern each coefficient of \(z^n\) separately.
So the free solution lies in \(\mathcal S\).

\emph{The normalizations.}
Let \(D\in\mathcal S\) and put \(y_i=cD_i\).
Then \(v(D_i)\ge-1/(p+1)\) for every \(i\).
For \(p\mid i\) we have \(iD_i=(i/p)s^{p-1}y_i\equiv0\), since \(v(s^{p-1})>0\).
Hence \(D'(1)\equiv0\), and \(u=1-D'(1)\) is a unit with \(u\equiv u^{-1}\equiv1\).
Since \(a=dsz\equiv0\), the series \(1/(1+a)\) is integral and congruent to \(1\).
So \(P=cC=(c-\sum_iy_i)/(1+a)\) is integral, and \(P\equiv-\sum_iy_i\).

\emph{The inner series.}
We have \(a/(du)=sz/u\) and \(C^{i-1}s^{i-1}=P^{i-1}\pi^{i-1}\).
So \(U=1+szJ\) with
\[
 J=-\frac tu+\sum_{i\ge2}D_i\,\pi^{i-1}P^{i-1}z^{i-1}\frac{t^i}{u^i}.
\]
For \(p\nmid i\) the coefficient of \(t^i\) is congruent to zero.
For \(p\mid i\), \(D_i\pi^{i-1}=y_i\pi^{i-p}\) is integral, and congruent to zero unless \(i=p\).
Hence \(J\) is integral, \([t]J=-1/u\), and
\begin{equation}\label{eq:Jred}
 J\equiv-t+y_pP^{p-1}z^{p-1}t^p .
\end{equation}

\emph{The quotient.}
Expanding \(U^d\) gives \(Q=(1-U^d)/a=-\sum_{j=1}^d\beta_jz^{j-1}J^j\) with \(\beta_j=\binom dj s^{j-1}/d\).
By \eqref{eq:binom}, \(v(\beta_j)\ge(j-1)p/(p^2-1)-v(j)\).
This bound is positive for \(j\ge2\) with \(p\nmid j\).
For \(p\mid j\) it is at least \(-1/(p+1)\), with equality only for \(j=p\).
Indeed this amounts to \(jp-1\ge(p^2-1)v(j)\), and \(jp-1\ge p^{b+1}-1\ge(p^2-1)b\) for \(b=v(j)\ge1\), with equality throughout only for \(j=p\).
Moreover \(c\beta_p=\binom{d-1}{p-1}cs^{p-1}/p=\binom{d-1}{p-1}\equiv1\) by the remark after \eqref{eq:binom}.
If \(p\mid j\) and \(p\nmid i\), the coefficient of \(t^i\) in \(J^j=(J^{j/p})^p\) is divisible by \(p\), by the multinomial theorem.
Three facts follow.
\begin{enumerate}
\item[(a)] \(cQ\) is integral and \(cQ\equiv-z^{p-1}J^p\), because \(v(c\beta_j)>0\) for \(j\ne p\).
\item[(b)] \([t^i]Q\equiv0\) for \(i\ge2\) with \(p\nmid i\).
For \(j=1\) this is \eqref{eq:Jred}, for \(p\nmid j\ge2\) it follows from \(v(\beta_j)>0\), and for \(p\mid j\) from \(v(\beta_j)\ge-1/(p+1)>-1\) and the divisibility by \(p\).
\item[(c)] \([t]Q=1/u\), because \(J^j\) starts in degree \(j\).
\end{enumerate}

\emph{The update.}
In \(T_a(D)=t-uQ-\sum_{m\ge2}(-1)^ma^{m-1}D^{[m]}(1)Q^m\), both \(D^{[m]}(1)\) and \(Q\) have valuation at least \(-1/(p+1)\).
So the \(m\)-th term has valuation at least
\[
 (m-1)\Big(e+\frac p{p^2-1}\Big)-\frac{m+1}{p+1}\ \ge\ e-\frac{2p-3}{p^2-1}\ >\ 0 ,
\]
since the left side increases with \(m\) and \(e\ge1\).
These terms are therefore congruent to zero.
The constant term of \(T_a(D)\) vanishes, and by (c) so does the linear term.
By (b), \([t^i]T_a(D)\equiv0\) for \(p\nmid i\).
By (a), \(cT_a(D)\) is integral and
\begin{equation}\label{eq:cT}
 cT_a(D)\equiv z^{p-1}J^p .
\end{equation}
Thus \(T_a\) maps \(\mathcal S\) into itself, and the free solution \(D\) lies in \(\mathcal S\).

\emph{The residual equation.}
Apply \eqref{eq:cT} to the free solution, which satisfies \(T_a(D)=D\).
By \eqref{eq:Jred}, \((A+B)^p\equiv A^p+B^p\) and \((-t)^p\equiv-t^p\),
\[
 \sum_iy_it^i\equiv-z^{p-1}t^p+z^{p-1+p(p-1)}y_p^{\,p}P^{p(p-1)}t^{p^2}.
\]
Hence \(y_p\equiv-z^{p-1}\), \(y_{p^2}\equiv-z^{p-1+2p(p-1)}P^{p(p-1)}\), and \(y_i\equiv0\) for all other \(i\).
With \(P\equiv-\sum_iy_i\) this gives
\[
 P\equiv z^{p-1}+z^{p-1+2p(p-1)}P^{p(p-1)} .
\]
This equation determines the reduction \(\overline P\in\mathbb F_p[[z]]\) recursively.
Since \((p-1)(1+2p+p(p-1))=p^3-1\), we get \(\overline P=z^{p-1}\mathsf F(z^{p^3-p})\), where \(\mathsf F\in\mathbb F_p[[X]]\) is the unique solution of \(\mathsf F=1+X\mathsf F^{p(p-1)}\).

Let \(\widetilde{\mathsf F}\in\mathbb Z[[X]]\) be the unique solution of the same equation over \(\mathbb Z\).
Its reduction modulo \(p\) is \(\mathsf F\).
Put \(M=p(p-1)\).
By the Lagrange inversion formula \cite[Theorem~5.4.2]{Stanley} applied to
\(\widetilde{\mathsf F}-1=X(1+(\widetilde{\mathsf F}-1))^M\)
over \(\mathbb Q\), the coefficient of \(X^r\) in \(\widetilde{\mathsf F}\) is
\[
 \frac1r\binom{Mr}{r-1}=\frac1{(M-1)r+1}\binom{Mr}{r}\qquad(r\ge1),
\]
and the constant coefficient is \(1\).
The reduced series \(\mathsf F\) is not a polynomial, since a polynomial of degree \(\delta\) would give \(\delta=1+M\delta\).

\emph{Scaling back.}
We have \(cdE=cC/u=P/u\equiv\overline P\).
The coefficient of \(z^n\) in \(cdE\) is \(cd^{n+1}s^n[a^n]E\), of valuation \(1/(p+1)+(n+1)e+np/(p^2-1)+v([a^n]E)\).
It is integral, and it is a unit exactly when \([z^n]\overline P\ne0\), that is, when \(n=p-1+(p^3-p)r\) with \([X^r]\mathsf F\ne0\).
This is the bound with its cases of equality, and there are infinitely many such \(r\).
So \(|[a^n]E|\le p^{e+1/(p+1)}p^{(e+p/(p^2-1))n}\) with equality infinitely often.
This gives the radius, and on the boundary circle infinitely many terms have norm \(p^{e+1/(p+1)}\).
For \(p=2\) squaring is additive over \(\mathbb F_2\), so \(\sum_{j\ge0}X^{2^j-1}\) solves \(\mathsf F=1+X\mathsf F^2\), and it is \(\mathsf F\).
The indices of equality are \(n=1+6(2^j-1)=6\cdot2^j-5\).
For \(d=2\) we have \(e=1\), which gives the bound \(-(4+5n)/3\) and the radius \(2^{-5/3}\).

\emph{The value at a branch.}
Let \(D_*\) be the fixed point of Proposition~\ref{pr:contract}, and let \(C(b),u(b)\in\mathcal O_K\langle b\rangle\) be the quantities \eqref{eq:liftdefs} at \(D_*\), as in Section~\ref{su:scalar}.
The proof of Theorem~\ref{th:free} shows that \(D_*(a/(d\theta),t)\) is the free solution.
So the series \(C\) and \(u\) of the free solution are \(C(a/(d\theta))\) and \(u(a/(d\theta))\).
Since \(u(b)\equiv1\) modulo \(\theta\), it is a unit of \(\mathcal O_K\langle b\rangle\), and \(C(b)/(du(b))=\sum_ne_nb^n\) lies in \(K\langle b\rangle\), with \(e_n\to0\).
Hence \([a^n]E=e_n(d\theta)^{-n}\).
A branch has scale \(a_0=d\theta b_\beta\) with \(|b_\beta|=1\), and \(D=D_*(b_\beta,t)\), \(C=C(b_\beta)\), \(u=u(b_\beta)\) (proof of Theorem~\ref{th:class}).
So \(\sum_n[a^n]E\,a_0^n=\sum_ne_nb_\beta^n\) converges to \(C(b_\beta)/(du(b_\beta))\), because evaluation at \(b_\beta\) is continuous on \(K\langle b\rangle\).
Lemma~\ref{le:derivative} gives \(C=da_0^{d-1}u\) at the branch, so \(E(a_0)=a_0^{d-1}\).
This argument never divides by \(C\).
\end{proof}

\subsection{The tame free scalar and spatial cutoffs}\label{su:tamescalar}

In this subsection \(p\nmid d\).
By the proof of Theorem~\ref{th:free}, \(E\) has coefficients in \(\Zp\), and \(E(0)=1/d\) is a unit.
So \(E\) converges on the open unit disc and is a unit there, and its radius is at least \(1\).
Whether its coefficients tend to zero is open (Section~\ref{se:open}).
By Theorem~\ref{th:class} there is no normalized fixed profile at a tame prime, whatever the answer.
Consistently, \(E\) cannot equal \(a^{d-1}\) on \(0<|a|<1\), and Theorem~\ref{th:class}(1) excludes \(|a|\ge1\).
The unnormalized fixed profiles of Theorem~\ref{th:powers} exist at tame primes and are outside this statement.
We compare \(E\) with the separately normalized scalar obtained by omitting spatial degrees \(d^j\) and higher.
For infinitely many such cutoffs we determine the exact order of the discrepancy modulo \(p\).

Write \(f^{\rm fr}=1-\mathsf L\phi\) with \(\phi=t-D=t+\sum_{i\ge2}\phi_it^i\), so that \(\mathsf L=(1+a)/\phi(1)=1/C\) and \(E=\phi(1)/(d(1+a)\phi'(1))\).
Taking the coefficients of positive degree in \(f^{\rm fr}(f^{\rm fr}(aEt)^d)=-af^{\rm fr}(t)\) gives
\begin{equation}\label{eq:phirec}
 \phi_i=-a^{i-1}E^i\,[t^i]\,\phi\big((1-\mathsf L\phi)^d\big),\qquad i\ge2 .
\end{equation}
For \(N\ge1\) let \(E_{\le N}\) be the scalar obtained by imposing \eqref{eq:phirec} only for \(2\le i\le N\), with \(\phi_i=0\) for \(i>N\), and with \(\mathsf L\) and \(E\) computed from the truncated \(\phi\).
The right side of \eqref{eq:phirec} carries the factor \(a\), so the truncated system has a unique solution in \(\Zp[[a]]\).
We reduce modulo \(p\) and write \(\nu\) for the \(a\)-adic valuation on \(\mathbb F_p[[a]]\).

\begin{theorem}\label{th:cutoff}
Let \(p\nmid d\), \(j\ge1\), \(I=d^j\) and \(\mathsf b_j=\sum_{r=1}^j(d^r-1)\).
Put \(\Delta=E-E_{\le I-1}\).
\begin{enumerate}
\item In \(\Zp[[a]]\) the series \(\Delta\) has \(a\)-adic order \(\mathsf b_j\), and its coefficient of \(a^{\mathsf b_j}\) has valuation \(v(I-1)\).
\item If \(d\not\equiv1\pmod p\), then \(\nu(\Delta)=\mathsf b_j\) for \(I\not\equiv1\pmod p\), and \(\nu(\Delta)=\mathsf b_j+1\) for \(I\equiv1\pmod p\).
\item If \(d\equiv1\pmod p\), let \(\mathsf q\) be the largest power of \(p\) dividing \(d-1\).
Then \(\nu(\Delta)\ge\mathsf b_j+\mathsf q-1\), with equality if and only if \(p\nmid j\).
\end{enumerate}
\end{theorem}

\begin{corollary}\label{co:ternarycutoff}
Let \((d,p)=(2,3)\) and \(I=2^j\), \(j\ge1\).
Then
\[
 \nu\big(E-E_{\le I-1}\big)=\begin{cases}2I-j-2,& j\ \text{odd},\\ 2I-j-1,& j\ \text{even}.\end{cases}
\]
For \(I=2,4,8,16\) the orders are \(1,5,11,27\).
\end{corollary}

\begin{proof}
Here \(\mathsf b_j=2^{j+1}-2-j=2I-j-2\), and \(2^j\equiv1\pmod3\) exactly for even \(j\).
Apply Theorem~\ref{th:cutoff}(2).
\end{proof}

Theorem~\ref{th:cutoff} compares two separately normalized solutions.
It does not bound the coefficients of \(E_{\le I-1}\) itself.
Every tame pair has infinitely many cutoffs at which the discrepancy modulo \(p\) is known exactly, also for odd \(d\) at \(p=2\): all \(j\) when \(d\not\equiv1\pmod p\), and all \(j\) prime to \(p\) otherwise.

\begin{proof}[Proof of Theorem~\ref{th:cutoff}]
By induction on \eqref{eq:phirec}, \(\phi_i\) is divisible by \(a^{i-1}\) for \(i\ge2\), and \(\mathsf L\) and \(E\) are units of \(\Zp[[a]]\).

\emph{Spatial estimates.}
Let \(k\) be \(\Qp\) or \(\mathbb F_p\) with the trivial absolute value, and give \(k((a))\) the \(a\)-adic absolute value, with \(|a|<1\).
Regard \(f=f^{\rm fr}=\sum_if_it^i\) as a series over \(k((a))\), after reduction modulo \(p\) when \(k=\mathbb F_p\).
Then \(f_0=1\), \(f_1=-\mathsf L\) and \(f_i=-\mathsf L\phi_i\) for \(i\ge2\).
For rational \(w>0\) put \(\mathsf M(w)=\sup_i(iw-\operatorname{ord}_af_i)\), so that \(\|f\|_{|a|^{-w}}=|a|^{-\mathsf M(w)}\) when this is finite.
We say that \(f\) has a \emph{unique dominant monomial} on radius \(|a|^{-w}\) if \(iw-\operatorname{ord}_af_i\to-\infty\) and the supremum is attained at a single index.

For \(0<w<1\) the unique dominant monomial has degree \(1\) and \(\mathsf M(w)=w\), since \(iw-(i-1)=w-(i-1)(1-w)<w\) for \(i\ge2\).
Let \(1<w<d/(d-1)\).
In \(f(aEt)\) the term of degree \(i\) has exponent \(i(w-1)-\operatorname{ord}_af_i\) on radius \(|a|^{-w}\).
This is \(0\) for \(i=0\), \(w-1\) for \(i=1\), and at most \((w-1)+(i-1)(w-2)<w-1\) for \(i\ge2\), because \(w<2\).
So \(f(aEt)\) has a unique dominant monomial of degree \(1\) and exponent \(w-1>0\), and \(f(aEt)^d\) has one of degree \(d\) and exponent \(d(w-1)<w\).
Suppose that \(f\) has a unique dominant monomial of degree \(\delta\) on radius \(|a|^{-d(w-1)}\).
Then \(\sum_if_i\big(f(aEt)^d\big)^i\) converges in norm on radius \(|a|^{-w}\).
Its \(i\)-th term has norm \(|f_i|\,|a|^{-id(w-1)}\), and the supremum over \(i\ne\delta\) is attained, hence smaller than the term \(i=\delta\).
In that term the dominant monomial of \(f(aEt)^{d\delta}\) strictly dominates.
So the composite has a unique dominant monomial, of degree \(d\delta\) and exponent \(\mathsf M(d(w-1))\).
For each spatial degree and each order in \(a\) only finitely many \(i\) contribute, since \(f_i\) is divisible by \(a^{i-1}\) and the nonconstant terms of \(f(aEt)\) by \(a\).
So this limit is the formal composite, which equals \(-af\) by the free identity.
Hence \(f\) has a unique dominant monomial of degree \(d\delta\) on radius \(|a|^{-w}\), and \(\mathsf M(w)=1+\mathsf M(d(w-1))\).

Put \(w_{-1}=0\) and \(w_j=\sum_{r=0}^jd^{-r}\) for \(j\ge0\), so that \(w_j<d/(d-1)\).
The map \(w\mapsto d(w-1)\) sends \((w_{j-1},w_j)\) onto \((w_{j-2},w_{j-1})\) for \(j\ge1\).
By induction on \(j\), on \((w_{j-1},w_j)\) the unique dominant monomial of \(f\) has degree \(I=d^j\), and \(\mathsf M(w)=Iw-\mathsf b_j\), because \(\mathsf b_j=\mathsf b_{j-1}+I-1\) with \(\mathsf b_0=0\).
Hence \(\operatorname{ord}_af_I=\mathsf b_j\), and \(iw-\operatorname{ord}_af_i<Iw-\mathsf b_j\) for \(i\ne I\).
For \(i>I\) and any \(w\) in the interval, \(w>1\) gives \(\operatorname{ord}_af_i>\mathsf b_j+(i-I)w>\mathsf b_j+i-I\).
Since \(\mathsf L\) is a unit, the same statements hold for \(\phi_i\).
Using both choices of \(k\), we obtain in \(\Zp[[a]]\): the coefficients of \(\phi_I\) below \(a^{\mathsf b_j}\) vanish, \(\epsilon=[a^{\mathsf b_j}]\phi_I\) is a unit, and \(\phi_i\) is divisible by \(a^{\mathsf b_j+i-I+1}\) for \(i>I\).

\emph{The first discrepancy.}
Let \(\psi\) be the truncated solution, and let \(\tau=\sum_{i\ge I}\phi_it^i\) be the tail of \(\phi\).
Then \(\tau\equiv\epsilon a^{\mathsf b_j}t^I\) modulo \(a^{\mathsf b_j+1}\).
Write \(R_i(\phi)\) for the right side of \eqref{eq:phirec}, with \(\mathsf L\) and \(E\) computed from \(\phi\).
If two inputs agree modulo \(a^m\), then \(\mathsf L\), \(E\) and the bracket agree modulo \(a^m\), so \(R_i\) agrees modulo \(a^{m+i-1}\).
The inputs \(\phi\) and \(\psi\) differ by \(\tau\) and by the differences of the retained rows.
Starting from agreement modulo \(a^0\), induction gives \(\phi_i\equiv\psi_i\) modulo \(a^{\mathsf b_j+1}\) for \(2\le i<I\).
Varying \(\phi\) by \(\eta t^k\) varies \(E\) by
\begin{equation}\label{eq:Evar}
 \eta\,\frac{\phi'(1)-k\phi(1)}{d(1+a)\phi'(1)^2},\qquad\text{which is }\ \eta\,\frac{1-k}d\ \text{ at }a=0 .
\end{equation}
Terms quadratic in \(\tau\) have order at least \(2\mathsf b_j\).
Hence \(\Delta\equiv\epsilon(1-I)a^{\mathsf b_j}/d\) modulo \(a^{\mathsf b_j+1}\).
Since \(I\ne1\) and \(\epsilon\) and \(d\) are units, this proves (1), and (2) when \(I\not\equiv1\pmod p\).

\emph{The next order for \(d\not\equiv1\).}
Let \(d\not\equiv1\) and \(I\equiv1\pmod p\).
Then \(p\) is odd, because every \(d\) prime to \(2\) is odd, and \(j\ge2\), so \(I\ge4\) and \(\mathsf b_j\ge4\).
We compute \([a^{\mathsf b_j+1}]\Delta\) modulo \(p\), with \(A=\binom d2\).
The tail rows \(i>I\) start at order \(\mathsf b_j+2\), and \([a^{\mathsf b_j+1}]\phi_I\) enters through \eqref{eq:Evar} with the factor \((1-I)/d\equiv0\).
The direct term from \(\epsilon a^{\mathsf b_j}t^I\) contributes \(\epsilon[a](\phi'(1)-I\phi(1))/d=\epsilon(2-I)[a]\phi_2/d\), and \eqref{eq:phirec} at \(i=2\), \(a=0\) gives \([a]\phi_2=-A/d^2\).
This contribution is \(-\epsilon A/d^3\).
Among the retained rows only \(\phi_2\) can change at order \(\mathsf b_j+1\), since \(R_i\) carries \(a^{i-1}\).
At \(a=0\), where \(\phi=t\) and \(\mathsf L=1\), vary \(\phi\) by \(\eta t^I\).
The outer \(\phi\) contributes \(\eta(1-t)^{dI}\), whose coefficient of \(t^2\) is \(\eta\binom{dI}2\).
The normalization \(\mathsf L=1/\phi(1)\) changes by \(-\eta\), so \(1-\mathsf L\phi\) changes by \(\eta(t-t^I)\), and the inner power contributes \(d(1-t)^{d-1}\eta(t-t^I)\), whose coefficient of \(t^2\) is \(-2A\eta\).
The variation of \(E\) is \((1-I)/d\equiv0\).
So \(\phi_2-\psi_2\equiv-\epsilon\big(\binom{dI}2-2A\big)a^{\mathsf b_j+1}/d^2\), and by \eqref{eq:Evar} with \(k=2\) this changes \(E\) by \(-1/d\) times that amount.
The sum is \(\epsilon\big(\binom{dI}2-3A\big)/d^3\).
Since \(p\) is odd and \(dI\equiv d\), we have \(\binom{dI}2\equiv A\), and the sum is \(-2\epsilon A/d^3=-\epsilon(d-1)/d^2\not\equiv0\).
Terms quadratic in \(\tau\) start at order \(2\mathsf b_j>\mathsf b_j+1\).
This proves (2).

\emph{The case \(d\equiv1\).}
Write \(d=1+\mathsf qm\) with \(p\nmid m\).
Let \(\mathcal T\) be the set of series over \(\mathbb F_p[[a]]\) of the form \(F_0(t^{\mathsf q})+tF_1(t^{\mathsf q})\).
For \(G\in\mathcal T\) the power \(G^{\mathsf q}\) is a series in \(t^{\mathsf q}\), by the Frobenius.
So \(F_0(G^{\mathsf q})+GF_1(G^{\mathsf q})\in\mathcal T\), that is, \(\mathcal T\) is closed under composition whenever it is defined.
It is closed under sums, scalar multiples and the substitution \(t\mapsto aEt\), and it contains \(t^d\), since \(d\equiv1\pmod{\mathsf q}\).
Hence, if \(\phi\bmod p\) lies in \(\mathcal T\), then so do \((1-\mathsf L\phi)^d\) and \(\phi((1-\mathsf L\phi)^d)\), and the right side of \eqref{eq:phirec} vanishes modulo \(p\) for \(i\not\equiv0,1\pmod{\mathsf q}\).
The reductions of the full and of the truncated solution are the unique solutions of the reduced recursions, obtained by iteration from \(\phi=t\), and the cutoff preserves \(\mathcal T\).
So both reductions lie in \(\mathcal T\).
The lowest row \(i\ge2\) allowed by \(\mathcal T\) is \(\mathsf q\), so modulo \(p\) the retained recursion gains \(\mathsf q-1\) orders, and the comparison gives \(\phi_i\equiv\psi_i\) modulo \((p,a^{\mathsf b_j+\mathsf q-1})\) for \(i<I\).
Also \(I\equiv1\pmod{\mathsf q}\), and the next allowed row after \(I\) is \(I+\mathsf q-1\), which starts at order at least \(\mathsf b_j+\mathsf q\).
So \(\tau\equiv\phi_It^I\) modulo \((p,a^{\mathsf b_j+\mathsf q})\).

Modulo \(p\) we have \(i-I\equiv i-1\).
This vanishes for \(i\equiv1\pmod{\mathsf q}\) and equals \(-1\) for \(\mathsf q\mid i\).
So \(\phi'(1)-I\phi(1)\equiv-\sum_{\mathsf q\mid i}\phi_i\equiv-[a^{\mathsf q-1}]\phi_{\mathsf q}\,a^{\mathsf q-1}\) modulo \((p,a^{\mathsf q})\).
By \eqref{eq:phirec} at \(i=\mathsf q\) and \(a=0\), \([a^{\mathsf q-1}]\phi_{\mathsf q}=-(-1)^{\mathsf q}A/d^{\mathsf q}\) with \(A=\binom d{\mathsf q}\).
Thus by \eqref{eq:Evar} the variation of \(E\) in the direction \(t^I\) is \((-1)^{\mathsf q}Aa^{\mathsf q-1}/d^{\mathsf q+1}\) modulo \((p,a^{\mathsf q})\).
The coefficients of \(\phi_I\) above \(a^{\mathsf b_j}\) therefore contribute only beyond order \(\mathsf b_j+\mathsf q-1\), and the direct contribution at that order is \(\epsilon(-1)^{\mathsf q}A/d^{\mathsf q+1}\).
Among the retained rows only \(\phi_{\mathsf q}\) responds at this order.
At \(a=0\) the variation of \([t^{\mathsf q}]\phi((1-\mathsf L\phi)^d)\) in the direction \(\eta t^I\) is \(\eta(-1)^{\mathsf q}A_I\), with \(A_I=\binom{dI}{\mathsf q}\), from the outer \(\phi\).
The inner power contributes \(d(1-t)^{d-1}\eta(t-t^I)\), whose coefficient of \(t^{\mathsf q}\) is \((-1)^{\mathsf q-1}\mathsf q\binom d{\mathsf q}\eta\equiv0\), because \(I>\mathsf q\).
The variation of \(E\) is \((1-I)/d\equiv0\).
So \(\phi_{\mathsf q}-\psi_{\mathsf q}\equiv-\epsilon(-1)^{\mathsf q}A_Ia^{\mathsf b_j+\mathsf q-1}/d^{\mathsf q}\), and by \eqref{eq:Evar} this changes \(E\) by \((1-\mathsf q)/d\equiv1/d\) times that amount.
Terms quadratic in \(\tau\) start at order \(2\mathsf b_j\ge\mathsf b_j+\mathsf q\), since \(\mathsf b_j\ge d-1\ge\mathsf q\).
The same accounting shows that all lower coefficients of \(\Delta\) vanish modulo \(p\), and
\[
 [a^{\mathsf b_j+\mathsf q-1}]\Delta\equiv\epsilon(-1)^{\mathsf q}\,\frac{A-A_I}{d^{\mathsf q+1}}\pmod p .
\]
By Lucas's theorem, \(\binom n{\mathsf q}\) is congruent modulo \(p\) to the base-\(p\) digit of \(n\) at the place \(\mathsf q\).
That digit is \(m\bmod p\) for \(d=1+\mathsf qm\), and \((j+1)m\bmod p\) for \(dI=d^{j+1}\equiv1+(j+1)\mathsf qm\pmod{p\mathsf q}\).
So \(A-A_I\equiv-jm\), which is nonzero exactly when \(p\nmid j\).
This proves (3).
\end{proof}
\section{Hyperbolicity and the two expanding directions}\label{se:spectrum}

From now on \(p\mid d\) and \(f\) is a branch.
This section shows that the derivative of \(R\) at \(f\) has exactly two expanding eigenvalues, computes their valuations from two coefficients of the Fredholm determinant, and determines their first corrections.

\subsection{The derivative and analytic estimates}\label{su:derivative}

The tangent space to the affine space of profiles is \(\mathcal H=t\Cp\langle t\rangle\), with the orthonormal basis \(t,t^2,\ldots\).
Write \(\eta H=H(1)\).
On \(\mathcal H\) we also use the norm
\[
 \|H\|_*=\max\big(|\eta H|,\ |d|\,\|H\|\big),
\]
which is equivalent to the Gauss norm.
Recall \(x=a^d\), \(b_*=a^{d-1}\), \(\tau=aC=dxu\), and \(|C|=|d||b_*|\).
Below, \(O(y)\) denotes a quantity of norm at most \(|y|\), also for operators.

\begin{lemma}\label{le:analytic}
Let \(0<r\le|a||x|\) and \(H\in\mathcal H\) with \(\|H\|_*\le r\).
Then \(F=f+H\) satisfies \(|A(F)/a-1|\le r/|a|\) and \(\|F(A^dt)\|\le1\), so \(R(F)\) is defined.
Moreover \(R(f+H)=f+LH+\mathcal N(H)\), where \(L\) is a bounded operator on \(\mathcal H\) and
\[
 \|\mathcal N(H)\|\le\frac{r^2}{|d||x||a|},\qquad
 \|\mathcal N(H_1)-\mathcal N(H_2)\|\le\frac{r}{|d||x||a|}\,\|H_1-H_2\|_*
\]
for \(\|H\|_*,\|H_1\|_*,\|H_2\|_*\le r\).
The map \(H\mapsto R(f+H)\) is analytic on this ball, and the same estimates hold for families of \(H\) depending analytically on parameters in a Tate algebra.
\end{lemma}

\begin{proof}
Put \(\mu=A/a-1=-\eta H/a\), so \(|\mu|\le r/|a|\le|x|<\rho_1\).
The inner series is \(F(A^dt)=U+\Delta\) with
\[
 \Delta=\sum_{n\ge1}f_nx^nt^n\big((1+\mu)^{dn}-1\big)+\sum_{n\ge1}H_nx^n(1+\mu)^{dn}t^n .
\]
We have \(|f_nx^n|\le|x|^n/|C|\le|x/C|=|\theta|\) for \(n\ge1\), and \(|(1+\mu)^N-1|\le|N||\mu|\) for \(|\mu|<\rho_1\) by \eqref{eq:binom}.
So the first sum has norm at most \(|d||\theta|r/|a|\).
The second has norm at most \(\|H\||x|\le r|x|/|d|\), which is smaller.
Hence \(\Delta_0:=\|\Delta\|\le|d||\theta|r/|a|<\rho_1\), and \(F(A^dt)\) is integral.
Then \(S_F=F(A^dt)^d\) satisfies \(\|S_F-S\|\le|d|\Delta_0\) and \(S_F-S-dU^{d-1}\Delta=O(|d|\Delta_0^2/\rho_1)\).
The nonlinear part of \(\Delta\) in \(H\) has norm at most \(\max(|d||\theta|(r/|a|)^2/\rho_1,\ r^2|x|/|a|)\le|d|(r/|a|)^2\), using \(|\theta|=\rho_1\).
Now
\[
 R(F)=-a^{-1}(1+\mu)^{-1}\big(f(S_F)+H(S_F)\big),\qquad f(S)=-af .
\]
Expand \(f(S_F)=f(S)+f'(S)(S_F-S)+O(\|f\|\,\|S_F-S\|^2)\), \(H(S_F)=H(S)+O(\|H\|\,\|S_F-S\|)\) and \((1+\mu)^{-1}=1-\mu+O(\mu^2)\), with \(\|f\|\le1/|C|\) and \(\|H\|\le r/|d|\).
The terms of degree at least two in \(H\) are then bounded as follows, with \(B=r^2/(|a|^2|C|)=r^2/(|d||x||a|)\):
\(\mu^2f\) has norm at most \(B\);
\(\mu a^{-1}(f'(S)(S_F-S)+H(S))\) has norm at most \(\max(|d|^2|\theta|/|a|,\ |C|/|d|)\,B\le B\);
\(a^{-1}f'(S)\) times the nonlinear part of \(S_F-S\) has norm at most \((|d|^2/|a|)B\le B\);
and the remainders \(a^{-1}O(\|f\|\|S_F-S\|^2)\) and \(a^{-1}O(\|H\|\|S_F-S\|)\) are at most \(B\).
Here we used \(e\ge1\ge h\), so \(|d|^2\le|a|\).
This proves the bound on \(\mathcal N\).
Every term above is a convergent sum of products of factors, each of which is linear in \(H\) or independent of \(H\).
Replacing one factor at a time by a difference gives the Lipschitz bound, and the same sums define \(R\) analytically, also over a Tate algebra of parameters.
\end{proof}

We identify \(L=DR_f\).
Differentiating \(G(S)=-aG\) gives \(G'(S)\,dU^{d-1}\,U'=-aG'\) with \(U'(t)=xG'(xt)/C\), hence
\begin{equation}\label{eq:Gprimeid}
 G'(S)\,U^{d-1}\,G'(xt)=-u\,G'(t),
\end{equation}
by Lemma~\ref{le:derivative}.
The series \(G'(xt)=-1+O(x)\) is a unit of \(\Cp\langle t\rangle\).

\begin{proposition}\label{pr:L}
The derivative is \(L=M+\tau^{-1}W\eta\), where
\[
 W=G-C-dtG',\qquad MH=-\frac{H(S)-H(1)}a+\frac{G'(t)}{G'(xt)}\,\frac{H(xt)}x .
\]
The operator \(M\) is the norm-convergent sum of the rank-one operators
\[
 A_mH=(-1)^{m+1}a^{m-1}H^{[m]}(1)\,Q^m\ (m\ge1),\qquad B_iH=H_i\,x^{i-1}t^i\,\frac{G'(t)}{G'(xt)}\ (i\ge1),
\]
with \(\|A_m\|\le|a|^{m-1}\) and \(\|B_i\|\le|x|^{i-1}\).
In particular \(\|M\|\le1\), \(\|W\|\le1\), and \(L\) is completely continuous.
Moreover \(\eta W=du-(1+a)C\).
\end{proposition}

\begin{proof}
Vary \(F=f+H\) to first order.
Then \(\delta A=-\eta H\), the inner series changes by \(H(xt)+f'(xt)\,dx\,t\,\delta A/a\), and \(S\) changes by \(dU^{d-1}\) times this.
The outer value changes by \(H(S)+f'(S)\,\delta S\), and the prefactor \(-A^{-1}\) changes by \(\delta A/a^2\), which multiplies \(f(S)=-af\).
Collecting terms and rewriting with \eqref{eq:Gprimeid} and \(\tau=dxu\):
the term \((\eta H/a)f\) equals \(\tau^{-1}G\,\eta H\);
the term \(-a^{-1}H(S)\) equals \(-(H(S)-H(1))/a-\tau^{-1}C\,\eta H\);
the term \(-a^{-1}f'(S)dU^{d-1}H(xt)\) equals \((G'(t)/G'(xt))H(xt)/x\);
and the term containing \(\delta A\) inside the inner series equals \(-\tau^{-1}d\,tG'(t)\,\eta H\).
This gives the formula.
For the expansion of \(M\), write \(S-1=-aQ\) with \(Q\) integral and use the Taylor expansion of \(H\) at \(1\), with \(|H^{[m]}(1)|\le\|H\|\).
The second part is \(\sum_iH_ix^{i-1}t^i\) times the integral unit \(G'(t)/G'(xt)\).
Finally \(\eta W=G(1)-C-dG'(1)=-aC-C+du\).
\end{proof}

\subsection{The Fredholm determinant}\label{su:fredholm}

Serre's theory of completely continuous operators on \(p\)-adic Banach spaces \cite{Serre62} applies to \(L\).
The Fredholm determinant \(P(z)=\det(1-zL)=\sum_{i\ge0}c_iz^i\) is an entire function of \(z\) \cite[Prop.~7]{Serre62}, it depends continuously on \(L\) \cite[Prop.~7(c)]{Serre62}, and it is multiplicative \cite[Prop.~7, Cor.~1]{Serre62}.
We compute its coefficients from the rank-one expansion of Proposition~\ref{pr:L}.

\begin{lemma}\label{le:rankone}
Let \(L=\sum_\nu w_\nu\otimes\varphi_\nu\) be a sum over a countable index set, with \(\|w_\nu\|\,\|\varphi_\nu\|\to0\).
Then
\[
 c_i=(-1)^i\sum_{\nu_1<\cdots<\nu_i}\det\big(\varphi_{\nu_a}(w_{\nu_b})\big)_{a,b=1}^i ,
\]
and each term has norm at most \(\prod_a\|w_{\nu_a}\|\,\|\varphi_{\nu_a}\|\).
\end{lemma}

\begin{proof}
For finitely many terms this is the classical expansion of \(\det(1-z\sum w_\nu\otimes\varphi_\nu)\), computed on the finite-dimensional span of the \(w_\nu\).
The bound on each term follows from the expansion of the determinant over permutations and the ultrametric inequality.
For the general case, apply the finite case to the partial sums, which converge to \(L\) in operator norm, and use the continuity of the coefficients \cite[Prop.~7(c)]{Serre62} and the convergence of the right side.
\end{proof}

We use the determinant and spectral decompositions of \cite[Propositions~7 and~10--12]{Serre62} and evaluate the minors for this derivative.

\begin{proposition}\label{pr:fredholm}
The coefficients of \(\tau P(z)\) are integral, and
\[
 \tau P(z)\equiv z^2\pmod\theta .
\]
Moreover \(v(\tau)=e+dk\), \(v(\tau c_1)=e\), and \(v(\tau c_i)\ge(i-3)k\) for \(i\ge4\).
\end{proposition}

\begin{proof}
Apply Lemma~\ref{le:rankone} to the terms \(A_m\), \(B_i\) and the term \(W\otimes\eta/\tau\).
Only \(A_1\) and \(B_1\) have norm one, and all other terms have norm at most \(|a|\).
So an \(i\)-element subset not containing the \(W\) term contributes at most \(|\tau|\,|a|^{\max(i-2,0)}\) to \(\tau c_i\), as at most two of its factors have norm one.
A subset containing it contributes at most the product of the norms of the other \(i-1\) terms.
So every term of \(\tau c_i\) is integral, and for \(i\ge4\) it has valuation at least \((i-3)k\).

Modulo \(\theta\), Remark~\ref{re:Gmodtheta} gives \(Q\equiv Q_0:=t-t^p\), \(W\equiv-Q_0\), \(G'(t)/G'(xt)\equiv1\).
So \(A_1H\equiv H'(1)Q_0\), \(B_1H\equiv H_1t\), and \(W\equiv-Q_0\) with \(\eta Q_0=0\), \([t]Q_0=1\) and \(Q_0'(1)\equiv1\).
Also \(W'(1)=(1-d)G'(1)-dG''(1)\equiv-1\) and \([t]W\equiv-1\).
The contributions of subsets containing the \(W\) term and otherwise only \(A_1,B_1\) are, modulo \(\theta\):
for \(\{W\}\), \(-\eta W\equiv0\);
for \(\{W,A_1\}\), \(\det\begin{pmatrix}\eta W&\eta Q_0\\ W'(1)&Q_0'(1)\end{pmatrix}\equiv0\);
for \(\{W,B_1\}\), \(\det\begin{pmatrix}\eta W&\eta t\\ {[t]W}&1\end{pmatrix}\equiv\det\begin{pmatrix}0&1\\-1&1\end{pmatrix}=1\);
for \(\{W,A_1,B_1\}\), the determinant of \(\begin{pmatrix}0&0&1\\-1&1&1\\-1&1&1\end{pmatrix}\), which is \(0\).
All other subsets contribute multiples of \(\theta\).
Hence \(\tau P\equiv z^2\).
Finally \(\tau c_1=-\eta W-\tau\operatorname{tr}M\).
Here \(v(\eta W)=v(du)=e\), because \(v(C)>e\), and \(v(\tau\operatorname{tr}M)\ge v(\tau)>e\).
\end{proof}

\begin{theorem}\label{th:spectrum}
The derivative \(L\) at a branch has exactly two eigenvalues \(\delta,\lambda\) with \(|\delta|,|\lambda|>1\).
Both are simple, both lie in \(K\), and
\[
 v(\delta)=-dk,\qquad v(\lambda)=-e .
\]
There is a closed \(L\)-invariant complement \(\mathcal H_s\) of the two eigenlines on which the spectral radius of \(L\) is at most \(p^{-h/2}\), that is, \(\limsup_n\|L^n|_{\mathcal H_s}\|^{1/n}\le p^{-h/2}\).
The same holds after extension of scalars to any complete extension of \(K\).
\end{theorem}

\begin{proof}
Consider the Newton polygon of \(\tau P\).
By Proposition~\ref{pr:fredholm} it has vertices \((0,e+dk)\), \((1,e)\) and \((2,0)\), and the remaining points \((3,v(\tau c_3))\) with \(v(\tau c_3)\ge h\) and \((i,v(\tau c_i))\) with \(v(\tau c_i)\ge(i-3)k\).
All slopes after the vertex \((2,0)\) are at least \(\min(h,k/2)>h/2\).
So \(P\) has exactly one zero of valuation \(dk\), one of valuation \(e\), and all other zeros have valuation less than \(-h/2\) \cite[Ch.~VI, \S2.3]{Robert}.
The coefficients of \(P\) lie in \(K\), and a zero of a given valuation that is unique is fixed by \(\operatorname{Gal}(\overline{\mathbb Q}_p/K)\), so it lies in \(K\).
Put \(\delta\) and \(\lambda\) for the reciprocals of the first two zeros.

By the Riesz decomposition \cite[Prop.~12]{Serre62}, a simple zero \(\nu^{-1}\) of \(P\) gives \(\mathcal H=N_\nu\oplus F_\nu\) with \(N_\nu\) one-dimensional and \(L\)-invariant, so it is an eigenline with eigenvalue \(\nu\), and \(F_\nu\) closed, \(L\)-invariant, with \(1-\nu^{-1}L\) invertible on it.
Since \(\delta,\lambda\in K\), we work over \(K\).
Applying this to \(\delta\) and then to \(\lambda\) on \(F_\delta\) gives \(\mathcal H=Kw_\delta\oplus Kw_\lambda\oplus\mathcal H_s\) over \(K\), with \(\mathcal H_s\) closed and invariant.
Extending scalars gives the corresponding decomposition over \(\Cp\) and over any complete extension of \(K\).
By multiplicativity \cite[Prop.~7, Cor.~1]{Serre62}, \(P(z)=(1-z\delta)(1-z\lambda)P_s(z)\) with \(P_s(z)=\det(1-zL_s)\), \(L_s=L|_{\mathcal H_s}\), since the zeros of the first two factors are \(\delta^{-1}\) and \(\lambda^{-1}\).
The Fredholm resolvent \(P_s(z)(1-zL_s)^{-1}=\sum_m\Xi_mz^m\) is entire \cite[Prop.~10]{Serre62}, so \(\|\Xi_m\|r^m\to0\) for every \(r>0\).
Let \(r\in|\Cp^\times|\) with \(1<r<p^{h/2}\), and choose \(\varsigma\in\Cp\) with \(|\varsigma|=r\).
Then \(P_s\) has no zero in \(|z|\le r\), so \(P_s(\varsigma z)\) is a unit of \(\Cp\langle z\rangle\) by Lemma~\ref{le:units}.
Hence the coefficients \(\chi_n\in K\) of the formal inverse \(1/P_s(z)=\sum_n\chi_nz^n\) satisfy \(|\chi_n|r^n\to0\).
Comparing coefficients in \((1-zL_s)^{-1}=P_s(z)^{-1}\cdot P_s(z)(1-zL_s)^{-1}\) gives \(L_s^n=\sum_{m\le n}\chi_{n-m}\Xi_m\), with all operator norms taken on \(\mathcal H_s\) over \(K\).
So \(r^n\|L_s^n\|\le\max_{m\le n}|\chi_{n-m}|r^{n-m}\,\|\Xi_m\|r^m\to0\).
Letting \(r\to p^{h/2}\) gives the bound on the spectral radius.
Determinants are unchanged under extension of scalars, so the argument applies over any complete extension.
\end{proof}

\subsection{The first corrections of the two multipliers}\label{su:jets}

\begin{theorem}\label{th:jets}
The expanding eigenvalues satisfy
\[
 \delta x=1-b_*-\frac xd+O\Big(\frac{ax}d\Big),\qquad
 J:=d\lambda=1+d+b_*+\frac xd+O(C).
\]
\end{theorem}

\begin{proof}
Let \(\nu\in\{\delta,\lambda\}\) and \(Lw=\nu w\).
Then \(\eta w\ne0\), for otherwise \(Mw=\nu w\) with \(\|M\|\le1<|\nu|\).
Normalize \(\eta w=1\).
Then \((\nu-M)w=\tau^{-1}W\), and applying \(\eta\) to \(w=(\nu-M)^{-1}\tau^{-1}W\) gives
\begin{equation}\label{eq:resolventeq}
 \tau\nu=\eta(1-M/\nu)^{-1}W=\sum_{j\ge0}\nu^{-j}\,\eta M^jW .
\end{equation}
We need two evaluations.
From \(G(S(1))-G(1)=-aG(1)-G(1)=\tau(1+a)\) and \(G'(1)=-u\), we get \(|S(1)-1|=|\tau|\).
Hence for \(H\in\mathcal H\)
\begin{equation}\label{eq:etaM}
 \eta MH=uH'(0)+O(C)\|H\|,\qquad (MH)'(0)=H'(0)+H'(1)/u ,
\end{equation}
and
\begin{equation}\label{eq:MHone}
 (MH)'(1)=H'(1)+(u-G''(1))H'(0)+O(x)\|H\| .
\end{equation}
For the first, \((H(S(1))-H(1))/a=O(\tau/a)\|H\|=O(C)\|H\|\), and \((G'(1)/G'(x))H(x)/x=uH_1+O(x)\|H\|\), with \(|x|\le|C|\).
For the second, \(S'(0)=dU'(0)=dxf'(0)=-dx/C\) and \(dx/(aC)=1/u\), while the second part of \(M\) has derivative \(H_1\) at \(0\).
For the third, \(S'(1)=-aG'(1)/G'(S(1))=-a(1+O(\tau))\), \(G'(1)/G'(x)=u+O(x)\) and the derivative of \(G'(t)/G'(xt)\) at \(1\) is \(-G''(1)+O(x)\).

\emph{The fast eigenvalue.}
At \(\nu=\delta\), \eqref{eq:resolventeq} and \(\eta W=du-(1+a)C\), \(\eta MW=u(d-1)+O(C)\) (since \(W'(0)=(1-d)G'(0)=d-1\)) give
\[
 \delta x=1-(1+a)b_*+\delta^{-1}\frac{d-1+O(C)}d+O\Big(\frac{|\delta|^{-2}}{|d|}\Big),
\]
using \(C/(du)=b_*\).
Since \(|\delta|^{-1}=|x|\) by Theorem~\ref{th:spectrum} and \(|x/d|=|\theta||b_*|\), first \(\delta x=1+O(b_*)\), so \(\delta^{-1}=x(1+O(b_*))\).
Substituting, \(\delta^{-1}(d-1)/d=x-x/d+O(xb_*/d)\), and the term \(+x\) cancels \(-ab_*=-x\).
All remaining errors are \(O(ax/d)\).

\emph{The slow eigenvalue.}
Put \(\mathcal G=(1-M/\lambda)^{-1}W\), which is integral since \(\|M/\lambda\|\le|d|<1\), so \(\eta\mathcal G=\tau\lambda\).
Put \(l=\mathcal G'(0)\), \(w=\mathcal G'(1)/u\) and \(D_*=G''(1)/u\).
From \(\mathcal G=W+\lambda^{-1}M\mathcal G\), applying \(\eta\) and \eqref{eq:etaM}, and using \(\tau\lambda^2/u=xJ^2/d\) and \(\lambda\eta W/u=J(1-(1+a)b_*)\), we get
\begin{equation}\label{eq:J1}
 l=-J\big(1-(1+a)b_*\big)+\frac{xJ^2}d+O(C).
\end{equation}
Differentiating at \(0\) and at \(1\), with \(W'(1)/u=d-1-dD_*\), \eqref{eq:etaM} and \eqref{eq:MHone}, we get
\begin{equation}\label{eq:J23}
 l=d-1+\frac dJ(l+w),\qquad w=d-1-dD_*+\frac dJ\big(w+(1-D_*)l\big)+O(dx).
\end{equation}
For a unit \(J'\), the system \eqref{eq:J23} without its error term is a contraction in \((l,w)\) with constant \(|d|\), so it has a unique integral solution \((l(J'),w(J'))\), which is Lipschitz in \(J'\) with constant \(|d|\).
At \(J_0=1+d\) the solution is \(l=w=-J_0\), as one checks by substitution.
The actual pair differs from \((l(J),w(J))\) by \(O(dx)\).
Substituting \(l=-J_0+O(d(J-J_0))+O(dx)\) into \eqref{eq:J1} gives \(J-J_0=O(b_*)\), since \(|x/d|\le|b_*|\).
Then \(l=-J_0+O(db_*)=-J_0+O(C)\), and \eqref{eq:J1} becomes \(J=J_0+J(1+a)b_*+xJ^2/d+O(C)\).
In the two small terms, replacing \(J\) by \(1\) and dropping \(ab_*=x\) costs \(O(C)\), because \(|db_*|=|C|\), \(|x|\le|C|\) and \(|xb_*/d|\le|C|\).
\end{proof}
\section{The branch field}\label{se:arith}

This section identifies the branches with the first division field of the multiplicative formal group, computes the integral invariants of the scale, and proves that the scale, its powers and both multipliers generate \(K\).
The last part of the section uses these computations to show that the two expanding eigenvalues are not resonant.

\subsection{The Galois action and the torsion marker}\label{su:marker}

\begin{proposition}\label{pr:regular}
The group \(\operatorname{Gal}(K/\Qp)\) permutes the \(p-1\) branches simply transitively.
The automorphism \(\sigma_j\) of Lemma~\ref{le:cyclo} sends the branch labeled \(\beta\) to the branch labeled \(j\beta\).
\end{proposition}

\begin{proof}
Coefficientwise conjugation sends branches to branches.
Write \(a=d\theta b\).
Then \(\sigma_j(a)/(d\theta)=\omega(j)\sigma_j(b)\), and \(\sigma_j(b)\equiv b\) modulo \(\theta\) because \(K/\Qp\) is totally ramified.
So the label \(\beta\) is multiplied by \(j\), and Theorem~\ref{th:class} identifies the image.
\end{proof}

Put \(Z=U(1)=f(x)\).
By \eqref{eq:Ucoeff}, \(Z-1=\gamma_1+\sum_{i\ge2}\gamma_i\) with \(|\gamma_1|=|\theta|\) and \(|\gamma_i|<|\theta|\), so \(v(Z-1)=h\).

\begin{theorem}\label{th:marker}
The element \(\zeta=Z\exp(-\log(Z^p)/p)\) is a primitive \(p\)-th root of unity, and \(v(Z/\zeta-1)=dk\).
It is the unique \(p\)-th root of unity with \(v(Z-\zeta)>h\).
Put \(T=\zeta^{-1}\), \(A_0=T-1\), \(a_0=dA_0\) and \(x_0=a_0^d\).
Then
\begin{equation}\label{eq:marker}
 \frac ad=A_0+x_0\big(1+(1-\mathbf 1_{p=2})A_0\big)+O(\theta^2x_0).
\end{equation}
In particular \(v(a/d-A_0)=dk\), and \(U_0:=a/a_0\) satisfies \(U_0-1=x_0/A_0+(1-\mathbf1_{p=2})x_0+O(\theta x_0)\).
\end{theorem}

\begin{proof}
Since \(v(Z-1)=h\), every term of \(Z^p-1=\sum_{l=1}^p\binom plY^l\), \(Y=Z-1\), has valuation at least \(1+h\).
So \(\log(Z^p)\) is defined.
From \(G(S(1))-G(1)=\tau(1+a)\) and \(G(1+y)-G(1)=-uy+O(y^2)\) we get
\begin{equation}\label{eq:Zd}
 Z^d-1=-d(1+a)x+O(d^2x^2),\qquad v(Z^d-1)=e+dk .
\end{equation}
Since \(v(Z^d-1)>h\), \(\log(Z^d)=(d/p)\log(Z^p)\) has valuation \(e+dk\), so \(v(\log(Z^p)/p)=dk>h\).
Hence \(\zeta'=\exp(-\log(Z^p)/p)\) is defined with \(v(\zeta'-1)=dk\), and \(\zeta=Z\zeta'\) satisfies \(\zeta^p=Z^p\exp(-\log Z^p)=1\).
Also \(v(\zeta-1)=h\), so \(\zeta\ne1\).
Distinct \(p\)-th roots of unity are at distance \(\rho_1=|\theta|\), which proves uniqueness.

Since \(\zeta^d=1\), \(\log(Z/\zeta)=\log(Z^d)/d=-(1+a)x+O(dx^2)\), and exponentiating, using \(v(n!)\le(n-1)h\),
\begin{equation}\label{eq:Zzeta}
 Z=\zeta\big(1-(1+a)x+O(x^2/p)\big).
\end{equation}
Write \(Y_1=Z^{d-1}\) and \(G_2=[t^2]G\).
Evaluating \eqref{eq:Gprimeid} at \(t=1\) gives \(G'(Z^d)\,Y_1\,G'(x)=u^2\).
Here \(G'(Z^d)=-u-d(1+a)G''(1)x+O(d^2x^2)\) by \eqref{eq:Zd}, and \(G'(x)=-1+2G_2x+O(x^2)\).
Using \(Y_1/u=1+O(x)\), this gives
\[
 u=Y_1(1-2G_2x)+d(1+a)G''(1)x+O(x^2).
\]
On the other hand \(Z=G(x)/C=1-x/C+(G_2/C)x^2+O(x^3/C)\) and \(x/C=a/(du)\), so
\[
 \frac ad=u(1-Z)+\frac adG_2x+O\Big(\frac adx^2\Big).
\]
By \eqref{eq:Zzeta}, \(Y_1(1-Z)=A_0+(1+a)x-(d-1)(1+a)A_0x+O(x^2/p)\), since \(\zeta^{-1}(1-\zeta)=A_0\).
First we derive the first-order relation \(a/d=A_0+O(x)\).
The expression for \(u\) gives \(u=Y_1+O(x)\), and \eqref{eq:Zzeta} gives \(Z=\zeta+O(x)\).
Since \(\zeta^d=1\), also \(Y_1=Z^{d-1}=\zeta^{-1}+O(x)=T+O(x)\).
As \(|a/d|<1\), the displayed expression for \(a/d\) gives \(a/d=u(1-Z)+O(x)=T(1-\zeta)+O(x)=A_0+O(x)\).
Substituting, and using \(a/d=A_0+O(x)\) in the term \((a/d)G_2x\),
\[
 \frac ad=A_0+x\Big[(1+a)-A_0\big((d-1)(1+a)+G_2\big)+d(1+a)(1-\zeta)G''(1)\Big]+O(x^2/p).
\]
We reduce the bracket modulo \(\theta^2\) using Remark~\ref{re:Gmodtheta}.
For odd \(p\): \(v(a)>2h\), \(v(d)\ge1\ge2h\), \(G_2\equiv0\) modulo \(\theta\) and \(d-1\equiv-1\), so the bracket is \(1+A_0\) modulo \(\theta^2\).
For \(p=2\): \(\zeta=-1\), \(A_0=-2\), \(v(a)\ge2\), \(G_2\) is odd and \(d\) is even, so the bracket is \(1+2(d-1)+2G_2\equiv1\) modulo \(4\).
Finally \(x/x_0=U_0^d\) with \(v(U_0-1)=dk-h\), so \(v(x/x_0-1)\ge e+dk-h\ge2h\), and \(v(x/p)=dk-1\ge2h\).
This proves \eqref{eq:marker}, and dividing by \(A_0\) gives the formula for \(U_0\).
\end{proof}

Thus the critical orbit selects one primitive \(p\)-th root of unity on each branch, and \(a/d\) is close to \(\zeta^{-1}-1\) without being equal to it.
The projection in Theorem~\ref{th:marker} removes the principal part of \(Z\) exactly.
The labels are Galois equivariant: since \(a/d\equiv A_0\) modulo \(\theta^2\), the branch labeled \(\beta\) has the marker \(\zeta\) with \((\zeta^{-1}-1)/\theta\equiv\beta\) modulo \(\theta\).

\subsection{Integral invariants of the scale}\label{su:lattices}

\begin{theorem}\label{th:lattice}
Let \(\mathbf m_K\) be the maximal ideal of \(\mathcal O_K\).
\begin{enumerate}
\item The conjugates of \(a/d\) form a \(\Zp\)-basis of \(\mathbf m_K\).
Hence the \(\Zp\)-span of the conjugates of \(a\) is \(d\,\mathbf m_K\), of index \(p^{Ne+1}\) in \(\mathcal O_K\).
\item The element \(a/d\) is a uniformizer, and \(\mathcal O_K=\Zp[a/d]\).
The order \(\Zp[a]\) has index \(p^{eN(N-1)/2}\) in \(\mathcal O_K\), and its discriminant has valuation \(eN(N-1)+N-1\).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The elements \(1,A_0,\ldots,A_0^{N-1}\) form a \(\Zp\)-basis of \(\mathcal O_K\), since \(A_0\) is a uniformizer of the totally ramified extension \(K\) and these powers have distinct valuations modulo \(1\).
The conjugates of \(A_0\) are \(T^j-1\) for \(1\le j\le N\), and \((T^j-1)/(T-1)=\sum_{i<j}(1+A_0)^i\) has coefficient \(1\) at \(A_0^{j-1}\) and none at higher powers.
So the \(T^j-1\) form a basis of \(A_0\mathcal O_K=\mathbf m_K\).
By Theorem~\ref{th:marker}, each conjugate of \(a/d\) differs from the corresponding \(T^j-1\) by an element of valuation \(dk\ge1+h\), that is, by an element of \(p\,\mathbf m_K\).
A family congruent to a basis modulo \(p\,\mathbf m_K\) is a basis.
For the index, \([\mathcal O_K:\mathbf m_K]=p\) and \([\mathbf m_K:d\mathbf m_K]=p^{eN}\).

(2) Since \(v(a/d)=h\), it is a uniformizer, and \(1,a/d,\ldots,(a/d)^{N-1}\) is an integral basis.
The order \(\Zp[a]\) has basis \(a^i=d^i(a/d)^i\), \(0\le i<N\), so its index is \(\prod_i|d|^{-i}=p^{eN(N-1)/2}\).
The conjugates of \(a/d\) have pairwise differences of valuation \(h\), because their quotients by \(\theta\) have distinct residues by Proposition~\ref{pr:regular}.
The discriminant of the integral basis therefore has valuation \(N(N-1)h=N-1\), and passing to \(\Zp[a]\) multiplies it by the square of the index.
\end{proof}

The two lattices answer different questions.
The orbit lattice of the scale is as large as it can be, a normal basis of an ideal, while the ring generated by the scale is small.

\subsection{Generation of the field}\label{su:generation}

For \(p\) odd and \(1\le j\le N\) put \(R_j=(T^j-1)/(T-1)=\sigma_j(A_0)/A_0\).
For a principal unit \(\epsilon\) with \(v(\epsilon-1)>h\) we use the isometric logarithm.
A unit of \(K\) is a root of unity times a principal unit, and it is a root of unity if and only if the logarithm of its principal part vanishes.

\begin{lemma}\label{le:Rj}
Let \(p\ge5\) and \(j\not\equiv\pm1\) modulo \(p\).
Choose \(b'\) with \(2b'\equiv j-1\) modulo \(p\).
Then \(T^{-b'}R_j/\omega(j)=1+\tfrac{j^2-1}{24}A_0^2+O(A_0^3)\), so its logarithm has valuation \(2h\).
For every \(j\), \(R_j=j\big(1+\tfrac{j-1}2A_0\big)+O(A_0^2)\).
\end{lemma}

\begin{proof}
Write \(T=1+X\) with \(X=A_0\).
Then \(R_j=j+\binom j2X+\binom j3X^2+O(X^3)\) and \(T^{-b'}=1-b'X+\tfrac{b'(b'+1)}2X^2+O(X^3)\).
The linear coefficient of the product is \(j((j-1)/2-b')\), which is divisible by \(p\), and \(|pX|\le|X|^3\) since \(p\ge5\).
With \(b'=(j-1)/2\) the quadratic coefficient is \(j(j^2-1)/24\).
Finally \(j/\omega(j)\in1+p\Zp\subset1+O(X^3)\).
The last formula is the first two terms of \(R_j\).
\end{proof}

\begin{theorem}\label{th:generation}
Each of the following generates \(K\) over \(\Qp\): \(a^i\) for every nonzero integer \(i\), \(\delta\), and \(\lambda\).
More precisely, for odd \(p\) and every nonidentity \(\sigma\in\operatorname{Gal}(K/\Qp)\), the principal part of \(\sigma(a)/a\) has nonzero logarithm, of valuation \(2h\) if \(\sigma\ne\sigma_{-1}\), \(dk-h\) if \(\sigma=\sigma_{-1}\) and \(d\) is even, and \(dk\) if \(\sigma=\sigma_{-1}\) and \(d\) is odd.
\end{theorem}

\begin{proof}
For \(p=2\) there is nothing to prove, so let \(p\) be odd.
We have \(\sigma_j(a)/a=R_j\,\sigma_j(U_0)/U_0\), and \(v(\sigma_j(U_0)/U_0-1)\ge dk-h>2h\).

\emph{Powers of the scale.}
If \(j\not\equiv\pm1\), Lemma~\ref{le:Rj} shows that the principal part of \(R_j\) has logarithm of valuation \(2h\), so the same holds for \(\sigma_j(a)/a\).
For \(\sigma=\sigma_{-1}\), \(R_{-1}=-T^{-1}\) is a root of unity, and we must show \(\sigma(U_0)\ne U_0\).
We have \(\sigma(A_0)=-A_0/T\) and \(\sigma(x_0)=(-1)^dx_0\), since \(T^d=1\).
If \(d\) is even, \(\sigma(x_0/A_0)=-Tx_0/A_0\), so by Theorem~\ref{th:marker} \(\sigma(U_0)-U_0=-(1+T)x_0/A_0+O(x_0)\), of valuation \(dk-h\).
If \(d\) is odd, \(\sigma(x_0/A_0)-x_0/A_0=(T-1)x_0/A_0=x_0\) and \(\sigma(x_0)-x_0=-2x_0\), so \(\sigma(U_0)-U_0=-x_0+O(\theta x_0)\), of valuation \(dk\).
In the odd case both terms of \eqref{eq:marker} are needed.
In all cases the principal part of \(\sigma(a)/a\) has nonzero logarithm, so \((\sigma(a)/a)^i\ne1\) for \(i\ne0\), and \(a^i\) generates \(K\).

\emph{The fast multiplier.}
By Theorem~\ref{th:jets}, \(\delta x=1-b_*+O(x/d)\), so
\[
 \frac{\sigma(\delta)}\delta=\frac{\sigma(\delta x)}{\delta x}\Big(\frac{\sigma(a)}a\Big)^{-d},\qquad \frac{\sigma(\delta x)}{\delta x}=1+O(b_*).
\]
If \(\sigma=\sigma_j\) with \(j\not\equiv\pm1\), then \(d\ge p\ge5\), so \((d-1)k>e+2h\), and the logarithm of \(\sigma(\delta)/\delta\) has valuation exactly \(e+2h\).
If \(\sigma=\sigma_{-1}\) and \(d\) is odd, then \(\sigma(a)/a\equiv-1\) and \(\sigma(\delta)/\delta\equiv(-1)^{-d}=-1\) modulo \(\theta\).
If \(\sigma=\sigma_{-1}\) and \(d\) is even, then \((\sigma(a)/a)^{-d}=(\sigma(U_0)/U_0)^{-d}\) has logarithm of valuation \(e+dk-h\).
Also \(\sigma(b_*)=(\sigma(a))^{d-1}\equiv-Tb_*\equiv-b_*\) modulo \(\theta b_*\), so \(\sigma(\delta x)/\delta x-1\) has valuation exactly \((d-1)k\), which is smaller than \(e+dk-h\).
In each case \(\sigma(\delta)\ne\delta\).

\emph{The slow multiplier.}
By Theorem~\ref{th:jets}, \(J-(1+d)=b_*(1+a/d)+O(C)=a_0^{d-1}T+O(C)\), using \(a/d=A_0+O(x)\), \(|b_*x|\le|C|\) and \(v(U_0-1)\ge e\).
Then \(\sigma_j(a_0^{d-1}T)/(a_0^{d-1}T)=R_j^{d-1}T^{j-1}\).
If \(j^{d-1}\not\equiv1\) modulo \(p\), this reduces to \(j^{d-1}\ne1\), and \(\sigma_j(J)-J\) has valuation \((d-1)k<e+(d-1)k=v(C)\).
If \(j^{d-1}\equiv1\), Lemma~\ref{le:Rj} and \(p\mid d\) give \(R_j^{d-1}T^{j-1}-1\equiv\tfrac{j-1}2A_0\) modulo \(\theta^2\), so \(\sigma_j(J)-J\) has valuation \((d-1)k+h\), which is again less than \(v(C)\) because \(e\ge1>h\).
So \(\sigma_j(\lambda)\ne\lambda\) for \(j\ne1\).
\end{proof}

\begin{remark}\label{re:ramification}
The field \(K\) is totally and tamely ramified of degree \(p-1\), with discriminant exponent \(p-2\) and, for odd \(p\), conductor exponent \(1\).
By Theorem~\ref{th:generation}, these are also the invariants of \(\Qp(a)\), \(\Qp(\delta)\) and \(\Qp(\lambda)\).
The valuation of \(\delta\) alone only shows that \([\Qp(\delta):\Qp]\ge(p-1)/\gcd(d,p-1)\).
The corrections of Theorems~\ref{th:jets} and~\ref{th:marker} are needed for the remaining automorphisms, including inversion.
\end{remark}

\subsection{No resonance between the two multipliers}\label{su:resonance}

\begin{theorem}\label{th:nonres}
For every integer \(m\ge2\), \(\lambda^m\ne\delta\).
\end{theorem}

\begin{proof}
Since \(v(\lambda^m)=-me\) and \(v(\delta)=-dk\), a resonance forces \(m=dk/e=d(Ne+1)/(Ne)\) to be an integer.
Then \(v(m)=e+v(Ne+1)-v(e)\ge e-v(e)\ge1\).

\emph{Case \(p\ge5\).}
Take \(\sigma=\sigma_j\) with \(j\not\equiv\pm1\).
By the proof of Theorem~\ref{th:generation}, \(\log(\sigma(\delta)/\delta)\) has valuation \(e+2h\).
Since \(\sigma(J)/J=1+O(a_0^{d-1})\), the logarithm of \((\sigma(\lambda)/\lambda)^m\) has valuation at least \((d-1)k+1>e+2h\).
So \((\sigma(\lambda)/\lambda)^m\ne\sigma(\delta)/\delta\), which excludes \(\lambda^m=\delta\).

\emph{Case \(p=3\).}
Integrality of \(m=d(2e+1)/(2e)\) forces \(2e\mid d\), so \(d\) is even.
For the inversion \(\sigma\), \(\log(\sigma(\delta)/\delta)\) has valuation \((d-1)k\), and since \((-1)^{d-1}\ne1\), \(\sigma(J)-J\) has valuation \((d-1)k\), so \(\log((\sigma(\lambda)/\lambda)^m)\) has valuation \((d-1)k+v(m)>(d-1)k\).

\emph{Case \(p=2\), \(d=2\).}
Here \(m=4\) and \(a=4\alpha\) with \(\alpha\in\mathbb Z_2^\times\).
Theorem~\ref{th:jets} gives \(16\delta=\alpha^{-2}(1-a-a^2/2+O(a^3/2))\equiv1-4\alpha\equiv5\) modulo \(8\), while \(J=2\lambda\) is odd, so \((2\lambda)^4\equiv1\) modulo \(8\).

\emph{Case \(p=2\), \(d\ge4\).}
Here \(m=d+s\) with \(s=d/e\) an integer.
Write \(d=2^eD'\) with \(D'\) odd and put \(L_0=(d-1)(e+1)=v(b_*)\).
By Theorem~\ref{th:jets}, \(J=(1+d)(1+O(2^{L_0}))\) and \(\delta=x^{-1}(1+O(2^{L_0}))\).
Here \(T=-1\), \(a_0=-2d\), and \(x=a_0^d(1+O(2^{L_0}))\) because \(v(U_0^d-1)\ge e+dk-1>L_0\).
So \(\lambda^m=\delta\) would give \((1+d)^m(2d)^dd^{-m}\equiv1\) modulo \(2^{L_0}\).
Since \(d+s=s(e+1)\) and \(d^{-s}=2^{-d}D'^{-s}\), this reads
\[
 y^s\equiv1\pmod{2^{L_0}},\qquad y=\frac{(1+d)^{e+1}}{D'} .
\]
Choose \(\epsilon=\pm1\) with \(\epsilon y\equiv1\) modulo \(4\).
If \(\epsilon^s=-1\), then \((\epsilon y)^s\equiv-1\) modulo \(2^{L_0}\), which is impossible since \((\epsilon y)^s\equiv1\) modulo \(4\).
Otherwise \(s\log(\epsilon y)\equiv0\) modulo \(2^{L_0}\), and the logarithm is an isometry on \(1+4\mathbb Z_2\), so \(v(y-\epsilon)\ge L_0-v(s)\).
Hence the positive integer \((1+d)^{e+1}-\epsilon D'\) is divisible by \(2^{L_0-v(s)}\), and \(v(s)\le e\).
For \(d=4\) this integer is \(124\) or \(126\), less than \(2^{L_0-v(s)}=2^8\).
For even \(d\ge6\), \(d+1\le2^{d-3}\), so \((1+d)^{e+1}+D'\le2^{1+(e+1)(d-3)}<2^{L_0-e}\), because \(1+(e+1)(d-3)<(e+1)(d-1)-e\).
In both cases a positive integer smaller than \(2^{L_0-v(s)}\) would be divisible by it, a contradiction.
\end{proof}
\section{Invariant graphs and eigen-curves}\label{se:graphs}

This section turns the splitting of Theorem~\ref{th:spectrum} into local invariant graphs of \(R\), and linearizes \(R\) along each expanding line.
The second step uses the absence of resonance proved in Theorem~\ref{th:nonres}.

The local analytic graph construction follows the ultrametric stable and unstable manifold methods of \cite{Glockner}.
The dimensions here come from the computed spectrum.

\begin{theorem}\label{th:graphs}
Let \(f\) be a branch.
\begin{enumerate}
\item There is a neighborhood \(\mathcal U\) of \(f\) and a local analytic graph \(W^s\subset\mathcal U\) of codimension two, tangent to \(f+\mathcal H_s\), such that \(F\in\mathcal U\) lies on \(W^s\) if and only if all forward iterates \(R^j(F)\) lie in \(\mathcal U\).
These iterates then tend to \(f\).
\item There is a two-dimensional local analytic graph \(W^u\), tangent to \(f+Kw_\delta+Kw_\lambda\), consisting of the profiles that have a backward history \(F_0=F\), \(R(F_{j-1})=F_j\) for \(j\le0\), contained in \(\mathcal U\).
Such a history is unique and tends to \(f\).
\item For each \(\nu\in\{\delta,\lambda\}\) there is a unique analytic germ \(s\mapsto\Phi_\nu(s)\) of profiles with
\[
 \Phi_\nu(0)=f,\qquad \eta\,\Phi_\nu'(0)=1,\qquad \Phi_\nu'(0)\in Kw_\nu,\qquad R(\Phi_\nu(s))=\Phi_\nu(\nu s)
\]
on a disc where both sides are defined.
\end{enumerate}
All these objects are defined over \(K\).
\end{theorem}

\begin{proof}
Write \(H=s+v_\delta w_\delta+v_\lambda w_\lambda\) with \(s\in\mathcal H_s\), and normalize \(\eta w_\nu=1\).
By Theorem~\ref{th:spectrum} there are \(\rho<1\) and \(i_0\) with \(\|L_s^{i_0}\|<\rho^{i_0}\).
The norm \(\|s\|_s=\max_{0\le l<i_0}\rho^{-l}\|L_s^ls\|\) is equivalent to the Gauss norm on \(\mathcal H_s\) and satisfies \(\|L_ss\|_s\le\rho\|s\|_s\).
Use the norm \(\max(\|s\|_s,|v_\delta|,|v_\lambda|)\) on \(\mathcal H\).
By Lemma~\ref{le:analytic}, \(R(f+H)=f+LH+\mathcal N(H)\) with \(\mathcal N\) analytic of order two.
Shrinking the radius \(r_0\) of the ball \(\mathcal U\), we may assume that \(\mathcal N\) has Lipschitz constant \(\kappa<1\) on it, with \(\kappa\le\rho\).
Write \(V=\operatorname{diag}(\delta,\lambda)\), so \(\|V^{-1}\|=|\lambda|^{-1}<1\), and split \(\mathcal N=(\mathcal N_s,\mathcal N_v)\).

(1)
For \(s_0\) with \(\|s_0\|_s\le r_0\), consider sequences \(y_j=(s_j,v_j)\), \(j\ge0\), in the ball of radius \(r_0\), and the map
\[
 s'_0=s_0,\qquad s'_{j+1}=L_ss_j+\mathcal N_s(y_j),\qquad v'_j=V^{-1}\big(v_{j+1}-\mathcal N_v(y_j)\big).
\]
It preserves the ball, and it contracts in the supremum norm with constant \(\max(\rho,\kappa,|\lambda|^{-1})<1\).
Its unique fixed point corresponds to the unique orbit of \(R\) in the ball whose initial stable coordinate is \(s_0\).
The subspace of sequences tending to zero is closed and preserved, so the fixed point tends to zero.
The graph \(W^s\) is \(\{f+s_0+v_0(s_0)w\}\).
Running the same iteration on bounded analytic functions of \(s_0\), with the supremum of the norms of the homogeneous terms on a smaller ball, gives the same estimates, so \(v_0(s_0)\) is analytic.
Its linear part vanishes because \(\mathcal N\) has order two.

(2)
For \(v_0\) prescribed, consider sequences \(y_j\), \(j\le0\), in the ball, and the map
\[
 v'_0=v_0,\qquad v'_{j-1}=V^{-1}\big(v_j-\mathcal N_v(y_{j-1})\big),\qquad s'_j=L_ss_{j-1}+\mathcal N_s(y_{j-1}).
\]
The same estimates apply, and the fixed point is the unique backward history in the ball.
The closed subspace of histories tending to zero as \(j\to-\infty\) is preserved, so the fixed point tends to zero at the negative end.
Running the iteration on bounded analytic functions of \(v_0\), with \(v_0\) as a Tate parameter on a smaller ball, gives the same estimates, so the history depends analytically on \(v_0\).
Linearizing at \(v_0=0\), where the history is identically zero, the terms \(\mathcal N\) of order two drop out and the recursion gives \(s_0=0\) to first order.
So \(s_0\) is an analytic function of \(v_0\) with zero linear term, and \(W^u\) is its graph.

(3)
For \(i\ge2\), \(\nu^i\) is not an eigenvalue of \(L\): it differs from \(\delta\) and \(\lambda\) by Theorem~\ref{th:nonres} and by comparing absolute values, and \(|\nu^i|>1\) exceeds the spectral radius on \(\mathcal H_s\).
Since \(L\) is completely continuous, \(\nu^i-L\) is invertible \cite[Prop.~11]{Serre62}.
For large \(i\), \(|\nu^i|>\|L\|\) and the Neumann series gives \(\|(\nu^i-L)^{-1}\|\le|\nu|^{-i}\).
So \(M_0=\sup_{i\ge2}\|(\nu^i-L)^{-1}\|<\infty\).
For \(\epsilon>0\) let \(\mathcal S_\epsilon\) be the space of series \(\Psi(s)=sw_\nu+\sum_{i\ge2}\psi_is^i\) with \(\psi_i\in\mathcal H\), \(\|\psi_i\|\epsilon^i\to0\), and the norm \(\|\Psi\|_\epsilon=\sup_i\|\psi_i\|\epsilon^i\).
These are the restricted series on the disc \(|s|\le\epsilon\), as needed to apply the Tate-parameter estimate below.
Define
\[
 \mathcal T(\Psi)=sw_\nu+\sum_{i\ge2}(\nu^i-L)^{-1}\big([s^i]\mathcal N(\Psi(s))\big)s^i .
\]
By Lemma~\ref{le:analytic} over the Tate algebra of the disc \(|s|\le\epsilon\), there is \(C_1\) with \(\|\mathcal N(\Psi)\|_\epsilon\le C_1b^2\) and Lipschitz constant \(C_1b\) on \(\|\Psi\|_\epsilon\le b\), for \(b\) small.
Choose \(b\) with \(M_0C_1b<1\) and then \(\epsilon\) with \(\epsilon\|w_\nu\|\le b\).
Then \(\mathcal T\) maps the ball of radius \(b\) into itself and contracts it, so it has a unique fixed point.
Comparing coefficients, the fixed point satisfies \([s^i]\big(L\Psi(s)+\mathcal N(\Psi(s))\big)=\nu^i\psi_i\) for all \(i\ge1\), which is \(R(f+\Psi(s))=f+\Psi(\nu s)\) wherever both sides converge.
Conversely, the coefficients of any germ with these properties satisfy the same recursion, so the germ is unique.

All operators, series and iterations have coefficients in \(K\), and the fixed points of contractions started in \(K\) stay in \(K\).
\end{proof}

\subsection{What the two expanding directions measure}\label{su:measure}

For even \(d\) and a profile \(F\) near \(f\) put \(A_i=A(R^iF)\) and \(Q_j=\prod_{i<j}(-A_i)\).
Section~\ref{se:cascade} shows that \(Q_j\) is the position of the critical orbit of the spatial map at time \(2^j\), and that the same holds for odd \(d\) with the folded map defined there.
The ratio \(Q_{j+1}/Q_j=-A_j\) is the ratio of two consecutive marked returns.

\begin{proposition}\label{pr:slowobservable}
Let \(\nu\in\{\delta,\lambda\}\) and let \(b\ne0\) be small.
On the curve \(\Phi_\nu\), the parameters \(s_n=b\nu^{-n}\) satisfy \(-A(R^n\Phi_\nu(s_n))=\Phi_\nu(b)(1)\), independently of \(n\).
In the coordinate \(o(s)=\Phi_\nu(s)(1)-q=s+O(s^2)\), the consecutive gap ratios of the parameters \(o(s_n)\) tend to \(\nu\).
\end{proposition}

\begin{proof}
Iterating \(R(\Phi_\nu(s))=\Phi_\nu(\nu s)\) gives \(R^n\Phi_\nu(s_n)=\Phi_\nu(b)\).
The ratios \((s_n-s_{n+1})/(s_{n+1}-s_{n+2})\) equal \(\nu\) exactly, and \(o\) is tangent to the identity.
\end{proof}

So the slow eigenvalue \(\lambda\) is observable: tuning a parameter along \(\Phi_\lambda\) so as to hold one ratio of consecutive marked returns fixed produces parameters converging at the rate \(\lambda\).
The tuning is needed, because a generic one-parameter family is dominated by the fast direction, as the next section shows for the family \(f+ct\).

\begin{proposition}\label{pr:boundedvariation}
Let \(H\in\mathcal H\) and suppose that the sums \(\sum_{i<j}\eta(L^iH)\) are bounded in \(j\).
Then \(H\in\mathcal H_s\).
\end{proposition}

\begin{proof}
Write \(H=y_\delta w_\delta+y_\lambda w_\lambda+h_s\).
Then \(\eta(L^iH)=y_\delta\delta^i+y_\lambda\lambda^i+\eta(L_s^ih_s)\), and the last term tends to zero.
If \(y_\delta\ne0\), the sum over \(i<j\) has norm \(|y_\delta||\delta|^{j-1}\) for large \(j\), because \(\sum_{i<j}\delta^i=(\delta^j-1)/(\delta-1)\) and \(|\delta|>|\lambda|>1\). This is unbounded.
If \(y_\delta=0\ne y_\lambda\), the same holds with \(\lambda\).
\end{proof}

The sums in Proposition~\ref{pr:boundedvariation} are, up to the factor \(-1/a\), the first variations of \(\log Q_j\) along a family with tangent \(H\), since \(\delta A_i=-\eta(L^iH)\).
Suppose a family arises from an analytic change of spatial coordinate \(\psi_\epsilon\) with \(\psi_\epsilon(0)=0\) and \(\psi_\epsilon(1)=1\), defined along the marked orbit and intertwining the marked returns.
Then the variation of \(\log Q_j\) is \(-X(q^j)/q^j\) with \(X=\partial_\epsilon\psi_\epsilon|_{\epsilon=0}\), which is bounded because \(X(0)=0\).
In this sense neither expanding direction comes from a change of spatial coordinates. For odd \(d\) the change of coordinates must also respect the signs of the folded map of Section~\ref{se:cascade}.
\section{Superstable cascades}\label{se:cascade}

This section realizes the renormalization operator as the second iterate of one spatial map, and proves that the one-parameter family \(f+ct\) has a cascade of superstable parameters of periods \(2^{n+1}\) converging at the rate \(\delta\).
For odd \(d\) the spatial map must be folded by a sign, and we show why.

\subsection{Spatial maps}\label{su:spatialmaps}

For even \(d\) and a profile \(F\) put \(\mathsf H_F(z)=F(z^d)\).
For odd \(d\), \(p\) is odd.
Fix a set \(\Sigma\subset\mathbb F_p^\times\) of representatives of \(\mathbb F_p^\times/\{\pm1\}\) containing \(1\).
For \(z\in K^\times\) let \(j=\lfloor v(z)/k\rfloor\), write \(z=a^jy\) with \(0\le v(y)<k\), and \(y=\theta^{v(y)/h}y'\) with \(y'\) a unit.
Put \(r(z)=z\) if the residue of \(y'\) lies in \(\Sigma\), \(r(z)=-z\) otherwise, and \(r(0)=0\).
Over a finite extension \(K'\) of \(K\), with uniformizer \(\varpi'\) and residue field \(\mathbb F'\), fix a set \(\Sigma'\subset\mathbb F'^\times\) of representatives of \(\mathbb F'^\times/\{\pm1\}\) containing \(1\).
Write \(y=\varpi'^{\,v(y)/v(\varpi')}y'\) with \(y'\) a unit, and use the residue of \(y'\) in \(\mathbb F'\) and the set \(\Sigma'\) in the definition of \(r\).
For odd \(d\) put \(\mathsf H_F(z)=F(r(z)^d)\).
For even \(d\) put \(r(z)=z\), so that \(\mathsf H_F(z)=F(r(z)^d)\) for every \(d\).

\begin{lemma}\label{le:fold}
Let \(d\) be odd.
\begin{enumerate}
\item \(|r(z)|=|z|\), \(r\) is even, \(r(z)=z\) for \(|z-1|<1\), and \(|r(z)-r(w)|\le|z-w|\).
\item If \(A\in K\) with \(|A/a-1|<1\), then \(r(-Az)=A\,r(z)\).
\item For \(F\in K\langle t\rangle\), the map \(\mathsf H_F\) is even, locally analytic on \(K^\times\), and strictly differentiable at \(0\) with derivative \(0\).
If \([t]F\ne0\), then \(\mathsf H_F\) is not given by a power series on any neighborhood of \(0\).
\end{enumerate}
\end{lemma}

\begin{proof}
(1)
Replacing \(z\) by \(-z\) negates the residue of \(y'\), so it changes the sign choice, and \(r(-z)=r(z)\).
A unit \(z\) with \(|z-1|<1\) has \(j=0\), \(y'=z\) and residue \(1\in\Sigma\).
If \(|z-w|<|z|\), then \(z,w\) have the same valuation and \(y'_z/y'_w\equiv1\), so the signs agree and \(|r(z)-r(w)|=|z-w|\).
Otherwise \(|z-w|\ge\max(|z|,|w|)\ge|r(z)-r(w)|\).

(2)
We have \(-Az=a^{j+1}\cdot\big(-(A/a)y\big)\) with \(v(-(A/a)y)=v(y)\), and the residue of the unit part is the negative of that of \(y'\).
So the sign of \(-Az\) is opposite to that of \(z\), and \(r(-Az)=-\big(\pm(-Az)\big)=A\,r(z)\).

(3)
Evenness follows from (1).
On each ball where the sign is constant, \(\mathsf H_F(z)=F((\pm z)^d)\) is analytic.
For \(|z|,|w|\le b\), \(|r(z)^d-r(w)^d|\le b^{d-1}|z-w|\), so \(|\mathsf H_F(z)-\mathsf H_F(w)|\le\|F\|b^{d-1}|z-w|\), which gives strict differentiability with derivative zero.
If \(\mathsf H_F\) were a power series near \(0\), it would be even, so \(|\mathsf H_F(z)-1|\) would be a constant times \(|z|^{2l}\) for small \(z\) and some \(l\).
But \(|\mathsf H_F(z)-1|=|[t]F|\,|z|^d\) for small \(z\), and \(d\) is odd.
\end{proof}

For a profile \(F\) with \(\|F(A^dt)\|\le1\) put \(\mathsf P_F(z)=\mathsf H_F(-Az)\), where \(A=A(F)\).

\begin{proposition}\label{pr:return}
Let \(F\) be a profile near \(f\), so that \(R(F)\) is defined, \(F(A^dt)\) is close to \(1\), and \(|A/a-1|<1\). For odd \(d\) assume \(F\) has coefficients in \(K\).
Then on the closed unit disc
\begin{equation}\label{eq:returnid}
 \mathsf H_F\big(\mathsf P_F(z)\big)=-A\,\mathsf H_{R(F)}(z).
\end{equation}
Let \(F_0=F\) and \(F_{i+1}=R(F_i)\) for \(i<n\), where \(F_0,\ldots,F_{n-1}\) satisfy these hypotheses, put \(A_i=A(F_i)\) and \(Q_j=\prod_{i<j}(-A_i)\), and write \(\mathsf H=\mathsf H_{F_0}\).
Then for \(j\le n\) and \(|z|\le1\),
\begin{equation}\label{eq:towerid}
 \mathsf H^{2^j}(Q_jz)=Q_j\,\mathsf H_{F_j}(z).
\end{equation}
All intermediate points of these compositions lie in the closed unit disc, and each is either in \(|w|\le|a|\) or in \(|w-1|<1\).
\end{proposition}

\begin{proof}
For even \(d\), \(\mathsf P_F(z)=F(A^dz^d)\) and \(\mathsf H_F(\mathsf P_F(z))=F(F(A^dz^d)^d)=-A\,R(F)(z^d)\).
For odd \(d\), Lemma~\ref{le:fold}(2) gives \(\mathsf P_F(z)=F(A^dr(z)^d)\), which is close to \(1\), so \(r(\mathsf P_F(z))=\mathsf P_F(z)\) and the same computation applies with \(r(z)^d\) in place of \(z^d\).
For \eqref{eq:towerid} use induction on \(j\).
Applying the case \(j\) to the input \(-A_jz\) gives \(\mathsf H^{2^j}(Q_j(-A_jz))=Q_j\mathsf P_{F_j}(z)\).
Applying it again to \(\mathsf P_{F_j}(z)\) and using \eqref{eq:returnid} gives \(\mathsf H^{2^{j+1}}(Q_{j+1}z)=Q_j\mathsf H_{F_j}(\mathsf P_{F_j}(z))=Q_{j+1}\mathsf H_{F_{j+1}}(z)\).
The statement about intermediate points follows from the same induction.
\end{proof}

No sign is inserted between the iterates: for odd \(d\), \eqref{eq:towerid} is an identity for ordinary iterates of the single map \(\mathsf H\) over \(K\).
The proof does not use that \(\mathsf H\) maps the whole unit disc into itself.
At the branch itself, \(Q_j=q^j\), so the critical orbit of \(\mathsf H_f\) returns at the times \(2^j\) to the points \(q^j\to0\).

\subsection{The cascade}\label{su:centers}

Recall \(\beta=1/|d\delta|=|x|/|d|<1\).

\begin{theorem}\label{th:cascade}
Let \(F_c=f+ct\) and let \(\mathsf H_c=\mathsf H_{F_c}\), with the fold over \(K\) for odd \(d\).
For every \(n\ge0\) the closed disc \(|c|\le|a||\delta|^{-n}\) contains exactly one \(c_n\) for which \(0\) is a periodic point of \(\mathsf H_{c}\) of exact period \(2^{n+1}\).
The cycle is superattracting, and \(c_n\) is a simple zero of \(c\mapsto\mathsf H_c^{2^{n+1}}(0)\).
Moreover
\[
 v(c_n)=k(1+dn),\qquad
 \left|\frac{c_n-c_{n+1}}{\delta\,(c_{n+1}-c_{n+2})}-1\right|\le\beta^n .
\]
The parameters \(c_n\), the profiles \(R^j(f+c_nt)\) for \(0\le j\le n\), the products \(Q_j\) and all points of the cycle lie in \(K\).
For odd \(p\), each \(c_n\) generates \(K\).
\end{theorem}

The scalar equation that defines \(c_n\) is analytic over \(\Cp\), and its solution is unique over every complete extension of \(K\).
The spatial statements concern the folded map over \(K\) when \(d\) is odd, or over a finite extension of \(K\) on which the sign section has been fixed.

\begin{proof}
\emph{The fast projection.}
Put \(T_f=L/\delta\) and \(B_0=W/(\tau\delta)\).
Then \(|\eta B_0|=|\eta W|/(|\tau||\delta|)=1\) and \(|d|\|B_0\|\le1\), so \(\|B_0\|_*=1\).
Also \(T_f-B_0\eta=M/\delta\) has \(\|M/\delta\|_*\le\beta\), and \(\|T_f\|_*\le1\).
Let \(w\) be the fast eigenvector with \(\eta w=1\).
From \(w=B_0+(M/\delta)w\) we get \(\|w\|_*=1\) and \(\|w-B_0\|_*\le\beta\).
Every \(H\in\mathcal H\) decomposes as \(H=yw+k'\) with \(y=\eta H\) and \(\eta k'=0\), and \(\|H\|_*=\max(|y|,\|k'\|_*)\).
In these coordinates \(T_f(y,k')=(y+\ell(k'),Dk')\), where \(\ell(k')=\eta(T_fk')\) and \(Dk'=T_fk'-\ell(k')w\), with \(\|\ell\|,\|D\|\le\beta\).
Define \(\Pi(y,k')=y+\ell(I-D)^{-1}k'\).
Then \(\Pi T_f=\Pi\), \(\|\Pi-\eta\|_*\le\beta\), the splitting \(H=\Pi(H)w+(H-\Pi(H)w)\) is isometric for \(\|\cdot\|_*\), and \(T_f\) contracts \(\ker\Pi\) by the factor \(\beta\).

\emph{The scalar equation.}
Fix \(n\), let \(|s|\le|a|\), and put \(H_0=\delta^{-n}st\), so \(\|H_0\|_*\le r_0\), where \(r_j=|a||\delta|^{j-n}\).
Define \(f+H_{j+1}=R(f+H_j)\) for \(j<n\).
By Lemma~\ref{le:analytic}, since \(r_j\le|a||x|\) for \(j<n\),
\[
 \|\mathcal N(H_j)\|_*\le\frac{r_j^2}{|d||x||a|}=\beta|\delta|^{j+1-n}r_{j+1},\qquad
 \frac1{|\delta|}\operatorname{Lip}(\mathcal N)\le\beta|\delta|^{j+1-n}
\]
on the ball of radius \(r_j\).
By induction \(\|H_j\|_*\le r_j\) for \(j\le n\).
Moreover \(H_n=L^nH_0+\sum_{j<n}L^{n-1-j}\mathcal N(H_j)\), and each term of the sum has \(\|\cdot\|_*\le\beta|a|\).
Since \(\eta(T_f^nt)=\Pi(t)+(\eta-\Pi)(T_f^nt)=1+O(\beta)\), we obtain
\[
 \eta H_n=s+\varepsilon_n(s),\qquad |\varepsilon_n(s)|\le\beta|a|,\qquad |\varepsilon_n(s)-\varepsilon_n(s')|\le\beta|s-s'| ,
\]
with \(\varepsilon_n\) analytic on \(|s|\le|a|\).
The equation \(\eta H_n=a\) is therefore equivalent to \(s=a-\varepsilon_n(s)\), which has exactly one solution \(s_n\) in the disc, with \(|s_n-a|\le\beta|a|\).
Iterating from \(s=a\) shows \(s_n\in K\), and the derivative of \(\eta H_n\) in \(s\) is a unit.
Put \(c_n=\delta^{-n}s_n\), so \(v(c_n)=k+ndk\).

\emph{Exact period.}
For \(|c|\le|a||\delta|^{-n}\) the levels \(F_i=R^i(F_c)\) for \(i<n\) satisfy the hypotheses of Proposition~\ref{pr:return}, with \(|A_i|=|a|\).
The level \(F_n\) is only evaluated at zero and one.
Applying \eqref{eq:towerid} at level \(n\) to \(z=1\) gives \(\mathsf H_c^{2^n}(Q_n)=Q_nF_n(1)=-Q_nA_n\), and with \(z=0\) it gives \(\mathsf H_c^{2^n}(0)=Q_n\).
Hence \(\mathsf H_c^{2^{n+1}}(0)=-Q_nA_n\), with \(Q_n\ne0\).
So \(0\) is periodic of period dividing \(2^{n+1}\) exactly when \(A_n=a-\eta H_n=0\), that is, when \(c=c_n\).
Since \(\mathsf H_c^{2^n}(0)=Q_n\ne0\), the exact period is \(2^{n+1}\), including \(n=0\), where \(Q_0=1\).
The zero of \(-Q_nA_n\) at \(c_n\) is simple, and the cycle is superattracting because \(0\) is a critical point.

\emph{Adjacent depths.}
Compare the sequence for depth \(n+1\), after discarding its first step, with the sequence for depth \(n\), at the same \(s\).
Divide the difference at step \(j\) by \(a\delta^{j-n}\).
At step zero the normalized difference is \(s(T_f-I)t/a+\mathcal N(\delta^{-n-1}st)/(a\delta^{-n})\), of norm at most \(1\), with \(\Pi\)-component at most \(\beta|\delta|^{-n}\le\beta^{n+1}\), because \(\Pi(T_f-I)=0\) and \(|\delta|^{-1}\le\beta\).
Each step applies \(T_f\) plus an error of norm at most \(\beta|\delta|^{j+1-n}\) times the current normalized difference.
In the isometric splitting, induction gives a kernel component at most \(\beta^j\) and a \(\Pi\)-component at most \(\beta^n\) for \(j\le n\), because \(\beta|\delta|^{j+1-n}\beta^j\le\beta^n\).
Hence \(|\eta H^{(n+1)}_{n+1}(s)-\eta H^{(n)}_n(s)|\le|a|\beta^n\) on \(|s|\le|a|\), and since \(s\mapsto s+\varepsilon(s)\) is an isometry, \(|s_{n+1}-s_n|\le|a|\beta^n\).
Now
\[
 \frac{c_n-c_{n+1}}{\delta(c_{n+1}-c_{n+2})}=\frac{s_n-\delta^{-1}s_{n+1}}{s_{n+1}-\delta^{-1}s_{n+2}},
\]
the denominator has norm \(|a|\), and numerator minus denominator has norm at most \(|a|\beta^n\).

\emph{Fields.}
The operator \(R\) preserves coefficients in \(K\), and so does the spatial map, also for odd \(d\), since \(r\) maps \(K\) to \(K\).
For generation, \(s_n=a(1+O(\beta))\) and \(\delta^{-n}=x^n(1+O(b_*))\) give \(c_n=a_0^{1+dn}(1+O(b_*))\), using \(|\beta|\le|b_*|\) and \(v(U_0-1)\ge(d-1)k\).
For \(j\ne1\), \(\sigma_j(c_n)/c_n=R_j^{1+dn}(1+O(b_*))\).
If \(j^{1+dn}\not\equiv1\) modulo \(p\), the residue changes.
Otherwise Lemma~\ref{le:Rj} gives \(R_j^{1+dn}-1\equiv(1+dn)\tfrac{j-1}2A_0\) modulo \(\theta^2\), which has valuation \(h\) since \(1+dn\equiv1\) modulo \(p\), and \(h<(d-1)k\).
\end{proof}

For \(d=p=2\) the cascade has \(v_2(c_n)=4n+2\) and the ratios converge with relative error at most \(2^{-3n}\).

\subsection{Why the fold is needed}\label{su:fold}

For odd \(d\), the unfolded map \(g(z)=f(z^d)\) does not have the return \eqref{eq:towerid}, and its critical orbit leaves the unit disc.

\begin{proposition}\label{pr:unfolded}
Let \(d\) be odd and \(g(z)=f(z^d)\).
Then \(g^4(0)=-af(-1)\) and \(v(g^4(0))=k+h-v(C)=2h-(d-1)k<0\).
For \((d,p)=(3,3)\) and \((5,5)\) this valuation is \(-2\) and \(-9/2\).
\end{proposition}

\begin{proof}
We have \(g(0)=1\), \(g(1)=-a\), \(g(-a)=f(-x)=U(-1)\) since \(d\) is odd, and \(g(U(-1))=f(S(-1))=-af(-1)\).
We show \(G(-1)+G(1)\equiv(d-1)\theta b/u\) modulo \(\theta^2\).
In \eqref{eq:liftdefs}, \(J\equiv-t/u\) modulo \(\theta^2\), and \(v(\kappa_j)\ge2h\) for \(j\ne1,2,p\), while \(\kappa_2=(d-1)\theta/2\).
So \(Q(1)+Q(-1)\equiv-\kappa_2b\,(J(1)^2+J(-1)^2)=-(d-1)\theta b/u^2\), because the odd powers \(J^1\) and \(J^p\) cancel.
In \eqref{eq:Gexp}, \(2C\) and the feedback terms vanish modulo \(\theta^2\).
Hence \(G(-1)+G(1)\equiv(d-1)\theta b/u\), and since \(G(1)=-aC\equiv0\), \(v(G(-1))=h\).
So \(v(f(-1))=h-v(C)\) and \(v(g^4(0))=k+h-e-(d-1)k\).
\end{proof}

At an even order the conjugated return reproduces \(g\), while at an odd order the same conjugation produces \(g(-z)\), whose cubic or higher odd leading coefficient has the opposite sign.
The fold \(r\) corrects this sign along the whole orbit, at the price of analyticity at \(0\) by Lemma~\ref{le:fold}(3).

\subsection{Comparison with unicritical polynomials}\label{su:polynomials}

The analytic family \(f+ct\) has large coefficients.
A family with good reduction behaves differently.
For polynomial maps over \(\mathbb Z_p\), the corresponding multiplier-zero cycle-lifting case preserves the length of a reduced cycle \cite[Sections~3 and~7]{DesJardinsZieve}.
The reduced quadratic centers have the explicit classification in \cite[Lemma~5.2 and Theorem~1.6]{BuffFloydKochParry}.
Here the parameter Hensel argument applies to every indicated degree and gives the distinct-period spacing.

\begin{proposition}\label{pr:polynomial}
Let \(p\mid d\) and \(P_c(z)=z^d+c\).
Every parameter \(c\in\Cp\) for which \(0\) is periodic is integral, and the exact period of \(0\) under \(P_c\) equals the exact period of \(0\) under the reduction \(z^d+\overline c\).
Consequently two such parameters with different periods are at distance one, and along any sequence of such parameters with pairwise distinct periods the ratios of consecutive differences do not converge.
\end{proposition}

\begin{proof}
If \(|c|>1\), then \(|P_c^m(0)|=|c|^{d^{m-1}}\to\infty\), so \(0\) is not periodic.
Let \(\pi_m(c)=P_c^m(0)\), so \(\pi_1=c\) and \(\pi_{m+1}=\pi_m^d+c\).
Then \(\pi_{m+1}'=d\pi_m^{d-1}\pi_m'+1\equiv1\) modulo \(\mathbf m\) for integral \(c\).
So each \(\pi_m\) has at most one zero in each residue disc, and a residue zero lifts to a zero by Hensel's lemma.
Let \(c\) have exact period \(n\) and let \(n'\mid n\) be the exact period of \(0\) under \(z^d+\overline c\).
The lift of the residue zero of \(\pi_{n'}\) in the disc of \(c\) is also a zero of \(\pi_n\), so it equals \(c\), and \(n=n'\).
Different periods therefore give different residues.
If the ratios of consecutive differences converged along a sequence with distinct periods, the limit would be a unit, and the residues would eventually satisfy a fixed linear recurrence over \(\overline{\mathbb F}_p\).
They would then lie in one finite field \(\mathbb F_{q'}\), and every orbit of \(z^d+\overline c\) with \(\overline c\in\mathbb F_{q'}\) has period at most \(q'\), which contradicts the unbounded periods.
\end{proof}

Along a sequence of parameters with distinct periods, the proposition excludes a limiting gap ratio.
Theorem~\ref{th:cascade} is a statement about the analytic family through the fixed point, not about polynomial families.
\section{Fields of the marked dynamics}\label{se:fields}

The normalized branches and their associated centers and cycles are defined over \(K\).
We identify which distinguished points generate \(K\) and give the field of each coordinate by a formula.
The formula expresses the field of each marked coordinate \(q^ry\) through finitely many exact \(p\)-adic tests, and Sections~\ref{su:descentrestricted}--\ref{su:ternarysextic} show that these tests are decided, with explicit precision, for large families of coordinates, and that the exceptional prefixes \(r\) are rare.
For \(p=2\) everything is defined over \(\mathbb Q_2\), so we assume \(p\) odd when discussing generation.
Write \(\mathsf H=\mathsf H_f\) for the spatial map of the branch, folded if \(d\) is odd.

\subsection{The marked repelling cycles}\label{su:repelling}

\begin{lemma}\label{le:zstar}
The map \(\mathsf H\) has a unique fixed point \(z_*\) with \(|z_*-1|\le|b_*|\).
It lies in \(K\), and
\[
 z_*-1=-(1+a)b_*+O(b_*^2/d),\qquad \mathsf H'(z_*)=-b_*^{-1}\big(1+O(b_*/d)\big).
\]
For every \(j\ge0\), the point \(q^jz_*\) is periodic of exact period \(2^j\) with multiplier \(\mathsf H'(z_*)\).
\end{lemma}

\begin{proof}
Near \(1\) the fold is the identity, so \(\mathsf H(z)=g(z)=f(z^d)\) there.
We have \(g(1)-1=q-1\), a unit, and \(g'(1)=df'(1)=-b_*^{-1}\) by Lemma~\ref{le:derivative}.
The Taylor coefficients of \(g\) at \(1\) are bounded by \(\|f\|\le1/|C|\).
On \(|w|\le|b_*|\), the equation \(g(1+w)=1+w\) is equivalent to
\[
 w=-\frac{(q-1)+\sum_{m\ge2}g^{[m]}(1)w^m}{g'(1)-1}.
\]
The first term has norm \(|b_*|\), and the sum, divided by \(|g'(1)-1|=|b_*|^{-1}\), has norm at most \(|b_*|^3/|C|=|b_*|^2/|d|<|b_*|\) and Lipschitz constant at most \(|b_*|^2/|C|=|b_*/d|<1\).
So there is a unique solution, in \(K\), and \(z_*-1=-(q-1)b_*/(1+b_*)+O(b_*^2/d)=-(1+a)b_*+O(b_*^2/d)\).
The multiplier differs from \(g'(1)\) by at most \(|b_*|/|C|=1/|d|\), which is \(|b_*/d|\) relative to \(|g'(1)|\).

By \eqref{eq:towerid} at the branch, \(\mathsf H^{2^j}(q^jz)=q^j\mathsf H(z)\) for \(|z|\le1\), so \(q^jz_*\) is periodic with period dividing \(2^j\).
Differentiating this identity at \(z_*\) shows that the multiplier is \(\mathsf H'(z_*)\).
The identity with \(j=1\) gives \(\mathsf H^{2l}(qw)=q\mathsf H^l(w)\).
Along the cycle of \(q^jz_*\) with \(j\ge1\), positions at even times are small and positions at odd times are close to \(1\), so the exact period \(P_j\) is even.
Then \(q\mathsf H^{P_j/2}(q^{j-1}z_*)=q^jz_*\), so \(P_{j-1}\) divides \(P_j/2\), while \(P_j\) divides \(2P_{j-1}\).
Since \(P_0=1\), \(P_j=2^j\).
\end{proof}

\subsection{Generation by marked points}\label{su:markedgen}

\begin{theorem}\label{th:markedfields}
Let \(p\) be odd.
Each of the following generates \(K\) over \(\Qp\):
\begin{enumerate}
\item the marked critical returns \(q^j\), \(j\ge1\), and every center \(c_n\);
\item the branch \(f\) (its coefficients), and every normalized center profile \(R^j(f+c_nt)\), \(0\le j\le n\);
\item every marked repelling point \(q^jz_*\), \(j\ge0\), and its multiplier;
\item every point \(\mathsf H^{2l+1}(0)\) with \(l\ge1\) of the critical orbit of \(\mathsf H\), and every point \(\mathsf H_{c_n}^{2l+1}(0)\) with \(1\le l<2^n\) of the cycle of \(c_n\).
\end{enumerate}
The points \(0\) and \(1=\mathsf H(0)\) are rational.
\end{theorem}

\begin{proof}
(1) This is Theorem~\ref{th:generation} for \(a^j\) and Theorem~\ref{th:cascade} for \(c_n\).

(2)
The linear coefficient of \(f\) is \(-1/C\).
Since \(u=Z^{d-1}+O(x)=T(1+O(x))\) by \eqref{eq:Zzeta} and the formula for \(u\) in the proof of Theorem~\ref{th:marker}, we get \(C=da_0^{d-1}T(1+O(x/A_0))\).
As in the proof of Theorem~\ref{th:generation}, \(\sigma_j(a_0^{d-1}T)/(a_0^{d-1}T)=R_j^{d-1}T^{j-1}\) differs from \(1\) either in its residue or at valuation exactly \(h\), and \(v(x/A_0)=dk-h>h\).
So \(\sigma_j(C)\ne C\) for \(j\ne1\).
For a center profile, the linear coefficient is \(-1/C+[t]H_j\), and \(\|H_j\|\le\|H_j\|_*/|d|\le|a|/|d|\) by the proof of Theorem~\ref{th:cascade}.
Its relative difference from \(-1/C\) is at most \(|aC/d|=|x|\), so the same comparison applies.

(3)
For the multiplier, \(\sigma_j(b_*)/b_*=R_j^{d-1}(\sigma_jU_0/U_0)^{d-1}\), which either changes residue or, if \(j^{d-1}\equiv1\), differs from \(1\) at valuation exactly \(h\) by Lemma~\ref{le:Rj}, while \(v(b_*/d)=(d-1)k-e>h\).

For the point, use the logarithm of principal parts.
For \(\sigma\ne1\) put \(\ell_\sigma(y)=\log\) of the principal part of \(\sigma(y)/y\).
If \(\sigma(q^jz_*)=q^jz_*\), then \(j\,\ell_\sigma(q)+\ell_\sigma(z_*)=0\).
Put \(Z_*=\log z_*\) and \(L_1=(d-1)k\).
By Lemma~\ref{le:zstar}, \(Z_*=-(1+a_0)a_0^{d-1}+O(b_*^2/d)\), and \(\ell_\sigma(z_*)=\sigma(Z_*)-Z_*\).
For \(\sigma=\sigma_i\) the difference of the leading term has valuation \(L_1\) if \(i^{d-1}\not\equiv1\), and \(L_1+h\) otherwise, since then the relative change is \(-\tfrac{i-1}2A_0\) modulo \(\theta^2\). The error has valuation at least \(2L_1-e>L_1+h\).

If \(\sigma\) is the inversion, \(v(\ell_\sigma(q))\) is \(dk-h\) or \(dk\) by Theorem~\ref{th:generation}, and both exceed \(L_1+h\) because \(k>2h\).
So \(j\ell_\sigma(q)+\ell_\sigma(z_*)\ne0\).

If \(\sigma=\sigma_i\) with \(i\not\equiv\pm1\), then \(v(j\ell_\sigma(q))=v(j)+2h\).
A cancellation requires this to equal \(L_1\) or \(L_1+h\), hence \(L_1\equiv2h\) or \(L_1+h\equiv2h\) modulo \(1\).
Since \(L_1\equiv(d-1)h\), the second case means \(d\equiv2\) modulo \(N\), and then \(i^{d-1}=i\not\equiv1\), which is not the case where the order \(L_1+h\) occurs.
The first case means \(d\equiv3\) modulo \(N\), so \(d\) is odd, \(i^{d-1}\not\equiv1\), and \(v(j)=L_1-2h\).
In this case let \(\iota\) be the inversion.
Since \(\iota\) commutes with \(\sigma\), also \((\iota-1)\big(j\ell_\sigma(q)+\ell_\sigma(z_*)\big)=0\).
Direct substitution with \(\iota(A_0)=-A_0/T\) and \(T^d=1\) gives
\[
 (\iota-1)Z_*=(2d-1)d^{d-1}A_0^d+O(b_*^2/d),
\]
whose leading term has valuation \(L_1+h\).
Its \(\sigma_i\)-difference has valuation \(L_1+h\) if \(i^d\not\equiv1\), and \(L_1+h+e+2h\) if \(i^d\equiv1\), by Lemma~\ref{le:Rj}. The error has valuation at least \(2L_1-e>L_1+e+3h\), since \(d\ge5\).
On the other hand \((\iota-1)\ell_\sigma(q)=(\sigma-1)(\iota-1)\log U_0\), because \(\iota(R_i)/R_i=T^{1-i}\) is a root of unity, and \(v((\iota-1)\log U_0)=dk\) for odd \(d\) by Theorem~\ref{th:generation}.
So \(v\big(j(\iota-1)\ell_\sigma(q)\big)\ge L_1-2h+dk>L_1+e+3h\).
The two terms cannot cancel, and \(q^jz_*\) generates \(K\).

(4)
Let \(2l+1>1\) and \(s=v_2(l)\).
By \eqref{eq:towerid}, \(\mathsf H^{2l}(0)=q^{s+1}y\) with \(y=\mathsf H^{l/2^s}(0)\), a position at an odd time, so \(y\in1+\theta\mathcal O_K\).
For odd \(d\), Lemma~\ref{le:fold}(2) shows that the sign retraction sends \(q^{s+1}y\) to \(a^{s+1}y\).
Hence \(\mathsf H^{2l+1}(0)=f(x^{s+1}y^d)\), and since \(y^d=1+O(d\theta)=1+O(a)\),
\[
 \mathsf H^{2l+1}(0)-1=-\frac{x^{s+1}}C(1+O(a))=-\frac{a_0^{ds+1}}{dT}\big(1+O(a)\big).
\]
For \(i\ne1\), the ratio of the \(\sigma_i\)-conjugate of the leading term to itself is \(R_i^{ds+1}T^{1-i}\).
It changes the residue unless \(i^{ds+1}\equiv1\), and then it is \(1-\tfrac{i-1}2A_0\) modulo \(\theta^2\), of valuation \(h<k\).
Within the cycle of \(c_n\), \eqref{eq:towerid} gives \(\mathsf H_{c_n}^{2l}(0)=Q_{s+1}Y\) with \(s+1\le n\) and \(Y\in1+\theta\mathcal O_K\).
Each factor \(-A_i\) of \(Q_{s+1}\) differs relatively from \(q\) by \(O(x)\), and the parameter term \(c_n(\cdots)\) costs \(O(aC)\) relative to the leading term.
So the same leading term and the same argument apply.
\end{proof}

\subsection{The field of an individual point}\label{su:fieldformula}

Theorem~\ref{th:markedfields} concerns specific points.
We now give, for odd \(p\), an exact formula for the field generated by any point of the form \(q^ry\) with \(r\ge0\) and \(y\in1+\theta\mathcal O_K\).
Lemma~\ref{le:shape} below shows that all nonzero marked points have this form.

Put \(m_0=Nk=Ne+1\), the \(\theta\)-adic valuation of \(q\), and
\[
 u_q=\frac q{\theta^{m_0}\,\omega(\overline{q/\theta^{m_0}})}\in1+\theta\mathcal O_K .
\]
For \(w\in1+\theta\mathcal O_K\) let \(t(w)\in\mathbb F_p\) be the residue of \((w-1)/(\zeta-1)\).
Then \(w\zeta^{-t(w)}\equiv1\) modulo \(\theta^2\), and we write
\[
 L(w):=\log\big(w\zeta^{-t(w)}\big)=\sum_{i=0}^{N-1}b_i(w)\,\theta^i,\qquad b_i(w)\in\Qp .
\]
These coordinates are computed from \(w\) alone, by the convergent logarithm series and the relation \(\theta^N=-p\).
For a tail \(y\) and \(1\le i<N\) define \(E_i(y)\subset\Zp\) by
\[
 E_i(y)=\begin{cases}\{-b_i(y)/b_i(u_q)\}\cap\Zp&\text{if }b_i(u_q)\ne0,\\ \Zp&\text{if }b_i(u_q)=0=b_i(y),\\ \emptyset&\text{if }b_i(u_q)=0\ne b_i(y),\end{cases}
\]
and for an integer \(r\ge0\) put \(g_r(y)=\gcd\big(N,r,\{i:1\le i<N,\ r\notin E_i(y)\}\big)\).

\begin{theorem}\label{th:fieldformula}
Let \(p\) be odd, \(r\ge0\) and \(y\in1+\theta\mathcal O_K\).
The field generated over \(\Qp\) by \(q^ry\) is
\[
 \Qp(q^ry)=\begin{cases}K&\text{if }r\,t(u_q)+t(y)\ne0\text{ in }\mathbb F_p,\\ \Qp(\theta^{g_r(y)})&\text{otherwise.}\end{cases}
\]
For every divisor \(b>1\) of \(N\) and every fixed \(y\), the set of \(r\ge0\) for which \(q^ry\) lies in the subfield of degree \(N/b\) is
\[
 b\mathbb Z_{\ge0}\cap\{r:r\,t(u_q)+t(y)=0\}\cap\bigcap_{1\le i<N,\ b\nmid i}E_i(y),
\]
and this set is empty or a single point.
\end{theorem}

\begin{proof}
For the cyclotomic field \(K=\mathbb Q_p(\zeta_p)\), the principal-unit logarithm and its first-annulus image are described in \cite[Theorem~1.4 and the erratum]{SarkarShaikhLog} and \cite[Theorem~2.1]{SarkarLogAnnuli}. We now apply the tame, torsion and logarithm coordinates to each marked return.
The unit group of \(\mathcal O_K\) is the direct product of \(\mu_{p-1}\), \(\mu_p\) and \(1+\theta^2\mathcal O_K\).
Indeed \(1+\theta^2\mathcal O_K\) is torsion-free because the logarithm is injective on it, \(\zeta\notin1+\theta^2\mathcal O_K\), and \([1+\theta\mathcal O_K:1+\theta^2\mathcal O_K]=p\).
The map \(t\) is a homomorphism, because first digits add under multiplication, and \(\log\) is a homomorphism killing roots of unity.
Write \(q^ry=\theta^{m_0r}\omega_q^r\,w\) with \(\omega_q\in\mu_{p-1}\) and \(w=u_q^ry\), so \(t(w)=rt(u_q)+t(y)\) and \(b_i(w)=rb_i(u_q)+b_i(y)\).
By Lemma~\ref{le:cyclo}, \(\sigma_j(\theta^{m_0r})/\theta^{m_0r}=\omega(j)^{m_0r}=\omega(j)^r\), since \(m_0\equiv1\) modulo \(N\).
Write \(w=\zeta^{t(w)}w'\) with \(w'\in1+\theta^2\mathcal O_K\).
Then
\[
 \frac{\sigma_j(q^ry)}{q^ry}=\omega(j)^r\cdot\zeta^{(j-1)t(w)}\cdot\frac{\sigma_j(w')}{w'} ,
\]
and the three factors lie in the three factors of the direct product.
So \(\sigma_j\) fixes \(q^ry\) if and only if \(\omega(j)^r=1\), \((j-1)t(w)=0\) and \(\sigma_j(\log w')=\log w'\).
The last condition reads \(b_i(w)(\omega(j)^i-1)=0\) for all \(i\), since the \(b_i(w)\) lie in \(\Qp\).
If \(t(w)\ne0\), only \(j=1\) fixes the point, and its field is \(K\).
If \(t(w)=0\), the stabilizer consists of the \(j\) whose order divides \(r\) and every \(i\) with \(b_i(w)\ne0\), \(1\le i<N\).
Now \(b_i(w)\ne0\) exactly when \(r\notin E_i(y)\).
The stabilizer is therefore the subgroup of order \(g_r(y)\) of the cyclic group \(\operatorname{Gal}(K/\Qp)\), whose fixed field is \(\Qp(\theta^{g_r(y)})\), because \(\theta^{g_r(y)}\) is a root of the Eisenstein polynomial \(X^{N/g_r(y)}+p\).

The point lies in the subfield of degree \(N/b\) exactly when \(b\mid g_r(y)\), which gives the displayed set.
It remains to find \(i\) with \(b\nmid i\) and \(b_i(u_q)\ne0\), for then \(E_i(y)\) has at most one point.
If there were none, \(\log(u_q')\) would lie in the span of the \(\theta^i\) with \(b\mid i\), and an element \(\sigma_j\) of order \(b\) would fix \(u_q'\).
Then \(\sigma_j(q)/q\) would be a root of unity, contradicting Theorem~\ref{th:generation}.
\end{proof}

\begin{remark}\label{re:schanuel}
The \(p\)-adic Schanuel theorem \cite[Theorem~A]{OAISchanuel} states that \(\operatorname{trdeg}_{\mathbb Q}\mathbb Q(Z,\exp Z)\ge\dim_{\mathbb Q}\langle Z\rangle_{\mathbb Q}\) for every finite tuple \(Z\) in \(\{z\in\Cp:v(z)>h\}\).
It applies to the conjugates of \(L(u_q)\) and \(L(y)\), since \(\log\) of an element of \(1+\theta^2\mathcal O_K\) has valuation at least \(2h\).
For a small tail \(y\) (Section~\ref{su:descentrestricted}) every character component of \(L(y)\) is nonzero (Proposition~\ref{pr:longgaps}(1)).
So the conjugates of \(L(y)\) form a \(\Qp\)-basis of \(K\), they are linearly independent over \(\mathbb Q\), and the theorem gives transcendence degree at least \(N\) for the graph of the tail.
This does not decide the field of \(q^ry\).
For a nonidentity subgroup generator \(\sigma\), the condition \(r(\sigma-1)L(u_q)+(\sigma-1)L(y)=0\) is an integral relation among the conjugate logarithms.
Exponentiation makes it a multiplicative relation among the conjugates of \(u_q\zeta^{-t(u_q)}\) and \(y\zeta^{-t(y)}\).
Independence of the tail's conjugates does not exclude it.
For fixed \(r\), with \(A=(\sigma-1)L(u_q)\) and \(B=(\sigma-1)L(y)\), the relation places the graph point \((A,B,\exp A,\exp B)\) on the surface \(B=-rA\), \(\exp(B)\exp(A)^r=1\).
Theorem~\ref{th:generation} gives \(A\ne0\).
So the inputs on this surface have rational rank one, less than its dimension two, and the finiteness theorem at full rank \cite[Theorem~1.2]{OAISchanuel} does not apply.
The surface also changes with \(r\).
Rational independence of the conjugates does not force a character component to be nonzero either: for \(p\ge5\) the conjugates of \(Z=p\sum_{0\le j<N,\,j\ne1}\theta^j\) are rationally independent, yet its \(\theta\)-coordinate is zero.
Indeed, a rational relation among them gives a rational polynomial of degree less than \(N\) vanishing at the \(j\)-th power of a primitive \(N\)-th root of unity for every \(0\le j<N\), \(j\ne1\).
Since the first power is conjugate to the \((N-1)\)-st, the polynomial vanishes at all \(N\)-th roots of unity and is zero.
Nor does the analytic structure of the return alone exclude descent: for \(p=3\), \(d=6\) the unit \(z\) of Proposition~\ref{pr:ternaryquotient}(4), which is not a marked continuation, gives \(q^6U(xz^6)\in\mathbb Q_3\).
\end{remark}

\begin{lemma}\label{le:shape}
Every nonzero point of the critical orbit of \(\mathsf H\), of the cycle of a center \(c_n\), and of the cycle of a marked repelling point \(q^nz_*\), has the form \(q^ry\) with \(r\ge0\) and \(y\in1+\theta\mathcal O_K\).
Explicitly:
\begin{enumerate}
\item for the time \(m=2^rl\) with \(l\) odd, \(\mathsf H^m(0)=q^r\mathsf H^l(0)\);
\item for \(0<m=2^rl<2^{n+1}\) with \(l\) odd, \(\mathsf H_{c_n}^m(0)=q^r\cdot Y\prod_{i<r}(A_i/a)\), with \(Y=\mathsf H_{F_r}^l(0)\) and \(F_r=R^r(f+c_nt)\);
\item for \(0\le m<2^n\) with binary digits \(m_0,\ldots,m_{n-1}\), the point of the cycle of \(q^nz_*\) at time \(m\) is \(\mathsf P_{m_0}\circ\cdots\circ\mathsf P_{m_{n-1}}(z_*)\), where \(\mathsf P_0(z)=qz\) and \(\mathsf P_1(z)=\mathsf H(qz)\). If \(m_0=\cdots=m_{r-1}=0\) and \(m_r=1\), this is \(q^r\) times a point of \(1+\theta\mathcal O_K\), and for \(m=0\) it is \(q^nz_*\).
\end{enumerate}
\end{lemma}

\begin{proof}
Iterating \eqref{eq:towerid} gives \(\mathsf H^{2^ru}(Q_rz)=Q_r\mathsf H_{F_r}^u(z)\), which proves (1) and (2) with \(z=0\).
A position at an odd time is \(\mathsf H\) of a point of norm at most \(|q|\), and \(|f(w^d)-1|\le|q|^d/|C|=|\theta|\) for \(|w|\le|q|\), so it lies in \(1+\theta\mathcal O_K\).
The products \(A_i/a\) lie in \(1+O(x)\).
For (3), \(\mathsf H^{2l}(qw)=q\mathsf H^l(w)\) shows that the cycle of \(q^nz_*\) at time \(m\) is \(\mathsf P_{m_0}\) applied to the cycle of \(q^{n-1}z_*\) at time \(\lfloor m/2\rfloor\), and induction gives the formula.
\end{proof}

By Theorem~\ref{th:fieldformula} and Lemma~\ref{le:shape}, every nonzero marked coordinate of every depth lies in \(K\), its field is given by an explicit formula in finitely many \(p\)-adic constants of that coordinate, and the field of a tuple of coordinates is the compositum of their fields.
No coordinate requires ramification beyond \(K\) as the depth grows.
The formula is exact. It does not give a bound on the precision needed to decide the equalities \(b_i(w)=0\) from truncated data.
\subsection{Effective descent for restricted addresses}\label{su:descentrestricted}

Here and in Sections~\ref{su:fullfield} and~\ref{su:ternarysextic} we decide the tests of Theorem~\ref{th:fieldformula} at explicit precision for large families of coordinates.
We keep the notation of Section~\ref{su:fieldformula}.
This section fixes the notation for the tails and proves the basic estimate: for a tail with a run of zero digits, every character component of the logarithm has an exact valuation (Proposition~\ref{pr:longgaps}).
Section~\ref{su:fullfield} uses it with the remaining tails to prove generation, and Section~\ref{su:ternarysextic} specializes it to \(p=3\), \(d=6\).

Let \(p\) be odd and \(f\) a branch, with \(T=\zeta^{-1}\), \(A_0=T-1\), \(x_0=(dA_0)^d\) and \(X=dk\) as in Section~\ref{se:arith}, and put \(\Omega=T+T^{-1}-2=A_0^2/T\).
Let \(\iota=\sigma_{-1}\) be the inversion and \(L^\pm=(1\pm\iota)L/2\).
We write \(o(\theta^n)\) for a quantity of valuation greater than \(nh\).
By Theorem~\ref{th:fieldformula} and Lemma~\ref{le:shape}, \(\sigma\) fixes a coordinate \(q^ry\) exactly when the order of \(\sigma\) divides \(r\), \(r\,t(u_q)+t(y)=0\) in \(\mathbb F_p\), and \(rD_\sigma+(\sigma-1)L(y)=0\) with \(D_\sigma=(\sigma-1)L(u_q)\).

Call a unit \(y\) an \emph{odd tail} if it is a point of the critical orbit, of a marked repelling cycle, or of a center cycle, at an odd time greater than one, after the factorization of Lemma~\ref{le:shape}.
A nontrivial odd tail of the critical orbit or of a repelling cycle has the form \(y=U(x^sz^d)\), where \(s\ge0\) is the number of zero digits after its first digit one, and \(z\) is a later odd tail or an endpoint \(1\) or \(z_*\).
On the cycle of \(c_n\), let \(z\) be the later unscaled odd return at level \(r+s+1\), with terminal value \(1\) allowed.
Write \(A_i=A(F_i)\) for the scale of the center profile at level \(i\), and put \(Q=\prod_{i=r}^{r+s}(-A_i)\) and \(P=\prod_{i<r}(A_i/a)\).
The tail is \(y=P\mathsf H_{F_r}(Qz)\).
For odd \(d\), Lemma~\ref{le:fold}(2) applied to each factor gives the folded input \((\prod_{i=r}^{r+s}A_i)^dz^d\).
For even \(d\), \((Qz)^d\) is the same input.
It has valuation \((s+1)X\) and differs from \(x^{s+1}z^d\) by a relative error of valuation at least \(X\).
The tail is \emph{small} if \(s\ge1\) and a \emph{unit tail} if \(s=0\).
A \emph{pure return} on the cycle of \(c_n\) is the point at a time \(2^{r}\), \(1\le r\le n\); we put \(w=n-r+1\).

For small tails the individual coordinates have exact valuations, whatever the continuation.
Write \(\chi(\sigma_j)=\omega(j)\) and \(\Pi_i=N^{-1}\sum_\sigma\chi(\sigma)^{-i}\sigma\), so that \(\Pi_iL(w)=\theta^ib_i(w)\) for \(0\le i<N\).
Since \(NX=d(Ne+1)\), the element \(x\) has \(\theta\)-adic valuation \(NX\equiv d\pmod N\).
For \(s\ge1\) and \(0\le i<N\) let \(j_i(s)\in\{1,\ldots,N\}\) be the representative of \(i-sd\) modulo \(N\).

\begin{proposition}\label{pr:longgaps}
Let \(p\) be odd, \(f\) a normalized branch and \(s\ge1\).
\begin{enumerate}
\item Let \(y\) be a small tail with \(s\) zero digits of the critical orbit, of a marked repelling cycle or of a center cycle, or let \(y=U(x^sz^d)\) for an arbitrary unit \(z\) of \(K\).
Then for every \(0\le i<N\),
\[
 v(\Pi_iL(y))=sX+j_i(s)h,\qquad v(b_i(y))=1+\Big\lfloor\frac{sNX-i}N\Big\rfloor .
\]
\item Fix \(r\ge0\) and \(0\le i<N\).
Call \(s\ge1\) a tie for \(i\) if \(v(r\Pi_i L(u_q))=sX+j_i(s)h\), with \(v(0)=+\infty\).
There is at most one tie for each \(i\), and there is none if \(r=0\).
The projection \(\Pi_i L(u_q^ry)\) can vanish only at a tie, so at most \(p-1\) lengths admit any vanishing coordinate.
Away from a tie for \(i\),
\[
 v(\Pi_i L(u_q^ry))=\min\big(v(r\Pi_i L(u_q)),sX+j_i(s)h\big)\le sX+1.
\]
Knowing \(u_q^ry\) to absolute precision greater than \(sX+1\) determines this valuation.
Knowing \(r\Pi_i L(u_q)\) to absolute precision greater than \(s_0X+1\) determines the ties \(s\le s_0\) for \(i\).
\item For each \(r\ge0\), at most one \(s\ge1\) admits a small tail \(y\) with \(s\) zero digits, in any of the three marked families, such that \(q^ry\) lies in a proper subfield of \(K\).
\end{enumerate}
\end{proposition}

The valuation of \(\Pi_j(\zeta-1)\) for \(1\le j<N\) is Stickelberger's valuation of the Gauss sum \(\sum_b\omega(b)^{-j}\zeta^b\), which also follows from the Gross--Koblitz formula \cite{GrossKoblitz}.
The character sums have the classical Stickelberger valuations, as in \cite[Theorem~1.7]{GrossKoblitz}.
The marker calculation transfers them to the logarithms of the actual tails.
We include the short proof.
What is specific here is the transfer of every character grade through the marker, the continuation and the center perturbations.
Part (2) bounds the exceptional gap lengths for a fixed prefix, whereas Theorem~\ref{th:fullfield}(6) bounds the exceptional prefixes.
A bound on lengths permits several marked addresses at the same length.
Valuations do not decide exact cancellation at a tied length.
For \(p=3\) and \(d=6\), Proposition~\ref{pr:ternaryquotient} in Section~\ref{su:ternarysextic} reduces the odd-coordinate equality to an equality in \(\mathbb Q_3\).

\begin{proof}
(1) Write \(a=\theta^{Nk}u\) with \(u\) a unit, so \(x^sz^d=\theta^{sNX}(u^sz)^d\).
Every unit \(V\) of \(\mathcal O_K\) is \(c\zeta^tV_2\) with \(c\in\mu_{p-1}\) and \(V_2\in1+\theta^2\mathcal O_K\), as in the proof of Theorem~\ref{th:fieldformula}.
Since \(p\mid d\), \(\zeta^d=1\), and \(\log\) and \(\exp\) are inverse isometries on \(1+\theta^2\mathcal O_K\), we get \(V^d=c^d(1+O(p^e\theta^2))\).
Apply this to \(V=u^sz\).
By Theorem~\ref{th:marker} and \eqref{eq:Ucoeff}, \([t]U=\zeta-1+O(x)\) and \(v([t^j]U)\ge h+(j-1)X\) for \(j\ge2\).
Hence \(t(y)=0\) and \(L(y)=c^d\theta^{sNX}(\zeta-1)+E\).
The linear coefficient, the unit factor and the nonlinear and logarithm terms contribute to \(E\) at valuations at least \(sX+X\), \(sX+e+3h\) and \(2sX+h\), using \(v(j)\le(j-1)h\).
All exceed \(sX+1\), since \(X\ge d\ge3\) and \(e\ge1\).

On a center cycle use \(y=P\mathsf H_{F_r}(Qz)\) with the powered input described above.
The relative input error of valuation at least \(X\) changes \(f\) at valuation at least \(sX+h+X\), by the coefficients of \(U\).
The difference \(F_r-f\) vanishes at \(0\) and has Gauss norm at most \(|a||x|^{n-r}/|d|\) by the proof of Theorem~\ref{th:cascade}, so at the input it has valuation at least \(h+(n-r+s+1)X\).
The factor \(P\) costs at least \((n-r+1)X\) in the logarithm, because \(A_i/a-1=-\eta H_i/a\) and \(|\eta H_i|\le\|H_i\|_*\le|a||\delta|^{i-n}\) in the notation of the proof of Theorem~\ref{th:cascade}.
These exceed \(sX+1\), and the torsion digit stays \(0\).
So the same expansion holds with the same leading term.

Put \(\varpi=\zeta-1\).
For \(1\le j<N\), \(\sigma_b(\varpi)=\sum_{l=1}^b\binom bl\varpi^l\), so the coefficient of \(\varpi^l\) in \(\Pi_j\varpi\) is \(N^{-1}\sum_{b=1}^{p-1}\omega(b)^{-j}\binom bl\in\Zp\).
Modulo \(p\), \(\omega(b)\equiv b\), and \(\binom bl\) is a polynomial in \(b\) of degree \(l\), with zero constant term and leading coefficient \(1/l!\).
Since \(\sum_{b\in\mathbb F_p^\times}b^{\ell}=0\) unless \(N\mid\ell\), and \(N\equiv-1\), this coefficient is \(0\) modulo \(p\) for \(l<j\) and \(1/j!\) modulo \(p\) for \(l=j\).
Terms with a coefficient divisible by \(p\), and terms with \(l>j\), have valuation greater than \(jh\).
So \(v(\Pi_j\varpi)=jh\).
Also \(\Pi_0\varpi=N^{-1}\operatorname{Tr}(\varpi)=-p/N\), of valuation \(1=Nh\).
Since \(c\in\Qp\) and \(\sigma(\theta^m)=\chi(\sigma)^m\theta^m\), we have \(\Pi_i(c^d\theta^m\varpi)=c^d\theta^m\Pi_{i-m}\varpi\), with indices modulo \(N\).
With \(m=sNX\equiv sd\), this has valuation \(sX+j_i(s)h\le sX+1\).
The projections preserve the ideal \(\{v>sX+1\}\), because \(N\) is a unit, which proves the first formula.
For the second, \(b_i(y)\in\Qp\) has valuation \(sX+(j_i(s)-i)h=(sNX-i+j_i(s))/N\), which is the integer in \(\big((sNX-i)/N,(sNX-i)/N+1\big]\).

(2) If \(\Pi_iL(u_q^ry)=0\), then \(v(r\Pi_iL(u_q))=sX+j_i(s)h\), which lies in \([sX+h,sX+1]\).
These intervals are disjoint for distinct \(s\), since \(X>1\).
This gives at most one \(s\), and none for \(r=0\) by (1).
Away from a tie, the two projected summands of \(rL(u_q)+L(y)\) have unequal valuations, so the valuation of their sum is the smaller one.
A change of \(u_q^ry\) at valuation greater than \(sX+1\) keeps the torsion digit and changes the logarithm at the same valuation.
The last assertion follows because a tie at \(s\le s_0\) needs \(v(r\Pi_iL(u_q))\le s_0X+1\).

(3) By Theorem~\ref{th:fieldformula}, a proper subfield requires \(r\in E_1(y)\), that is \(b_1(u_q^ry)=0\), because \(b\nmid1\) for every \(b>1\).
By (2) with \(i=1\), this happens for at most one \(s\).
\end{proof}

\subsection{Generation of the branch field by marked points}\label{su:fullfield}

We keep the notation of Section~\ref{su:descentrestricted}.
The next theorem treats the unit tails, the pure returns and the small tails at \(p\ge5\), and bounds the exceptional prefixes.

\begin{theorem}\label{th:fullfield}
Let \(p\) be odd and \(f\) a branch.
\begin{enumerate}
\item \(t(u_q)=-1/2\).
For \(p\ge5\),
\[
 L^-(u_q)=\begin{cases}\dfrac{x_0(T+1)}{2A_0}\big(1+\Omega/2+o(\theta^2)\big),& d\ \text{even},\\[2mm] \dfrac{x_0}2\big(1-\Omega/2+o(\theta^2)\big),& d\ \text{odd}.\end{cases}
\]
\item For \(p\ge7\), and for \(p=5\) with \(d\) odd, every nonzero point of the critical orbit other than \(1\), every point of every marked repelling cycle, and every point of the cycle of \(c_n\) at a time whose odd part exceeds \(1\), generates \(K\).
\item For \(p=5\) and \(d\) even, a small tail with \(s\ge1\) gives a proper field only if \(d\equiv2\pmod4\), \(s\) is even, \(s\equiv4\pmod5\), and \(s\) lies in a single computable residue class modulo \(5^{\lceil X-1-h-e-1/2\rceil}\).
\item For \(p=3\), a unit tail other than the repelling endpoint gives a proper field only if \(d\) is odd and \(r\equiv8\pmod{18}\); a small tail only if \(r\) is even, \(3\mid r\) and \(v(r)=(s-1)X+2h\) for \(d\) even or \(s\) odd, \(v(r)=(s-1)X+h\) for \(d\) odd and \(s\) even.
\item A pure return with \(r\ge2\) has \(t(y)=0\) and \(L(y)=-x_0^w\big(1+w\frac{x_0}d\frac T{A_0}+O(x)\big)\).
For \(p\ge5\) and \(v(w)<v(d)\) it generates \(K\).
For \(p\ge5\) the inversion fixes no pure return with \(dw\) odd, none with \(d\) odd, \(w\) even and \(v(w)>e\), and, for \(p\ge7\), none with \(d\) even and \(v(w)\ge2e+2\).
For \(p\ge7\), an automorphism \(\sigma_i\) of odd prime order fixes a pure return only if \(i^{dw}=1\) and \(2(v(dw)+2h)\) equals \(X+e+h\), \(X+2h\) or \(X\) according as \(i^d=1\), \(i^d=i^2\) or neither.
\item For \(N_0\ge0\), the number of \(r\in[0,N_0]\) for which some coordinate \(q^ry\), with \(y\) any nonzero unit-valued factor after extracting \(q^r\), including the tails called small above and the pure-return and endpoint factors, of any of the three families at any depth and address, lies in a proper subfield of \(K\), is \(O_{p,d}\big((N_0+1)^{\log_p(2)/k}\big)\); finite tests give a computable set of candidates of this size.
\end{enumerate}
The points \(0\) and \(1\) are rational, and the pure positive returns \(q^j\), the centers and the starting points \(q^jz_*\) generate \(K\) by Theorem~\ref{th:markedfields}.
\end{theorem}

\begin{proof}
(1) Write \(A_0=\theta a_1(1+b\theta+O(\theta^2))\) with \(a_1\) a Teichm\"uller unit.
The inversion gives \(\iota(A_0)/A_0=-T^{-1}\), so \(1-2b\theta\equiv T^{-1}\equiv1-A_0\) modulo \(\theta^2\), and \(b\theta\equiv A_0/2\).
Since \(a/(dA_0)-1\) has valuation \(X-h>2h\) by Theorem~\ref{th:marker}, and \(\zeta-1\equiv-A_0\) modulo \(\theta^2\), the first digit of \(u_q\) is \(-1/2\).
For the projection, put \(g=U\) and \(\mathsf B=f''/f'\), integral on \(\mathbb D\) by strict dominance.
From \(\mathsf B=S''/S'+S'\,\mathsf B\circ S\), \(g'(t)=g'(0)(1+O(x))\), \(S(1)-1=O(dx)\) and \(S'(\alpha)=-a\), we get \(\mathsf B(1)=(d-1)g'(0)/(\zeta(1+a))+O(x)\) and \(\mathsf B(0)=(d-1)g'(0)/(1+a)+O(x)\).
With \(\alpha=1-dx+O(x^2/p)\), \(g(1)=\zeta(1-(1+a)x)+O(x^2/p)\), \(g'(\alpha)=g(1)-1+xg'(0)\mathsf B(0)/2+O(x^2)\) and \(g(\alpha)=g(1)-dxg'(0)+O(x^2/p)\), the relation \(-a/d=\alpha g'(\alpha)/g(\alpha)\) gives
\[
 L\Big(\frac a{dA_0}\Big)=x_0\Big(\frac T{A_0}-\frac{(d-1)A_0}{2T(1+dA_0)}\Big)+O\Big(\frac{x_0^2}{pA_0^2}\Big).
\]
The factor \(dA_0\) of the scale has inversion ratio \(-T^{-1}\), a root of unity, so it contributes nothing to \(L^-\).
Since \(\iota x_0=(-1)^dx_0\), and \(1+dA_0\) may be replaced by \(1\) at this precision, the odd projections of the two fractions give the formulas.

(2) A unit tail \(y\ne z_*\) has \(t(y)=1\) and \(L(y)=-x_0(1+O(a))\), because the other odd units have logarithms of valuation at least \(X\), and changing the input unit from \(1\) costs its logarithm plus \(e\) under the \(d\)-th power and \(h\) under \(g\); the center perturbations cost at least \(X+k\).
At the repelling endpoint the linear change is \(+x_0(1+O(a))\) by Lemma~\ref{le:zstar}, cancelling the marker, and \(L(y)=O(ax_0)\).
A small tail has \(t(y)=0\) and \(L(y)=x_0^s(T^{-1}-1)(1+O(a))\), since \(z^d=1+O(a)\), the first coefficient of \(U\) is \(\zeta-1+O(x)\), and the center prefix costs at least \((n-r+1)X\).
So a proper field requires \(r\equiv2\pmod p\) for unit tails and \(p\mid r\) for small tails.

Unit tails, \(p\ge5\).
A non-inversion is excluded, since \(v(rD_\sigma)=2h\) by Theorem~\ref{th:generation} while \((\sigma-1)L(y)\) has valuation at least \(X\).
For the inversion with \(d\) even, \(rD_\iota\) has valuation \(X-h\), while \((\iota-1)L(y)\) has valuation at least \(X+k\), since \(\iota x_0=x_0\).
For \(d\) odd, fixedness would make \(r=-L^-(y)/L^-(u_q)=2(1+\Omega/2+\epsilon)\) with \(v(\epsilon)>2h\), which is impossible for a rational integer since \(0<2h<1\).
At the repelling endpoint the tail is too small to cancel the scale.

Small tails, \(p\ge5\).
The odd projection of \(L(y)\) is \(\frac{x_0^s}2(T^{-1}-T)(1+o(\theta^2))\) if \(ds\) is even and \(\frac{x_0^s}2\Omega(1+o(\theta^2))\) if \(ds\) is odd.
A non-inversion \(\sigma_i\) multiplies \(x_0^s\) by \(i^{ds}(1+o(\theta^2))\), \(T^{-1}-T\) by \(i(1+\frac{i^2-1}6A_0^2+O(A_0^3))\) and \(\Omega\) by \(i^2(1+\frac{i^2-1}{12}A_0^2+O(A_0^3))\), so it changes the odd projection at valuation at most \(sX+4h\).
Fixedness gives \(v(r)+2h\ge sX+h\) from the full logarithm, so the odd scale contribution \(r(\sigma_i-1)L^-(u_q)\) has valuation at least \(v(r)+X-h>sX+4h\), and the odd projections cannot cancel.
For the inversion, \(J=-L^-(y)/L^-(u_q)\) would be the integer \(r\).
Up to a rational constant and relative error \(o(\theta^2)\), \(J\) is \(x_0^{s-1}\Omega/(1+\Omega/2)\) for \(d\) even, \(x_0^{s-1}\Omega/(1-\Omega/2)\) for \(d,s\) odd, and \(x_0^{s-1}(T-T^{-1})/(1-\Omega/2)\) for \(d\) odd, \(s\) even.
Since \(\sigma_2\Omega=4\Omega+\Omega^2\) and \(\sigma_2(x_0)/x_0=(T+1)^d=2^d(1+o(\theta^2))\), the ratio \(\sigma_2J/J\) is \(2^{d(s-1)}\) times \(4-5\Omega\), \(4+7\Omega\), \(2+4\Omega\) respectively, up to \(o(\theta^2)\).
It must equal \(1\), which needs the coefficient of \(\Omega\) to vanish modulo \(p\).
This excludes all cases except \(p=5\) with \(d\) even and \(p=7\) with \(d,s\) odd.
In the latter, all relative errors have valuation greater than \(4h\), and the exact factor is \((4+\Omega)(1-\Omega/2)/(1-2\Omega-\Omega^2/2)=4+7\Omega+\frac{31}2\Omega^2+O(\Omega^3)\), whose quadratic term has nonintegral valuation \(4h\) and dominates \(7\Omega\).
So the inversion is excluded.
With Theorem~\ref{th:markedfields} for \(q^j\) and \(q^jz_*\), this proves (2), the center times with odd part greater than one being small or unit tails.

(3) For \(p=5\) and \(d\) even, the odd projection of the two fractions in (1), after extracting \((T+1)/(2A_0)\), is exactly \(\mathsf B_d(\Omega)=1-\frac{(d-1)\Omega(1+d\Omega)}{2(1-d(d-1)\Omega)}\), with relative error of valuation at least \(N_*=X-1-h\), and the tail error is at least \(X-h\).
Applying \(\sigma_2\) to \(J\) gives the test \((T+1)^{m''}\Omega'\mathsf B_d(\Omega)/(\Omega\mathsf B_d(\Omega'))\equiv1\) to valuation \(N_*\), with \(m''=d(s-1)\) and \(\Omega'=4\Omega+\Omega^2\).
Its residue forces \(m''\equiv2\pmod4\).
In \(\mathbb Q_5(\Omega)\), \(\Omega^2+5\Omega+5=0\), and \(\Omega'\mathsf B_0(\Omega)/(\Omega\mathsf B_0(\Omega'))=-1\) exactly.
To valuation greater than \(e+1/2\), \(\mathsf B_0(\Omega)/\mathsf B_d(\Omega)=1+d\Omega/2\) and \((T+1)^{m''}=-(1+m''\Omega/8)\), using \((T+1)^2=T(4+\Omega)\), \(5\mid m''/2\) and \(2^{m''}\equiv-1\).
The test becomes \(d\Omega((s-1)/8+3/2)\equiv0\), so \(s\equiv4\pmod5\), and dividing two such tests with Lemma~\ref{le:Rj} shows that two admissible \(s\) agree modulo \(5^{\lceil N_*-e-1/2\rceil}\).

(4) For \(p=3\) and \(d\) odd, the projected scale retains relative precision greater than \(1\) at unit tails, and \(\Omega=-3\), so rationality gives \(r\equiv2(1+\Omega/2)=-1\pmod9\); with \(2\mid r\) this is \(r\equiv8\pmod{18}\).
For \(d\) even the valuation argument of (2) applies.
A small tail has \(t(y)=0\), so with \(t(u_q)=-1/2\) from (1) the tame and torsion conditions are \(2\mid r\) and \(3\mid r\).
The only nontrivial automorphism is the inversion, and it fixes \(q^ry\) only if \(\Pi_1L(u_q^ry)=L^-(u_q^ry)=0\).
By Proposition~\ref{pr:longgaps}(2) this requires a tie, \(v(r)+v(L^-(u_q))=sX+j_1(s)h\).
Here \(v(L^-(u_q))\) is \(X-h\) for \(d\) even and \(X\) for \(d\) odd by Theorem~\ref{th:generation}, and \(j_1(s)\) is \(1\) if \(ds\) is even and \(2\) if \(ds\) is odd.
This gives the stated values of \(v(r)\).

(5) In the notation of the proof of Theorem~\ref{th:cascade}, the tail is \(y=\prod_{i<r}(1-\eta H_i/a)\), and \(\eta H_i/a=\delta^{i-n}(1+O(\beta))\) for \(i<n\), by iterating the linear error bound up to \(i\).
For \(r\ge2\) the refinement \(\eta H_{r-1}/a=\delta^{-w}(1+O(x))\) holds: the nonlinear error of one step is at most \(|a|\xi^2/|x|\) after projection, with \(\xi=\|H\|_*/|a|\le|x|\), using \(|\binom{dn}l|\le|d|/|l|\) and \(\xi^{l-2}\le|l|\) for \(l\ge2\); the last step costs \(|x|\) relatively, earlier ones \(\beta|x|\), and \(\eta-\Pi\) vanishes on the fast eigenline.
In a scaled iterate the last projected nonlinear term costs \(|x|\) relatively and earlier terms cost at most \(\beta|x|\).
The normalized scalar at time \(i\) differs from the common fast amplitude by a linear error at most \(\beta^{i+1}\), since \(\eta-\Pi\) vanishes on the fast eigenline.
For \(i\ge1\) this is at most \(|x|\).
Compare with the terminal scalar \(1\) to obtain the asserted refinement at \(i=r-1\).
The factor of index \(r-1\) dominates the logarithm of the product.
With \(\delta^{-1}=x_0(1+b_*+O(x))\) from Theorem~\ref{th:jets} and \(b_*=x_0/(dA_0)+O(x)\), this gives the formula.

For \(p\ge5\), \(r=1\) is excluded by the torsion digit, and \(p\mid r\) is necessary.
For the inversion with \(dw\) even and \(p\nmid w\), the quotient \(-L^-(y)/L^-(u_q)\) is \(\frac{wx_0^w}d(1\mp\Omega/2+o(\theta^2))\), and with \(dw\) odd it is \(2x_0^{w-1}(1+\Omega/2+o(\theta^2))\); the \(\sigma_2\)-comparison gives a nonzero correction of nonintegral valuation, so the inversion is excluded.
For \(v(w)<e\), \(e-v(w)>2h\) leaves the same precision.
A stabilizer of even order contains the inversion, so it remains to treat \(\sigma=\sigma_i\) of odd prime order, which needs \(p\ge7\).
Put \(D_0=\tfrac12\log(\Omega_i/\Omega)\) with \(\Omega_i=T^i+T^{-i}-2\), and \(\mathsf b=v(dw)+2h\).
Then
\[
 D_0=\frac{i^2-1}{24}\Big(\Omega-\frac{i^2+11}{120}\Omega^2\Big)+o(\theta^4),\qquad
 \frac{\sigma D_\sigma}{D_\sigma}=i^2\Big(1-\frac{i^4-1}{120}\Omega+o(\theta^2)\Big),
\]
and \(D_\sigma-D_0\) has valuation at least \(X-h\).
If \(i^{dw}\ne1\), the numerator \((\sigma-1)L(y)\) has conjugate ratio \(i^{dw}(1+o(\theta^2))\), incompatible with \(\sigma D_\sigma/D_\sigma\) since \(i^4\ne1\).
If \(i^{dw}=1\) and \(2\mathsf b<(d-1)k\), then \(J=(\sigma-1)L(y)/D_\sigma\) satisfies \(\sigma J/J=1+\tfrac12dw(D_0+\sigma D_0)+o(p^{\mathsf b})\), with a correction of valuation exactly \(\mathsf b\) because \(1+i^2\ne0\).
So \(i^{dw}=1\) and \(2\mathsf b\ge(d-1)k\) are necessary, and they fail for \(v(w)<e\) at \(p\ge7\).

For larger \(v(w)\) and \(r\ge2\), the next correction is \(L(y)=-\delta^{-w}\big(1+\frac{d-1}{2(1+dA_0)}x_0+O(p^{2X-k-e})\big)\), where \(O(p^\gamma)\) has valuation at least \(\gamma\).
Indeed, expanding the last update in \(Y=\eta H/a\) with \(H=aYV\), \(\eta V=1\), the quadratic coefficient times \(x\) is \(1-\frac{d-1}{2(1+dA_0)}+O(p^{X-k-e})\), from the exact first piece \(f((1-Y)^d)/(a(1-Y))\) and \(f'(1)=-a/(dx)\), with insertion costs at most \(1/|d|\) and \(1/|ad|\); higher coefficients cost at least \(2X-e\).
Write \(\mathsf c_2=1-\frac{d-1}{2(1+dA_0)}+O(p^{X-k-e})\) for the scaled quadratic coefficient.
Earlier nonlinear terms cost at least \(2X-2e\) in valuation in the last normalized scalar.
At the final update \(Y=\delta^{-1}(1+O(x))\), so the terminal value \(1\) gives the common fast amplitude \(1-\mathsf c_2x+O(p^{2X-k-e})\).
At time \(r-1\le n-2\) the same amplitude applies with error of valuation at least \(2X-2e\).
The next earlier factor of the logarithm contributes \(-\delta^{-w-1}(1+O(\beta))\); all still earlier factors and higher logarithm terms cost at least \(2X\) relatively.
This gives the coefficient \(1-\mathsf c_2\) in the refined logarithm.
For \(d\) odd, \(w\) even, \(v(w)>e\), replacing \(\delta^{-w}\) by \(x_0^w\) costs valuation at least \(v(w)+X-k>X+2h\), and the quotient becomes \((d-1)x_0^w(1+\Omega/2+o(\theta^2))\), excluding the inversion.
For \(d\) even and \(v(w)\ge2e+2\), the error exceeds \(X+e+3h\), the difference of the inverse denominators is \(-d(T-T^{-1})/(1-d(d-1)\Omega)\), and the quotient is \(-\frac{d(d-1)}2x_0^w\frac\Omega{1+\Omega/2}(1+o(\theta^2))\), which the first small-tail comparison excludes at \(p\ge7\).

Both \(i^{dw}=1\) and \(2\mathsf b\ge(d-1)k=X-k\) are now necessary.
Since \(p\ge7\) and \(d\ge p\), the bound gives \(\mathsf b>e+4h\) and \(v(w)>2e+2h\) (for the second inequality use integrality of \(v(w)\) at \(d=7\)).
The errors in replacing \(\delta^{-w}\) by \(x_0^w\) and in the refined logarithm have relative valuations at least \(v(w)+X-k\) and \(2X-k-e\), both greater than \(X+e+h\).
On the correction term, conjugating the extracted \(x_0^w\) costs at least \(X+\mathsf b>X+e+h\).
On the constant part, replacing \(D_\sigma\) by \(D_0\) costs at least \(\mathsf b+X-3h>X+e+h\).

Finally, for \(\sigma_i\) of odd prime order apply \(\mathcal D(Y)=(\sigma^2Y-\sigma Y)-(\sigma D_\sigma/D_\sigma)(\sigma Y-Y)\), which vanishes at \(Y=L(y)\) for a fixed point.
After dividing by \(-x_0^w\), replacing \(L(y)\) by \(-x_0^w(1+\mathsf c_1x_0)\), \(\mathsf c_1=\frac{d-1}{2(1+dA_0)}\), costs more than \(X+e+h\), and so does replacing \(D_\sigma\) by \(D_0\) on the constant part.
With \(l=dwD_0\), the constant part gives \(e^l(e^{\sigma l}-1)-(\sigma l/l)(e^l-1)=\sigma l(l+\sigma l)/2+o(p^{2\mathsf b})\), of valuation exactly \(2\mathsf b\).
The correction part has valuation \(X+e+h\) if \(i^d=1\), \(X+2h\) if \(i^d=i^2\), and \(X\) otherwise.
The leading character of \(\sigma l/l\) is \(i^2\ne-1\), so the constant contribution has valuation \(2\mathsf b\).
If \(i^d=1\), the first difference of \(\mathsf c_1x_0\) comes from \(1+dA_0\), at valuation \(X+e+h\); its leading character is \(i\ne i^2\).
If \(i^d\ne1\), the first difference has valuation \(X\) and conjugate ratio \(i^d(1+o(\theta^2))\).
The \(\Omega\)-coefficient of \(\sigma D_\sigma/D_\sigma\) is nonzero because \(i^4\ne1\); hence the subtraction raises the valuation to \(X+2h\) exactly when \(i^d=i^2\), and otherwise leaves \(X\).
These comparisons are necessary tests; the three equal-valuation cases are not resolved.
Distinct valuations cannot cancel, which gives the three ties.

(6) For each nonidentity \(\sigma\), \(D_\sigma\ne0\) has known valuation.
Let \(m_1\) be the least integer greater than \(\log_p(N_0+1)+\max_\sigma v(D_\sigma)+1\), and \(j_1=1+\lceil m_1/k\rceil\).
For a tail known to precision \(m_1\), the congruence \(rD_\sigma+(\sigma-1)L(y)\equiv0\) to valuation \(m_1\) admits at most one \(r\in[0,N_0]\), since two solutions differ by a multiple of \(p^{\lceil m_1-v(D_\sigma)\rceil}>N_0\).
So it suffices to bound the number of balls of radius \(p^{-m_1}\) containing tails.
Critical and repelling tails lie in \(O(2^{j_1})\) balls by the diameter bound of Theorem~\ref{th:addresses}(1) below (Section~\ref{se:addresses}), including shorter words ending at \(z_*\).
For a center of depth \(n\) and remaining depth \(l=n-r\ge j_1\), the maps at level \(i\) differ from the unperturbed ones by at most \(p^{-(n-i)X}\), and an error at the letter \(b<j_1\) costs at least \((l-b)X+bk\ge m_1\) at the end, since the two images compared lie in the same address ball; the prefix product costs \((l+1)X\).
For \(l<j_1\), include all \(O(m_1)\) small prefixes \(r<m_1/(X-e)+1\) as candidates, and discard them only from the cover argument for the remaining prefixes.
For the remaining prefixes compare adjacent depths: \(\|H^{(n+1)}_{i+1}-H^{(n)}_i\|_*\le|a||x|^{n-i}\beta^i\), where the estimate loses \(e\) upon conversion to Gauss norm and recovers \(X\) when the zero-constant profile change is evaluated at a folded input of valuation \(X\), so the aligned scales and digit maps agree to valuation at least \(m_1\), and each remaining time of length \(l\) contributes one ball for all larger prefixes.
Summing over \(\sigma\) gives \(O(2^{j_1})=O((N_0+1)^{\log_p(2)/k})\) candidates, computed by evaluating one representative of each word.
\end{proof}

The tests in (5) and (6) are necessary conditions.
They do not decide whether a surviving candidate satisfies the exact equality of logarithms.

\subsection{The ternary sextic case}\label{su:ternarysextic}

For \(p=3\) and \(d=6\) the valuations of Proposition~\ref{pr:longgaps} can be compared explicitly with those of the scale, and the remaining exact cancellation becomes an equality in \(\mathbb Q_3\).
Here \(N=2\), and the coordinates of Theorem~\ref{th:fieldformula} are the even projection \(b_0(w)=\Pi_0L(w)\) and the odd projection \(\theta b_1(w)=\Pi_1L(w)=L^-(w)\) of \(L(w)\) under the inversion.

\begin{theorem}\label{th:ternarydescent}
Let \(p=3\), \(d=6\), and let \(f\) be either branch, so \(K=\mathbb Q_3(\sqrt{-3})\), \(v(a)=3/2\), \(v(x)=9\) and \(v(\theta)=1/2\).
\begin{enumerate}
\item The even and odd projections of \(L(u_q)\) have valuations \(1\) and \(17/2\), and every odd tail \(y\) has \(v(L(y))\ge9\).
\item For every odd tail \(y\) and every \(r>0\) prime to \(3\), the even and odd projections of \(L(u_q^ry)\) have valuations \(1\) and \(17/2\).
They are decided by knowing \(u_q^ry\) to precision greater than \(17/2\), and \(q^ry\) generates \(K\).
\item Let \(y=U((q^sz')^6)\) with \(s\ge1\) and \(z'\) an odd tail or \(1\).
The even and odd projections of \(L(y)\) have valuations \(9s+1\) and \(9s+1/2\).
For \(r>0\) with \(v_3(r)\notin\{9s-8,9s\}\), the projections of \(L(u_q^ry)\) have the valuations \(\min(9s+1,1+v_3(r))\) and \(\min(9s+1/2,17/2+v_3(r))\), decided at any precision beyond the larger, and \(q^ry\) generates \(K\).
At \(v_3(r)=9s\) the odd projection is still nonzero and \(q^ry\) generates \(K\).
At \(v_3(r)=9s-8\) a proper field requires \(r\) even and exact cancellation of the odd logarithm projections.
For \(r=0\) the valuations are those of \(L(y)\).
\item For \(y=1\) both projections of \(L(u_q^r)\) vanish exactly when \(r=0\).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The odd projection of \(L(u_q)\) has valuation \(17/2=dk-h\) by Theorem~\ref{th:generation}.
For the even one, \(a=d(T-1)(1+O(x/(T-1)))\) by Theorem~\ref{th:marker}, \(N_{K/\mathbb Q_3}(\theta)=3\) and \(N(T-1)=3\), so \(N(u_q)=4(1+\epsilon)\) with \(v(\epsilon)\ge17/2\).
The norm kills the cube roots of unity and the Teichm\"uller sign, so the even projection is half the logarithm of \(N(u_q)\), of valuation \(v(\log4)=1\).
At a precision \(P\ge1/2\) on the unit, the torsion digit is fixed and the logarithm is isometric on the error, so \(b_0\) is known to precision greater than \(P\) and \(\theta b_1\) to precision greater than \(P\).

For the tails, a small input to an odd return has the form \(q^sz'\), \(s\ge1\), with \(z'\) a principal unit, up to products of scale ratios \(1+O(x)\) on a center cycle.
The inner coefficient bounds give \(v(U((q^sz')^6)-1)=9s+1/2\).
For a unit input \(z\) with \(v(\log z)\ge15/2\), the sixth power kills torsion and \(v(z^6-1)\ge17/2\). The inner series is \(3^{-1/2}\)-Lipschitz, and \(v(\log U(1))=9\) by Theorem~\ref{th:marker}.
So the logarithm after a unit return has valuation at least \(9\), even if \(U(1)\) has a nontrivial torsion digit.
The endpoints \(1\) and \(z_*\) have logarithms of valuations \(\infty\) and \(15/2\) by Lemma~\ref{le:zstar}.
Induction along the addresses of Lemma~\ref{le:shape} gives \(v(L(y))\ge9\) for critical and repelling tails.
On a center cycle, at level \(i<n\), \(A_i/a-1=O(x)\) and \(\|H_i\|\le|a||x|^{n-i}/|d|\) by the proof of Theorem~\ref{th:cascade}. Replacing \(x\) by \(A_i^6\) costs valuation at least \(9\), and \(H_i\) evaluated at \(A_i^6z^6\) costs at least \(v(a)+9-v(d)+9\), since \(H_i(0)=0\).
The period-two return at level \(n\) has odd value \(1\), and the scale ratios of an extracted prefix add logarithms of valuation at least \(9\).
So the bound holds for all three types.

(2) Since \(v_3(r)=0\), the projections of \(rL(u_q)\) have valuations \(1\) and \(17/2\), which are strictly below the valuations of the corresponding projections of \(L(y)\).
The nonzero odd projection excludes the inversion from the stabilizer, so \(q^ry\) generates \(K\) by Theorem~\ref{th:fieldformula}.

(3) Since \((q^s)^6=x^s\), the tail is \(y=U(x^sz'^6)\).
Proposition~\ref{pr:longgaps}(1), with \(N=2\), \(X=9\), \(h=1/2\), \(j_0(s)=2\) and \(j_1(s)=1\), gives the valuations \(9s+1\) and \(9s+1/2\) for the even and odd projections of \(L(y)\).
By (1), the projections of \(rL(u_q)\) have valuations \(1+v_3(r)\) and \(17/2+v_3(r)\).
So the ties of Proposition~\ref{pr:longgaps}(2) are \(v_3(r)=9s\) for the even projection and \(v_3(r)=9s-8\) for the odd one.
Away from them the minima give the valuations, and they are decided at any precision beyond the larger, as in (1).
The odd projection is tied only at \(v_3(r)=9s-8\), so it is nonzero for every other \(r\), including \(v_3(r)=9s\).
A nonzero odd projection excludes the inversion, and then \(q^ry\) generates \(K\) by Theorem~\ref{th:fieldformula}.
At the odd tie the tame condition is \(2\mid r\).
The torsion congruence is automatic, since \(3\mid r\) and \(t(y)=0\).
The remaining condition is that the odd projections cancel, \(rL^-(u_q)+L^-(y)=0\).

(4) For \(y=1\), \(L(u_q^r)=rL(u_q)\), whose projections have valuations \(1+v_3(r)\) and \(17/2+v_3(r)\) for \(r>0\).
\end{proof}

At the tie \(v_3(r)=9s-8\) a valuation comparison only locates a possible cancellation.
The next proposition reduces the odd tie to an equality in \(\mathbb Q_3\) and computes the quotient modulo \(3^{9s+1}\).
For the critical continuation \(1\) and a fixed gap \(s\), the valuations of the nonzero odd residuals are unbounded as \(r\) varies, so no precision depending only on \(s\) decides their vanishing.
On the critical orbit and the repelling cycles the small tails are \(y=U(x^sz^6)\) with \(s\ge1\).
Since \(T^2+T+1=0\), \(x_0=(6A_0)^6=-6^6\cdot27\) is rational.

\begin{proposition}\label{pr:ternaryquotient}
Let \(p=3\), \(d=6\), let \(f\) be either branch, and let \(y\) be a small tail of one of the three marked families, with \(s\ge1\) zero digits.
Put \(J(y)=-L^-(y)/L^-(u_q)\).
\begin{enumerate}
\item \(J(y)\in\mathbb Q_3\) and \(v_3(J(y))=9s-8\).
For \(r\ge0\), \(q^ry\in\mathbb Q_3\) if and only if \(r=J(y)\) and \(r\) is even.
The even projection of \(L(u_q^ry)\) vanishes exactly at \(r=-b_0(y)/b_0(u_q)\).
This equality forces \(v_3(r)=9s\), and then \(q^ry\) generates \(K\).
\item If \(r=J(y)\), then \(r\equiv x_0^{s-1}\cdot546/73\pmod{3^{9s+1}}\).
For \(s=1\) this reads \(r\equiv40452\pmod{3^{10}}\).
\item The critical-orbit point at time \(2^r(1+2^{s+1})\) is \(q^rU(x^s)\).
Put \(J_s=J(U(x^s))\).
For every integer \(m\ge9s+1\), the least positive even integer \(r_m\) with \(r_m\equiv J_s+3^m\pmod{3^{m+1}}\) satisfies \(v_3(r_m)=9s-8\) and the congruence in (2), and
\[
 v\big(L^-(u_q^{r_m}U(x^s))\big)=m+17/2 .
\]
Thus \(q^rU(x^s)\in\mathbb Q_3\) for some \(r\ge0\) if and only if \(J_s\) is a positive even integer, and no precision depending only on \(s\) decides by reduction whether the odd projection vanishes on these addresses.
\item There is \(z\in1+\theta^2\mathcal O_K\) with \(v(\log z)=1\) such that \(q^6U(xz^6)\in\mathbb Q_3\).
\end{enumerate}
\end{proposition}

Part (4) concerns a unit that is not a marked continuation, since those have logarithms of valuation at least \(15/2\) by Theorem~\ref{th:ternarydescent}(1) and Lemma~\ref{le:zstar}.
The principal-unit logarithm used for this unrestricted-unit test is the cyclotomic logarithm discussed in \cite{SarkarShaikhLog,SarkarLogAnnuli}.
A proof excluding descent for marked tails must use a restriction on the continuation beyond its being a unit.

\begin{proof}
(1) The odd projections lie in the line \(\theta\mathbb Q_3\), and \(L^-(u_q)\ne0\) has valuation \(17/2\) by Theorem~\ref{th:ternarydescent}(1).
So \(J(y)\in\mathbb Q_3\).
By Proposition~\ref{pr:longgaps}(1), the odd and even projections of \(L(y)\) have valuations \(9s+1/2\) and \(9s+1\), which gives \(v_3(J(y))=9s-8\).
By Theorem~\ref{th:fieldformula} with \(N=2\), \(q^ry\in\mathbb Q_3\) exactly when \(2\mid r\), \(r\,t(u_q)+t(y)=0\) in \(\mathbb F_3\), and \(rL^-(u_q)+L^-(y)=0\).
Here \(t(y)=0\) and \(t(u_q)=-1/2\) by Theorem~\ref{th:fullfield}(1), so the middle condition is \(3\mid r\), which follows from \(r=J(y)\).
The even projections of \(L(u_q)\) and \(L(y)\) have valuations \(1\) and \(9s+1\), so cancellation of the even projection needs \(v_3(r)=9s\).
At that valuation the odd projection is not tied, so it is nonzero by Proposition~\ref{pr:longgaps}(2).

(2) We write \(O_j\) for an element of valuation at least \(j\).
Let \(g=U\), \(S=g^6\), \(C_1=g'(0)\), \(\varpi=\zeta-1\), and \(\mathsf B=f''/f'\), integral on \(\mathbb D\) as in the proof of Theorem~\ref{th:fullfield}(1).
By Theorem~\ref{th:marker} and \eqref{eq:Ucoeff}, \(C_1=\varpi+O_9\), \(g'=\varpi+O_9\) and \(g''/g'=O_9\) on \(\mathbb D\), and \([t^j]g=O_{1/2+9(j-1)}\).
By \eqref{eq:Zd}, \(S(1)-1=-6(1+a)x+O_{20}\).
Since \(\|S'\|\le3^{-3/2}\), the fixed point \(\alpha\) of \(S\) near \(1\) has \(v(\alpha-1)\ge10\).
Expanding at \(\alpha\) with \(S'(\alpha)=-a\) gives \(S(1)-1=(1+a)(\alpha-1)+O_{20}\), so \(\alpha=1-6x+O_{20}\).
Also \(S'(1)=-a+O_9\), and \(\mathsf B(S(1))-\mathsf B(1)=O_{10}\).
The identity \(\mathsf B=S''/S'+S'\,\mathsf B\circ S\) at \(1\) and at \(0\), with \(S(0)=1\) and \(S'(0)=6C_1=-a\zeta+O_{10}\), gives
\[
 (1+a)\mathsf B(1)=5\varpi/\zeta+O_9,\qquad \mathsf B(0)=5\varpi/(1+a)+O_9 .
\]
By the proof of Theorem~\ref{th:marker}, \(\log(g(1)/\zeta)=-(1+a)x+O_{19}\).
The quadratic exponential term has valuation \(18\) and the higher ones more, so \(g(1)=\zeta(1-(1+a)x)+O_{18}\).
Since \(g(t)=f(xt)\), \([t^2]g=xC_1\mathsf B(0)/2\), and the coefficients of degree at least \(3\) cost at least \(37/2\).
Hence \(g'(\alpha)=g(1)-1+[t^2]g+O_{18}\) and \(g(\alpha)=g(1)-6xC_1+O_{18}=\zeta(1-x)+O_{18}\).
Substituting in \(a/6=-\alpha g'(\alpha)/g(\alpha)\), and then replacing \(a\) by \(6A_0\) inside the coefficient of \(x\), gives
\[
 \frac a6=A_0+x\Big(T-\frac{5A_0^2}{2T(1+6A_0)}\Big)+O_{18}.
\]
Divide by \(A_0\), replace \(x\) by \(x_0\) using \(v(x/x_0-1)\ge19/2\), and take the logarithm.
The errors have valuations at least \(35/2\), \(18\) and \(17\), and the last is raised to \(35/2\) by the odd projection, because odd elements have valuations in \(1/2+\mathbb Z\).
The factor \(6A_0\) contributes nothing odd, since its inversion ratio \(-T^{-1}\) is a root of unity.
Conjugation in \(\mathbb Q(T)\) now gives
\[
 L^-(u_q)=x_0\frac{T+1}{2A_0}\Big(1-\frac{5\Omega(1+6\Omega)}{2(1-30\Omega)}\Big)+O_{35/2}=-\frac{73}{182}\,x_0\frac{T+1}{2A_0}+O_{35/2},
\]
with \(\Omega=A_0^2/T=-3\).
For the tail, \(L(y)=C_1x^sz^6+\cdots\) with \(z\) the continuation.
Its errors against \(x_0^s\varpi\) come from \(C_1-\varpi\), from \(x^s/x_0^s-1\), from \(z^6-1=O_{17/2}\) (Theorem~\ref{th:ternarydescent}(1) and Lemma~\ref{le:zstar}), from the nonlinear and logarithm terms, and on a center cycle from the perturbations bounded in the proof of Proposition~\ref{pr:longgaps}.
They have valuations at least \(9s+9\), \(9s+10\), \(9s+9\), \(18s+1/2\) and \(9s+9\), so \(L^-(y)=x_0^s(T^{-1}-T)/2+O_{9s+19/2}\) after odd projection.
Since \((T^{-1}-T)A_0/(T+1)=-\Omega\), the quotient of the leading terms is \(x_0^{s-1}\Omega/(-73/182)=x_0^{s-1}\cdot546/73\), of valuation \(9s-8\).
Both relative errors have valuation at least \(9\), so \(J(y)\equiv x_0^{s-1}\cdot546/73\pmod{3^{9s+1}}\).
At \(s=1\), \(73\cdot40452-546=50\cdot3^{10}\).

(3) The binary digits of \(1+2^{s+1}\) are \(1\), then \(s\) zeros, then \(1\), and the last odd return is \(1\), so Lemma~\ref{le:shape} gives the point \(q^rU(x^s)\).
Since \(2\) is a unit in \(\mathbb Z_3\), \(r_m\) exists.
Then \(v_3(r_m-J_s)=m>9s-8\), so \(v_3(r_m)=9s-8\), the congruence of (2) holds, and \(L^-(u_q^{r_m}U(x^s))=(r_m-J_s)L^-(u_q)\) has valuation \(m+17/2\).
The equivalence is (1), since \(J_s\ne0\).

(4) The sixth powers of elements of \(1+\theta^2\mathcal O_K\) form \(\mathcal U=1+\{v\ge2\}\), because \(\log\) is an isometry there.
For \(\mathsf u\ne\mathsf u'\) in \(x\,\mathcal U\), \(g(\mathsf u)-g(\mathsf u')=C_1(\mathsf u-\mathsf u')+E\) with \(v(E)\ge v(\mathsf u-\mathsf u')+19/2\), by the coefficient bounds.
So for \(V\in g(x)+\{v\ge23/2\}\), the map \(\mathsf u\mapsto\mathsf u+(V-g(\mathsf u))/C_1\) sends \(x\,\mathcal U\) into itself and contracts, and its fixed point solves \(g(\mathsf u)=V\).
Hence \(L(g(x\,\mathcal U))=H+\{v\ge23/2\}\) with \(H=L(g(x))\).
By (2), \(J_1\equiv546/73\pmod{3^{10}}\), and \(546/73-6=108/73\) has valuation \(3\).
So \(W=6L^-(u_q)+H^-=(6-J_1)L^-(u_q)\) has valuation \(23/2\).
Take \(\mathsf u=xz^6\in x\,\mathcal U\) with \(L(g(\mathsf u))=H-W\).
Then \(L^-(u_q^6g(\mathsf u))=0\), the torsion digit of \(u_q^6g(\mathsf u)\) is \(0\), and \(2\mid6\), so \(q^6U(xz^6)\in\mathbb Q_3\) by Theorem~\ref{th:fieldformula}.
Reading the isometries backwards, \(v(\mathsf u-x)=23/2-1/2\), so \(v(z^6-1)=2\) and \(v(\log z)=1\).
\end{proof}
\subsection{Formal groups}\label{su:formal}

The branch field \(K\) is the first division field of the multiplicative formal group, and also of the Lubin--Tate formal group of \(\Qp\) for the uniformizer \(p\) \cite{LubinTate}.
It is natural to ask whether the renormalization dynamics is itself a formal-group endomorphism in some coordinate.
The next proposition shows where formal groups do appear, and proves two obstructions for the marked critical dynamics.

For the first Lubin--Tate division field, see \cite[Theorem~1 and the cyclotomic example]{LubinTate}.
The generators in this proposition are the marked quantities of this renormalization.
For general ultrametric hyperbolic linearization see \cite{LindahlZieve}.
The integral conjugacy and semiconjugacy tests below use the marked point data.

\begin{proposition}\label{pr:formal}
Let \(f\) be a branch.
\begin{enumerate}
\item The map \(t\mapsto U(t)-1\) is an analytic bijection from the closed disc \(|t|\le|\theta|^{-1}\) onto the closed unit disc, with \(|U(t)-U(t')|=|\theta||t-t'|\).
In the coordinate \(X=U-1\) the inner power is \(S-1=(1+X)^d-1\), the multiplication by \(d\) of the multiplicative formal group, which is the composite of \(e\) multiplications by \(p\) and an automorphism.
\item The map \(S\) has a unique fixed point \(t_*\) in the closed unit disc, \(G(t_*)=0\), and the series \(L_*(X)=G(t_*+X)/G'(t_*)\) is integral with linear coefficient \(1\) and satisfies \(L_*\big(S(t_*+X)-t_*\big)=q\,L_*(X)\).
\item There is no invertible integral formal series \(\varphi\) with \(\varphi\big(S(t_*+X)-t_*\big)=[q]_{\mathcal F}(\varphi(X))\), where \(\mathcal F\) is any Lubin--Tate formal group over \(\mathcal O_K\) for a uniformizer of \(K\).
\item Let \(w(z)\,dz\) be a meromorphic differential defined on neighborhoods of the points \(\mathsf H^m(0)\), \(m\ge0\), whose germ at \(0\) is nonzero of finite order.
Then there is no constant \(c\ne0\) with \(w(\mathsf H(z))\mathsf H'(z)=c\,w(z)\) on these neighborhoods. For odd \(d\) the identity is required on the nonzero sign sectors.
\item Consequently there is no analytic map \(\varphi\), defined on neighborhoods of the marked orbit with a nonconstant germ at \(0\), and no affine map \(\mathsf A(X)=[\alpha]_{\mathcal G}(X)+_{\mathcal G}\beta\) of a one-dimensional formal group \(\mathcal G\) over \(\Cp\), defined on a disc containing the image of \(\varphi\), with \(\varphi\circ\mathsf H=\mathsf A\circ\varphi\).
\end{enumerate}
\end{proposition}

\begin{proof}
(1)
On \(|t|\le|\theta|^{-1}\) we have \(|xt|<1\), so \(U\) is defined.
In \eqref{eq:Ucoeff}, \(|\gamma_1||\theta|^{-1}=1\) and \(|\gamma_i||\theta|^{-i}\le|C|^{i-1}<1\) for \(i\ge2\).
After the substitution \(t=\theta^{-1}t'\), the series \(U-1\) has a unit linear coefficient and all other coefficients in \(\mathbf m\), so it is an isometric analytic automorphism of the closed unit disc, with inverse obtained by contraction.
The second statement is the identity \(S=U^d\) and \(d=p^ed_0\) with \(d_0\) a unit.

(2)
Since \(S=1-aQ\) with \(Q\) integral, \(S\) contracts the closed unit disc by \(|a|\) and has a unique fixed point \(t_*\).
From \(G(S(t_*))=-aG(t_*)\) we get \((1+a)G(t_*)=0\).
Since \(G'\equiv pt^{p-1}-1\) modulo \(\theta\), \(G'(t_*)\) is a unit, so \(L_*\) is integral with linear coefficient \(1\).
Finally \(L_*(S(t_*+X)-t_*)=G(S(t_*+X))/G'(t_*)=-aL_*(X)=qL_*(X)\).

(3)
The centered map \(X\mapsto S(t_*+X)-t_*=S(t_*+X)-S(t_*)\) has all coefficients divisible by \(a\), so its reduction is zero.
For a Lubin--Tate group \(\mathcal F\) with uniformizer \(\varpi\), the series \([\varpi]_{\mathcal F}\) reduces to \(X^p\) \cite[\S1]{LubinTate}, since the residue field of \(K\) is \(\mathbb F_p\).
Writing \(q=\varpi^{m_0}\epsilon\) with \(\epsilon\) a unit, \([q]_{\mathcal F}=[\varpi]_{\mathcal F}^{\circ m_0}\circ[\epsilon]_{\mathcal F}\) reduces to \(X^{p^{m_0}}\) composed with the reduction of the automorphism \([\epsilon]_{\mathcal F}\), which is nonzero.
If \(\varphi\) existed, reducing the identity would give \(\overline\varphi(0)=0\) on the left and a nonzero series on the right.

(4)
Suppose such \(w\) and \(c\) exist, and write \(w(z)=w_sz^s(1+O(z))\) near \(0\), with \(w_s\ne0\).
Iterating along the orbit, \(w(\mathsf H^{2^j}(z))(\mathsf H^{2^j})'(z)=c^{2^j}w(z)\) near \(0\).
By \eqref{eq:towerid} at the branch, \(\mathsf H^{2^j}(z)=q^j\mathsf H(z/q^j)\) for \(|z|\le|q|^j\), so
\[
 \mathsf H^{2^j}(z)=q^j\pm q^{j(1-d)}f'(0)z^d+O(z^{2d}),\qquad
 (\mathsf H^{2^j})'(z)=\pm d\,q^{j(1-d)}f'(0)z^{d-1}(1+O(z^d)),
\]
with a sign that is constant on each sign sector.
For large \(j\), \(w\) is analytic and nonzero at \(q^j\), so the left side is \(\pm w(q^j)\,d\,q^{j(1-d)}f'(0)\,z^{d-1}(1+O(z))\).
Comparing orders gives \(s=d-1\), and then \(w(q^j)=w_sq^{j(d-1)}(1+o(1))\).
Comparing absolute values of leading coefficients gives \(|w_s||df'(0)|=|c|^{2^j}|w_s|\) for all large \(j\).
So \(|c|=1\) and \(|df'(0)|=1\).
But \(|df'(0)|=|d|/|C|=1/|b_*|>1\).

(5)
Let \(\omega_{\mathcal G}\) be the invariant differential of \(\mathcal G\).
It is invariant under translations, and \([\alpha]^*\omega_{\mathcal G}=\alpha'\,\omega_{\mathcal G}\), where \(\alpha'\) is the linear coefficient of \([\alpha]\).
If \([\alpha]\ne0\), then \(\alpha'\ne0\), and \(w\,dz=\varphi^*\omega_{\mathcal G}\) is a meromorphic differential with \(\mathsf H^*(w\,dz)=\alpha'w\,dz\).
Its germ at \(0\) is nonzero of finite order because \(\varphi\) is nonconstant, which contradicts (4).
If \([\alpha]=0\), then \(\varphi(q^j)=\varphi(\mathsf H(\mathsf H^{2^j-1}(0)))=\beta\) for all \(j\ge1\), and \(\varphi-\beta\) has zeros accumulating at \(0\), so \(\varphi\) is constant near \(0\).
\end{proof}

Near a regular fixed point, an analytic conjugacy over \(K\) between the centered return and \([q]_{\mathcal F}\) does exist, namely \(\ell_{\mathcal F}^{-1}\circ L_*\) with \(\ell_{\mathcal F}\) the logarithm of \(\mathcal F\).
It is not integral, which is consistent with (3).
Lubin \cite{Lubin94} studied commuting families of invertible and noninvertible series, and the question of when they come from formal groups has been developed in \cite{Berger16,Poyeton,Debaisieux}.
Proposition~\ref{pr:formal} proves two obstructions, although the branch field is a Lubin--Tate division field.
There is no integral conjugacy of the centered return to Lubin--Tate multiplication by \(q\).
There is no analytic affine formal-group semiconjugacy along the marked orbit with nonconstant critical germ.
\section{Binary addresses}\label{se:addresses}

The critical orbit of the spatial map returns at the times \(2^j\).
This section shows that its closure is a binary adding machine at every prime, including odd primes, and measures how regular the address map is.
By \cite[Theorem~1]{Mahler} the expansion coefficients are the forward differences.
We determine their sharp size for the branch address map.

\begin{theorem}\label{th:addresses}
Let \(f\) be a branch and \(\mathsf H=\mathsf H_f\).
There is a unique continuous map \(h_0:\mathbb Z_2\to K\) with \(h_0(m)=\mathsf H^m(0)\) for all integers \(m\ge0\).
It satisfies
\[
 h_0(0)=0,\qquad h_0(2y)=q\,h_0(y),\qquad h_0(2y+1)=\mathsf H(q\,h_0(y)),\qquad h_0(y+1)=\mathsf H(h_0(y)),
\]
and it is a homeomorphism from \(\mathbb Z_2\) onto the closure of the critical orbit.
So the closure of the critical orbit, with \(\mathsf H\), is conjugate to addition of \(1\) on \(\mathbb Z_2\).
Moreover:
\begin{enumerate}
\item for \(j\ge1\), every cylinder \(h_0(y+2^j\mathbb Z_2)\) has diameter at most \(|\theta||q|^{j-1}\), and the cylinder of \(0\) has diameter at least \(|q|^j\);
\item hence \(|h_0(y)-h_0(y')|\le|\theta/q|\,|y-y'|_2^{\,k\log_2p}\), and the exponent \(k\log_2p\) cannot be increased;
\item for odd \(p\), every forward difference \(\Delta^nh_0(0)\), \(n\ge1\), is a unit, so \(m\mapsto\mathsf H^m(0)\) has no continuous extension to \(\Zp\);
\item for \(p=2\), the Mahler coefficients \(c_n=\Delta^nh_0(0)\) satisfy \(|c_n|_2=O(n^{-k})\), and \(n^k|c_n|_2\) does not tend to zero.
\end{enumerate}
\end{theorem}

\begin{proof}
Let \(\mathbb D\) be the closed unit disc of \(K\), and put \(\mathsf P_0(z)=qz\), \(\mathsf P_1(z)=\mathsf H(qz)\).
For \(|w|\le|q|\), \(|\mathsf H(w)-1|\le|q|^d\|f-1\|\le|x|/|C|=|\theta|\), so \(\mathsf P_0(\mathbb D)\subset q\mathcal O_K\) and \(\mathsf P_1(\mathbb D)\subset1+\theta\mathcal O_K\), two disjoint balls in \(\mathbb D\).
The map \(\mathsf P_1\) is \(|\theta|\)-Lipschitz on \(\mathbb D\): \(|r(qz)^d-r(qw)^d|\le|q|^d|z-w|\) by Lemma~\ref{le:fold}(1), and \(f\) is \(1/|C|\)-Lipschitz.
Both maps are \(|q|\)-Lipschitz on each of the two balls.
On \(q\mathcal O_K\) this follows from \(|r(qz)^d-r(qw)^d|\le|q|^{2d-1}|z-w|\) and \(|\theta||q|^{d-1}\le|q|\).
On \(1+\theta\mathcal O_K\) the fold is trivial, \(r(qz)=az\) by Lemma~\ref{le:fold}(2), and \(|z^d-w^d|\le|d||z-w|\) by the binomial bound for \(|z/w-1|\le|\theta|\), so \(\mathsf P_1\) is \(|\theta d|=|q|\)-Lipschitz there.

For digits \(\epsilon_0,\ldots,\epsilon_{j-1}\), the set \(\mathsf P_{\epsilon_0}\circ\cdots\circ\mathsf P_{\epsilon_{j-1}}(\mathbb D)\) therefore has diameter at most \(|\theta||q|^{j-1}\): the innermost map costs at most \(|\theta|\), and each later map acts on points of one ball and costs \(|q|\).
These sets are nested.
For \(y=\sum_i\epsilon_i2^i\in\mathbb Z_2\) let \(h_0(y)\) be the point of the intersection.
For an integer \(m\) the composition applied to \(0\) is unchanged by appending zero digits, since \(\mathsf P_0(0)=0\).
The two digit relations hold by construction, and the bound on cylinders gives continuity and the upper bound in (1).

The identity \(h_0(l+1)=\mathsf H(h_0(l))\) for integers \(l\ge0\) follows by induction.
It holds for \(l=0\), and for \(l=2m\) it is the relation \(h_0(2m+1)=\mathsf H(qh_0(m))\).
For \(l=2m+1\), by induction and by \eqref{eq:towerid} with \(j=1\),
\[
 \mathsf H(h_0(2m+1))=\mathsf H^2(qh_0(m))=q\,\mathsf H(h_0(m))=q\,h_0(m+1)=h_0(2m+2).
\]
So \(h_0(m)=\mathsf H^m(0)\), and by continuity \(h_0(y+1)=\mathsf H(h_0(y))\) on \(\mathbb Z_2\).
Uniqueness follows from the density of the integers.
In particular \(h_0(2^j)=q^j\), which gives the lower bound in (1).

Suppose \(h_0(y)=h_0(y')\) with \(y\ne y'\).
Applying \(\mathsf H\) gives \(h_0(y+n)=h_0(y'+n)\) for all \(n\ge0\), and by density \(h_0(t+y'-y)=h_0(t)\) for all \(t\).
The periods of \(h_0\) form a nonzero closed subgroup of \(\mathbb Z_2\), so they contain \(2^j\mathbb Z_2\) for some \(j\).
But \(h_0(2^j)=q^j\ne0=h_0(0)\).
So \(h_0\) is injective, and as a continuous injection of a compact space it is a homeomorphism onto its image, which is the closure of the orbit.

(2)
If \(|y-y'|_2=2^{-j}\) with \(j\ge1\), then \(|h_0(y)-h_0(y')|\le|\theta/q||q|^j\) and \(|q|^j=p^{-kj}=(2^{-j})^{k\log_2p}\).
For \(j=0\) the unit-disc bound suffices, since \(|\theta/q|>1\).
The pair \(0,2^j\) shows that no larger exponent works.

(3)
Positions at even times are divisible by \(q\) and positions at odd times lie in \(1+\theta\mathcal O_K\), by Lemma~\ref{le:shape}.
So \(\mathsf H^m(0)\) reduces to the parity of \(m\), and \(\Delta^nh_0(0)\equiv\sum_{i\ \rm odd}(-1)^{n-i}\binom ni=(-2)^{n-1}\) modulo \(\mathbf m_K\), a unit for odd \(p\).
By Mahler's theorem \cite{Mahler}, a function on the nonnegative integers extends continuously to \(\Zp\) only if its forward differences at \(0\) tend to zero.

(4)
Now \(K=\mathbb Q_2\) and \(k=e+1\) is an integer.
Let \(h_j(m)=h_0(m\bmod2^j)\) on the nonnegative integers.
By (1), \(\|h_j-h_{j-1}\|_\infty=O(2^{-kj})\).
For an integral \(2^j\)-periodic sequence \(\phi\), the shift \(\mathsf T\) satisfies \((\mathsf T-1)^{2^j}\equiv\mathsf T^{2^j}-1=0\) modulo \(2\), so \(|\Delta^n\phi(0)|\le2^{-\lfloor n/2^j\rfloor}\|\phi\|_\infty\).
Since \(h_1\) is the parity sequence, \(|\Delta^nh_1(0)|=2^{1-n}\).
Writing \(h_0=h_1+\sum_{j\ge2}(h_j-h_{j-1})\) on the integers,
\[
 |c_n|\le\max\Big(2^{1-n},\ \sup_{j\ge2}C2^{-kj}2^{-\lfloor n/2^j\rfloor}\Big)\le C'n^{-k},
\]
because with \(\tau=n/2^j\) the quantity \(2^{-kj}2^{-\lfloor\tau\rfloor}=n^{-k}\tau^k2^{-\lfloor\tau\rfloor}\) is at most a constant times \(n^{-k}\).
In particular \(h_0(y)=\sum_nc_n\binom yn\) on \(\mathbb Z_2\), by Mahler's theorem.

Suppose \(n^k|c_n|\to0\).
The coefficient of \(y^l\) in \(\binom yn=\frac yn\prod_{i=1}^{n-1}(\frac yi-1)\) has norm at most \(n^l\), since \(|1/i|_2\le i\).
Split the Newton series into a finite prefix and a tail with \(|c_n|\le\varepsilon n^{-k}\).
For \(n|y|_2\le1\), the part of \(c_n\binom yn\) of degree above \(k\) has norm at most \(\varepsilon n^{-k}(n|y|_2)^{k+1}\le\varepsilon|y|_2^k\).
For \(n|y|_2>1\), both \(c_n\binom yn\) and its part of degree at most \(k\) have norm at most \(\varepsilon|y|_2^k\).
Hence \(h_0(y)=\sum_{i\le k}\beta_iy^i+o(|y|_2^k)\) as \(y\to0\), with \(\beta_i=\sum_nc_n[y^i]\binom yn\).
At \(y=2^j\), \(h_0(2^j)=q^j\) has norm \(2^{-kj}\), so \(\beta_i=0\) for \(i<k\), and \((q/2^k)^j\to\beta_k\) with \(|\beta_k|=1\).
Hence \(q=2^k\).
Then \(h_0(y)=q^{-j}h_0(2^jy)\to\beta_ky^k\), and \(\beta_k=h_0(1)=1\), so \(h_0(y)=y^k\) on \(\mathbb Z_2\).
If \(k\) is even, \(h_0(-1)=h_0(1)\), contradicting injectivity.
If \(k\) is odd, \(h_0(-1)=-1\), and then \(h_0(0)=\mathsf H(-1)=\mathsf H(1)=q\ne0\), since \(\mathsf H\) is even.
\end{proof}

The time coordinate stays \(\mathbb Z_2\) at odd primes: the renormalization squares ordinary iteration, whatever the residue characteristic.
Adding machines on the critical orbits of real infinitely renormalizable maps are classical. See \cite{BuescuStewart,McMullen,Buescu} and, for real maps with \(2\)-adic time, \cite{DSV09}.
Over \(K\) the conjugacy is explicit, and its regularity is measured exactly by the scale.

The infinite minimal systems in the two Fan--Liao classes have odometer structures with infinitely many factors of \(p\).
Fan and Liao \cite[Theorem~1.1 and Section~4]{FanLiao15} consider a convergent power series with coefficients in \(\mathcal O_{K'}\) acting on \(\mathcal O_{K'}\), where \(K'/\Qp\) is finite.
If no positive iterate is the identity, they decompose the space into periodic points, invariant clopen pieces of type \((k\ell p^n,e')\), and points attracted to a periodic orbit or to such a piece. Here \(e'\) and \(f'\) are the ramification index and residue degree of \(K'/\Qp\), \(1\le k\le p^{f'}\), and \(\ell\mid p^{f'}-1\).
The minimal subsystems of these pieces are adding machines whose structure sequences grow by a factor \(1\) or \(p\) at each step and by \(p\) infinitely often. If a positive iterate is the identity, all orbits are finite.
For polynomials of degree at least two over \(\Zp\), the structure sequences of minimal clopen invariant sets are \((k,k\ell,k\ell p,k\ell p^2,\ldots)\), where \(1\le k\le p\) and \(\ell\mid p-1\) \cite[Theorem~C]{FanLiao}.
At odd \(p\) the binary adding machine is excluded in these two classes.
Chabert, Fan and Fares \cite[Theorems~1.1, 1.2 and~3.4]{CFF} show that a minimal \(1\)-Lipschitz system on an infinite complete subset of a discrete valuation domain with finite residue field is isometric on a Legendre set, with the odometer determined by that set's structure sequence.
The spatial map here falls outside the integral and isometric settings for the following reasons.
For even \(d\), the coefficient of \(z^d\) in \(\mathsf H(z)=f(z^d)\) is the linear coefficient \(-1/C\) of \(f\), of norm \(1/|C|=|\theta|/|x|>1\) by \eqref{eq:Ucoeff} and Proposition~\ref{pr:valuation}.
For odd \(d\), Lemma~\ref{le:fold}(3) shows that the folded map is not given by a power series even near \(0\).
Nor is \(\mathsf H\) an isometry, or even \(1\)-Lipschitz, on the closure of the critical orbit.
Indeed, let \(j\ge2\).
For \(|w|<1\) the linear term of \(f(w)-1\) dominates, because \(\|f-1\|\le\|f\|=\|G\|/|C|\le1/|C|\).
So the orbit points \(1=\mathsf H(0)\) and \(\mathsf H(q^j)=f(\pm q^{jd})\) are at distance \(|q|^{jd}/|C|\).
Their images are \(\mathsf H(1)=f(1)=q\) and, by \eqref{eq:towerid} with \(j=1\), \(\mathsf H^2(q^j)=q\,\mathsf H(q^{j-1})\), at distance \(|q|^{1+(j-1)d}/|C|\).
The ratio of the two distances is \(|q|^{1-d}>1\).
Instead, the closure of the critical orbit is coded by the two maps \(\mathsf P_0\) and \(\mathsf P_1\) of the proof, which contract by \(|q|\) on the two balls, and the binary time comes from the two branches of this coding.

For even \(d\) the critical point of \(\mathsf H\) is wild, because its local degree \(d\) is divisible by \(p\), and by Theorem~\ref{th:addresses} it is recurrent and not periodic.
Rivera-Letelier \cite{RL05} constructed the first rational maps with coefficients algebraic over \(\Qp\) that have a wild recurrent critical point, in every one-parameter family over a finite extension of \(\Qp\) with a Misiurewicz bifurcation.
The branches give explicit instances of such a critical point, with the closure of its orbit described by Theorem~\ref{th:addresses}, but \(\mathsf H\) is a power series on the closed unit disc of \(K\) and not a rational map.
\section{Profiles outside the normalized class}\label{se:outside}

This section begins the second part of the paper, which treats all fixed profiles; Sections~\ref{se:rows}, \ref{se:dynout} and~\ref{se:arithout} continue it.
From here on \(f\) is no longer assumed to be a branch.
Theorem~\ref{th:class} classifies normalized fixed profiles.
The normalization of Definition~\ref{de:normalized} is a condition on the derivative normalization \(G\), and this section shows that it is not automatic.
We determine exactly when it holds, classify all fixed profiles in a range that strictly contains the normalized ones, and show that outside that range there are infinitely many fixed profiles, with unbounded field degrees, for every prime and every critical order.
We then reduce every fixed profile to one with a simple zero, classify those whose reduced profile has a derivative without zeros, and prove that every fixed profile is determined by finitely many coefficients.
Section~\ref{se:rows} completes the classification of all fixed profiles, including those whose reduced profile has critical points.

In this section we treat both sign conventions at once.
Fix \(\sigma\in\{1,-1\}\).
A \emph{\(\sigma\)-fixed profile} is an \(f\in1+t\Cp\langle t\rangle\) with
\begin{equation}\label{eq:sigmafixed}
 q=f(1)\ne0,\quad f'(0)\ne0,\quad r=\sigma q^d,\quad U=f(rt),\quad \|U\|\le1,\quad S=U^d,\quad f(S)=qf .
\end{equation}
For \(\sigma=(-1)^d\) and \(q=-a\) this is \eqref{eq:fixed}.
For \(\sigma=1\) it is the literal equation \(g(g(qz))=qg(z)\) for \(g(z)=f(z^d)\).
Normalization means, as before, that \(G=-f/f'(0)\) is integral and \(u=-G'(1)\) is a unit.
We write
\[
 \varrho=\|U-1\|,\qquad s=\|S-1\|,\qquad M=\|f\|,\qquad H=|f'(1)|,\qquad \Lambda=M/H .
\]
Recall \(h_j=1/\varphi(p^j)\) and \(\rho_j=p^{-h_j}\) from Section~\ref{su:roots}.

\subsection{Statements}

\begin{theorem}\label{th:test}
Every \(\sigma\)-fixed profile has \(|q|<1\), \(\varrho<1\) and \(s<1\).
For a \(\sigma\)-fixed profile the following are equivalent:
\begin{enumerate}
\item it is normalized;
\item \(s^2<|q|\) and \(\varrho<\rho_2\);
\item \(s\le|q|\).
\end{enumerate}
Both strict inequalities in (2) are sharp separately.
Over \(\mathbb Q_2\) with \(d=2\) and \(\sigma=1\) there is a fixed profile with \(|q|=2^{-6}\), \(\varrho=1/4\), \(s=1/8\), \(\|G\|=2^{12}\) and \(|u|=1/8\).
Over \(\mathbb Q_2(i)\) with \(d=4\) and \(\sigma=1\) there is a fixed profile with \(|q|=2^{-5/2}\), \(\varrho=\rho_2=2^{-1/2}\), \(s=1/4\), \(\|G\|=\sqrt2\) and \(|u|=1\).
\end{theorem}

The first example fails both conditions of Definition~\ref{de:normalized}.
The second keeps the unit derivative ratio and fails only the integrality of \(G\).

\begin{theorem}\label{th:strict}
For \(1\le j\le e\) put
\[
 Q_j=|d|\rho_j,\qquad s_j=|d|\,p^{j-1}\rho_1 ,
\]
and call \(j\) \emph{retained} if \(s_j^2<Q_j\).
The \(\sigma\)-fixed profiles with \(s^2<|q|\) are exactly the following.
For each retained \(j\) and each primitive \(p^j\)-th root of unity \(\zeta\) there is exactly one, characterized by
\[
 |rf'(0)-(\zeta-1)|<\rho_1 .
\]
It has \(\varrho=\rho_j\), \(|q|=Q_j\), \(s=s_j\), \(\|G\|=s_j/Q_j\) and \(|u|=1\).
Its coefficient field and its scale field \(\Qp(q)\) both equal \(\Qp(\zeta)\).
The Taylor series of \(f\) has radius \(p^{dh_j/(d-1)}\), that of \(g(z)=f(z^d)\) has radius \(p^{h_j/(d-1)}\), and both diverge at every point of the boundary circle.
The index \(j=1\) is always retained when \(p\mid d\), and it gives exactly the normalized profiles.
\end{theorem}

For \(\sigma=(-1)^d\) the level \(j=1\) recovers the \(p-1\) branches of Theorem~\ref{th:class}, labeled by the primitive \(p\)-th roots of unity.
For \(j\ge2\) the profiles of Theorem~\ref{th:strict} are fixed profiles outside the normalized class, with \(\|G\|=s_j/Q_j>1\).
If \(p\nmid d\) there are no fixed profiles with \(s^2<|q|\) at all.

\begin{theorem}\label{th:powers}
Let \(m\ge2\) with \(p\mid D=md\).
For every level-one \(\sigma\)-fixed profile \(F\) of order \(D\), with scale \(\mu=F(1)\), the power \(f=F^m\) is a \(\sigma\)-fixed profile of order \(d\) with scale \(q=\mu^m\).
This gives \(p-1\) distinct fixed profiles of order \(d\) for each such \(m\), and the families for different \(m\) are disjoint.
They are not normalized: \(\|G\|=H_0^{m-1}/|m|>1\) and \(|u|=Q_0^{m-1}<1\), where \(Q_0=|D|\rho_1\) and \(H_0=1/(|D|Q_0^{D-1})\).
They have \(v(q)=m(v(D)+h)\), \(s=Q_0\), coefficient field \(\Qp(\zeta_p)\), and spatial radius \(p^{mh/(D-1)}\), with divergence on the boundary circle.
In particular fixed profiles exist for every prime \(p\) and every order \(d\ge2\).
\end{theorem}

\subsection{Necessary conditions}\label{su:necessary}

\begin{lemma}\label{le:weakbasic}
Let \(f\) be a \(\sigma\)-fixed profile.
Then \(d\,r\,f'(1)=q\), so \(H=1/(|d||q|^{d-1})>1\).
Moreover \(|q|<1\), \(\varrho<1\) and \(s<1\).
\end{lemma}

\begin{proof}
Differentiating \(f(S)=qf\) at \(0\) gives \(f'(1)\,d\,rf'(0)=qf'(0)\).
The proof of Theorem~\ref{th:class}(1) applies verbatim with \(x=r\), so \(|q|<1\), and then \(H>1\).
If \(\varrho=1\), then \(U\) has norm one and nonconstant reduction, and so does \(S=U^d\).
Lemma~\ref{le:compose}(2) gives \(\|f\circ S\|=\|f\|\), while \(\|qf\|=|q|\,\|f\|<\|f\|\).
Hence \(\varrho<1\).
Since \(S-1=\sum_{j\ge1}\binom dj(U-1)^j\), also \(s\le\varrho<1\).
\end{proof}

\begin{proposition}\label{pr:strictnec}
Let \(f\) be a \(\sigma\)-fixed profile with \(s^2<|q|\).
Then \(p\mid d\), and:
\begin{enumerate}
\item \(\Lambda=s/|q|\ge1\), \(\Lambda s<1\), and \(\Lambda|r|<1\);
\item \(f'\) has strictly dominant constant term, \(|f'(0)|=\|f'\|=H\), and \(|u|=1\), \(\|G\|=\Lambda\);
\item \(U-1\) has strictly dominant linear term \(x=rf'(0)\), and \(\varrho=|x|=|q|/|d|\);
\item \(\varrho=\rho_j\) for some \(1\le j\le e\), and then \(|q|=Q_j\) and \(s=s_j\);
\item there is a unique \(d\)-th root of unity \(\zeta\) with \(|U(1)-\zeta|<\rho_1\). It has order \(p^j\), \(|U(1)-\zeta|=|r|\), and \(|x-(\zeta-1)|\le\max(|r|,\Lambda\varrho|r|)<\rho_1\).
\end{enumerate}
\end{proposition}

\begin{proof}
(1)
By Lemma~\ref{le:compose}(3), \(H\le M\).
Expand \(f(S)=q+f'(1)(S-1)+\sum_{m\ge2}f^{[m]}(1)(S-1)^m\).
The constant has norm \(|q|<|q|M\), because \(M\ge H>1\).
The terms with \(m\ge2\) have norm at most \(Ms^2<M|q|\).
The left side has norm \(\|qf\|=|q|M\).
So the linear term must have norm exactly \(|q|M\), that is, \(Hs=|q|M\).
This gives \(\Lambda=s/|q|\), which is at least \(1\), and \(\Lambda s=s^2/|q|<1\).
Finally \(\Lambda|r|=s|q|^{d-1}<1\).

(2)
The Taylor coefficients of \(f'\) at \(1\) are bounded by \(M\), so \(f'(S)=f'(1)+O(Ms)\) and \(Ms=\Lambda sH<H\).
Thus \(f'(S)\) has norm \(H\) and strictly dominant constant term.
Differentiating \(f(S)=qf\) gives
\begin{equation}\label{eq:diffeq}
 f'(S)\,d\,U^{d-1}\,r\,f'(rt)=q\,f'(t).
\end{equation}
Here \(\|U^{d-1}\|=1\) since \(\varrho<1\).
Taking Gauss norms and using \(H|d||r|=|q|\) gives \(\|f'(rt)\|=\|f'\|\).
Since \(|r|<1\), this forces the coefficient of \(t^0\) in \(f'\) to have maximal norm, so \(L_0:=|f'(0)|=\|f'\|\ge H\).
The nonlinear coefficients of \(U\) satisfy \(|f_nr^n|\le M|r|^2\le\Lambda L_0|r|\cdot|r|<L_0|r|\) by (1).
So \(U-1\) has strictly dominant linear term, of norm \(L_0|r|\).
Similarly \(f'(rt)=f'(0)+O(\|f'\||r|)\) has strictly dominant constant term, and so does \(U^{d-1}\).
By \eqref{eq:diffeq}, \(f'\) is a product of series with strictly dominant constant terms divided by \(q\).
Hence \(f'\) has strictly dominant constant term, and \(H=|f'(1)|=|f'(0)|=L_0\).
Then \(|u|=|f'(1)/f'(0)|=1\) and \(\|G\|=M/L_0=\Lambda\).

(3)
This was shown in (2): \(\varrho=L_0|r|=H|r|=|q|/|d|\).

(4)
Put \(Z=U(1)\).
Then \(f(S(1))-f(1)=q^2-q\) has norm \(|q|\).
Expanding at \(1\), the linear term has norm \(H|S(1)-1|\) and the others at most \(M|S(1)-1|^2\le\Lambda sH|S(1)-1|\), which is smaller.
Hence \(|Z^d-1|=|S(1)-1|=|q|/H=|d||r|\).
Also \(|Z-1|=\varrho\), because the linear term of \(U-1\) dominates at \(t=1\).
Suppose \(\varrho\ne\rho_i\) for all \(1\le i\le e\).
By \eqref{eq:rootproduct}, \(|Z^d-1|=\prod_\xi\max(\varrho,|1-\xi|)\ge\varrho\prod_{\xi\ne1}|1-\xi|=|d|\varrho\).
This gives \(|r|\ge\varrho=H|r|>|r|\), a contradiction.
So \(\varrho=\rho_j\) with \(1\le j\le e\). In particular \(e\ge1\), that is, \(p\mid d\).
Then \(|q|=|d|\varrho=Q_j\).
For the Gauss norm of \(S-1=\prod_\xi(U-\xi)\), note \(\|U-\xi\|=\max(\varrho,|1-\xi|)\) because \(U-1\) has zero constant term.
The roots of order \(p^i\) with \(i\le j\) contribute \(\rho_j\) each, \(p^j\) factors in all including \(\xi=1\), and those of order \(p^i\) with \(j<i\le e\) contribute \(\rho_i^{\varphi(p^i)}=p^{-1}\) per level.
Hence \(s=\rho_j^{p^j}p^{-(e-j)}=p^{-1-h}p^{j-e}=s_j\).

(5)
Let \(\xi_0\) be a \(d\)-th root of unity nearest to \(Z\).
For every other root \(\xi\), \(|\xi_0-\xi|\le\max(|\xi_0-Z|,|Z-\xi|)=|Z-\xi|\).
If \(|Z-\xi_0|\ge\rho_1\), then \(|Z^d-1|\ge\rho_1\prod_{\xi\ne\xi_0}|\xi_0-\xi|=|d|\rho_1\).
But \(|Z^d-1|=|d||r|\) and \(|r|=|q|^d\le p^{-d}<\rho_1\).
So \(|Z-\xi_0|<\rho_1\).
Distinct \(d\)-th roots of unity are at distance at least \(\rho_1\), so \(\xi_0=:\zeta\) is unique, and \(|Z-\xi|=|\zeta-\xi|\) for \(\xi\ne\zeta\).
Then \eqref{eq:rootproduct} gives \(|Z-\zeta|=|r|\).
Since \(|r|<\varrho\), \(|\zeta-1|=|Z-1|=\rho_j\), so \(\zeta\) has order \(p^j\).
Finally \(|Z-1-x|\le M|r|^2=\Lambda\varrho|r|\), and \(\Lambda\varrho|r|<|q|\le\rho_1\), so \(|x-(\zeta-1)|<\rho_1\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:test}]
The first assertion is Lemma~\ref{le:weakbasic}.

(1)\(\Rightarrow\)(3).
If \(f\) is normalized, then \(M=|f'(0)|\), and \(|u|=1\) gives \(H=|f'(0)|=M\).
In the expansion of \(f(S)\) at \(1\), the constant has norm \(|q|<|q|M\) and the terms of order at least two have norm at most \(Ms^2<Hs\).
The left side has norm \(|q|M=|q|H\).
If \(Hs\ne|q|H\), the norm of the right side would be either \(Hs\) or less than \(|q|H\).
So \(s=|q|\).

(3)\(\Rightarrow\)(1) and (2).
If \(s\le|q|\), then \(s^2<|q|\), and Proposition~\ref{pr:strictnec} applies.
It gives \(|u|=1\) and \(\|G\|=\Lambda=s/|q|\le1\), so \(f\) is normalized.
It also gives \(\varrho=\rho_j\) with \(s_j/Q_j=\Lambda\le1\).
For \(j\ge2\), \(s_j/Q_j=p^{j-1}\rho_1/\rho_j>p^{j-1}\rho_1\ge p\rho_1\ge1\), since \(\rho_j<1\), so \(j=1\) and \(\varrho=\rho_1<\rho_2\).

(2)\(\Rightarrow\)(1).
Proposition~\ref{pr:strictnec} gives \(\varrho=\rho_j\), and \(\varrho<\rho_2\) forces \(j=1\).
Then \(\Lambda=s_1/Q_1=1\), so \(\|G\|=1\) and \(|u|=1\).

The two examples are constructed in Section~\ref{su:witness}.
\end{proof}

\subsection{Construction in the strict range}\label{su:strictconstruct}

Fix a retained \(j\) and a primitive \(p^j\)-th root of unity \(\zeta\).
Abbreviate \(\varrho=\rho_j\), \(Q=Q_j\), \(s=s_j\), \(\Lambda=s/Q\), and put \(R=Q^d\) and \(\varepsilon=\varrho\Lambda R\).
Then \(\Lambda s<1\), \(\Lambda R<1\), and
\[
 c=\max(\varrho,\Lambda s,\Lambda R)<1 .
\]
Choose \(\eta=Q\).
Then \(\max(R,\varepsilon)<\eta<\rho_1\), and \(\eta\) lies in the value group of \(\Qp(\zeta)\).
Let \(y\) range over the closed disc \(|y|\le\eta\) and put \(x=\zeta-1+y\), so \(|x|=\varrho\).
We work over the Tate algebra of this disc, with its Gauss norm, which is multiplicative.
In it \(x\) is invertible with \(|x^{-1}|=\varrho^{-1}\).

The idea is to solve for the centered coordinate \(\kappa=(f-q)/f'(1)\) instead of \(f\).
If \(f\) is a \(\sigma\)-fixed profile, then \(\kappa(1)=0\), \(\kappa'(1)=1\), and
\begin{equation}\label{eq:Kidentity}
 \kappa(S)=q\kappa+\kappa(S(1)),
\end{equation}
because \(f(S)-q=qf-q=q(f-q)+(q^2-q)\) and \(\kappa(S(1))=(q^2-q)/f'(1)\).
Differentiating at \(t=1\) gives \(q=\kappa'(S(1))S'(1)\).
Moreover \(U=q+f'(1)\kappa(rt)\) and \(f'(1)=q/(dr)\), so the coefficients of \(t^i\) with \(i\ge2\) in \(U\) are \((q/d)\kappa_ir^{i-1}\).

Let \(\mathcal X\) be the set of triples \((\kappa,q,V)\) with \(\kappa\) a series in \(t\) over the parameter algebra, \(q\) a parameter function, and \(V\) a series divisible by \(t^2\), such that
\[
 \kappa(1)=0,\quad \kappa'(1)=1,\quad \|\kappa\|\le\Lambda,\qquad \Big|\frac q{dx}-1\Big|\le c,\qquad \|V\|\le\varepsilon .
\]
For \((\kappa,q,V)\in\mathcal X\) put \(r=\sigma q^d\), \(U=1+xt+V\), \(S=U^d\), and define
\begin{equation}\label{eq:Kupdate}
 \mu=\kappa'(S(1))\,S'(1),\qquad \kappa_+=\frac{\kappa(S)-\kappa(S(1))}\mu,\qquad q_+=\mu,\qquad V_+=\frac qd\sum_{i\ge2}\kappa_ir^{i-1}t^i .
\end{equation}

\begin{lemma}\label{le:Kcontract}
The map \((\kappa,q,V)\mapsto(\kappa_+,q_+,V_+)\) sends \(\mathcal X\) into itself, and its square contracts by the factor \(c\) in the norm \(\max(\|\Delta \kappa\|/\Lambda,|\Delta q|/Q,\|\Delta V\|/\varepsilon)\).
\end{lemma}

\begin{proof}
Since \(|x|=\varrho\) and \(\|V\|\le\varepsilon<\varrho\), we have \(\|U-1\|=\varrho\) and, as in Proposition~\ref{pr:strictnec}(4), \(\|S-1\|=s\).
In \(S'(1)=dU(1)^{d-1}U'(1)\) we have \(|U(1)^{d-1}-1|\le\varrho\) and \(|U'(1)/x-1|\le\varepsilon/\varrho=\Lambda R\).
The Taylor coefficients of \(\kappa'\) at \(1\) are bounded by \(\Lambda\), so \(|\kappa'(S(1))-1|\le\Lambda s\).
Hence \(|\mu/(dx)-1|\le c\) and \(|\mu|=|d|\varrho=Q\).
The series \(\kappa_+\) satisfies \(\kappa_+(1)=0\) and \(\kappa_+'(1)=1\).
In \(\kappa(S)-\kappa(S(1))=\sum_{m\ge1}\kappa^{[m]}(S(1))(S-S(1))^m\) the term \(m=1\) has norm at most \(s\) and the others at most \(\Lambda s^2<s\), so \(\|\kappa_+\|\le s/Q=\Lambda\).
Finally \(|q/d|=\varrho\), \(|\kappa_i|\le\Lambda\) and \(|r|^{i-1}\le R\) for \(i\ge2\), so \(\|V_+\|\le\varepsilon\).

For two inputs let \(k,z,w\) be \(\|\Delta \kappa\|/\Lambda\), \(|\Delta q|/Q\) and \(\|\Delta V\|/\varepsilon\).
Since \(U_1-U_2=\Delta V\) and \(\|\Delta V/U_2\|\le\varepsilon<\rho_1\), the binomial bound \(|(1+y)^d-1|\le|d||y|\) for \(|y|<\rho_1\), which follows from \eqref{eq:binom}, gives \(\|\Delta S\|\le|d|\varepsilon w\).
Because \(\Delta \kappa\) and \(\Delta \kappa'\) vanish at \(1\), \(|\Delta \kappa'(S(1))|\le\Lambda sk\).
Also \(|\kappa_2'(S_1(1))-\kappa_2'(S_2(1))|\le\Lambda|d|\varepsilon w=(\Lambda Q)\,\Lambda Rw\le\Lambda Rw\), because \(|d|\varrho=Q\) and \(\Lambda Q=s<1\).
The relative change of \(S'(1)\) is at most \(\Lambda Rw\).
Hence \(z_+=|\Delta\mu|/Q\le\max(\Lambda sk,\Lambda Rw)\le c\max(k,w)\).

For \(\kappa_+\), write the numerator difference as \([\Delta \kappa(S_1)-\Delta \kappa(S_1(1))]+[\kappa_2(S_1)-\kappa_2(S_2)]-[\kappa_2(S_1(1))-\kappa_2(S_2(1))]\).
The first bracket has norm at most \(\Lambda s^2k\), since \(\Delta \kappa\) has zero constant and linear Taylor terms at \(1\).
The other two are bounded by \(\|\Delta S\|\le|d|\varepsilon w\), since \(\kappa\) is an isometry on the disc of radius \(s\) about \(1\) by \(\kappa'(1)=1\) and \(\Lambda s<1\).
Dividing by \(\mu\) and adding the change of \(1/\mu\) gives
\[
 k_+\le\max\Big(\frac{s^2k}{Q},\ \frac{|d|\varepsilon w}{Q\Lambda},\ \Lambda sk,\ \Lambda Rw\Big)\le c\max(k,w),
\]
using \(s^2/Q=\Lambda s\) and \(|d|\varepsilon/(Q\Lambda)=R\le\Lambda R\).
For \(V_+\), the relative changes of \(q\), of \(r^{i-1}\) and of \(\kappa_i\) are at most \(z\), \(z\) and \(k\), so \(w_+\le\max(k,z)\).
Combining, after two steps all three ratios are at most \(c\max(k,z,w)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:strict}]
\emph{Construction.}
By Lemma~\ref{le:Kcontract} there is a unique fixed point \((\kappa,q,V)\) in \(\mathcal X\), depending analytically on \(y\).
It satisfies \eqref{eq:Kidentity} with \(q=\mu\).
We impose the single scalar condition
\begin{equation}\label{eq:Kscalar}
 \Phi(y):=\kappa(S(1))-d\,r\,(q-1)=0 .
\end{equation}
Assume \eqref{eq:Kscalar} and put \(f=q+q\kappa/(dr)\).
Evaluating \eqref{eq:Kidentity} at \(t=0\) gives \(\kappa(0)=-\kappa(S(1))/q=dr(1-q)/q\), hence \(f(0)=1\).
Also \(f(1)=q\), and \eqref{eq:Kidentity} gives \(f(S)=q+(q/dr)(q\kappa+\kappa(S(1)))=qf\).
Differentiating \eqref{eq:Kidentity} at \(t=0\) gives \(q\kappa'(0)=\kappa'(1)S'(0)=dx\), so the linear coefficient of \(f(rt)\) is \(q\kappa'(0)/d=x\), and its higher coefficients are those of \(V\).
Hence \(f(rt)=1+xt+V=U\), and \(\|U\|\le1\).
Since \(f'(0)=x/r\ne0\), \(f\) is a \(\sigma\)-fixed profile.

On \(|y|\le\eta\) we have \(U(1)=\zeta+y+V(1)\) and \(\zeta^d=1\).
So \(S(1)-1=(1+w)^d-1\) with \(w=(y+V(1))\zeta^{-1}\) and \(|w|\le\eta<\rho_1\).
By the binomial bound, \(S(1)-1=d\zeta^{-1}y+O(\text{norm}<|d|\eta)\).
The expansion \(\kappa(S(1))=(S(1)-1)+\sum_{m\ge2}\kappa^{[m]}(1)(S(1)-1)^m\) adds terms of norm at most \(\Lambda(|d|\eta)^2<|d|\eta\), because \(\Lambda|d|\eta\le\Lambda s<1\).
The term \(d\,r(q-1)\) has norm \(|d|R<|d|\eta\).
Hence \(\Phi(y)=d\zeta^{-1}(y-\psi(y))\) with \(\|\psi\|_\eta<\eta\) on the disc \(|y|\le\eta\).
The map \(y\mapsto\psi(y)\) sends the disc into itself and is a contraction with constant \(\|\psi\|_\eta/\eta<1\).
So \eqref{eq:Kscalar} has exactly one solution with \(|y|\le\eta\).

\emph{Completeness.}
Let \(f\) be a \(\sigma\)-fixed profile with \(s^2<|q|\).
Proposition~\ref{pr:strictnec} gives \(j\) and \(\zeta\), and \(|y|=|x-(\zeta-1)|\le\max(R,\varepsilon)<\eta\).
The triple \(\kappa=(f-q)/f'(1)\), \(q\), \(V=U-1-xt\) lies in \(\mathcal X\): \(\|\kappa\|\le M/H=\Lambda\), \(\|V\|\le M|r|^2=\varepsilon\), and \(q/(dx)=f'(1)/f'(0)\) differs from \(1\) by at most \(c\) by \eqref{eq:diffeq}, because the three factors there differ from their constant terms by at most \(\Lambda s\), \(\varrho\) and \(\Lambda R\).
It is fixed by \eqref{eq:Kupdate} and satisfies \eqref{eq:Kscalar}.
So \(f\) is the profile constructed from \(\zeta\).
For it, the label \(|rf'(0)-(\zeta-1)|=|y|<\rho_1\) holds, and different \(\zeta\) give disjoint labels because distinct roots are at distance at least \(\rho_1\).
The data \(\varrho,|q|,s,\|G\|,|u|\) are those of Proposition~\ref{pr:strictnec}.

\emph{Fields.}
Start the iteration at \(\kappa=t-1\), \(q=dx\), \(V=0\), which lies in \(\mathcal X\), and the scalar contraction at \(y=0\).
Everything stays over \(\Qp(\zeta)\), so the coefficients of \(f\) lie in \(\Qp(\zeta)\).
At the solution, \(q=\kappa'(S(1))\,d\,U(1)^{d-1}U'(1)\) with \(|U(1)\zeta^{-1}-1|\le\max(R,\varepsilon)\), \(|U'(1)/x-1|\le\Lambda R\) and \(|\kappa'(S(1))-1|\le\Lambda|d|R\).
Hence \(|q/d-x\zeta^{-1}|<\rho_1\) and \(|x\zeta^{-1}-(1-\zeta^{-1})|\le\eta<\rho_1\), so
\[
 |q/d-(1-\zeta^{-1})|<\rho_1 .
\]
If \(\tau\in\operatorname{Gal}(\Qp(\zeta)/\Qp)\) fixes \(q\), then \(|\zeta^{-1}-\tau(\zeta)^{-1}|<\rho_1\), so \(\tau(\zeta)=\zeta\).
Thus \(\Qp(q)=\Qp(\zeta)\), and the coefficient field is \(\Qp(\zeta)\) as well.

\emph{Radii.}
Put \(T=\varrho^{-d/(d-1)}\).
For \(1\le l\le T\) the ratio of the \(i\)-th coefficient of \(U-1\) to the linear one on radius \(l\) is at most \(\Lambda(Rl)^{i-1}\).
Now \(\Lambda RT=s|q|^{d-1}T<1\), because \(|q|^{d-1}T=|d|^{d-1}\varrho^{\,d-1-d/(d-1)}\le1\). For \(d=2\) this uses \(|2|\le\rho_1\le\varrho\).
So \(\|S\|_l=\max(1,\varrho l)^d\), and the argument of Theorem~\ref{th:spatial}, with \(\theta\) replaced by \(x\) and \(|a|\) by \(|q|\), gives radius exactly \(T=p^{dh_j/(d-1)}\) with divergence on the boundary.
For \(g\) take \(d\)-th roots.

\emph{Retained levels.}
For \(j=1\), \(s_1=Q_1\), so \(s_1^2<Q_1\).
Theorem~\ref{th:test} shows that the normalized profiles are exactly those of level one.
\end{proof}

\subsection{Powers, and the two examples}\label{su:witness}

\begin{proof}[Proof of Theorem~\ref{th:powers}]
Let \(F\) be a level-one \(\sigma\)-fixed profile of order \(D\), with scale \(\mu\) and inner argument \(r=\sigma\mu^D\).
For \(f=F^m\) and \(q=\mu^m\) we have \(\sigma q^d=\sigma\mu^{md}=r\), so the inner argument is unchanged.
Then \(f(rt)^d=F(rt)^D=S\), \(f(S)=F(S)^m=\mu^mF^m=qf\), \(f(0)=1\), \(f(1)=q\), \(f'(0)=mF'(0)\ne0\), and \(\|f(rt)\|=\|F(rt)\|^m\le1\).
So \(f\) is a \(\sigma\)-fixed profile of order \(d\).
By Theorem~\ref{th:strict} for \(F\), \(\|F\|=|F'(0)|=|F'(1)|=H_0\) and \(\|S-1\|=Q_0\).
Hence \(\|G\|=\|F\|^m/(|m|H_0)=H_0^{m-1}/|m|\) and \(|u|=|F(1)^{m-1}F'(1)/F'(0)|=Q_0^{m-1}\).

The coefficients of \(F\) are recovered from those of \(f\) as the unique formal \(m\)-th root with constant term \(1\).
So the coefficient fields agree, and distinct \(F\) give distinct \(f\).
The map \(S\) is a contraction of the closed unit disc, since \(\|S-1\|<1\), and has a unique fixed point \(\alpha\).
Evaluating \(F(S)=\mu F\) at \(\alpha\) gives \(F(\alpha)=0\).
The zero is simple, because \(F'\) has strictly dominant constant term by Proposition~\ref{pr:strictnec}(2) and so has no zero.
Hence \(f\) has a zero of order exactly \(m\) at \(\alpha\), which distinguishes the families for different \(m\).
The radius statement follows as in Theorem~\ref{th:strict}: \(f\) converges wherever \(F\) does, and the boundary argument applies to \(f(S)=qf\) with \(S\) of reduced degree \(D\) on the limiting circle.
For every \(p\) and \(d\) the choice \(m=p\) gives \(p\mid md\).
\end{proof}

\begin{proof}[Construction of the examples in Theorem~\ref{th:test}]
Take \(p=2\) and \(\sigma=1\).

For the first example, let \(F\) be the level-one fixed profile of order \(D=4\) given by Theorem~\ref{th:strict} with \(\zeta=-1\). It is defined over \(\mathbb Q_2\).
Put \(f=F^2\), of order \(d=2\).
Here \(Q_0=|4|\rho_1=1/8\), so \(|q|=1/64\) and \(s=1/8\), and \(s^2=|q|\).
The inner series is \(f(rt)=F(rt)^2\), and \(F(rt)^2-1=(F(rt)-1)(F(rt)+1)\).
The first factor has Gauss norm \(\rho_1=1/2\), and the second has constant term \(2\) and nonconstant part of norm \(1/2\), so it has Gauss norm \(1/2\).
Hence \(\varrho=1/4<\rho_2\).
By Theorem~\ref{th:powers}, \(H_0=1/(|4|\,8^{-3})=2^{11}\), so \(\|G\|=2^{12}\) and \(|u|=1/8\).

For the second example, take \(d=4\) and the level \(j=2\) of Theorem~\ref{th:strict} with \(\zeta=i\).
Then \(\varrho=\rho_2=2^{-1/2}\), \(|q|=Q_2=2^{-5/2}\) and \(s=s_2=|4|\cdot2\cdot\rho_1=1/4\).
So \(s^2=1/16<|q|\), the level is retained, \(\|G\|=s/|q|=\sqrt2\) and \(|u|=1\).
The coefficient field is \(\mathbb Q_2(i)\).
\end{proof}
\subsection{Extraction of roots}\label{su:extract}

Outside the range \(s^2<|q|\) we use a different mechanism.
Every fixed profile has a zero at the attracting fixed point of its inner map, and removing the multiplicity of that zero reduces the problem to profiles with a simple zero.

\begin{theorem}\label{th:extract}
Let \(f\) be a \(\sigma\)-fixed profile of order \(d\).
The map \(S\) has a unique fixed point \(\alpha\) in the closed unit disc, and \(f(\alpha)=0\).
Let \(m\ge1\) be the multiplicity of this zero and \(D=md\).
Then there is a unique \(F\in1+t\Cp\langle t\rangle\) with \(F^m=f\).
It is a \(\sigma\)-fixed profile of order \(D\), with scale \(\mu=S'(\alpha)\), so that \(q=\mu^m\), and it has the same inner map \(S\) and a simple zero at \(\alpha\).
Its coefficients generate the same field as those of \(f\).
Conversely, for every \(\sigma\)-fixed profile \(F\) of order \(D=md\) with a simple zero at its fixed point, \(F^m\) is a \(\sigma\)-fixed profile of order \(d\).
\end{theorem}

\begin{proof}
By Lemma~\ref{le:weakbasic}, \(\|S-1\|=s<1\), so \(S\) maps the closed unit disc into itself and is Lipschitz with constant \(s\).
It has a unique fixed point \(\alpha\), and \(f(\alpha)=f(S(\alpha))/q\) forces \(f(\alpha)=0\) because \(q\ne1\).
Write \(f(\alpha+w)=c\,w^m(1+O(w))\) with \(c\ne0\).
Comparing leading terms in \(f(S(\alpha+w))=qf(\alpha+w)\) gives \(c\,(S'(\alpha)w)^m=qc\,w^m\), so \(\mu=S'(\alpha)\ne0\) and \(\mu^m=q\).

On a small disc about \(\alpha\) choose an \(m\)-th root \(c^{1/m}\) and set \(W=c^{1/m}(t-\alpha)(1+O(t-\alpha))^{1/m}\), using the binomial series.
Then \(W(S)^m=f(S)=qf=(\mu W)^m\).
The quotient \(W(S)/(\mu W)\) is analytic near \(\alpha\), with value \(1\) at \(\alpha\), and its \(m\)-th power is \(1\).
So it is identically \(1\) and \(W(S)=\mu W\) near \(\alpha\).
For a large integer \(n\) the iterate \(S^n\) maps the closed unit disc into that small disc, and \(\widetilde W=\mu^{-n}W\circ S^n\in\Cp\langle t\rangle\) extends \(W\).
It satisfies \(\widetilde W(S)=\mu\widetilde W\) and \(\widetilde W^m=q^{-n}f(S^n)=f\).
Hence \(\widetilde W(0)\) is an \(m\)-th root of unity \(\omega\), and \(F=\omega^{-1}\widetilde W\) has \(F(0)=1\), \(F^m=f\) and \(F(S)=\mu F\).
Evaluating at \(0\) and using \(S(0)=1\) gives \(F(1)=\mu\).
The inner argument of order \(D\) is \(\sigma\mu^{D}=\sigma q^d=r\).
Moreover \(F(rt)^m=f(rt)=U\), so \(F(rt)^D=S\) and \(\|F(rt)\|=\|U\|^{1/m}\le1\).
Finally \(F'(0)=f'(0)/m\ne0\), and \(F\) has a simple zero at \(\alpha\) because \(f\) has a zero of order \(m\).
A series in \(1+t\Cp[[t]]\) has a unique \(m\)-th root in \(1+t\Cp[[t]]\), whose coefficients lie in the field generated by those of the series.
This proves uniqueness and the statement on fields.
The converse is the computation in the proof of Theorem~\ref{th:powers}.
\end{proof}

\subsection{Returns with a delay}\label{su:delayed}

We now classify the profiles whose extracted root \(F\) has a derivative without zeros on the closed unit disc.
For an order \(D\) with \(p\mid D\) put
\[
 E=v(D),\qquad P=p^E,\qquad \psi(z)=z\prod_{\xi^D=1,\ \xi\ne1}\max(z,|1-\xi|)\quad(0<z<1).
\]
By \eqref{eq:rootproduct}, \(\psi(|y|)=|(1+y)^D-1|\) whenever \(|y|\) differs from every \(|1-\xi|\).
If \(z\) is not one of the radii \(\rho_1,\ldots,\rho_E\) and \(p^l\) roots satisfy \(|1-\xi|<z\), then
\begin{equation}\label{eq:psi}
 \psi(z)=z^{p^l}p^{-(E-l)} .
\end{equation}
For integers \(k\ge0\) and \(1\le j\le E\) put
\[
 n_k=1+P+\cdots+P^k,\qquad L=L_{k,j}=\varphi(p^j)\,n_k,\qquad b_0=p^{-1/L}.
\]

\begin{theorem}\label{th:zerofree}
Let \(f\) be a \(\sigma\)-fixed profile of order \(d\), let \(m\) be the multiplicity of its zero at the fixed point of \(S\), and put \(D=md\).
Suppose that the extracted root \(F\) of Theorem~\ref{th:extract} has no zero of \(F'\) on the closed unit disc.
Then \(p\mid D\), and there are \(k\ge0\) and \(1\le j\le E\) such that \(f\) belongs to the following list.
Conversely every member of the list is such a profile.
For each pair \((k,j)\) the list consists of one Galois orbit of \(L=L_{k,j}\) profiles.
For each of them, with \(x=rF'(0)\) and \(\mu=F(1)\):
\begin{enumerate}
\item \(|x|=b_0=p^{-1/L}\), and \(\Qp(x)=\Qp(\mu)\) is the coefficient field of \(F\) and of \(f\). It is totally ramified of degree \(L\) over \(\Qp\);
\item the scale is \(q=\mu^m\), with \(v(q)=m(E+1/L)\), and its field is \(\Qp(\mu^m)\);
\item \(s=\psi(b_0)\);
\item the Taylor series of \(g(z)=f(z^d)\) has radius \(R_g=b_0^{-m/(D-1)}\), that of \(f\) has radius \(R_g^d\), and both diverge at every point of the boundary circle.
\end{enumerate}
For \(k=0\) and \(m=1\) the list agrees with Theorem~\ref{th:strict} at the retained levels, and it also contains the levels that Theorem~\ref{th:strict} does not retain.
\end{theorem}

The phrase ``with a delay'' refers to the mechanism of the proof.
The orbit \(a_i=S^i(0)\) of the critical value under the inner map has increments \(\Delta_i=a_{i+1}-a_i\).
For \(k=0\) the first increment already meets a circle of roots of unity.
For \(k\ge1\) the increments shrink for \(k\) steps by the dominant binomial term of degree \(P\) before they meet the circle of \(p^j\)-th roots.

\begin{corollary}\label{co:infinite}
For every prime \(p\), every \(d\ge2\) and every sign \(\sigma\) there are infinitely many \(\sigma\)-fixed profiles of order \(d\).
Fix \(m\) with \(p\mid md\), and take \(j=E\) and \(k\ge1\).
These profiles satisfy \(s^2\ge|q|\), their scale valuations \(m(E+1/L)\) are distinct and converge to \(mE\), and the degrees \(L\) of their coefficient fields are unbounded.
If \(p\mid d\) one can take \(m=1\), and then the zero at the fixed point is simple, so none of these profiles is a power as in Theorem~\ref{th:powers}.
\end{corollary}

\begin{proof}
By Theorem~\ref{th:zerofree} the profiles exist and have the stated valuations and degrees.
For \(j=E\) and \(k\ge1\), all \(P\) roots of \(p\)-power order lie strictly within \(b_0\) of \(1\), since \(b_0>\rho_E\), so \(s=\psi(b_0)=b_0^P\) by \eqref{eq:psi}.
Then \(s^2\ge|q|\) means \(2P/L\le m(E+1/L)\).
Since \(n_k\ge1+P\), we have \(L\ge(P-P/p)(P+1)\ge2P-1\), and \(m(E+1/L)\ge1+1/L\ge2P/L\).
\end{proof}

The rest of this subsection proves Theorem~\ref{th:zerofree}.
We work at order \(D\) with the scale \(\mu\) and inner argument \(r=\sigma\mu^D\).
Fix \(0<b_0<1\) and put
\[
 Q_0=|D|b_0,\qquad R_0=Q_0^D,\qquad \gamma=R_0/\rho_1,\qquad c=\max(b_0,\gamma).
\]
Then \(\gamma<1\), since \(R_0\le p^{-D}<\rho_1\).
The scalar \(x\) will range over the circle \(|x|=b_0\).
Choose \(\beta\) algebraic over \(\Qp\) with \(|\beta|=b_0\) and write \(x=\beta z\) with \(|z|=1\).
All parameter calculations take place in the Laurent Tate algebra of the circle: series \(\sum_{n\in\mathbb Z}c_nz^n\) over \(\Qp(\beta)\) with \(c_n\to0\) as \(|n|\to\infty\), with the Gauss norm.
This norm is multiplicative, by reduction to Laurent polynomials over the residue field.
The calculations also specialize to each scalar \(x\).

\subsubsection*{The inner series at a prescribed linear coefficient}

Let \(V\) be divisible by \(t^2\) with \(\|V\|\le b_0\gamma\), and let \(\mu\) satisfy \(|\mu/(Dx)-1|\le c\).
Put \(U_F=1+xt+V\), \(S=U_F^D\), and
\[
 a_i=S^i(0),\qquad A_i=(S^i)'(0),\qquad H_i(t)=\frac{S^i(rt)-a_i}{rA_i},
\]
where superscripts on \(S\) denote iteration.
Since \(\|U_F-1\|=b_0\), the map \(S\) is a contraction of the closed unit disc with constant at most \(b_0\), with a fixed point \(\alpha\).
At every point \(y\) of the disc, \(S'(y)/(Dx)=U_F(y)^{D-1}U_F'(y)/x\) differs from \(1\) by at most \(c\).
So \(|A_i|=Q_0^i\).
For \(\|w\|\le1\) with \(b_0\|w\|<\rho_1\) define \(J(y,w)\) by
\[
 1+J(y,w)=\frac{S(y+w)-S(y)}{S'(y)\,w}
 =\frac{U_F(y+w)-U_F(y)}{U_F'(y)\,w}\cdot\Big(1+\sum_{l=2}^D\frac1D\binom Dl Y^{l-1}\Big),
\]
where \(Y=(U_F(y+w)-U_F(y))/U_F(y)\).
The first factor differs from \(1\) by at most \(\gamma\|w\|\), because the Taylor coefficients of order at least two of \(U_F\) come from \(V\).
In the second factor \(\|Y\|\le b_0\|w\|\) and \(|\binom Dl/D|\le p^{v(l)}\le\rho_1^{-(l-1)}\).
Hence
\begin{equation}\label{eq:Jbound}
 \|J(y,w)\|\le\max(\gamma,b_0/\rho_1)\,\|w\|,\qquad\text{and}\qquad \|J(y,w)\|\le\|w\|/\rho_1\ \text{ if }\|w\|\le R_0 .
\end{equation}
Now \(H_0=t\) and \(H_{i+1}=H_i\,(1+J(a_i,rA_iH_i))\).
By induction each \(H_i\) has norm one and linear coefficient one, and \(\|rA_iH_i\|\le R_0Q_0^i\), so \(\|H_{i+1}-H_i\|\le\gamma Q_0^i\).
Let \(H_\infty\) be the limit. Then \(\|H_\infty-t\|\le\gamma\).
Define
\begin{equation}\label{eq:Vupdate}
 V_+=x\,(H_\infty-t),\qquad \mu_+=S'(\alpha).
\end{equation}

\begin{lemma}\label{le:Vcontract}
The update \eqref{eq:Vupdate} preserves the conditions on \((V,\mu)\), and its square contracts by the factor \(\gamma\) in the norm \(\max(\|\Delta V\|/b_0,|\Delta\mu|/Q_0)\).
\end{lemma}

\begin{proof}
The conditions are preserved by the estimates above.
Let \(u=\|\Delta V\|/b_0\), \(v=|\Delta\mu|/Q_0\) and \(w_*=\max(u,v)\) for two inputs.
Then \(\|\Delta S\|\le b_0u\), so the differences of the \(a_i\) and of \(\alpha\) are at most \(b_0u\).
The differences of \(S'(a_i)/(Dx)\) are at most \(u\), hence \(|\Delta A_i|\le Q_0^iu\), and \(|\Delta r|\le R_0v\).
So the increments \(rA_iH_i\) differ by at most \(R_0Q_0^i\max(w_*,\|\Delta H_i\|)\).
The function \(J\) is Lipschitz in its increment with constant \(1/\rho_1\) on \(\|w\|\le R_0\), and its dependence on \(V\) and on \(y\) costs at most \(\|w\|w_*\).
So the difference of \(J(a_i,rA_iH_i)\) is at most \(\gamma Q_0^i\max(w_*,\|\Delta H_i\|)\).
By induction \(\|\Delta H_i\|\le\gamma w_*\).
Therefore \(\|\Delta V_+\|/b_0\le\gamma w_*\) and \(|\Delta\mu_+|/Q_0\le u\).
After two steps both are at most \(\gamma w_*\).
\end{proof}

Starting from \(V=0\) and \(\mu=Dx\), the iteration converges to the unique fixed point, which depends analytically on \(x\) and is defined over the complete field generated by \(x\).

\subsubsection*{The scalar equation}

At the fixed point put \(\kappa_i(t)=(S^i(t)-a_i)/A_i\).
Since \(S^i\) is Lipschitz with constant \(b_0^i\), eventually \(\|A_i\kappa_i\|\le R_0\), and from then on \(\kappa_{i+1}=\kappa_i(1+J(a_i,A_i\kappa_i))\) with \(\|J\|\le b_0^i/\rho_1\).
So \(\kappa=\lim \kappa_i\) exists in \(\Cp\langle t\rangle\), with \(\kappa(0)=0\), \(\kappa'(0)=1\) and \(\kappa(rt)=rH_\infty\).
Since \(S(0)=1\), we have \(a_{i+1}=S^i(1)\), and
\[
 \kappa_i(S(t))=\kappa_{i+1}(t)\frac{A_{i+1}}{A_i}+\frac{a_{i+1}-a_i}{A_i}=\kappa_{i+1}(t)\,S'(a_i)+\kappa_i(1).
\]
Letting \(i\to\infty\) and using \(S'(a_i)\to S'(\alpha)=\mu\) gives
\begin{equation}\label{eq:Kdelay}
 \kappa(S)=\mu \kappa+\kappa(1).
\end{equation}
Put \(F=1+(x/r)\kappa\).
Then \(F(0)=1\) and \(F(rt)=1+xH_\infty=1+xt+V=U_F\).
By \eqref{eq:Kdelay}, \(F(S)=\mu F\) holds exactly when
\begin{equation}\label{eq:delayscalar}
 \kappa(1)=\frac rx(\mu-1),
\end{equation}
and then \(F(1)=F(S(0))=\mu\).
So every solution \(x\) of \eqref{eq:delayscalar} gives a \(\sigma\)-fixed profile \(F\) of order \(D\) with \(F'(0)=x/r\).
Its derivative has no zero on the closed unit disc.
Indeed \(\kappa'(t)=\lim_i\prod_{l<i}S'(S^l(t))/S'(a_l)\), and each factor differs from \(1\) by at most \(c\) in Gauss norm, so \(\|\kappa'-1\|\le c<1\) and Lemma~\ref{le:units} applies.
In particular the zero of \(F\) at \(\alpha\) is simple.

\begin{lemma}\label{le:necessarydata}
Let \(F\) be a \(\sigma\)-fixed profile of order \(D\) with no zero of \(F'\) on the closed unit disc, and put \(x=rF'(0)\), \(b_0=|x|\).
Then \(p\mid D\), and \(V=F(rt)-1-xt\) and \(\mu=F(1)\) form the fixed point of \eqref{eq:Vupdate} for this \(x\).
\end{lemma}

\begin{proof}
By Lemma~\ref{le:units}, \(F'\) has strictly dominant constant term.
So \(U_F'=rF'(rt)\) has strictly dominant constant term \(x\), \(|S'(y)|=|D||x|=Q_0\) on the closed unit disc, \(|\mu|=|S'(\alpha)|=Q_0\) and \(|r|=R_0\).
Applying \(F\) to the orbit gives \(F(S^i(rt))-F(a_i)=\mu^i(F(rt)-1)\) and \(F'(a_i)A_i=\mu^iF'(0)\).
Dividing, and using that \(|F'(a_i)|\) is constant while the increments tend to zero, gives
\[
 \lim_iH_i=\frac{F(rt)-1}x .
\]
For an increment of norm at most \(R_0\), every Taylor coefficient of \(S\) has norm at most one, so the relative nonlinear error in \(H_{i+1}/H_i\) is at most \(R_0Q_0^i/Q_0\).
Hence \(\|H_\infty-t\|\le R_0/Q_0<1\), and \(U_F-1\) has strictly dominant linear term of norm \(b_0\).

Suppose \(p\nmid D\).
Then for \(|y|,|y'|\le1\), \(|S(y)-S(y')|=b_0|y-y'|\), because \(|(1+Y)^D-1|=|Y|\) for \(|Y|<1\).
So \(|a_{i+1}-a_i|=b_0^i\) and \(|A_i|=Q_0^i=b_0^i\).
Since \(\kappa(1)=\lim(a_{i+1}-a_i)/A_i\) by the computation before \eqref{eq:Kdelay}, \(|\kappa(1)|=1\).
But \(\kappa=(F-1)/F'(0)\), by the same computation with input \(t\), so \(\kappa(1)=(r/x)(\mu-1)\) has norm \(R_0/b_0<1\).
This contradiction shows \(p\mid D\).

For \(p\mid D\), the first factor of \(1+J\) now differs from \(1\) by at most \(\|w\|\), since the higher Taylor coefficients of \(U_F\) are bounded by \(b_0\) and \(|U_F'|=b_0\).
With \eqref{eq:Jbound} this improves the relative error to \(R_0Q_0^i/\rho_1\), so \(\|H_\infty-t\|\le\gamma\) and \(\|V\|\le b_0\gamma\).
Also \(\mu/(Dx)=U_F(\alpha)^{D-1}U_F'(\alpha)/x\) differs from \(1\) by at most \(c\).
So \((V,\mu)\) satisfies the conditions of Lemma~\ref{le:Vcontract}, and it is fixed by \eqref{eq:Vupdate}.
By uniqueness it is the fixed point.
\end{proof}

\subsubsection*{The increments and the first tie}

Let \(\Delta_i=a_{i+1}-a_i\), so \(\Delta_0=1\) and \(\kappa(1)=\lim\Delta_i/A_i\).
Put \(Y_i=(U_F(a_{i+1})-U_F(a_i))/U_F(a_i)\).
Then \(Y_i=x\Delta_i(1+e_i)\) with \(|e_i|\le c<1\), and
\begin{equation}\label{eq:deltarec}
 \Delta_{i+1}=U_F(a_i)^D\big((1+Y_i)^D-1\big)=U_F(a_i)^D\prod_{\xi^D=1}\big(Y_i-(\xi-1)\big).
\end{equation}
We say that a \emph{tie} occurs at step \(i\) if \(|Y_i|\in\{\rho_1,\ldots,\rho_E\}\).
If there is no tie at step \(i\), then \(|\Delta_{i+1}|=\psi(|Y_i|)=\psi(b_0|\Delta_i|)\ge|D|\,b_0|\Delta_i|\).

\begin{lemma}\label{le:tie}
Let \(F\) be as in Lemma~\ref{le:necessarydata}.
Then a tie occurs.
If the first tie is at step \(k\) with \(|Y_k|=\rho_j\), then \(b_0=p^{-1/L_{k,j}}\).
\end{lemma}

\begin{proof}
If no tie ever occurs, then \(|\Delta_i|/|A_i|\) is nondecreasing, since \(|A_{i+1}|=|D|b_0|A_i|\), so \(|\kappa(1)|\ge1\).
This contradicts \(|\kappa(1)|=R_0/b_0<1\).
Let \(k\) be the first tie and \(z_i=|Y_i|=b_0|\Delta_i|\).
For \(i<k\), by \eqref{eq:psi}, \(z_{i+1}=b_0\psi(z_i)=b_0z_i^{P_i}p^{-(E-\log_pP_i)}\), where \(P_i\le P\) is the number of \(D\)-th roots of unity \(\xi\) with \(|1-\xi|<z_i\).
Writing \(z_i=b_0^{n_i'}p^{-c_i}\), we get \(n_0'=1\), \(c_0=0\), \(n_{i+1}'=1+P_in_i'\) and \(c_{i+1}=E-\log_pP_i+P_ic_i\).
The \(c_i\) are nonnegative integers.
At the tie, \(b_0^{n_k'}p^{-c_k}=\rho_j=p^{-h_j}\), and \(b_0<1\) gives \(c_k<h_j\le1\), so \(c_k=0\).
Since both terms in the recursion for \(c_{i+1}\) are nonnegative, \(c_k=0\) forces \(P_{k-1}=P\) and \(c_{k-1}=0\), and inductively \(P_i=P\) for all \(i<k\).
Hence \(n_k'=n_k\) and \(b_0^{n_k}=p^{-h_j}\), that is \(b_0=p^{-1/L_{k,j}}\).
\end{proof}

\subsubsection*{Counting the solutions on a circle}

\begin{lemma}\label{le:laurentcount}
Let \(\Phi\) be a Laurent Tate series on the circle \(|z|=1\) over a complete field \(L'\subset\Cp\), with \(\|\Phi\|=1\), whose reduction has lowest exponent \(n_-\) and highest exponent \(n_+\).
Then \(\Phi\) has exactly \(n_+-n_-\) zeros on the circle, counted with multiplicity, and they are algebraic over \(L'\).
\end{lemma}

\begin{proof}
Multiplying by \(z^{-n_-}\) and a scalar, we may assume the reduction is a polynomial of degree \(n=n_+-n_-\) with nonzero constant term.
Lift it to a monic polynomial \(P_0\) over \(\mathcal O_{L'}\) whose constant term \(c_0\) is a unit.
Every Laurent Tate series \(\Psi\) can be written \(\Psi=YP_0+W\) with \(W\) a polynomial of degree less than \(n\) and \(\|Y\|,\|W\|\le\|\Psi\|\).
For \(z^l\) with \(l\ge0\) this is Euclidean division by the monic \(P_0\).
For \(l<0\), the identity \(z^{-1}=c_0^{-1}z^{-1}P_0-c_0^{-1}(P_0-c_0)/z\) expresses \(z^{-1}\) as a multiple of \(P_0\) plus a polynomial of degree less than \(n\), with integral coefficients, and induction treats all \(z^l\).
Summing by convergence gives the division for \(\Psi\).
Now \(\Phi-P_0\) has norm \(\nu<1\).
Solve \(\Phi=(1+Y)(P_0+W)\) by letting \((Y,W)\) be the quotient and remainder of \(\Phi-P_0-YW\).
On the ball of radius \(\nu\) this map is a contraction with constant \(\nu\).
The factor \(1+Y\) is a unit, and \(P_0+W\) is a monic polynomial of degree \(n\) with integral coefficients and unit constant term.
So all its \(n\) roots have absolute value one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:zerofree}]
\emph{Necessity.}
By Theorem~\ref{th:extract}, \(f=F^m\) with \(F\) of order \(D\).
By Lemmas~\ref{le:necessarydata} and~\ref{le:tie}, \(p\mid D\), the pair \((V,\mu)\) of \(F\) is the fixed point of \eqref{eq:Vupdate}, \(x\) solves \eqref{eq:delayscalar}, and \(|x|=p^{-1/L_{k,j}}\) for some \(k,j\).

\emph{The residual on the circle.}
Fix \(k\), \(j\) and \(b_0=p^{-1/L}\), and run the construction over the Laurent Tate algebra of \(|x|=b_0\).
We claim that \(\Phi=\kappa(1)-(r/x)(\mu-1)\) has normalized reduction of width exactly \(L\).
Put \(z_i=b_0^{n_i}\).
For \(i<k\) we have \(z_i>\rho_E\): indeed \(n_k\ge Pn_i\) and \(\varphi(p^E)<P\le\varphi(p^j)\,n_k/n_i\), so \(n_i/L<1/\varphi(p^E)\).
And \(z_k=p^{-n_k/L}=\rho_j\).
For \(i<k\), every factor of \eqref{eq:deltarec} with \(\xi\) of \(p\)-power order reduces to a multiple of the reduction of \(Y_i\), and the other factors reduce to nonzero constants.
By induction \(Y_i\) has a dominant monomial, a constant times \(x^{n_i}\), of norm \(z_i\), and \(\Delta_{i+1}\) has a dominant monomial, a constant times \(x^{Pn_i}\).
At step \(k\) the factors with \(|\xi-1|<\rho_j\), which number \(p^{j-1}\), reduce to multiples of \(z^{n_k}\).
The \(\varphi(p^j)\) factors with \(\xi\) of order \(p^j\) reduce to binomials \(\nu z^{n_k}-\overline c_\xi\) with \(\overline c_\xi\ne0\).
The other factors reduce to constants, and \(U_F(a_k)^D\) reduces to \(1\).
So \(\Delta_{k+1}\) has reduction with lowest exponent \(n_kp^{j-1}\) and highest exponent \(n_kp^j\), a width of \(L\), and norm \(\psi(\rho_j)\).
After the tie, \(b_0\|\Delta_i\|\le b_0\psi(\rho_j)\le p^{-1-h}<\rho_1\) and the norms decrease.
By \eqref{eq:Jbound} the ratios \(\Delta_{i+1}/(S'(a_i)\Delta_i)=1+J(a_i,\Delta_i)\) reduce to \(1\) for \(i>k\).
Also \(A_{k+1}/(Dx)^{k+1}\) reduces to \(1\).
Hence \(\kappa(1)=\lim\Delta_i/A_i\) has the same reduction as \(\Delta_{k+1}/A_{k+1}\), of width \(L\) and norm \(\psi(\rho_j)/Q_0^{k+1}\).
Since \(\psi(\rho_j)\ge|D|\rho_j\) and \(Q_0\le1\), this norm is at least \(\rho_j/b_0>R_0/b_0=\|(r/x)(\mu-1)\|\).
So \(\Phi\) has the same reduction as \(\kappa(1)\).

\emph{Count and fields.}
By Lemma~\ref{le:laurentcount}, \eqref{eq:delayscalar} has exactly \(L\) solutions on the circle, counted with multiplicity, all algebraic.
The construction commutes with continuous automorphisms of \(\Cp\), by uniqueness, so the solutions form a union of Galois orbits.
Each solution has \(v(x)=1/L\), so \(\Qp(x)\) has ramification index at least \(L\) and at least \(L\) distinct conjugates on the circle.
The count forces a single orbit of \(L\) simple solutions, with \(\Qp(x)\) totally ramified of degree \(L\).
The coefficients of \(F\) lie in \(\Qp(x)\), and \(x=rF'(0)\) is recovered from them and from \(\mu=F(1)\).
Since \(v(\mu)=E+1/L\), also \(\Qp(\mu)=\Qp(x)\).
By Theorem~\ref{th:extract}, \(f=F^m\) has the same coefficient field, and its scale is \(q=\mu^m\).

\emph{Sufficiency and the remaining data.}
Each solution gives a profile \(F\) with zero-free derivative and a simple zero at \(\alpha\), and \(f=F^m\) is a \(\sigma\)-fixed profile of order \(d\) by Theorem~\ref{th:extract}.
The multiplicity of its zero at \(\alpha\) is \(m\), so its extracted root is \(F\).
Since \(\|U_F-1\|=b_0\) and \(U_F-1\) has zero constant term, \(s=\|S-1\|=\psi(b_0)\) by \eqref{eq:rootproduct} applied to Gauss norms.
For the radius put \(T_0=b_0^{-D/(D-1)}\).
Then \(R_0T_0=|D|^Db_0^{D-D/(D-1)}<\rho_1\).
We show by induction on \(i\) that \(\|H_i\|_l=l\) for \(1\le l\le T_0\).
This holds for \(H_0=t\).
If \(\|H_i\|_l=l\), the increment \(w=rA_iH_i\) has \(\|w\|_l=R_0Q_0^il<\rho_1\) and \(b_0\|w\|_l\le b_0R_0lQ_0^i<\rho_1\).
So \(J(a_i,w)\) is defined on radius \(l\), and the estimates leading to \eqref{eq:Jbound} give \(\|J(a_i,w)\|_l<1\).
The multiplier \(1+J(a_i,w)\) therefore has norm one and reduces to \(1\), and multiplicativity of \(\|\cdot\|_l\) gives \(\|H_{i+1}\|_l=\|H_i\|_l=l\).
Passing to the limit, \(\|F(rt)-1\|_l=|x|\,l\), that is, \(\|U_F-1\|_l=b_0l\).
The argument of Theorem~\ref{th:spatial}, with \(S\) of reduced degree \(D\), shows that \(F\), and hence \(f\), has radius exactly \(T_0\) in \(t\), with divergence on the boundary.
In the spatial variable this is \(T_0^{1/d}=b_0^{-m/(D-1)}\).

\emph{The case \(k=0\).}
Then \(L=\varphi(p^j)\) and \(b_0=\rho_j\).
For \(m=1\) and retained \(j\) the profiles of Theorem~\ref{th:strict} have zero-free derivative and \(\varrho=\rho_j\), so by uniqueness of the orbit they are the profiles of the list.
\end{proof}

\begin{example}\label{ex:cubic}
Take \(p=d=2\), \(m=1\), so \(D=2\), \(E=1\) and \(P=2\).
For \(k=1\), \(j=1\) we get \(L=3\) and \(b_0=2^{-1/3}\): one orbit of three profiles, with \(v_2(q)=4/3\), \(s=2^{-2/3}\) and \(R_g=2^{1/3}\).
Here \(s^2=|q|\).
For \(k=2\), \(j=1\) we get \(L=7\) and \(b_0=2^{-1/7}\): one orbit of seven profiles, with \(v_2(q)=8/7\), \(s=2^{-2/7}\) and \(R_g=2^{1/7}\).
Here \(s^2>|q|\).
In both cases the coefficient field is conjugate to \(\mathbb Q_2(2^{1/L})\).
Indeed \(x^L/2\) is a unit of the totally ramified field \(\mathbb Q_2(x)\), whose residue field is \(\mathbb F_2\), so it has residue \(1\) and, \(L\) being odd, an \(L\)-th root there by Hensel's lemma.
These profiles have simple zeros at their fixed points.
The cubic orbit and the square in Theorem~\ref{th:test} both lie on \(s^2=|q|\), with multiplicities one and two.
\end{example}

\begin{remark}\label{re:outsidescope}
Theorem~\ref{th:zerofree} covers every fixed profile whose extracted root has zero-free derivative, whatever the relation between \(s^2\) and \(|q|\).
Fixed profiles whose extracted derivative vanishes somewhere on the closed unit disc exist for every \(p\), \(d\), \(\sigma\) and every multiplicity \(m\ge1\) (Corollary~\ref{co:countable}).
Section~\ref{se:rows} classifies them together with the profiles of Theorem~\ref{th:zerofree}.
In that classification the profiles of Theorem~\ref{th:zerofree} are those with an empty list of cyclic critical points.
\end{remark}
\subsection{Finite determination and residue tables}\label{su:tables}

Theorems~\ref{th:strict} and~\ref{th:zerofree} give closed formulas in two sectors.
This subsection proves that every \(\sigma\)-fixed profile is determined by finitely many of its coefficients, computes its radius of convergence from its coefficients, and defines finite residue tables that approximate the profiles with prescribed norm data.
Section~\ref{se:rows} uses these tools to decide every table.

A \emph{row} is a tuple \(\nu=(Q,\varrho,s,M,J,T)\) of positive rational powers of \(p\) with \(Q,\varrho,s<1\), \(s^2\ge Q\), \(1<T\le Q^{-d}\) and \(J\le M\).
A \(\sigma\)-fixed profile \(f=1+\sum_{i\ge1}c_it^i\) has \emph{data} \(\nu\) if \(|q|=Q\), \(\|U-1\|=\varrho\), \(\|S-1\|=s\), \(\|f\|=M\), \(|f'(0)|=J\), and the Taylor series of \(f\) has radius of convergence \(T\).
Put \(R=Q^d=|r|\).
The condition \(s^2\ge Q\) only separates the rows from the range of Theorem~\ref{th:strict}.
Every statement and proof below applies verbatim to six-coordinate data without that condition.

\begin{theorem}\label{th:tables}
Fix \(p\), \(d\) and \(\sigma\).
\begin{enumerate}
\item For every \(\sigma\)-fixed profile, the radius of convergence of \(f\) is the unique \(T\) in \((1,R^{-1}]\) with \(\max_{i\ge1}|c_i|(RT)^i=T^{1/d}\).
It is a rational power of \(p\), the series diverges at every point of \(|t|=T\), and \(g(z)=f(z^d)\) has radius \(T^{1/d}\).
\item For every row \(\nu\) there is an explicit \(n=n(\nu)\) such that a profile with data \(\nu\) is determined by its prefix \(y=(q,c_1,\ldots,c_n)\).
Its coefficient field is the closed field generated over \(\Qp\) by the coordinates of \(y\).
\item For every finite extension \(K'\subset\Cp\) of \(\Qp\) and every \(\ell\ge1\) there is a decreasing sequence of finite sets of balls of radius \(p^{-\ell}\) in \(K'^{n+1}\), each obtained by finitely many exact computations in \(K'\), whose eventual value \(\mathcal E_\ell(K',\nu)\) is the set of these balls that contain the prefix of a profile with data \(\nu\) and coefficients in \(K'\).
\end{enumerate}
\end{theorem}

The sets in (3) are defined explicitly below.
By Theorem~\ref{th:rows} and Corollary~\ref{co:countable}, every coefficient field is a finite extension of \(\Qp\), so a profile with data \(\nu\) exists over \(\Cp\) if and only if \(\mathcal E_1(K',\nu)\ne\emptyset\) for some finite \(K'\).
By Theorem~\ref{th:rowdecide}, every row contains finitely many profiles, every set \(\mathcal E_\ell(K',\nu)\) is computable, and the stage at which the decreasing sequence in (3) reaches it can be recognized.

\subsubsection*{The radius and the coefficient bounds}

\begin{proof}[Proof of Theorem~\ref{th:tables}(1)]
The coefficients of \(U\) are \(c_ir^i\), so \(\|U-1\|_l=\max_{i\ge1}|c_i|(Rl)^i\) for \(l\le R^{-1}\).
Each term divided by \(l^{1/d}\) increases strictly with \(l\), so \(\phi(l)=\|U-1\|_l\,l^{-1/d}\) is strictly increasing, and it is continuous because \(|c_i|(Rl)^i\le|c_i|\to0\).
Now \(\phi(1)=\varrho<1\).
At \(l=R^{-1}\), \(\|U-1\|_l=\max_{i\ge1}|c_i|=\|f\|\ge H\ge Q^{-1}=R^{-1/d}\), using Lemma~\ref{le:weakbasic} and \(|d|Q^{d-2}\le1\).
So there is a unique crossing \(T\), and a monomial attaining the maximum at \(T\) gives \(T^{i-1/d}=|c_i|^{-1}R^{-i}\), so \(T\) is a rational power of \(p\).
For \(1<l<T\), \(\|U-1\|_l<l^{1/d}\), and since \(\|S\|_l=\max(1,\|U-1\|_l)^d\), we get \(\|S\|_l<l\).
Put \(m(l)=\|S\|_l\).
The sequence \(l_0=l\), \(l_{i+1}=m(l_i)\) decreases, and it reaches \(1\) after finitely many steps: otherwise it would converge to a point \(l^*\ge1\) with \(m(l^*)=l^*\), which is impossible for \(l^*>1\), while \(m=1\) near \(l=1\) because \(\varrho<1\).
Since \(f=q^{-1}f\circ S\) and \(f\) converges on the closed unit disc, reversing the chain shows that \(f\) converges on the closed disc of radius \(l\).
At \(T\), \(\|U-1\|_T=T^{1/d}>1\), so the normalized reduction of \(S\) on radius \(T\) is nonconstant and \(\|S\|_T=T\).
If \(f\) converged on the closed disc of radius \(T\), Lemma~\ref{le:compose}(2) after rescaling would give \(\|f\circ S\|_T=\|f\|_T\), while \(\|qf\|_T=Q\|f\|_T\).
Convergence at one point of the circle implies convergence on the closed disc.
\end{proof}

Fix a row \(\nu\), and choose a rational power \(l>1\) of \(p\) with \(Rl<1\) and
\[
 b_*=\sup_{i\ge1}\min(\varrho,MR^i)\,l^i<1 ;
\]
such an \(l\) exists because the supremum tends to \(\varrho\) as \(l\to1\).
Put \(\widehat M=M/Q\), and let \(n\ge1\) be least with
\begin{equation}\label{eq:nchoice}
 \widehat Ml^{-n-1}<\min(1,\varrho,s),\qquad Q^{-1}\max(l^{-n-1},MR^{n+1})<1 .
\end{equation}

\begin{lemma}\label{le:coeffbound}
A profile with data \(\nu\) satisfies \(|c_i|\le\min(M,\widehat Ml^{-i})\) and \(|c_i|R^i\le\varrho\) for all \(i\ge1\).
\end{lemma}

\begin{proof}
The bounds \(|c_i|\le M\) and \(|c_ir^i|\le\varrho\) are the definitions.
They give \(\|U-1\|_l\le b_*<1\), so \(\|S\|_l\le1\), and \(f=q^{-1}f\circ S\) gives \(\|f\|_l\le M/Q\).
\end{proof}

The \emph{prefix tests} on \(y=(q,c_1,\ldots,c_n)\) are: \(|q|=Q\); \(\max_{i\le n}|c_i|R^i=\varrho\); \(\|(1+\sum_{i\le n}c_ir^it^i)^d-1\|=s\); \(\max(1,\max_{i\le n}|c_i|)=M\); \(|c_1|=J\); and \(\max_{i\le n}|c_i|(RT)^i=T^{1/d}\).
If the remaining coefficients satisfy \(|c_i|\le\widehat Ml^{-i}\), then by \eqref{eq:nchoice} each omitted term is smaller than the corresponding threshold \(\varrho\), \(s\), \(1\le M\) or \(1<T^{1/d}\), so the prefix tests compute the data of the whole series, and by part (1) the radius.
Each prefix test is a norm equality with a positive value, so it is closed and locally constant.

\subsubsection*{The tail and finite determination}

For \(y\) in the box \(|q|=Q\), \(|c_i|\le\min(M,\widehat Ml^{-i})\), \(i\le n\), passing the prefix tests, and for a tail \(W=\sum_{i>n}c_it^i\) with \(\|W\|_l\le\widehat M\), put \(f=1+\sum_{i\le n}c_it^i+W\) and
\[
 \Theta_y(W)=\text{the part of degree }>n\text{ of }q^{-1}f(S),\qquad U=f(rt),\ S=U^d .
\]

\begin{lemma}\label{le:tail}
\(\Theta_y\) maps the ball \(\|W\|_l\le\widehat M\) into itself and is a contraction with constant \(Q^{-1}\max(l^{-n-1},MR^{n+1})\).
For the prefix of a profile with data \(\nu\), the fixed point is its tail.
The same holds for \(y\) varying in a closed polydisc on which the prefix tests are constant and the variation of \(q\) is less than \(Q\), with the Gauss norm of the Tate algebra of the polydisc; the fixed point then depends analytically on \(y\).
\end{lemma}

\begin{proof}
On radius \(l\), the prefix part of \(U-1\) has norm at most \(b_*\) and the tail part at most \(\widehat MR^{n+1}<1\) by \eqref{eq:nchoice}, so \(\|S\|_l\le1\) and \(\|q^{-1}f(S)\|_l\le M/Q=\widehat M\), since the tail has unit Gauss norm less than \(1\le M\).
For two tails, \(q^{-1}(f_1(S_1)-f_2(S_2))=q^{-1}\big((\Delta W)(S_1)+f_2(S_1)-f_2(S_2)\big)\).
The first term has radius-\(l\) norm at most \(\|\Delta W\|\le l^{-n-1}\|\Delta W\|_l\), because \(\Delta W\) has degrees above \(n\).
The second has radius-\(l\) norm at most \(M\|S_1-S_2\|_l\le M\|U_1-U_2\|_l\le MR^{n+1}\|\Delta W\|_l\).
Projection to degrees above \(n\) does not increase the norm.
A profile satisfies \(f=q^{-1}f(S)\), and its tail lies in the ball by Lemma~\ref{le:coeffbound}.
On a polydisc as described, \(q^{-1}\) is a geometric series and the same estimates hold in the multiplicative Gauss norm of the parameter algebra.
\end{proof}

For such \(y\) let \(f_y\) be the series with prefix \(y\) and tail the fixed point, and define
\[
 \Psi_i(y)=[t^i]\big(f_y(S_y)-qf_y\big),\qquad 0\le i\le n .
\]
Then \(f_y(S_y)-qf_y\) has no terms of degree above \(n\), and \(\Psi_0(y)=f_y(1)-q\), since \(S_y(0)=1\) and \(f_y(0)=1\).
So \(y\) is the prefix of a profile with data \(\nu\) if and only if it passes the prefix tests and \(\Psi(y)=0\).
In particular the equation \(\Psi_0=0\) is the condition \(f(1)=q\) that ties the scale coordinate to the series.

\begin{proof}[Proof of Theorem~\ref{th:tables}(2)]
By Lemma~\ref{le:tail}, \(f\) is determined by \(y\), and its coefficients lie in every complete field containing \(\Qp\) and the coordinates of \(y\), since the contraction can be run there.
Conversely the coordinates of \(y\) are coefficients of \(f\), and \(q=f(1)\).
So the coefficient field is the closed field generated by \(y\) over \(\Qp\).
\end{proof}

\subsubsection*{The finite tables}

Fix a finite \(K'\).
For an integer \(u\ge1\), fix in each ball of radius \(p^{-u}\) of the disc \(\{c\in K':|c|\le M\}\) a representative of least absolute value, taking \(0\) in the ball of \(0\); call the finite set of representatives \(\mathcal R_u\).
For \(a\ge1\) let \(j(a)\ge n\) be least with \(M^2\widehat Ml^{-j(a)-1}\le p^{-a}\), and \(u(a)\ge a\) least with \(M^2p^{-u(a)}<\min(p^{-a},Q,\varrho,s,J,1)\).
Let \(\Gamma_a\) be the finite set of tuples \((q,c_1,\ldots,c_{j(a)})\in\mathcal R_{u(a)}^{1+j(a)}\) with \(|q|=Q\), \(|c_i|\le\min(M,\widehat Ml^{-i})\), whose first \(n+1\) entries pass the prefix tests, and with
\begin{equation}\label{eq:stagea}
 \big\|A\big(A(\sigma q^dt)^d\big)-qA\big\|\le p^{-a},\qquad A=1+\sum_{i\le j(a)}c_it^i .
\end{equation}
The constant coefficient of the series in \eqref{eq:stagea} is \(A(1)-q\), because \(A(0)=1\) and the inner series has constant term \(1\); so the test imposes the scale relation together with the coefficients of the functional equation.
For \(\ell\le a\) let \(L_{\ell,a}\) be the set of balls of radius \(p^{-\ell}\) in \(K'^{n+1}\) that contain \((q,c_1,\ldots,c_n)\) for some element of \(\Gamma_a\).
The sets \(\bigcap_{\ell\le a'\le a}L_{\ell,a'}\) form a decreasing sequence of finite sets, each computed by finitely many exact operations in \(K'\), and we let \(\mathcal E_\ell(K',\nu)\) be their eventual value.

\begin{lemma}\label{le:perturb}
Let \((q,A)\) and \((q',A')\) have \(|q|=|q'|=Q\), \(\|A\|,\|A'\|\le M\), integral inner series \(A(\sigma q^dt)\), \(A'(\sigma q'^dt)\), and \(|q-q'|,\|A-A'\|\le\epsilon\le1\).
Then the residuals in \eqref{eq:stagea} differ by at most \(M^2\epsilon\).
\end{lemma}

\begin{proof}
The inner arguments satisfy \(|\sigma q^d-\sigma q'^d|\le\epsilon\), so the coefficients \(c_ir^i\) change by at most \(M\epsilon\).
Taking \(d\)-th powers of integral series does not increase differences.
The outer composition changes by at most \(\max(\|A-A'\|,\ M\cdot M\epsilon)\), and \(qA\) by at most \(M\epsilon\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:tables}(3)]
Let \(f\) be a profile with data \(\nu\) and coefficients in \(K'\), and let \(B\) be the ball of radius \(p^{-\ell}\) containing its prefix.
For \(a\ge\ell\), truncate \(f\) at degree \(j(a)\) and replace \(q\) and each coefficient by its representative in \(\mathcal R_{u(a)}\).
Truncation changes the series by at most \(\widehat Ml^{-j(a)-1}\) and rounding by at most \(p^{-u(a)}\), and neither increases absolute values.
By Lemma~\ref{le:perturb} the residual is at most \(\max(M^2\widehat Ml^{-j(a)-1},M^2p^{-u(a)})\le p^{-a}\).
The prefix tests survive because all changes of the relevant quantities are below \(Q,\varrho,s,J\) and \(1\).
The rounded prefix lies in \(B\).
So \(B\in L_{\ell,a}\) for every \(a\ge\ell\), and \(B\in\mathcal E_\ell(K',\nu)\).

Conversely let \(B\in\mathcal E_\ell(K',\nu)\).
For each \(a\ge\ell\) choose an element of \(\Gamma_a\) with prefix in \(B\), and extend it by zero coefficients.
All these series satisfy \(|c_i|\le\widehat Ml^{-i}\), and their coordinates lie in a compact box of \(K'\).
A diagonal subsequence converges coefficientwise, hence in the Gauss norm because of the uniform bound on the tails, and its scales converge.
By Lemma~\ref{le:perturb} the limit has residual zero.
The prefix tests and the coefficient bounds are closed conditions, so the limit is a profile with data \(\nu\), with coefficients in \(K'\) and prefix in \(B\).
\end{proof}

\subsubsection*{A lemma on local analytic graphs}

The following standalone lemma, which does not depend on the classification of Section~\ref{se:rows}, concerns arbitrary analytic equations on a polydisc and an arbitrary subset of their common zeros.

\begin{lemma}\label{le:graph}
Let \(K'\) be a finite extension of \(\Qp\), let \(P\) be a closed polydisc in \(\Cp^{n+1}\) with center and radius in \(K'\), and let \(\Psi_0,\ldots,\Psi_n\) be analytic over \(K'\) on \(P\).
Let \(X\) be a nonempty subset of the common zeros of the \(\Psi_i\) in \(P\), and \(I\) the ideal of functions analytic over \(K'\) on \(P\) that vanish on \(X\).
Let \(r_0\) be the largest rank of the gradients of elements of \(I\) at points of \(X\), attained at \(x_0\in X\), and let \(F\) be a complete field containing \(K'\) and the coordinates of \(x_0\).
Then there are a finite extension \(K''\subset F\) of \(K'\), a splitting of the coordinates into \(r_0\) dependent coordinates \(z\) and \(n+1-r_0\) free coordinates \(w\), a closed ball \(B_w\) with center and radius in \(K''\) containing \(w(x_0)\), and a map \(\varphi\) analytic over \(K''\) on \(B_w\), such that the graph \(\Gamma=\{(\varphi(w),w)\}\) contains \(x_0\), lies in \(P\), and consists of common zeros of the \(\Psi_i\).
If \(r_0=n+1\), then \(\Gamma=\{x_0\}\) and \(x_0\) has coordinates in \(K''\).
If \(x_0\) has coordinates in \(K'\), one can take \(K''=K'\).
\end{lemma}

\begin{proof}
Choose \(\chi_1,\ldots,\chi_{r_0}\in I\) whose gradients at \(x_0\) are independent, and coordinates \(z\) for which the minor \(\det(\partial \chi/\partial z)\) is nonzero at \(x_0\).
Let \(\chi_z=\partial \chi/\partial z\), and let \(\kappa\) be the operator norm of \(\chi_z(x_0)^{-1}\) for the maximum norm on coordinates.
We first fix the radius and then the algebraic center.
Expand \(\chi\) about \(x_0\).
On the closed polydisc \(P_\eta\) of radius \(\eta\) about \(x_0\), the terms of order at least two give \(\chi(z,w)-\chi(z',w)=\chi_z(x_0)(z-z')+E\) with \(\|E\|\le\epsilon(\eta)\|z-z'\|\), and also \(\|\chi_z(x)-\chi_z(x_0)\|\le\epsilon(\eta)\) for \(x\in P_\eta\), where \(\epsilon(\eta)\to0\) as \(\eta\to0\).
Fix \(\eta\in|K'^\times|\) so small that \(P_\eta\subset P\) and \(\gamma_0=\kappa\,\epsilon(\eta)<1\).
Then the derivative variation \(\chi_z(x)-\chi_z(x_0)\) stays strictly below the inverse-matrix bound \(\kappa^{-1}\) on all of \(P_\eta\).
So \(\chi_z(x)\) is invertible for every \(x\in P_\eta\), with \(\|\chi_z(x)^{-1}\|=\kappa\), by the geometric series.
Let \(\kappa_1\) be a Lipschitz constant of \(\chi\) on \(P_\eta\), and fix \(\delta\in|K'^\times|\) with \(\delta\le\eta\) and \(\kappa\kappa_1\delta\le\eta\).
Algebraic elements are dense in \(F\) by the theorem of Ax \cite[Theorem, p.~417]{Ax}, as recalled below.
So there is a point \(c\) with coordinates algebraic and in \(F\) and \(\|c-x_0\|\le\delta\).
Put \(K''=K'(c)\), or \(c=x_0\) and \(K''=K'\) if \(x_0\) is \(K'\)-rational.
Let \(B_w\) be the closed ball of radius \(\delta\) about \(w(c)\), which contains \(w(x_0)\), and consider \(\Phi_w(z)=z-\chi_z(c)^{-1}\chi(z,w)\) on the ball \(\|z-z(c)\|\le\eta\).
This ball is the ball of radius \(\eta\) about \(z(x_0)\).
For \(w\in B_w\) and \(z,z'\) in it,
\[
 \Phi_w(z)-\Phi_w(z')=\chi_z(c)^{-1}\big(\chi_z(c)-\chi_z(x_0)\big)(z-z')-\chi_z(c)^{-1}E,
\]
which has norm at most \(\gamma_0\|z-z'\|\).
Also \(\|\Phi_w(z(x_0))-z(x_0)\|=\|\chi_z(c)^{-1}(\chi(z(x_0),w)-\chi(x_0))\|\le\kappa\kappa_1\delta\le\eta\), because \(\chi(x_0)=0\).
So \(\Phi_w\) maps the \(\eta\)-ball into itself and contracts it by \(\gamma_0\), for every \(w\in B_w\).
The fixed point \(\varphi(w)\) is analytic over \(K''\) on \(B_w\), by the same contraction, with the same constant \(\gamma_0\), in the Tate algebra of \(B_w\).
Since \(x_0\) is a zero of \(\chi\) with \(\|z(x_0)-z(c)\|\le\eta\) and \(w(x_0)\in B_w\), we have \(z(x_0)=\varphi(w(x_0))\).
If \(r_0=n+1\) there are no free coordinates, and \(x_0\) is the limit of the iteration of \(\Phi\) started at \(c\), which takes place over \(K''\).

Let \(g\in I\).
For a free coordinate \(w_i\), the bordered determinant
\[
 D_i(g)=\det\begin{pmatrix}\chi_z&\partial \chi/\partial w_i\\ \partial g/\partial z&\partial g/\partial w_i\end{pmatrix}
\]
is a minor of size \(r_0+1\) of the Jacobian of elements of \(I\), so it vanishes on \(X\) by the maximality of \(r_0\), and \(D_i(g)\in I\).
Differentiating \(\chi(\varphi(w),w)=0\) gives \(\partial\varphi/\partial w_i=-\chi_z^{-1}\partial \chi/\partial w_i\), so on \(\Gamma\)
\[
 \frac\partial{\partial w_i}\big(g(\varphi(w),w)\big)=\frac{D_i(g)(\varphi(w),w)}{\det \chi_z(\varphi(w),w)} .
\]
By induction, every derivative of \(g|_\Gamma\) is a finite sum of analytic functions times restrictions of elements of \(I\), all of which vanish at \(x_0\).
In characteristic zero the Taylor coefficients of \(g|_\Gamma\) at \(w(x_0)\) are these derivatives divided by factorials, so \(g|_\Gamma\) vanishes near \(w(x_0)\), and on all of \(B_w\), since an analytic function on a closed ball has a convergent expansion about each of its points.
This applies to \(g=\Psi_i\in I\).
For \(r_0=0\) the same argument uses \(\partial g/\partial w_i\in I\) directly.
\end{proof}

The density of the algebraic elements used in the proof is the following standard consequence of Ax's theorem.
For a complete subfield \(F\subset\mathbb C_p\) containing \(\mathbb Q_p\), put \(E=F\cap\overline{\mathbb Q}_p\) and \(H=\mathrm{Gal}(\overline{\mathbb Q}_p/E)\).
For \(x\in F\) and \(\epsilon>0\), choose algebraic \(b\) with \(|x-b|<\epsilon\).
Every root of the minimal polynomial of \(b\) over \(F\) lies at distance \(|x-b|\) from \(x\), by uniqueness of the extended absolute value over \(F\).
Its coefficients lie in \(E\) because they are algebraic and in \(F\).
Hence \(|\tau(x)-x|<\epsilon\) for all \(\tau\in H\).
Thus \(F\) is fixed pointwise by \(H\), and Ax's fixed-field theorem \cite[Theorem, p.~417]{Ax} identifies its fixed field in \(\mathbb C_p\) with the completion of \(E\).
Since \(F\) is closed, \(F\) is that completion; in particular \(E\) is dense in \(F\).
\section{Classification outside the normalized class}\label{se:rows}

This section continues Section~\ref{se:outside} and classifies all \(\sigma\)-fixed profiles.
Theorem~\ref{th:zerofree} treats the profiles whose extracted root has a derivative without zeros.
Here the derivative may vanish.
The cyclic critical points of the extracted inner series fall into finitely many cycles of return maps, and the remaining critical points have finite incoming addresses.
The series factors through centered powers at the cyclic critical points, separated by analytic isometries.
A comparison of discs along two orbits then forces a cyclotomic equality at a prescribed stage, and this fixes the norm of every remaining parameter.
A contraction on the isometries constructs the profiles, and a scalar equation on a circle counts them.
The section ends with the finite decisions that follow: counting the profiles with given norm data, computing their residue tables, locating critical points by finite addresses, and deciding which scale valuations occur.

\subsection{Notation, labels and statements}\label{su:rowstatements}

Fix \(p\), \(d\ge2\) and \(\sigma\in\{1,-1\}\).
Let \(f\) be a \(\sigma\)-fixed profile of order \(d\), with \(q\), \(r\), \(U\), \(S\) and \(s=\|S-1\|\) as in \eqref{eq:sigmafixed}.
By Theorem~\ref{th:extract}, \(f=F^m\), where \(F\) is a \(\sigma\)-fixed profile of order \(D=md\) with scale \(\mu=F(1)\), the same inner argument \(r=\sigma\mu^D\) and the same inner map \(S\), and \(F\) has a simple zero at the fixed point \(\alpha\) of \(S\).
We call \(m\) the \emph{index} of \(f\).
Throughout this section we write
\[
 U_F(t)=F(rt),\qquad Q_F=|\mu|,\qquad R=|r|=Q_F^D,\qquad b_0=\|U_F-1\| ,
\]
so that \(U=U_F^m\), \(S=U_F^D\) and \(Q=|q|=Q_F^m\).
For the profiles of Theorem~\ref{th:zerofree} the number \(b_0\) is the one denoted in the same way there.
Since \(\|S-1\|<1\), the fixed point satisfies \(|\alpha-1|\le s\), so \(|\alpha|=1\).
For \(i\ge0\) put
\[
 \mathsf T_i(t)=S^i(rt),\qquad B_i=\mathsf T_i(\mathbb D),\qquad a_i=S^i(0)=\mathsf T_i(0),\qquad \varepsilon_i=|a_i-\alpha| ,
\]
where \(\mathbb D\) is the closed unit disc.
These are the \emph{return maps}, \emph{return discs} and the orbit of \(0\) under \(S\).
For an integer \(n\ge1\) we write \(P_n=p^{v(n)}\) and
\[
 \psi_n(z)=z\prod_{\xi^n=1,\ \xi\ne1}\max(z,|1-\xi|)\qquad(0<z<1),
\]
so that \(\psi_D\) is the function \(\psi\) of Section~\ref{su:delayed}.
The radii \(\rho_j\) with \(1\le j\le v(n)\) are the \emph{shells} of \(n\), and the largest of them is \(\rho_{v(n)}\).
For \(z\) above the largest shell \(\psi_n(z)=z^{P_n}\), by \eqref{eq:rootproduct}.

An analytic map \(h\) on a closed disc \(X\) maps \(X\) onto the closed disc about \(h(x_0)\), \(x_0\in X\), whose radius is the Gauss norm of \(h-h(x_0)\) on \(X\).
Indeed by Lemma~\ref{le:units}, after rescaling, \(h-w\) has a zero in \(X\) for every \(w\) in that disc.
The \emph{degree} \(\deg_Xh\) is the reduced degree of \(h-h(x_0)\) on \(X\).
It is the number of zeros in \(X\) of \(h-w\), counted with multiplicity, for every \(w\in h(X)\), and degrees multiply under composition of such maps by Lemma~\ref{le:compose}(2).
We write \(\deg h\) for \(\deg_{\mathbb D}h\).

A critical point of \(U_F\) is a zero of \(U_F'\) in \(\mathbb D\).
Since \(U_F'(0)=rF'(0)\ne0\), there are finitely many by Lemma~\ref{le:units}.
A critical point is \emph{cyclic} if it lies on a cycle \(c\mapsto\mathsf T_{i_1}(c)\mapsto\cdots\) of critical points (Lemma~\ref{le:critgraph}).
The cyclic critical points are the \emph{marks} of \(f\).

\subsubsection*{Labels}

The following arithmetic records the norms that the proofs force on a profile.
It involves only integers.

\begin{definition}\label{de:stages}
Let \(m\ge1\), \(D=md\), and let \(M\ge0\).
A \emph{decorated list} with \(M\) marks is a finite set of primitive cyclic words in the nonnegative integers, no two of which are rotations of each other and none equal to the constant word \(0\), with \(M\) letters in all, together with an order \(n\ge2\) attached to each word.
Its \emph{marks} are the positions in the words.
A mark \(l\) carries its letter \(h_l\), the order \(n_l\) of its word, and its predecessor \(\pi(l)\), the previous position in the cyclic word.
Reading forward from \(l\), the letters \(h_{\pi^{-1}(l)},h_{\pi^{-2}(l)},\ldots\) form the periodic \emph{outgoing stream} of \(l\).
Index the marks \(l=1,\ldots,M\) in the lexicographic order of their outgoing streams.

The \emph{stages} are the pairs \((i,l)\) with \(i\ge0\) and \(1\le l\le M+1\), ordered lexicographically.
The index \(l\le M\) is an inner power and \(l=M+1\) is the outer power.
Define integers \(X_{i,l}\) by \(X_{0,1}=0\) and the rules
\[
 X_{i,l+1}=\begin{cases}n_lX_{i,l},& i\le h_l,\\ n_lx_l+P_{n_l}(X_{i,l}-x_l),& i>h_l,\end{cases}\qquad
 X_{i+1,1}=P_D\,Y_i,\qquad Y_i=X_{i,M+1}+1,
\]
for \(1\le l\le M\), where \(x_l=X_{h_l,l}\) is the \emph{stored exponent} of the mark \(l\).
The stage \((h_l,l)\) is the \emph{marked stage} of \(l\).
A \emph{test} is an inner stage \((i,l)\) with \(i>h_l\) and \(p\mid n_l\), with test exponent \(X_{i,l}-x_l\), or an outer stage \((i,M+1)\) with \(p\mid D\), with test exponent \(Y_i\).
\end{definition}

\begin{definition}\label{de:label}
A \emph{label} consists of an index \(m\ge1\), a decorated list, a test stage \((k,l_*)\) that comes after every marked stage, and a level \(j\) with \(1\le j\le v(n)\), where \(n\) is the exponent of the power \(l_*\).
If \(a\) is the test exponent at \((k,l_*)\), put
\[
 L=a\,\varphi(p^j),\qquad b_0=p^{-1/L},\qquad \beta_l=b_0^{x_l},\qquad Q_F=|D|\,b_0\prod_{l=1}^M|n_l|\beta_l^{\,n_l-1} .
\]
The test stage is the \emph{tie} of the label.
A label with \(M=0\) is \emph{zero-free}; it is given by \(m\), \(k\) and \(j\), and then \(a=1+P+\cdots+P^k\) with \(P=P_D\), so that \(L=L_{k,j}\) is the number of Theorem~\ref{th:zerofree}.
\end{definition}

For the label of a single word \((1)\) of order \(2\), at an odd prime with \(p\mid D\), the stages give \(X_{1,1}=P\), \(x_1=P\), \(Y_1=1+2P\), and the outer test at time \(1\) gives \(L=\varphi(p^j)(1+2P)\).

\begin{theorem}\label{th:rows}
Fix \(p\), \(d\) and \(\sigma\).
\begin{enumerate}
\item Every \(\sigma\)-fixed profile \(f\) of order \(d\) determines a label: its index \(m\), its marks with their orders and the letters of their cycles, and as tie the first test at which the norms of Lemma~\ref{le:stages} reach a shell.
The profile has \(b_0=p^{-1/L}\) and \(|\mu|=Q_F\), with \(L\), \(b_0\) and \(Q_F\) as in Definition~\ref{de:label}.
The label is zero-free exactly when the extracted root has a derivative without zeros on \(\mathbb D\).
\item For every label there is exactly one Galois orbit of \(L\) distinct \(\sigma\)-fixed profiles of order \(d\) with that label.
Their coefficient fields are totally ramified of degree \(L\) over \(\Qp\).
\item The normalized profiles are those with the zero-free label \(m=1\), \(k=0\), \(j=1\), which exists when \(p\mid d\).
All other labels give profiles outside the normalized class.
\end{enumerate}
\end{theorem}

The index, the marks, the orders and the letters are read off from \(f\), so distinct labels give disjoint orbits.
The tie is also intrinsic.
The integer \(a\), and hence \(L\), depends only on the decorated list and the tie.

\begin{theorem}\label{th:rowdata}
Let \(f\) have a label with \(\mathcal N=\prod_ln_l\) and the numbers of Definition~\ref{de:label}.
\begin{enumerate}
\item Its six norm invariants are
\[
\begin{gathered}
 |q|=Q_F^m,\qquad \|U-1\|=\psi_m(b_0),\qquad \|S-1\|=\psi_D(b_0),\qquad
 \|f\|=\Big(\frac{b_0t_*}{\Lambda^*}\Big)^m,\\
 |f'(0)|=\frac{|m|\,b_0}{R}\prod_{l=1}^M|n_l|\,v_l^{\,n_l-1},\qquad
 T=b_0^{-D/(\mathcal N D-1)},
\end{gathered}
\]
where \(T\) is the radius of convergence of \(f\), and \(t_*\), \(\Lambda^*\) and the \(v_l\) are the explicit rational powers of \(p\) defined in Section~\ref{su:rowproofs}.
\item The reduced degree of \(f\) is \(m\,p^{\eta_{\rm deg}}\prod_{l=1}^Mn_l^{\,h_l+1}\) for an integer \(\eta_{\rm deg}\ge1\) computed from the label, and \(p\) divides \(D\prod_ln_l\).
In particular an extracted root with a critical point requires \(\deg f\ge4mp\), and \(\deg f\ge mp^3\) if \(p\nmid D\).
\end{enumerate}
\end{theorem}

\begin{corollary}\label{co:countable}
For every \(p\), \(d\) and \(\sigma\):
\begin{enumerate}
\item the set of \(\sigma\)-fixed profiles of order \(d\) is countably infinite, and so is the set of those outside the normalized class;
\item every coefficient field of a \(\sigma\)-fixed profile is a finite, totally ramified extension of \(\Qp\);
\item for every \(m\ge1\) there are \(\sigma\)-fixed profiles of index \(m\) whose extracted root has a critical point.
If \(p\mid D\) one can take a single mark of letter \(1\) and order \(2\) for odd \(p\), or \(3\) for \(p=2\), with the outer tie at time \(1\) and level \(v(D)\).
If \(p\nmid D\) one can take a single mark of letter \(1\) and order \(p\), with the inner tie at time \(2\) and level \(1\); then \(L=p(p-1)\), \(b_0=p^{-1/L}\), \(Q_F=\rho_1/p\) and \(s=b_0\).
\end{enumerate}
\end{corollary}

\begin{theorem}\label{th:rowdecide}
Fix \(p\), \(d\) and \(\sigma\), and let \(\nu=(Q,\varrho,s,M,J,T)\) be six positive rational powers of \(p\).
\begin{enumerate}
\item The profiles with data \(\nu\) form finitely many Galois orbits.
Their number, and the labels and sizes of the orbits, are computed by finitely many operations on rational numbers.
\item For an effectively presented finite extension \(K'\subset\Cp\) of \(\Qp\) and every \(\ell\ge1\), the set \(\mathcal E_\ell(K',\nu)\) of Theorem~\ref{th:tables}(3) is computable.
So is the stage at which the decreasing sequence defining it becomes constant.
From some depth on, every occupied ball has exactly one occupied ball of the next depth inside it.
\end{enumerate}
\end{theorem}

For the profiles of Theorem~\ref{th:zerofree} the data of Theorem~\ref{th:rowdata} can be recognized from the row alone.

\begin{proposition}\label{pr:rowtest}
Let \(\nu\) be six-coordinate data with \(R=Q^d\).
If \(JR>\min(MR^2,T^{1/d-2})\), then every \(\sigma\)-fixed profile with data \(\nu\) has an extracted root with zero-free derivative.
Its profiles are therefore the zero-free labels whose data in Theorem~\ref{th:rowdata} equal \(\nu\), and their number is the sum of the corresponding \(L\).
\end{proposition}

\begin{example}\label{ex:rowtest}
Let \(p=d=2\), either sign, and \(L=3\) or \(7\), with \(b=2^{-1/L}\), \(u=b/2\), \(R=u^2\).
The cubic and septic orbits of Example~\ref{ex:cubic} have the data \((u,b,b^2,M,b/R,b^{-2})\) with \(M=2^3\) for \(L=3\) and \(M=2^{25/7}\) for \(L=7\).
Here \(JR=b>b^3=T^{1/d-2}\), so Proposition~\ref{pr:rowtest} applies.
An index \(m\ge2\) would need \(v_2(Q)\ge m\,v_2(2m)\ge2\), while \(v_2(Q)=1+1/L\).
So each of the two rows contains exactly one orbit, of \(3\) and \(7\) profiles respectively, for each sign.
The test is sufficient and not necessary.
The fourth power of a normalized profile of order \(8\) at \(p=2\) has \(JR=2^{-3}\), \(M=2^{124}\) and \(T=2^{8/7}\), so it fails the test, although its extracted root is zero-free.
\end{example}

The last theorem concerns addresses of critical points and the scale valuations.
A \emph{return word} of length \(e\) is a composition \(W=\mathsf T_{i_1}\circ\cdots\circ\mathsf T_{i_e}\), written outermost first, and \(W(\mathbb D)\) is its \emph{cylinder}.
The \emph{incoming stream} of a mark \(c\) is the sequence of letters \(h,h',h'',\ldots\) with \(c=\mathsf T_h(c')\), \(c'=\mathsf T_{h'}(c'')\), \ldots, read backwards around its cycle.

\begin{theorem}\label{th:membership}
Fix \(p\), \(d\) and \(\sigma\).
\begin{enumerate}
\item For every \(\sigma\)-fixed profile, cylinders of distinct return words of the same length are disjoint.
A mark \(c\) lies in the cylinder of \((i_1,\ldots,i_e)\) if and only if this word is the initial segment of length \(e\) of the incoming stream of \(c\).
For a critical point that is not a mark there is a finite word, of length less than the number of critical points, such that it lies in a cylinder exactly when the word of the cylinder is an initial segment of that finite word.
\item The scale valuation does not determine these memberships.
Let \(p=3\), \(d=2\), \(m=1\) and either sign.
For every \(h\ge1\) there is a Galois orbit of \(2\cdot3^h\) profiles outside the normalized class with \(v(q)=3/2\), whose inner series \(U_F\) has a single mark, of order \(3\), lying in \(\mathsf T_h(\mathbb D)\) and in no other \(\mathsf T_i(\mathbb D)\).
\item There is an algorithm that decides, for every rational number \(V\), whether some \(\sigma\)-fixed profile outside the normalized class has \(v(q)=V\).
\end{enumerate}
\end{theorem}

\subsection{Return discs and local orders}\label{su:returns}

\begin{lemma}\label{le:returns}
Let \(f\) be a \(\sigma\)-fixed profile with extracted root \(F\).
\begin{enumerate}
\item \(F(\mathsf T_i(t))=\mu^iU_F(t)\).
The disc \(B_i\) has center \(a_i\) and radius at most \(Rs^i\), and \(|F|=Q_F^i\) on \(B_i\).
The discs \(B_i\) are pairwise disjoint, and \(\alpha\notin B_i\).
\item For return words \(W\ne W'\) of the same length, \(F(W(\mathbb D))\cap F(W'(\mathbb D))=\emptyset\).
\item Let \(e(z)\) be the order of the zero of \(U_F-U_F(z)\) at \(z\in\mathbb D\).
Then \(e(z)=\prod_{i\ge0}e(\mathsf T_i(z))\), and only finitely many factors differ from \(1\).
\item For every closed disc \(X\subset\mathbb D\) of positive radius, \(\deg_XU_F=\prod_{i\ge0}\deg_{\mathsf T_i(X)}U_F\), with finitely many factors different from \(1\).
\item \(Q_F\le|D|b_0\), and \(Q_F\le s\).
If \(p\mid D\), then \(Q_F\le1/p\), and the map \(w\mapsto w^D\) has degree one on every closed disc of radius less than \(\rho_1\) about a unit.
If \(p\nmid D\), the same holds for every radius less than \(1\).
\end{enumerate}
\end{lemma}

\begin{proof}
(5) We have \(\mu=S'(\alpha)=DU_F(\alpha)^{D-1}U_F'(\alpha)\) and \(\|U_F'\|\le\|U_F-1\|\), so \(Q_F\le|D|b_0\); also \(\|S'\|\le\|S-1\|=s\).
For a unit \(w_0\) and \(|w|<\rho_1\),
\[
 (w_0+w)^D-w_0^D=Dw_0^{D-1}w\Big(1+\sum_{i\ge2}\frac1D\binom Di(w/w_0)^{i-1}\Big),
\]
and \(|\binom Di/D|=|\binom{D-1}{i-1}/i|\le\rho_1^{-(i-1)}\) by \eqref{eq:binom}.
So the linear term strictly dominates on every disc of radius less than \(\rho_1\).
If \(p\nmid D\), then \(|\binom Di/D|\le1\) and every radius less than \(1\) works.

(1) The identity follows from \(F(S)=\mu F\).
Since \(\|U_F-1\|<1\), \(|U_F|=1\) on \(\mathbb D\), so \(|F|=Q_F^i\) on \(B_i\), and \(F(\alpha)=0\).
The map \(t\mapsto rt\) has image radius \(R\), and \(S\) is \(s\)-Lipschitz by Lemma~\ref{le:compose}(3).

(2) Induct on the length.
If \(F(\mathsf T_i(x))=F(\mathsf T_{i'}(x'))\), then \(Q_F^i=Q_F^{i'}\), so \(i=i'\), and \(U_F(x)=U_F(x')\).
Then \(S(x)=S(x')\) and \(F(x)=\mu^{-1}F(S(x))=F(x')\).
Apply this to the outermost letters, and then the induction hypothesis to the remaining words.

(3) Differentiating \(F(S)=\mu F\) in the sense of local orders gives \(e_F(y)=e_F(S(y))\,e_S(y)\), where \(e_F\) and \(e_S\) are the orders of \(F-F(y)\) and \(S-S(y)\) at \(y\).
Since \(U_F(y)\) is a unit and \(w\mapsto w^D\) is locally injective at units, \(e_S(y)=e(y)\), the order of \(U_F-U_F(y)\).
Also \(e(z)=e_F(rz)\).
Iterating from \(y=rz\) gives \(e(z)=\prod_{i<N}e(\mathsf T_i(z))\cdot e_F(\mathsf T_N(z))\).
For large \(N\), \(\mathsf T_N(z)\) lies in a disc about \(\alpha\) on which \(F'\) has no zero, because \(F'(\alpha)\ne0\), so the last factor is \(1\).
The same disc shows that \(e(\mathsf T_i(z))=1\) for large \(i\), since \(U_F'\ne0\) near \(\alpha\) by \(\mu\ne0\).

(4) Write \(U_F=\mu^{-N}F\circ\mathsf T_N\) and \(\mathsf T_{i+1}=(U_F\circ\mathsf T_i)^D\).
On \(X\) this is a composition of maps of closed discs: \(t\mapsto rt\), then alternately \(U_F\) on \(\mathsf T_i(X)\) and the \(D\)-th power on \(U_F(\mathsf T_i(X))\), for \(i<N\), and finally \(\mu^{-N}F\) on \(\mathsf T_N(X)\).
The discs \(U_F(\mathsf T_i(X))\) have radius at most \(b_0R\), and \(b_0R<\rho_1\) if \(p\mid D\) by (5), so the powers have degree one.
On a disc about \(\alpha\) of radius \(\rho\) with \(\|F\|\rho<|F'(\alpha)|\), the linear term of \(F\) at \(\alpha\) dominates by Lemma~\ref{le:compose}(3), so \(F\) has degree one on \(\mathsf T_N(X)\) for large \(N\).
Degrees multiply under composition.
\end{proof}

\begin{lemma}\label{le:critgraph}
Let \(\mathcal C\) be the set of critical points of \(U_F\).
\begin{enumerate}
\item If \(\mathsf T_i(x)\in\mathcal C\), then \(x\in\mathcal C\) and \(e(x)\ge e(\mathsf T_i(x))\).
Every \(z\in\mathcal C\) has some \(i\) with \(\mathsf T_i(z)\in\mathcal C\).
\item In the directed graph on \(\mathcal C\) with edges \(z\to\mathsf T_i(z)\), the vertices on cycles are the marks.
Along a cycle the order \(e\) is constant, and every mark has exactly one critical successor, its successor on the cycle.
The marks form disjoint cycles, each mark \(c_l\) has a unique letter \(h_l\) and predecessor \(c_{\pi(l)}\) with \(c_l=\mathsf T_{h_l}(c_{\pi(l)})\), and the cyclic word of letters is primitive and is not the constant word \(0\).
\item Let \(V_l\) be the composition of the return maps around the cycle of \(c_l\), starting and ending at \(c_l\).
Then \(\lambda_l=V_l'(c_l)\) satisfies \(0<|\lambda_l|<1\).
\item If \(z\in\mathcal C\) lies in a cylinder of length \(e>\#\mathcal C\), then \(z\) is a mark and the word of the cylinder is the initial segment of length \(e\) of its incoming stream.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) This is Lemma~\ref{le:returns}(3): \(e(x)\ge e(\mathsf T_i(x))>1\), and \(e(z)>1\) forces some factor \(e(\mathsf T_i(z))>1\).

(2) Every vertex has an outgoing edge, so cycles exist when \(\mathcal C\ne\emptyset\).
By (1) the order does not increase along edges, so it is constant along a cycle.
At a vertex \(z\) of a cycle, the product in Lemma~\ref{le:returns}(3) equals \(e(z)\) and contains the factor \(e(z)\) of the successor on the cycle, so every other factor is \(1\).
Two directed cycles meeting at a vertex have the same forward edges and hence coincide.
So the cycles are disjoint, and each mark has a unique predecessor on its own cycle.
Two letters \(i\ne i'\) with \(\mathsf T_i(c')=\mathsf T_{i'}(c')\) are impossible by Lemma~\ref{le:returns}(1).
The word of a cycle is primitive, because \(V_l\) is a contraction and has a unique fixed point.
It is not the constant word \(0\), because the only fixed point of \(\mathsf T_0\) is \(0\) and \(U_F'(0)\ne0\).

(3) By the chain rule, \(\mathsf T_h'(z)=r\prod_{i<h}S'(\mathsf T_i(z))\), and \(S'(y)=DU_F(y)^{D-1}U_F'(y)\).
So \(\mathsf T_h'(z)=0\) exactly when \(\mathsf T_i(z)\in\mathcal C\) for some \(i<h\).
For \(z=c_{\pi(l)}\) and \(h=h_l\) this does not happen by (2).
Each return map is \(R\)-Lipschitz, so \(|\lambda_l|<1\).

(4) Write \(z=\mathsf T_{i_1}(z_1)\), \(z_1=\mathsf T_{i_2}(z_2)\), \ldots, \(z_{e-1}=\mathsf T_{i_e}(z_e)\).
By (1) all \(z_\nu\) are critical, so \(z_e\to\cdots\to z_1\to z\) is a walk of length \(e\) in the graph.
Since \(e>\#\mathcal C\), it meets a cycle, and from there on it follows the cycle by (2).
So \(z\) is a mark and the walk reads its incoming stream backwards.
\end{proof}

\subsection{The normal form}\label{su:normalform}

For a mark \(c_l\) the map \(V_l\) has an attracting fixed point with multiplier \(\lambda_l\).
The Koenigs limit
\[
 \phi_l(t)=\lim_{a\to\infty}\lambda_l^{-a}\big(V_l^a(t)-c_l\big)
\]
exists uniformly on \(\mathbb D\).
Indeed on a disc \(|t-c_l|\le\rho\) on which \(|V_l(t)-c_l-\lambda_l(t-c_l)|\le|\lambda_l||t-c_l|^2/\rho'\) with \(\rho<\rho'\), the factors \(\lambda_l^{-1}(V_l(t)-c_l)/(t-c_l)\) differ from \(1\) by at most \(|t-c_l|/\rho'\), and the iterates shrink geometrically.
Then \(\phi_l\circ V_l=\lambda_l\phi_l\), \(\phi_l(c_l)=0\), \(\phi_l'(c_l)=1\), and \(\phi_l\) is an isometry on a disc about \(c_l\).
An analytic \(\chi\) on \(\mathbb D\) with \(\chi\circ V_l=\lambda_l\chi\) and \(\chi(c_l)=0\) is a constant multiple of \(\phi_l\).
Indeed \(\chi\circ\phi_l^{-1}\) commutes with multiplication by \(\lambda_l\) near \(0\), so only its linear term survives since \(\lambda_l^n\ne\lambda_l\) for \(n\ge2\), and \(\chi=\lambda_l^{-a}\chi\circ V_l^a\) extends the identity to \(\mathbb D\).
At \(\alpha\) let \(\phi_*\) be the analogous linearizing function of \(S\), with \(\phi_*\circ S=\mu\phi_*\), \(\phi_*(\alpha)=0\), \(\phi_*'(\alpha)=1\).
Since \(F(S)=\mu F\) and \(F\) has a simple zero at \(\alpha\), \(F=F'(\alpha)\phi_*\).

\begin{theorem}\label{th:normalform}
Let \(f\) be a \(\sigma\)-fixed profile with marks \(c_1,\ldots,c_M\), indexed as in Definition~\ref{de:stages}, with orders \(n_l\).
There are analytic maps \(I_l(z)=z+V_l^\circ(z)\), \(0\le l\le M\), with \(V_l^\circ\in z^2\Cp\langle z\rangle\) and \(\|V_l^\circ\|<1\), and a scalar \(y\) with \(|y|=b_0\), such that
\begin{equation}\label{eq:normalform}
 P_1=I_0,\qquad P_{l+1}=I_l\big((P_l-P_l(c_l))^{n_l}\big)\ (1\le l\le M),\qquad U_F=1+y\big(P_{M+1}-P_{M+1}(0)\big).
\end{equation}
Each \(I_l\) and each \(P_l\) maps \(\mathbb D\) onto \(\mathbb D\).
For \(1\le l\le M\), \(P_l-P_l(c_l)\) is a nonzero multiple of \(\phi_l\), and
\begin{equation}\label{eq:chartshift}
 P_l\big(\mathsf T_{h_l}(t)\big)-P_l(c_l)=C_l\big(P_{\pi(l)}(t)-P_{\pi(l)}(c_{\pi(l)})\big),\qquad C_l\ne0 .
\end{equation}
Moreover \(\deg_{B_i}U_F=\prod_{h_l=i}n_l\), \(\deg U_F=\prod_ln_l\), and
\begin{equation}\label{eq:Qproduct}
 Q_F=|D|\,b_0\prod_{l=1}^M|n_l|\,\beta_l^{\,n_l-1},\qquad \beta_l=|P_l(\alpha)-P_l(c_l)| .
\end{equation}
\end{theorem}

The maps \(I_l\) are isometries of \(\mathbb D\) tangent to the identity at \(0\).
We call \eqref{eq:normalform} the \emph{normal form} of \(f\).
The relation \eqref{eq:chartshift} says that the coordinate before the power \(l\), pulled back along the return map arriving at \(c_l\), is the coordinate before the power \(\pi(l)\).

For the proof fix \(N>1+\max_lh_l\), so that no outgoing stream uses the digit \(N-1\), and so large that \(F'\) has no zero on the disc about \(\alpha\) of radius \(s^N\), and put \(E_N=\mu^{-N}F\).
The identities \(U_F=E_N\circ\mathsf T_N\) and \(\mathsf T_{i+1}=(U_F\circ\mathsf T_i)^D\) give
\begin{equation}\label{eq:depthone}
 U_F=E_N\circ\mathsf p\circ U_F|_{B_{N-1}}\circ\mathsf p\circ\cdots\circ\mathsf p\circ U_F|_{B_0}\circ A_0,\qquad \mathsf p(w)=w^D,\ A_0(t)=rt .
\end{equation}

\begin{lemma}\label{le:depth}
Let \(k\ge1\), and let \(W_1,\ldots,W_{N^k}\) be the return words of length \(k\) in the letters \(0,\ldots,N-1\), ordered by the index \(\sum_\nu i_\nu N^{\nu-1}\) of \(W=\mathsf T_{i_1}\circ\cdots\circ\mathsf T_{i_k}\).
Then \(U_F\) on \(\mathbb D\) is a composition in which the occurrences of \(U_F\) are its restrictions to \(W_1(\mathbb D),\ldots,W_{N^k}(\mathbb D)\), in this order, and all other maps are \(A_0\), \(\mathsf p\) and \(E_N\), each applied on a disc where its derivative has no zero.
The composition of the maps preceding the occurrence on \(W_\iota(\mathbb D)\) is \(W_\iota\).
\end{lemma}

\begin{proof}
For \(k=1\) this is \eqref{eq:depthone}, since the composition preceding the occurrence on \(B_i\) is \(\mathsf T_i\).
For the induction, replace each occurrence \(U_F|_{W(\mathbb D)}\) by \eqref{eq:depthone} applied at points of \(W(\mathbb D)\).
Inside this block the occurrences are on \(\mathsf T_i(W(\mathbb D))\) in the order of \(i\), and the composition preceding the one on \(\mathsf T_i(W(\mathbb D))\) is \(\mathsf T_i\circ W\).
Its index is \(i+N\cdot\operatorname{index}(W)\), which gives the order.
The derivative of \(A_0\) is \(r\), that of \(\mathsf p\) does not vanish at units, and \(E_N\) is applied on discs inside \(B_N\), where \(F'\ne0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:normalform}]
If \(M=0\), then \(\mathcal C=\emptyset\) by Lemma~\ref{le:critgraph}(2), so \(U_F'\) has no zeros and \(\deg_{\mathbb D}U_F=\prod_{i\ge0}\deg_{B_i}U_F\).
On sufficiently small discs the map is a similarity, and in this zero-free case the strictly dominant derivative profile and the form of Theorem~\ref{th:zerofree} give \(\deg_{\mathbb D}U_F=1\).
Thus choose \(y=U_F'(0)\) and \(I_0=(U_F-1)/y\).
This ends the case \(M=0\).
Let \(M\ge1\).
Let \(\kappa_l\) be the length of the cycle of \(c_l\), and choose \(k\) a common multiple of all \(\kappa_l\) with \(k>\#\mathcal C\).
The incoming stream of \(c_l\) is periodic, so its initial segment of length \(k\) is the word \(V_l^{k/\kappa_l}\), with letters less than \(N\).
By Lemma~\ref{le:critgraph}(4) and Lemma~\ref{le:returns}(2), the occurrence of \(U_F\) on \(V_l^{k/\kappa_l}(\mathbb D)\) is the only one whose disc contains \(c_l\), and the disc of every other occurrence contains no critical point.
Call these occurrences \emph{marked}.
The index of \(V_l^{k/\kappa_l}\) divided by \(N^k-1\) equals the number with base-\(N\) digits \(0.h_{\pi^{-1}(l)}h_{\pi^{-2}(l)}\ldots\), the outgoing stream of \(c_l\).
Distinct periodic digit sequences give distinct numbers, since no stream is constant equal to \(0\) or to \(N-1\).
So the marked occurrences appear in the order \(c_1,\ldots,c_M\).

Enlarging \(k\) by multiples of the \(\kappa_l\), we may assume that each \(\phi_l\) restricts to a bijection from \(V_l^{k/\kappa_l}(\mathbb D)\) onto \(\lambda_l^{k/\kappa_l}\phi_l(\mathbb D)\) with analytic inverse.
Put \(\omega_l=\lambda_l^{-k/\kappa_l}\phi_l\) on that disc.
Let \(\Sigma_l\) be the part of the composition of Lemma~\ref{le:depth} from the input of the marked occurrence of \(c_l\) to the input of that of \(c_{l+1}\), and \(\Sigma_M\) the part from the input of the marked occurrence of \(c_M\) to the output.
Then \(V_{l+1}^{k/\kappa_{l+1}}=\Sigma_l\circ V_l^{k/\kappa_l}\), and \(U_F=\Sigma_M\circ V_M^{k/\kappa_M}\).
Put \(\mathcal P_l=\omega_{l+1}\circ\Sigma_l\circ\omega_l^{-1}\) on \(\phi_l(\mathbb D)\) for \(l<M\), and \(\mathcal P_M=\Sigma_M\circ\omega_M^{-1}\).
Since \(\phi_l\circ V_l^{k/\kappa_l}=\lambda_l^{k/\kappa_l}\phi_l\),
\[
 \phi_{l+1}=\mathcal P_l\circ\phi_l\ (l<M),\qquad U_F=\mathcal P_M\circ\phi_M .
\]
As \(\phi_l\) maps \(\mathbb D\) onto \(\phi_l(\mathbb D)\), the map \(\mathcal P_l\) is determined by these identities and does not depend on \(k\).
The derivative of \(\Sigma_l\) vanishes only at \(c_l\), with order \(n_l-1\), because the only critical point in its occurrences is \(c_l\) in the first one, and all other maps have nonzero derivative.
So \(\mathcal P_l'\) vanishes only at \(0\), with order \(n_l-1\).

We show that \(\mathcal P_l(z)=\mathcal G_l(z^{n_l})\) with \(\mathcal G_l'\) zero-free on its disc.
Near \(c_l\), \(U_F(c_l+w)=U_F(c_l)+\gamma w^{n_l}\widetilde U(w)\) with \(\gamma\ne0\) and \(\widetilde U(0)=1\), convergent for \(|w|\le\rho_0\).
For \(z\in\phi_l(\mathbb D)\) let \(v=\omega_l^{-1}(z)\).
Then \(v-c_l=\lambda_l^{k/\kappa_l}z(1+\epsilon_k(z))\) with \(\|\epsilon_k\|\to0\) as \(k\) grows through multiples of the \(\kappa_l\), because \(\phi_l\) is tangent to the identity at \(c_l\).
So \(U_F(v)=U_F(c_l)+\gamma\lambda_l^{n_lk/\kappa_l}z^{n_l}U_k(z)\) with \(\|U_k-1\|\to0\).
For large \(k\), \(J_k(z)=zU_k(z)^{1/n_l}\), defined by the binomial series, is an automorphism of the disc \(\phi_l(\mathbb D)\) with \(\|J_k-\mathrm{id}\|\to0\) and \(\|J_k^{-1}-\mathrm{id}\|\to0\).
Then \(\mathcal P_l\circ J_k^{-1}\) is a series in \(z^{n_l}\), since the rest of \(\Sigma_l\) is applied to \(U_F(v)\).
As \(k\to\infty\), \(\mathcal P_l\circ J_k^{-1}\to\mathcal P_l\) in the Gauss norm of the disc, and series in \(z^{n_l}\) form a closed subspace.
So \(\mathcal P_l(z)=\mathcal G_l(z^{n_l})\).
Then \(\mathcal P_l'(z)=n_lz^{n_l-1}\mathcal G_l'(z^{n_l})\), so \(\mathcal G_l'(0)\ne0\).
Every point of the image disc of \(z\mapsto z^{n_l}\) is a power \(z^{n_l}\), so a zero of \(\mathcal G_l'\) there would give a zero of \(\mathcal P_l'\) other than \(0\).

The initial map \(\phi_1=\lambda_1^{-k/\kappa_1}\phi_1\circ V_1^{k/\kappa_1}\) has zero-free derivative on \(\mathbb D\), since \(V_1^{k/\kappa_1}\) is the composition of the pieces before the first marked occurrence, which have nonzero derivative.
Rescale every disc \(\phi_l(\mathbb D)\), a closed disc about \(0\), to \(\mathbb D\) by a scalar of norm \(\|\phi_l\|\).
We obtain maps \(\Gamma_0,\ldots,\Gamma_M\) of \(\mathbb D\) onto \(\mathbb D\) with zero-free derivatives, and with \(\Pi_1=\Gamma_0\) and \(\Pi_{l+1}=\Gamma_l(\Pi_l^{n_l})\), where \(\Pi_l\) is the rescaled \(\phi_l\), together with
\[
 U_F=1+y\big(\Gamma_M(\Pi_M^{n_M})-\Gamma_M(\Pi_M(0)^{n_M})\big),\qquad |y|=b_0 .
\]
The Taylor coefficients of each \(\Gamma_l\) are bounded by \(1\), and by Lemma~\ref{le:units} its derivative has constant norm \(\gamma_l\le1\) on \(\mathbb D\).
Lemma~\ref{le:separation} below shows that every \(\Gamma_l\) has reduced degree one.
Then \(\Gamma_l(w)=\Gamma_l(0)+\gamma'_lI(w)\) with \(|\gamma'_l|=1\) and \(I\) tangent to the identity with \(\|I-\mathrm{id}\|<1\).
Moving the constants \(\Gamma_l(0)\) and the units \(\gamma'_l\) into the centering and the input scale of the next map, and the last ones into \(y\), gives \eqref{eq:normalform}, with \(P_l-P_l(c_l)\) a unit multiple of \(\Pi_l\).
The degree statements and \eqref{eq:Qproduct} are part of Lemma~\ref{le:separation}.

For \eqref{eq:chartshift}, the circuit of \(c_l\) is a cyclic permutation of the circuit of \(c_{\pi(l)}\): \(V_l\circ\mathsf T_{h_l}=\mathsf T_{h_l}\circ V_{\pi(l)}\), and \(\lambda_l=\lambda_{\pi(l)}\) by the chain rule.
So \(\chi=\phi_l\circ\mathsf T_{h_l}\) satisfies \(\chi\circ V_{\pi(l)}=\lambda_{\pi(l)}\chi\) and \(\chi(c_{\pi(l)})=0\), and \(\chi'(c_{\pi(l)})=\mathsf T_{h_l}'(c_{\pi(l)})\ne0\) by Lemma~\ref{le:critgraph}(3).
By uniqueness \(\chi\) is a nonzero multiple of \(\phi_{\pi(l)}\).
\end{proof}

\begin{lemma}\label{le:separation}
In the situation of the proof above, put \(\beta_l=|\Pi_l(\alpha)|\).
Then \(Q_F=|D|b_0\prod_l|n_l|\beta_l^{\,n_l-1}\prod_l\gamma_l\), so \(\beta_l\ge Q_F\) and \(\gamma_l\ge Q_F\).
Every \(\Gamma_l\) has reduced degree one, \(\deg_{B_i}U_F=\prod_{h_l=i}n_l\) and \(\deg U_F=\prod_ln_l\).
Moreover, for every \(l\):
\begin{enumerate}
\item \(|\Pi_l(x)|=|\Pi_l(a_i)-\Pi_l(\alpha)|>\beta_l\) for \(x\in B_i\), \(i<h_l\);
\item \(|\Pi_l(a_{h_l})|\le R<\beta_l\), so \(|\Pi_l(a_{h_l})-\Pi_l(\alpha)|=\beta_l\), and \(\varepsilon_{h_l+1}\le b_0\beta_l^{n_l}\);
\item \(|\Pi_l(x)-\Pi_l(\alpha)|<\beta_l\) and \(|\Pi_l(x)|=\beta_l\) for \(x\in B_i\), \(i>h_l\).
\end{enumerate}
\end{lemma}

\begin{proof}
All maps in the factorization are integral, so each \(\Pi_l\), each \(\Gamma_l\) and each power is \(1\)-Lipschitz on \(\mathbb D\).
The chain rule at \(\alpha\), with \(|U_F(\alpha)|=1\) and \(\mu=DU_F(\alpha)^{D-1}U_F'(\alpha)\), gives the formula for \(Q_F\).
Since \(\beta_l\le1\) and \(n_l\ge2\), \(\beta_l\ge\beta_l^{n_l-1}\ge Q_F\), and similarly \(\gamma_l\ge Q_F\).
Also \(R=Q_F^D<Q_F\).

(2) Since \(c_l\in B_{h_l}\), \(|\Pi_l(a_{h_l})-\Pi_l(c_l)|\le|a_{h_l}-c_l|\le R<\beta_l\).
The map from the \(\Pi_l\)-coordinate to \(S\) is \(b_0\)-Lipschitz, and the power \(w\mapsto w^{n_l}\) at inputs of norms \(\le R\) and \(\beta_l\) gives a difference of norm \(\beta_l^{n_l}\), so \(\varepsilon_{h_l+1}\le b_0\beta_l^{n_l}\).

(1) For \(i<h_l\), \(\varepsilon_{i+1}\le b_0|\Pi_l(a_i)-\Pi_l(\alpha)|\), and \(\varepsilon_{i+1}\ge\varepsilon_{h_l}\ge\beta_l\) because \(\varepsilon\) decreases and \(\Pi_l\) is \(1\)-Lipschitz.
So \(|\Pi_l(a_i)-\Pi_l(\alpha)|\ge\varepsilon_{h_l}/b_0>\beta_l\).
The disc \(\Pi_l(B_i)\) has radius at most \(R<\beta_l\).

(3) For \(i>h_l\), \(|\Pi_l(a_i)-\Pi_l(\alpha)|\le\varepsilon_i\le\varepsilon_{h_l+1}\le b_0\beta_l^{n_l}<\beta_l\), and again the radius of \(\Pi_l(B_i)\) is at most \(R\).

Now consider the factorization on \(B_i\).
For \(i\ne h_l\), \(\Pi_l(B_i)\) is a disc of radius at most \(R\) at distance at least \(\beta_l\) from \(0\).
If \(p\mid n_l\), then \(Q_F\le|n_l|\le1/p\), so \(R/\beta_l\le Q_F^{D-1}<\rho_1\), and the power has degree one by Lemma~\ref{le:returns}(5) applied to \(n_l\).
If \(p\nmid n_l\), any relative radius less than \(1\) gives degree one.
For \(i=h_l\) the disc \(\Pi_l(B_i)\) contains \(0\), so the power has degree \(n_l\) there.
Each \(\Gamma_l\) acts on discs of radius at most \(R<Q_F\le\gamma_l\), and its higher Taylor coefficients are bounded by \(1\), so its linear term dominates and it has degree one there.
Hence \(\deg_{B_i}U_F=\prod_{h_l=i}n_l\), and Lemma~\ref{le:returns}(4) with \(X=\mathbb D\) gives \(\deg U_F=\prod_ln_l\).
On the other hand the reductions of the maps in the factorization compose, so \(\deg U_F=\prod_ln_l\prod_l\deg\Gamma_l\).
So \(\deg\Gamma_l=1\) for every \(l\).
\end{proof}

\subsection{Stages and the first tie}\label{su:stages}

Let \(f\) have the normal form \eqref{eq:normalform}.
For \(i\ge0\) and \(1\le l\le M+1\) put \(z_{i,l}=|P_l(a_i)-P_l(\alpha)|\), so that \(z_{i,1}=\varepsilon_i\).
By Lemma~\ref{le:separation}, applied to \(P_l-P_l(c_l)\), which is a unit multiple of \(\Pi_l\), we have \(z_{h_l,l}=\beta_l\), and \(|P_l(x)-P_l(c_l)|\) is constant on \(B_i\) for \(i\ne h_l\): it equals \(z_{i,l}>\beta_l\) for \(i<h_l\) and \(\beta_l\) for \(i>h_l\).

\begin{lemma}\label{le:stages}
For \(1\le l\le M\) and \(i\ge0\):
\[
 z_{i,l+1}\begin{cases}=z_{i,l}^{\,n_l},& i\le h_l,\\ \le\beta_l^{n_l}\,\psi_{n_l}(z_{i,l}/\beta_l),& i>h_l,\end{cases}\qquad
 \varepsilon_{i+1}\le\psi_D(b_0z_{i,M+1}),
\]
with equality in the last two cases unless the argument of \(\psi\) is a shell.
Moreover the closed disc of radius \(z<\beta_l\) about \(P_l(\alpha)\) is mapped by \(w\mapsto(w-P_l(c_l))^{n_l}\) onto the closed disc of radius \(\beta_l^{n_l}\psi_{n_l}(z/\beta_l)\), and the closed disc of radius \(z\) about \(P_{M+1}(\alpha)\) is mapped onto the disc of radius \(\psi_D(b_0z)\) about \(\alpha\) by \(w\mapsto(1+y(w-P_{M+1}(0)))^D\), with no exception at shells.
\end{lemma}

\begin{proof}
The isometries \(I_l\) preserve distances.
For \(i<h_l\), the two centered inputs have norms \(z_{i,l}>\beta_l\), so their \(n_l\)-th powers differ by \(z_{i,l}^{n_l}\).
For \(i=h_l\) the inputs have norms at most \(R\) and exactly \(\beta_l\), so the difference has norm \(\beta_l^{n_l}\).
For \(i>h_l\) write the centered inputs as \(Y\) and \(Y(1+w)\) with \(|Y|=\beta_l\) and \(|w|=z_{i,l}/\beta_l<1\).
Then \(|Y^{n_l}((1+w)^{n_l}-1)|=\beta_l^{n_l}\prod_{\xi^{n_l}=1}|w-(\xi-1)|\) by \eqref{eq:rootproduct}, which is \(\beta_l^{n_l}\psi_{n_l}(|w|)\) unless \(|w|=|\xi-1|\) for some \(\xi\), and at most that in all cases.
The outer power is the same computation with \(|U_F(\alpha)|=1\) and \(|w|=b_0z_{i,M+1}\).
For the discs, the Gauss norm of \((1+zt)^n-1\), for \(|z|<1\), is \(\prod_\xi\max(|z|,|\xi-1|)=\psi_n(|z|)\) by multiplicativity, and the image of a closed disc is the closed disc whose radius is this Gauss norm.
\end{proof}

At a stage \((i,l)\) with \(i>h_l\) and \(p\mid n_l\) we call \(z_{i,l}/\beta_l\) the \emph{test value}, and at an outer stage with \(p\mid D\) we call \(b_0z_{i,M+1}\) the test value.
An \emph{event} is a stage whose test value is at most the largest shell of its exponent.
A \emph{tie} is a stage whose test value is a shell.

\begin{lemma}\label{le:firstevent}
At an event the output distance is at most the input distance divided by \(p\).
After the first event every test value is strictly less than \(1/p\), so there is no tie after the first event.
\end{lemma}

\begin{proof}
If \(p\mid n\) and \(z\le\rho_{v(n)}\), the \(\varphi(p^{v(n)})\) primitive roots of order \(p^{v(n)}\) contribute \(\rho_{v(n)}^{\varphi(p^{v(n)})}=1/p\) to \(\psi_n(z)\), and the other factors are at most \(1\), so \(\psi_n(z)\le z/p\).
For an inner event this gives \(z_{i,l+1}\le\beta_l^{n_l-1}z_{i,l}/p\le z_{i,l}/p\), and for an outer event \(\varepsilon_{i+1}\le b_0z_{i,M+1}/p\).
All maps are \(1\)-Lipschitz between successive stages, so distances never increase.

Let the first event be at time \(i\).
A later inner test at time \(i\) at a power \(l'\) with \(h_{l'}<i\) has value at most \(\varepsilon_i/(p\beta_{l'})\le\varepsilon_{h_{l'}+1}/(p\beta_{l'})\le b_0\beta_{l'}^{n_{l'}-1}/p<1/p\), by Lemma~\ref{le:separation}(2).
A later outer test at time \(i\) has value at most \(b_0\varepsilon_i/p<1/p\).
At times \(i'>i\) the input satisfies \(\varepsilon_{i'}\le\varepsilon_{i+1}\le b_0\varepsilon_i/p\).
For a power \(l'\) with \(h_{l'}<i\) the same bound as before applies.
If \(h_{l'}=i\) and the marked stage precedes the event, then \(\varepsilon_{i+1}\le b_0\beta_{l'}^{n_{l'}}/p\), and the later test values at \(l'\) are at most \(b_0\beta_{l'}^{n_{l'}-1}/p\).
If \(h_{l'}=i\) and the marked stage follows the event, then \(\beta_{l'}\le1/p\), and the later test values at \(l'\) are at most \(\varepsilon_{i+1}/\beta_{l'}\le b_0\beta_{l'}^{n_{l'}-1}<1/p\).
If \(h_{l'}>i\), then \(\beta_{l'}\le\varepsilon_{i+1}<1/p\), and again the later test values are at most \(b_0\beta_{l'}^{n_{l'}-1}<1/p\).
Later outer tests have values at most \(b_0\varepsilon_{i+1}<1/p\).
Finally \(1/p\le\rho_1\), which is the smallest shell.
\end{proof}

\begin{proposition}\label{pr:labelnec}
Let \(f\) be a \(\sigma\)-fixed profile with the normal form \eqref{eq:normalform}.
Then there is a tie strictly after the last marked stage, and it is the first event.
Before it every test value is strictly greater than the largest shell, and
\[
 z_{i,l}=b_0^{X_{i,l}},\qquad \beta_l=b_0^{x_l},
\]
for all stages up to the tie, with the integers of Definition~\ref{de:stages}.
If \(a\) is the test exponent at the tie and \(\rho_j\) its shell, then \(b_0=p^{-1/L}\) with \(L=a\varphi(p^j)\), and \(Q_F\) is the number of Definition~\ref{de:label}.
\end{proposition}

\begin{proof}
Suppose first that no tie occurs after the last marked stage \((h,l)\).
Consider the image of \(B_h\) under the stages from \((h,l)\) on, and compare it with the distance between the images of \(a_h\) and \(\alpha\).
Just before the power \(l\), the centered image of \(B_h\) lies in \(|w|\le R\), and the centered image of \(\alpha\) has norm \(\beta_l\).
After the power, the image of \(B_h\) has radius at most \(R^{n_l}\), and the separation is \(\beta_l^{n_l}\).
So the relative radius is at most \((R/\beta_l)^{n_l}\le R/\beta_l\le|D|b_0Q_F^{D-1}<b_0\), using \(\beta_l\ge\beta_l^{n_l-1}\ge Q_F/(|D|b_0)\) from \eqref{eq:Qproduct}.
All later inner powers are in the range \(i>h_{l'}\), since every marked stage precedes \((h,l)\).
At each later stage the disc of radius equal to the separation about the image of \(\alpha\) is mapped onto a disc of radius equal to the new separation, by Lemma~\ref{le:stages} and the absence of ties.
The image of \(B_h\) lies in that disc and contains the image of \(a_h\).
An analytic map from a disc of radius \(\rho\) onto a disc of radius \(\rho'\) is \(\rho'/\rho\)-Lipschitz on it, by rescaling and Lemma~\ref{le:compose}(3).
So the relative radius never increases, and \(\operatorname{rad}(B_i)/\varepsilon_i<b_0\) for all \(i>h\).
For large \(i\), \(F\) is a similarity on a disc about \(\alpha\) containing \(B_i\).
But \(F(B_i)=\mu^iU_F(\mathbb D)\) is the disc of radius \(Q_F^ib_0\) about \(\mu^i\), and \(|F(a_i)-F(\alpha)|=Q_F^i\), so the relative radius is exactly \(b_0\).
This contradiction shows that a tie occurs after the last marked stage.

By Lemma~\ref{le:firstevent} there is no tie after the first event.
A tie is an event, so the first event exists and is the tie found above, and every earlier test value is strictly above the largest shell.
Before the first event, the post-mark updates are therefore \(z\mapsto\beta_l^{n_l}(z/\beta_l)^{P_{n_l}}\) and \(\varepsilon_{i+1}=(b_0z_{i,M+1})^{P_D}\), and the pre-mark updates are \(z\mapsto z^{n_l}\).
Starting from \(\varepsilon_0=|\alpha|=1\), all distances are powers \(b_0^X\) with the integers of Definition~\ref{de:stages}.
At the tie \(b_0^a=\rho_j=p^{-1/\varphi(p^j)}\).
The formula for \(Q_F\) is \eqref{eq:Qproduct}.
\end{proof}

\subsection{Lifting a label}\label{su:rowlift}

Fix a label as in Definition~\ref{de:label}.
We construct the profiles with this label.

\begin{lemma}\label{le:autotests}
For every label:
\begin{enumerate}
\item every test before the tie has \(b_0^{X}>\rho_{v(n)}\), where \(X\) is its test exponent and \(n\) the exponent of its power;
\item \(v(Q_F)=E+A/L\), where \(E=v(D)+\sum_lv(n_l)\ge1\) and \(A=1+\sum_l(n_l-1)x_l\); moreover \(Q_F\le b_0/p\), \(\beta_l>Q_F\) for every \(l\), and \(b_0\ge\rho_1\);
\item define \(t_*\) by continuing the stage computation from the tie through the outer power of time \(k\), with \(\psi_{n_l}\) and \(\psi_D\) in place of the monomial updates; then \(t_*<\rho_1\beta_l\) for every \(l\), and \(t_*<1/p\);
\item for every \(l\), \(X_{i,l}\) increases strictly with \(i\).
\end{enumerate}
\end{lemma}

\begin{proof}
List the stages from \((0,M+1)\) on.
For a stage \(\varsigma\) put \(I_\varsigma=X_{i,l}-X_{i-1,l}\) if \(\varsigma=(i,l)\) is inner with \(i\ge1\), and \(I_\varsigma=Y_i-Y_{i-1}\) if it is outer, with \(Y_{-1}=0\).
The rules of Definition~\ref{de:stages} give \(I_{\varsigma'}=\mu_\varsigma I_\varsigma\) for consecutive stages, where the multiplier \(\mu_\varsigma\) is \(n_l\) at an inner stage with \(i\le h_l\), \(P_{n_l}\) at an inner stage with \(i>h_l\), and \(P_D\) at an outer stage.
For the inner stage with \(i=h_l+1\) this uses that the two affine rules agree at \(x_l\).
Since \(I_{(0,M+1)}=1\), all increments are positive integers, which gives (4).
Moreover \(x_l=\sum_{1\le i\le h_l}I_{(i,l)}\), the inner test exponent at \((i,l)\) is \(\sum_{h_l<i'\le i}I_{(i',l)}\), and the outer test exponent at time \(i\) is \(\sum_{i'\le i}I_{(i',M+1)}\).

(1) Let \(\varsigma\) be a test before the tie, at a power with \(P=P_n\ge p\), and let \(X\) be its test exponent.
Between two consecutive visits of this power the increment is multiplied by at least \(P\), so \(X<I_\varsigma(1+p^{-1}+p^{-2}+\cdots)=I_\varsigma p/(p-1)\).
The stage after \(\varsigma\) has increment \(PI_\varsigma\), and increments do not decrease, so \(PI_\varsigma\le I\), where \(I\) is the increment at the tie.
Also \(I\le a\le L\).
Hence \(X\varphi(P)<I_\varsigma P\le L\), that is, \(b_0^X>p^{-1/\varphi(P)}=\rho_{v(n)}\).

(2) The formula follows from \(v(b_0)=1/L\) and \(v(\beta_l)=x_l/L\).
The power of the tie has exponent divisible by \(p\), so \(|D|\prod|n_l|\le1/p\) and \(E\ge1\), and \(Q_F\le b_0/p\).
Since \(A\ge1+x_l\), \(v(Q_F)\ge1+A/L>x_l/L\).
Finally \(L\ge\varphi(p)=p-1\).

(3) The absolute input exponent does not decrease along the stages: \(n_lX\ge X\), \(n_lx_l+P_{n_l}(X-x_l)\ge X\) for \(X\ge x_l\), and \(P_D(X+1)>X\).
After the marked stage of \(l\) it is at least \(n_lx_l>x_l\) if \(x_l>0\); if \(x_l=0\), the tie has positive absolute exponent, since an inner test needs \(i\ge1\) and the outer test exponent at time \(0\) is \(1\).
So the absolute input at the tie is \(b_0^{X_*}\) with \(X_*>x_l\) for all \(l\).
By the computation in Lemma~\ref{le:firstevent}, the tie divides the absolute distance by at least \(p\), and later stages do not increase it.
So \(t_*\le b_0^{X_*}/p\), hence \(t_*/\beta_l<1/p\le\rho_1\) and \(t_*<1/p\).
\end{proof}

Write \(y=\beta_0z\) with \(\beta_0^L=p\) and \(|z|=1\), and work in the Laurent Tate algebra \(\mathcal L\) of the circle \(|z|=1\) over \(\Qp(\beta_0)\), as in Section~\ref{su:delayed}.
Its Gauss norm is multiplicative.
The strict leading-monomial estimates specialize pointwise on the circle; the equal-radius reduction and the width at the tie concern the Gauss norm, and after specialization a tie may give a smaller pointwise distance.
An element of \(\mathcal L\) has a \emph{leading monomial} \(\ell\) if it equals \(\ell(1+\epsilon)\) with \(\|\epsilon\|<1\), where \(\ell\) is a constant times a power of \(y\).
The \emph{open box} consists of tuples \((I_0,\ldots,I_M,\mu)\) with \(I_l=\mathrm{id}+V_l^\circ\), \(V_l^\circ\in z^2\mathcal L\langle z\rangle\), \(\|V_l^\circ\|<1\), and \(\mu\in\mathcal L\) of norm \(Q_F\).

\begin{lemma}\label{le:centers}
For \((I,\mu)\) in the open box there are unique \(c_1,\ldots,c_M\in\mathbb D\) with \(c_l=\mathsf T_{h_l}(c_{\pi(l)})\), where \(U_F\) is given by \eqref{eq:normalform}, \(S=U_F^D\), \(r=\sigma\mu^D\) and \(\mathsf T_i=S^i(r\,\cdot)\).
They depend analytically on the data, with Lipschitz constant \(1\) in the \(I_l\) and \(R/Q_F\) in \(\mu\).
\end{lemma}

\begin{proof}
A change of the centers by \(\eta\) changes each \(P_l\) by at most \(\eta\), since all maps are integral, hence \(U_F\) and \(S\) by at most \(b_0\eta\), and every \(\mathsf T_i\) by at most \(b_0\eta\).
Each \(\mathsf T_i\) is \(R\)-Lipschitz in its argument.
So the map \((c_l)\mapsto(\mathsf T_{h_l}(c_{\pi(l)}))\) contracts by \(\max(b_0,R)<1\).
A change of \(\mu\) by \(\Delta\mu\) changes \(r\) by at most \(R|\Delta\mu|/Q_F\), which gives the second constant, and a change of the \(I_l\) by \(\eta\) changes \(S\) by at most \(\eta\).
\end{proof}

\begin{lemma}\label{le:leading}
For \((I,\mu)\) in the open box and the centers of Lemma~\ref{le:centers}, put \(\alpha\) for the fixed point of \(S\).
\begin{enumerate}
\item For every stage up to the tie, \(P_l(a_i)-P_l(\alpha)\) has a leading monomial of norm \(b_0^{X_{i,l}}\), independent of \((I,\mu)\), and so has \(P_l(\alpha)-P_l(c_l)\), of norm \(\beta_l\).
The statements of Lemma~\ref{le:separation}(1)--(3) hold for \(i\le k\), with the Gauss norm.
\item \(\lambda=S'(\alpha)\) has a leading monomial \(\mu_*\) of norm \(Q_F\), independent of \((I,\mu)\).
\item At the tie the test value has a leading monomial \(\gamma y^a\) with \(|\gamma y^a|=\rho_j\), and \(a_{k+1}-\alpha\) has Gauss norm \(t_*\) and normalized reduction of width \(L\) in \(z\).
\item On the disc of radius \(t_*\) about \(\alpha\), \(S\) has strictly dominant linear term, and \(|S'|=Q_F\).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Induct along the stages, starting from \(a_0-\alpha=-\alpha\), with leading monomial \(-1\).
A map \(I_l\) multiplies differences by \(1\) plus a divided difference of \(V_l^\circ\), of norm less than \(1\), so it preserves leading monomials.
At a power \(l\) with \(i<h_l\), the incoming difference has norm \(z=b_0^{X_{i,l}}\).
Since \(c_l\in B_{h_l}\), \(|P_l(c_l)-P_l(\alpha)|\le\max(R,\varepsilon_{h_l})\), and \(\varepsilon_{h_l}\le\varepsilon_{i+1}\le b_0z\) by the Lipschitz bounds.
Also \(R<z\), since \(v(R)\ge Dv(Q_F)>A/L>X_{i,l}/L\).
So \(|P_l(c_l)-P_l(\alpha)|<z\), and the output difference has the leading monomial of the incoming one raised to \(n_l\).
This argument does not use the value of \(\beta_l\).
At \(i=h_l\), \(|P_l(a_{h_l})-P_l(c_l)|\le R<z\), so \(P_l(\alpha)-P_l(c_l)\) has the leading monomial \(-\ell\) of the incoming difference \(\ell\), and the output has leading monomial \(-(-\ell)^{n_l}\).
At \(i>h_l\) divide the incoming difference by \(P_l(\alpha)-P_l(c_l)\), obtaining \(w\) of norm \(b_0^{X_{i,l}-x_l}<1\).
Before the tie \(|w|\) is above the largest shell of \(n_l\), by Lemma~\ref{le:autotests}(1), or \(p\nmid n_l\).
In the product \((1+w)^{n_l}-1=\prod_\xi(w-(\xi-1))\), the factors with \(\xi\) of \(p\)-power order have leading monomial \(w\), and the others have constant leading term \(1-\xi\), with \(\prod(1-\xi)=n_l/P_{n_l}\), a unit.
So the output has leading monomial \((n_l/P_{n_l})\,w^{P_{n_l}}\) times the stored monomial raised to \(n_l\).
The outer step multiplies by \(y\), divides by \(U_F(\alpha)\), which has leading term \(1\), and is treated in the same way.
The statements on the discs \(B_i\) follow as in Lemma~\ref{le:separation}, since all comparisons there are strict.

(2) By the chain rule \(\lambda=DU_F(\alpha)^{D-1}y\prod_ln_l(P_l(\alpha)-P_l(c_l))^{n_l-1}\prod_lI_l'(\cdot)\), and the derivatives of the \(I_l\) have leading term \(1\).

(3) At the tie the factors of the root product with \(|\xi-1|<\rho_j\) have leading monomial \(w\), those with \(\xi\) of order \(p^j\) reduce to binomials \(\overline\gamma z^a-\overline{(\xi-1)}\) with both coefficients nonzero after normalization, and the others are constants.
So the normalized reduction is a monomial times a product of \(\varphi(p^j)\) binomials in \(z^a\), with lowest and highest exponents differing by \(a\varphi(p^j)=L\).
Multiplication by the stored monomials preserves the width.
After the tie every test value within time \(k\) is less than \(\rho_1\) by Lemma~\ref{le:firstevent}, so the remaining maps act with strictly dominant linear terms and preserve the width and the norm, which is \(t_*\) by Lemma~\ref{le:stages} for Gauss norms.

(4) Both \(t_*\) and \(R\) are less than every \(\rho_1\beta_l\), because \(R/\beta_l<Q_F^{D-1}\le1/p\le\rho_1\) and \(t_*<\rho_1\beta_l\) by Lemma~\ref{le:autotests}(3).
The outer relative radius is at most \(b_0\max(t_*,R)<\rho_1\).
Thus the whole disc of radius \(\max(t_*,R)\) is in the linear range.
\end{proof}

Fix \(\mu_*\) from Lemma~\ref{le:leading}(2), and restrict the open box by \(\|\mu/\mu_*-1\|<1\).
On the disc of radius \(t_*\) about \(\alpha\) the linearizing function \(\phi_*\) of \(S\), with \(\phi_*(S)=\lambda\phi_*\), \(\phi_*(\alpha)=0\), \(\phi_*'(\alpha)=1\), exists and is a similarity, by Lemma~\ref{le:leading}(4).
Extend it to \(\mathbb D\) by \(\phi_*=\lambda^{-n}\phi_*\circ S^n\) for any \(n\ge k+1\).

\begin{lemma}\label{le:update}
For \((I,\mu)\) in the box there are isometries \(I_l^+=\mathrm{id}+V_l^{\circ+}\) with \(\|V_l^{\circ+}\|\le\gamma:=R/Q_F\) and an invertible scalar \(\Lambda\in\mathcal L\) such that
\begin{equation}\label{eq:update}
 \phi_*\big(\mathsf T_{k+1}(t)\big)=\phi_*(a_{k+1})+\Lambda\big(P^+_{M+1}(t)-P^+_{M+1}(0)\big),
\end{equation}
where \(P^+\) is given by \eqref{eq:normalform} with the same centers and orders and the isometries \(I^+_l\).
The map \((I,\mu)\mapsto(I^+,\lambda)\) sends the closed box \(\|V_l^\circ\|\le\gamma\), \(\|\mu/\mu_*-1\|\le\eta_0\) into itself, where \(\eta_0=\max(\gamma,\|\lambda(\mathrm{id},\mu_*)/\mu_*-1\|)<1\), and its square contracts with factor \(\gamma\).
Every fixed point in the open box lies in the closed box.
\end{lemma}

\begin{proof}
Follow the composition \(t\mapsto rt\), then \eqref{eq:normalform} and the outer power at each time \(i=0,\ldots,k\), then \(\phi_*\).
Carry an expression \(v+\kappa X(t)\), where \(X\) maps \(\mathbb D\) onto \(\mathbb D\), \(X(0)=0\), \(X'(0)=1\), and \(|\kappa|\le R\); initially \(v=0\), \(\kappa=r\), \(X=t\).
At a step by an analytic map \(J\) with \(J'(v)\ne0\), replace \(v,\kappa\) by \(J(v),\kappa J'(v)\), and compose \(X\) with the normalized map \(x\mapsto(J(v+\kappa x)-J(v))/(\kappa J'(v))\), which is tangent to the identity.
Translations and affine maps have zero normalized error.
An old isometry \(I_l\) has normalized error at most \(R\), since its derivative is a unit and its higher Taylor coefficients are bounded by \(1\).
An unmarked inner power at time \(i\) acts on an input at distance at least \(\beta_l\) from its center, on all of \(B_i\), by Lemma~\ref{le:leading}(1).
Its normalized error is at most \(R/(|n_l|\beta_l)\le R/Q_F\), since \(Q_F\le|n_l|\beta_l^{n_l-1}\le|n_l|\beta_l\).
The outer power has normalized error at most \(R/|D|\le R/Q_F\).
The last map \(\phi_*\) acts on \(B_{k+1}\), which lies within \(\max(t_*,R)\) of \(\alpha\).
Its divided difference on increments of norm at most \(R\) is the limit of the products of the divided differences of \(S\) along the forward orbit, divided by \(\lambda\).
At each point within \(t_*\) of \(\alpha\) we have \(|S'|=Q_F\), and the Taylor coefficients of \(S\) are integral, so each factor has relative error at most \(|w|/Q_F\), where the increment \(w\) has norm at most \(RQ_F^{\nu}\) after \(\nu\) steps.
So its normalized error is at most \(R/Q_F\).
All derivatives used have norm at most \(1\), so \(|\kappa|\) never increases.

At the marked stage \((h_l,l)\) the input of the power vanishes at \(t=c_{\pi(l)}\), since \(\mathsf T_{h_l}(c_{\pi(l)})=c_l\).
So it equals \(\kappa(X(t)-X(c_{\pi(l)}))\).
Raise \(\kappa\) to the power \(n_l\), take \((X-X(c_{\pi(l)}))^{n_l}\) as the new coordinate, reset \(v=0\), and start the next isometry at the identity.
No derivative is divided at this step.
The marked stages occur in the order of \((h_l,l)\), and by the definition of the order of the marks, listing \(\pi(l)\) in increasing order of \((h_l,l)\) gives \(1,\ldots,M\).
Indeed the outgoing stream of \(\pi(l)\) is \(h_l\) followed by the outgoing stream of \(l\).
Since \(n_{\pi(l)}=n_l\), the composition has exactly the shape \eqref{eq:normalform} with centers \(c_1,\ldots,c_M\) in order.
This proves \eqref{eq:update} with \(\Lambda\) the last carried scalar, and a composition of maps tangent to the identity with errors at most \(\gamma\) has error at most \(\gamma\).

For the contraction, substitute for two inputs at distance \(d_*\) (the maximum of \(\|\Delta V^\circ\|\) and \(|\Delta\mu|/Q_F\)) the affine line through them, with a parameter on a disc of radius less than \(1/d_*\).
The estimates above hold uniformly on the line, because they used only the open box.
So the outputs \(I^+\) differ by at most \(\gamma d_*\), and \(\lambda/Q_F\) differs by at most \(d_*\).
If only \(\mu\) changes, the centers move by at most \(R|\Delta\mu|/Q_F\) by Lemma~\ref{le:centers}, so \(S\), \(\alpha\) and \(\lambda\) change by at most \(\gamma|\Delta\mu|\).
Hence \(\Delta\lambda/Q_F\le\max(\|\Delta V^\circ\|,\gamma|\Delta\mu|/Q_F)\), and after two steps every difference is at most \(\gamma d_*\).
The invariance of the closed box follows from the bound \(\gamma\) on the new isometries and the \(1\)-Lipschitz bound for \(\lambda\) in the isometries.
\end{proof}

\begin{proposition}\label{pr:scalarcount}
Let \((I,\mu)\) be the unique fixed point in the box, over \(\mathcal L\), with its centers, and put
\[
 \Phi=\phi_*(a_{k+1})-\Lambda/y .
\]
Then \(\Phi\) has Gauss norm \(t_*\) and normalized reduction of width \(L\), and it has exactly \(L\) zeros on the circle \(|y|=b_0\).
They are simple, algebraic, and form one Galois orbit, and each generates a totally ramified extension of degree \(L\).
At each zero, \(F=\phi_*/\phi_*(0)\) is a \(\sigma\)-fixed profile of order \(D\) with \(F(rt)=U_F(t)\), and \(F^m\) is a \(\sigma\)-fixed profile of order \(d\).
\end{proposition}

\begin{proof}
At the fixed point \(\lambda=\mu\) and \(P^+=P\).
Since \(\phi_*\) is a similarity near \(\alpha\), \(\phi_*(a_{k+1})\) has the leading reduction of \(a_{k+1}-\alpha\), of norm \(t_*\) and width \(L\) by Lemma~\ref{le:leading}(3).
We bound \(\Lambda\).
By \eqref{eq:update}, \(|\Lambda|\) is the radius of \(\phi_*(B_{k+1})\), which equals the radius of \(B_{k+1}\).
If \(M=0\) the bound \(|\Lambda|<b_0t_*\) below is the corresponding statement of Theorem~\ref{th:zerofree}.
Let \(M>0\), and follow \(B_h\) from the last marked stage \((h,l)\) as in the proof of Proposition~\ref{pr:labelnec}.
In the Gauss norm of \(\mathcal L\), the separation between the images of \(a_i\) and \(\alpha\) equals the radius of the image of the reference disc at every stage, including the tie, because the Gauss norm is multiplicative and the root products are computed factor by factor.
For \(j>k\), \(B_j\) lies within \(\max(t_*,R)\) of \(\alpha\) in Gauss norm.
This is strictly less than every \(\beta_l\) by Lemma~\ref{le:autotests}(3) and Lemma~\ref{le:separation}, and after specialization the same upper bound holds.
Therefore no centered factor vanishes on \(B_j\).
So the relative radius stays at most \((R/\beta_l)^{n_l}<b_0\), and \(|\Lambda|<b_0t_*\).
Hence \(\|\Lambda/y\|<t_*\), and \(\Phi\) has the reduction of \(\phi_*(a_{k+1})\).
Lemma~\ref{le:laurentcount} gives \(L\) zeros on the circle, counted with multiplicity, algebraic over \(\Qp(\beta_0)\).
The construction uses only \(y\) and operations defined over \(\Qp\), and all its fixed points are unique, so it commutes with continuous automorphisms of \(\Cp\) acting on \(y\), and the zeros form a union of Galois orbits.
Each zero has \(v(y)=1/L\), so its field has ramification index at least \(L\), and it has at least \(L\) distinct conjugates on the circle.
So there is one orbit of \(L\) simple zeros, each generating a totally ramified extension of degree \(L\).

At a zero, \eqref{eq:update} and \(\phi_*(\mathsf T_{k+1}(t))=\mu^{k+1}\phi_*(rt)\) give
\[
 \mu^{k+1}\phi_*(rt)=\phi_*(a_{k+1})+\frac\Lambda y\big(U_F(t)-1\big)=\frac\Lambda yU_F(t) .
\]
So \(\phi_*(0)=\mu^{-k-1}\Lambda/y\ne0\), and \(F=\phi_*/\phi_*(0)\) satisfies \(F(rt)=U_F(t)\), \(F(0)=1\), \(F(S)=\mu F\), hence \(F(1)=F(S(0))=\mu\), and \(F'(\alpha)\ne0\).
The inner map is \(F(rt)^D=S\) with \(r=\sigma\mu^D\), and \(\|F(rt)\|\le1\).
It remains to see \(F'(0)=U_F'(0)/r\ne0\), that is, that no power in \eqref{eq:normalform} has vanishing centered input at \(t=0\).
For \(h_l>0\) the centered input at \(0\) has norm \(z_{0,l}=1\).
At the fixed point \eqref{eq:chartshift} holds, because the carried coordinate before the marked stage \((h_l,l)\) is the new coordinate before the power \(\pi(l)\), which equals the old one.
With \(\mathsf T_0(0)=0\) it shows that a vanishing input at \(l\) with \(h_l=0\) forces one at \(\pi(l)\).
Around a cycle this reaches a positive letter, since the constant word \(0\) is excluded.
Finally \(F^m\) is a \(\sigma\)-fixed profile of order \(d\) by Theorem~\ref{th:extract}.
\end{proof}

\subsection{Proofs of the classification and the data}\label{su:rowproofs}

\begin{proof}[Proof of Theorem~\ref{th:rows}]
(1) Let \(f\) be a profile.
Theorem~\ref{th:normalform} gives its normal form, and Proposition~\ref{pr:labelnec} gives a label with \(b_0=p^{-1/L}\) and \(|\mu|=Q_F\).
The marks, orders and letters are intrinsic, and the tie is the first event.
If the extracted root has zero-free derivative, \(U_F'=rF'(rt)\) has no zeros and \(M=0\).
Conversely if \(M=0\), then \(U_F'\) has no zeros, so \(S'\) has none, and a zero \(w\) of \(F'\) would give \(F'(S^n(w))=0\) for all \(n\) by \(\mu F'=F'(S)S'\), hence \(F'(\alpha)=0\) by continuity, which is false.

(2) Existence.
At a fixed point of the update, just before the marked power \((h_l,l)\), the normalized carried input is \(P_{\pi(l)}\), because the update has installed the same isometries.
Restoring the carried scalar and subtracting the value at \(c_{\pi(l)}\) gives \eqref{eq:chartshift} for the constructed coordinates.
Proposition~\ref{pr:scalarcount} gives, for each of the \(L\) zeros \(y\), a profile \(F^m\) with coefficients in the complete field \(\Qp(y)\), since all iterations converge there.
We show that the constructed profile has the given label.
Each \(c_l\) is critical by \eqref{eq:normalform}.
Suppose the centered input of the power \(l\) vanishes at \(c_{j'}\), \(j'\ne l\).
By Lemma~\ref{le:leading}(1), on \(B_i\) with \(i\ne h_l\) that input has norm at least \(\beta_l\), so \(h_{j'}=h_l\).
By \eqref{eq:chartshift} with \(t=c_{\pi(j')}\), the centered input of the power \(\pi(l)\) vanishes at \(c_{\pi(j')}\).
Repeating, the incoming streams of \(c_l\) and \(c_{j'}\) agree, so \(c_l=c_{j'}\) as the common fixed point of the same contractions, a contradiction.
So the orders are exactly \(n_l\).
A further cyclic critical point would make some centered input vanish, and the same argument along its cycle identifies it with a mark.
So the marks of the profile are exactly \(c_1,\ldots,c_M\), with the given cycles.
The tie of the profile is the first event, which is the given tie by Lemma~\ref{le:autotests}(1) and the shell equality.
Their ordered centered Koenigs coordinates are intrinsic up to scalars.
Normalizing each intervening isometry to fix zero with derivative one successively fixes those scalar choices and determines the final factor \(y\) from \(U_F-1\).
This construction is over the coefficient field of \(F\): the marks are unique fixed points of the prescribed contractions, the charts are limits over that field, and the scalar normalizations are read from the Taylor coefficients.
Extraction places \(F\) over the coefficient field of \(f\).
Thus \(y\) lies in the coefficient field of \(f\), which proves that this field equals \(\Qp(y)\), the totally ramified field of degree \(L\), and shows that different values of \(y\) produce different profiles.
So the \(L\) profiles are distinct and conjugate under Galois, the profile has the given label, and \(L\) is its orbit size.

Uniqueness.
Let \(f'\) be any profile with the given label, with normal form \((I_l,y')\) and multiplier \(\mu'\).
By Proposition~\ref{pr:labelnec}, \(|y'|=b_0\), and by Lemma~\ref{le:leading}(2) at the point \(y'\), \(\mu'\) lies in the open box.
We claim that the update of Lemma~\ref{le:update} fixes \((I_l,\mu')\).
First \(\lambda=S'(\alpha)=\mu'\).
At the marked stage \((h_l,l)\) the carried input is \(P_l(\mathsf T_{h_l}(t))-P_l(c_l)\), which equals \(C_l(P_{\pi(l)}(t)-P_{\pi(l)}(c_{\pi(l)}))\) by \eqref{eq:chartshift}.
So each new coordinate before a power is an affine function of the old one.
Before the first power both are tangent to the identity at \(0\) and vanish there, so they agree.
After equal centered powers, which map \(\mathbb D\) onto \(\mathbb D\), the next new and old isometries are affinely related on \(\mathbb D\), and both fix \(0\) with derivative \(1\), so they agree.
For the last one use \(\phi_*=F/F'(\alpha)\) and \(F(\mathsf T_{k+1})=\mu'^{k+1}U_F\), which make the last coordinates affinely related.
So \((I_l,\mu')\) is a fixed point in the open box, hence the fixed point of Lemma~\ref{le:update} specialized at \(y'\).
Comparing constants in \eqref{eq:update} gives \(\Phi(y')=0\).
So \(f'\) is one of the constructed profiles.

(3) The normalized profiles are the level-one profiles of Theorem~\ref{th:strict} with \(m=1\), by Theorem~\ref{th:test}, that is, the zero-free label with \(m=1\), \(k=0\), \(j=1\).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{co:countable}]
(1) By Theorem~\ref{th:rows} every profile is determined by its label and a zero of a scalar equation with finitely many zeros.
Labels are finite combinatorial data, so they are countable.
There are infinitely many profiles outside the normalized class by Corollary~\ref{co:infinite}.

(2) This is Theorem~\ref{th:rows}(2).

(3) For \(p\mid D\) and odd \(p\), the word \((1)\) of order \(2\) has \(X_{1,1}=P\), \(x_1=P\), \(Y_1=1+2P\); the outer test at time \(1\) comes after the marked stage \((1,1)\), so it is a valid tie, at level \(v(D)\).
For \(p=2\) use order \(3\), with \(Y_1=1+3P\).
For \(p\nmid D\), the word \((1)\) of order \(p\) has \(Y_0=1\), \(X_{1,1}=1=x_1\), \(Y_1=p+1\), \(X_{2,1}=p+1\), and the inner test at time \(2\) has exponent \(p\).
At level \(1\) this gives \(L=p(p-1)\), \(Q_F=b_0\,|p|\,b_0^{p-1}=\rho_1/p\), and \(s=\psi_D(b_0)=b_0\).
In both cases \(c_1\) is a zero of \(U_F'\), so \(rc_1\) is a zero of \(F'\).
\end{proof}

We now define the quantities in Theorem~\ref{th:rowdata}.
The number \(t_*\) is that of Lemma~\ref{le:autotests}(3).
Starting from \(R\), multiply by \(|n_l|b_0^{X_{i,l}(n_l-1)}\) at each unmarked inner stage with \(i<h_l\), by \(|n_l|\beta_l^{n_l-1}\) at each unmarked inner stage with \(i>h_l\), by \(b_0|D|\) at each outer stage, and raise to the power \(n_l\) at each marked stage \((h_l,l)\), for all stages up to the outer stage of time \(k\).
Before raising at \((h_l,l)\), record the current value as \(C_l^*\).
Let \(\Lambda^*\) be the final value.
Put \(v_l=1\) if \(h_l>0\), and \(v_l=C^*_lv_{\pi(l)}\) if \(h_l=0\); this recursion terminates because the constant word \(0\) is excluded.

\begin{proof}[Proof of Theorem~\ref{th:rowdata}]
(1) The first three invariants follow from \(Q=Q_F^m\) and from \(\|U_F^n-1\|=\prod_{\xi^n=1}\|U_F-\xi\|=\psi_n(b_0)\), since \(U_F-1\) has zero constant term.
The carried scalar in the proof of Lemma~\ref{le:update} has norm \(\Lambda^*\) at the end, and \(|C_l|=C_l^*\) in \eqref{eq:chartshift}, because the derivatives used are those of Lemma~\ref{le:stages} on \(B_i\).
The image \(S^{k+1}(\mathbb D)\) is the disc of radius \(t_*\) about \(\alpha\), since \(\mathbb D\) is the disc of radius \(1=\varepsilon_0\) about \(\alpha\) and Lemma~\ref{le:stages} computes the images of reference discs exactly.
On it \(\phi_*\) is a similarity, so \(\phi_*(\mathbb D)=\mu^{-k-1}\phi_*(S^{k+1}(\mathbb D))\) is the disc of radius \(t_*Q_F^{-k-1}\) about \(0\).
With \(\phi_*(0)=\mu^{-k-1}\Lambda/y\) this gives \(\|F\|=b_0t_*/\Lambda^*\), and \(\|f\|=\|F\|^m\).
The chain rule in \eqref{eq:normalform} at \(t=0\) gives \(|U_F'(0)|=b_0\prod_l|n_l||P_l(0)-P_l(c_l)|^{n_l-1}\).
For \(h_l>0\) the distance is \(z_{0,l}=1\), and for \(h_l=0\) it is \(C_l^*v_{\pi(l)}\) by \eqref{eq:chartshift} at \(t=0\).
Then \(|f'(0)|=|m||U_F'(0)|/R\).

For the radius, let \(\mathcal N\ge2\); the case \(\mathcal N=1\) is Theorem~\ref{th:zerofree}.
Put \(T_0=b_0^{-D/(\mathcal N D-1)}\).
By Lemma~\ref{le:autotests}(2), \(Q_F\le b_0/p\) and \(b_0\ge\rho_1\), so
\[
 \frac R{Q_F}T_0^{\mathcal N}\le p^{1-D}\,b_0^{\,D-1-D\mathcal N/(D\mathcal N-1)}<1 .
\]
For \(D\ge3\) the exponent of \(b_0\) is positive.
For \(D=2\) it is \(-1/(2\mathcal N-1)\), and the bound is at most \(p^{-1+1/((p-1)(2\mathcal N-1))}<1\).
Run the normalization of Lemma~\ref{le:update} with inputs \(x\) of norm up to \(T_0^{\mathcal N}\).
Every map is then applied to increments of norm at most \(RT_0^{\mathcal N}<Q_F\), and all its error bounds hold with \(RT_0^{\mathcal N}\) in place of \(R\), with relative errors less than \(1\).
So the new isometries extend analytically to the disc of radius \(T_0^{\mathcal N}\) with strictly dominant linear terms, and at the fixed point they are the old ones.
On \(|t|\le T_0\), the centered coordinates \(P_l-P_l(c_l)\) then have strictly dominant leading monomial, since the constants \(P_l(c_l)\) have norm at most \(1\).
By induction \(\|P_{M+1}\|_{T_0}=T_0^{\mathcal N}\), and \(\|U_F-1\|_{T_0}=b_0T_0^{\mathcal N}=T_0^{1/D}>1\).
Then \(\|U-1\|_{T_0}=T_0^{m/D}=T_0^{1/d}\), which is the crossing of Theorem~\ref{th:tables}(1).
So \(T=T_0\).

(2) Since \(\phi_*\) is a similarity on \(S^{k+1}(\mathbb D)\), \(\deg F\) is the product of the degrees of the stage maps on the reference discs about the images of \(\alpha\), from radius \(1\) at time \(0\) through time \(k\).
The isometries have degree one.
For \(i\le h_l\) the reference disc of the power \(l\) has radius \(z_{i,l}\ge\beta_l\), so it contains the center, and the degree is \(n_l\).
For \(i>h_l\) the disc misses the center, and its degree is the number of \(n_l\)-th roots of unity \(\xi\) with \(|\xi-1|\le z_{i,l}/\beta_l\), a power of \(p\).
Each outer power acts on a disc of radius less than \(1\) about a unit, and its degree is likewise a power of \(p\).
At the tie the closed disc contains the roots of order \(p^j\), so the degree there is at least \(p\).
So \(\deg F=p^{\eta_{\rm deg}}\prod_ln_l^{h_l+1}\) with \(\eta_{\rm deg}\ge1\), and \(\deg f=m\deg F\) since reduction is multiplicative.
The power at the tie has exponent divisible by \(p\).
If \(M\ge1\), some cycle has \(\sum_l(h_l+1)\ge2\) over its marks, since its word is not the constant word \(0\), so \(\prod_ln_l^{h_l+1}\ge4\).
If moreover \(p\nmid D\), the tie is at an inner power with \(p\mid n_l\), and its cycle contributes at least \(p^2\).
\end{proof}

\begin{example}\label{ex:ternary}
Let \(p=d=3\), \(m=1\), so \(D=3\), and take the word \((1)\) of order \(2\) with the outer tie at time \(1\) and level \(1\).
Then \(a=7\), \(L=14\), \(b_0=3^{-1/14}\), \(x_1=3\), and \(v(Q_F)=1+4/14=9/7\).
The stage computation gives \(t_*=b_0^{21}\) and \(\Lambda^*=b_0^{153}\), so \(\|f\|=3^{131/14}\), and \(\deg f=36\).
By Theorem~\ref{th:rows} there are exactly \(14\) profiles with this label for each sign.
\end{example}

\subsection{Finite decisions}\label{su:rowdecide}

\begin{proof}[Proof of Theorem~\ref{th:rowdecide}(1)]
Let \(f\) have data \(\nu\).
Since \(Q_F\le s\) by Lemma~\ref{le:returns}(5), the index satisfies \(m\le w(Q)/w(s)\), where \(w(x)=-\log_px\).
For each such \(m\), \(b_0\) is determined by \(\psi_m(b_0)=\varrho\), because \(\psi_m\) is strictly increasing, and we check \(\psi_D(b_0)=s\).
By Theorem~\ref{th:rowdata}(1), \(\mathcal N=\prod n_l\) is determined by \(T\) and \(b_0\).
So there are at most \(\log_2\mathcal N\) marks, each with order at most \(\mathcal N\).
Each letter satisfies \(Q_F\le\beta_l\le\varepsilon_{h_l}\le s^{h_l}\), and at the tie \(\rho_1Q_F\le s^k\), since the test value is at most \(\varepsilon_k/\beta_l\) or \(b_0\varepsilon_k\).
So \(h_l\) and \(k\) are bounded, and \(Q_F=Q^{1/m}\) is known.
The labels compatible with these bounds are finitely many.
For each one compute \(L\) and the data of Theorem~\ref{th:rowdata}, which are rational powers of \(p\), and compare with \(\nu\).
By Theorem~\ref{th:rows} the profiles with data \(\nu\) are the orbits of the matching labels, of sizes \(L\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:rowdecide}(2)]
For each matching label the profiles are computable to any precision.
Over a finite extension containing \(\beta_0\), the centers, the isometries, \(\mu\), \(\phi_*\) and \(\Lambda\) are limits of contractions with the explicit factors \(\max(b_0,R)\), \(s\), \(R/Q_F\) and \(\gamma\) of Lemmas~\ref{le:centers} and~\ref{le:update}, with all divisions by elements of known leading monomial.
Laurent polynomials are dense in \(\mathcal L\), so \(\Phi\) and its derivatives are computable to any Gauss precision, and after normalization its Taylor coefficients about points of the circle are integral.
For a simple zero, the Newton map \(z\mapsto z-\Phi(z)/\Phi'(z_0)\) on a ball of radius \(\rho'<|\Phi'(z_0)|\) about \(z_0\) contracts with factor \(\rho'/|\Phi'(z_0)|\), and it maps the ball into itself if \(|\Phi(z_0)|<\rho'|\Phi'(z_0)|\).
These are strict inequalities, decided at finite precision.
Run them over balls with algebraic centers and increasing precision until \(L\) disjoint certified balls are found; this terminates because all \(L\) zeros are simple.
To decide which zeros give coefficients in \(K'\), convert each certified ball in \(z\) to the corresponding ball in \(y=\beta_0z\).
Take a finite normal field over \(K'\) containing \(\beta_0\) and the algebraic centers of the certified balls.
Each unique zero \(y\) lies in that field by the Newton contraction with the certified center.
Refine the \(y\)-balls and compare their Galois images with the certified balls until each image lies in a unique one of them.
Keep exactly those fixed by the entire Galois group.
This conversion is necessary because Galois can move \(\beta_0\).
By Theorem~\ref{th:rows}(2) and Theorem~\ref{th:extract}, a profile has coefficients in \(K'\) exactly when its zero \(y\) lies in \(K'\).
For the retained zeros compute the prefixes \((q,c_1,\ldots,c_n)\) of \(f=F^m\) to precision \(p^{-\ell}\), and list the balls of radius \(p^{-\ell}\) containing them.
This is \(\mathcal E_\ell(K',\nu)\).
Each set in the decreasing sequence of Theorem~\ref{th:tables}(3) contains \(\mathcal E_\ell(K',\nu)\), so the sequence has reached its eventual value as soon as it equals the computed set.
Distinct profiles have distinct prefixes by Theorem~\ref{th:tables}(2), so beyond a computable depth the finitely many prefixes lie in distinct balls, and each occupied ball has a single occupied ball of the next depth.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:rowtest}]
By Theorem~\ref{th:tables}(1), \(|c_i|(RT)^i\le T^{1/d}\), so
\[
 |c_ir^i|\le\min\big(MR^i,T^{1/d-i}\big),
\]
and both bounds decrease for \(i\ge2\).
The hypothesis gives \(|c_1r|=JR>|c_ir^i|\ge|ic_ir^i|\) for every \(i\ge2\).
So \(U'\) has strictly dominant constant term and no zero on \(\mathbb D\), by Lemma~\ref{le:units}.
Since \(U=U_F^m\) with \(U_F\) a unit, \(U_F'\) has no zero, and neither has \(F'\), by the argument in the proof of Theorem~\ref{th:rows}(1).
\end{proof}

\begin{proof}[Verification of Example~\ref{ex:rowtest}]
For \(L=3\) the zero-free label \(m=1\), \(k=1\), \(j=1\) at \(D=2\) gives \(Y_0=1\), \(Y_1=3\), \(t_*=\psi_2(1/2)=1/4\) and \(\Lambda^*=R(b/2)^2=b^4/16\), so \(\|f\|=b\,t_*/\Lambda^*=4/b^3=2^3\).
For \(L=7\), with \(k=2\), \(Y_2=7\), \(\Lambda^*=R(b/2)^3=b^5/32\) and \(\|f\|=8/b^4=2^{25/7}\).
In both cases \(J=b/R\) and \(T=b^{-2}\).
For the normalized order-eight profile, \(b_0=1/2\), \(Q_F=1/16\), \(R=2^{-32}\), \(t_*=\psi_8(1/2)=1/16\) and \(\Lambda^*=R/16\), so \(\|F\|=2^{31}\) and \(\|F^4\|=2^{124}\); also \(J=2^{29}\) and \(T=2^{8/7}\).
\end{proof}

\subsection{Addresses and the scale valuation}\label{su:membership}

\begin{proof}[Proof of Theorem~\ref{th:membership}(1)]
Disjointness is Lemma~\ref{le:returns}(2).
A mark \(c\) lies in the cylinder of every initial segment of its incoming stream, by following its cycle backwards, and in no other cylinder of the same length, by disjointness.
Let \(z\) be a critical point that is not a mark.
If \(z\in\mathsf T_i(x)\), then \(x\) is critical by Lemma~\ref{le:critgraph}(1), so the words of cylinders containing \(z\) correspond to walks ending at \(z\) in the critical graph.
A walk terminating at a nonmark cannot contain a repeated vertex, since it would then meet a cycle, and a cycle vertex has no other critical successor.
Its length is at most \(\#\mathcal C-1\).
By disjointness, for each length there is at most one cylinder containing \(z\), and the words of these cylinders are initial segments of each other.
The longest one is the required word.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:membership}(2)]
Take the word \((h)\) of order \(3\), \(h\ge1\), with \(D=2\).
The outer power is tame, so the stages give \(X_{i+1,1}=3X_{i,1}+1\) for \(i<h\), hence \(x_1=(3^h-1)/2\), and \(X_{h+1,1}=3x_1+1\).
The first test is the inner stage at time \(h+1\), with exponent \(X_{h+1,1}-x_1=3^h\), and it comes after the marked stage.
At level \(1\) this gives \(L=2\cdot3^h\).
By Lemma~\ref{le:autotests}(2), \(v(Q_F)=v(3)+(1+2x_1)/L=1+3^h/(2\cdot3^h)=3/2\).
Theorem~\ref{th:rows} gives one orbit of \(L\) profiles.
They are not normalized, since \(s=\psi_2(b_0)=b_0>|q|\).
The mark \(c\) satisfies \(c=\mathsf T_h(c)\), so it lies in \(\mathsf T_h(\mathbb D)\) and in no other \(\mathsf T_i(\mathbb D)\) by Lemma~\ref{le:returns}(1).
\end{proof}

The proof of Theorem~\ref{th:membership}(3) occupies the rest of the section.
By Theorem~\ref{th:rows}, a value \(V\) occurs exactly when some label other than the normalized one has \(m(E+A/L)=V\), with the notation of Lemma~\ref{le:autotests}(2).
A label with \(M\ge1\) never gives a normalized profile.
Indeed some letter is positive, so \(k\ge1\), and the outer test at time \(0\) is not the tie.
If \(p\mid D\), then \(b_0>\rho_{v(D)}\) by Lemma~\ref{le:autotests}(1), so \(s=b_0^{P_D}\); moreover \(L\ge P_D\varphi(p)\) since the increment after the outer stage of time \(0\) is \(P_D\), so \(v(s)\le1/(p-1)<v(q)\).
If \(p\nmid D\), then \(s=b_0\).
In both cases \(s>|q|\), and Theorem~\ref{th:test} applies.

\subsubsection*{An identity for the scale valuation}

Fix a label, and use the increments \(I_\varsigma\) of the proof of Lemma~\ref{le:autotests}.
Call a power \emph{wild} if its exponent is divisible by \(p\), and call a visit of an inner power \(l\) at time \(i\) \emph{active} if \(i\le h_l\) and \emph{inactive} otherwise; outer visits are inactive.
Let \(I\) be the increment at the tie, and \(a\) its test exponent.
Since the multipliers are \(n_l\) at active visits, \(P_{n_l}\) at inactive ones and \(P_D\) at outer ones, telescoping gives
\[
 I=1+\sum_{\text{active}}(n_l-1)I_\varsigma+\sum_{\text{inactive wild}}(P_\varsigma-1)I_\varsigma ,
\]
over the stages before the tie, where \(P_\varsigma\) is the \(p\)-part of the exponent of the power at \(\varsigma\).
The active visits of \(l\) contribute \((n_l-1)x_l\), so the first two terms add up to \(A\).
Also \(a=I+\sum I_\varsigma\) over the earlier inactive visits of the tie power.
Put \(c=(V/m-E)\varphi(p^j)\).
Then \(V=m(E+A/L)\) with \(L=a\varphi(p^j)\) is equivalent to \(A=ca\), and to
\begin{equation}\label{eq:valid}
 1=c+\sum_\varsigma\big(P_\varsigma-1+c\,\mathbf 1_{\varsigma\ \text{at the tie power}}\big)\frac{I_\varsigma}I ,
\end{equation}
where the sum runs over the inactive visits of wild powers before the tie.

An earlier visit of a wild power and the next visit of any wild power are separated by multipliers whose product is an integer at least the \(p\)-part of the first power.
This gives the following finite description of a label.
Read the visits of wild powers backwards from the tie, through the cyclic order of the wild powers in a lap, and stop at the earliest inactive visit of a wild power.
For each visit \(\varsigma\) record the integer \(r_\varsigma\), the increment at the next visit of a wild power divided by \(I_\varsigma\), and the \emph{digit} \(b_\varsigma\), which is the coefficient of \(I_\varsigma/I\) in \eqref{eq:valid} if \(\varsigma\) is inactive and \(0\) if it is active.
We call the resulting finite sequence the \emph{record} of the label.
The ratio \(r_\varsigma\) is the multiplier of \(\varsigma\) times the multipliers of the active tame visits before the next wild visit, so \(r_\varsigma\ge P_\varsigma\ge p\).
Along successive backward visits of the same wild power, the ratios do not decrease and the digits do not increase, because the set of active visits only grows backwards and \(n_l\) is a multiple of \(P_{n_l}\).
By \eqref{eq:valid}, the residuals \(y_0=1-c\) and \(y_\nu=r_\nu y_{\nu-1}-b_\nu\) along the record end with \(y=0\), at a positive digit unless the record is empty, in which case \(c=1\).

\subsubsection*{The search}

Enumerate \(m<V\), \(1\le E<V/m\), an ordered list of wild powers with positive valuations \(e_i\) summing to \(E\), appending the outer power with \(e=v(D)\) at the end of the list exactly when \(p\mid D\), a tie power and a level \(j\le e\) there.
This is finite, since \(V/m=E+A/L>1\).
For each choice put \(c=(V/m-E)\varphi(p^j)\) and \(C_0=\max_i(p^{e_i}-1+c)\), and search the records by a tree.
A node is a partial record with residual \(y\).
At a node with \(y=0\), accept and stop if the last digit is positive, or if the record is empty and \(c=1\); otherwise discard the node.
Discard nodes with \(y<0\).
At a node with \(y>0\), the next residual of any realization lies in \([0,C_0/(p-1)]\), since every later digit is at most \(C_0\) and the ratios are at least \(p\).
Thus try only integers \(r\) from the \(p\)-part of the current wild power up to \((C_0+C_0/(p-1))/y\), and take the digit to be \(0\) or the inactive digit of that power.
At each power require the new ratio to be at least its previous ratio and the new digit to be at most its previous digit, when a previous entry at that power exists.
Also discard the node if \(y\) is at least the sum obtained by repeating, for each wild power, its most recent ratio and digit forever in the backward order (with \(p^{e_i}\) and the inactive digit for powers not yet seen), divided successively by the products of the ratios.
This periodic sum is an exact rational number, and by the monotonicity above it bounds every continuation strictly, because a positive digit in it recurs.

The tree is finite.
All residuals have denominators dividing that of \(c\), so positive residuals are bounded below, and the ratios are bounded uniformly.
On an infinite branch each wild power would eventually keep a constant ratio and digit, by monotonicity and boundedness.
From then on, iterating the residual equation expresses the residual as the partial sum of the periodic digits divided by the successive products of the ratios, plus a remainder bounded by \(C_0/(p-1)\) divided by the last product.
The remainder tends to zero, so the residual equals the periodic sum, which the pruning excludes.

\subsubsection*{Realizing a record}

It remains to decide whether an accepted record comes from a label.
Call a choice made at the start of the search a \emph{setting}.
It consists of the index \(m\), the number \(E\), the list of wild powers in the order of a lap with their valuations, the tie power and the level \(j\).
A label \emph{realizes} a setting and a record if its index is \(m\), its wild powers in the order of a lap are the listed ones with the listed valuations, its tie lies at the tie power with level \(j\), and its record is the given one.

In this part we number the entries of a record chronologically.
Let a label realize a setting and a record with \(\nu_*\) entries.
Let \(\varsigma_0<\varsigma_1<\cdots<\varsigma_{\nu_*}\) be the visits of wild powers from the earliest inactive one up to the tie.
For \(0\le\nu<\nu_*\) the entry of \(\varsigma_\nu\) is the ratio \(r_\nu=I_{\varsigma_{\nu+1}}/I_{\varsigma_\nu}\) and the digit \(b_\nu\).
The visit \(\varsigma_{\nu_*}\) lies at the tie power, and, read from \(\varsigma_0\) to \(\varsigma_{\nu_*}\), the visits follow the cyclic order of the list in the forward direction.
Counting backwards from the tie power therefore determines the power of every \(\varsigma_\nu\) from the setting and \(\nu_*\).
Let \(\mathcal J\) be the set of stages \(\varsigma\) with \(\varsigma_0\le\varsigma<\varsigma_{\nu_*}\), and let \(\mathcal J_\nu\) be the set of stages with \(\varsigma_\nu\le\varsigma<\varsigma_{\nu+1}\).
As in the proof of Lemma~\ref{le:autotests}, the multiplier \(\mu_\varsigma\) of a stage is \(n_l\) at an active visit of an inner power \(l\), \(P_{n_l}\) at an inactive one, and \(P_D\) at an outer stage.
A mark is \emph{visible} if one of its visits in \(\mathcal J\) is active.

\begin{lemma}\label{le:recordbounds}
Let a label realize a setting and a record with \(\nu_*\) entries, and let \((k,l_*)\) be its tie.
\begin{enumerate}
\item Every letter is at most \(k\).
If the outer power is wild, then \(\varsigma_0=(0,M+1)\), and \(k\) is determined by the setting and \(\nu_*\).
\item Let the outer power be tame, and let \(H\) be the least letter of a wild mark.
Then \(\varsigma_0=(H+1,l_0)\), where \(l_0\) is the first wild mark of letter \(H\) in the order of a lap.
The setting and \(\nu_*\) determine which listed power is \(l_0\), and they determine \(k-H\).
Every wild letter lies in \([H,k]\).
\item For \(0\le\nu<\nu_*\), \(r_\nu=\prod_{\varsigma\in\mathcal J_\nu}\mu_\varsigma\).
Every stage of \(\mathcal J\) other than \(\varsigma_0,\ldots,\varsigma_{\nu_*-1}\) is a visit of a tame power.
Its multiplier is \(n_l\) if it is an active visit of an inner power \(l\), and \(1\) otherwise.
\item The number of visible marks is at most \(\sum_\nu\lfloor\log_2r_\nu\rfloor\), and the order of every visible mark divides some \(r_\nu\).
If the record is empty, no mark is visible.
\item A visible mark has letter at least \(1\) if the outer power is wild, and at least \(H+1\) if it is tame.
\end{enumerate}
\end{lemma}

\begin{proof}
The stages that carry increments are the stages from \((0,M+1)\) on.
An inner visit at time \(0\) is active, and an outer visit is inactive.
The tie comes after every marked stage \((h_l,l)\), so \(h_l\le k\) for every \(l\).
In every lap the wild powers are visited once each, in the order of the list.

(1) If the outer power is wild, the stage \((0,M+1)\) is an inactive visit of a wild power, and no earlier stage carries an increment.
So \(\varsigma_0=(0,M+1)\).
After it the wild visits run through the list lap by lap.
So the time of \(\varsigma_{\nu_*}\) is determined by \(\nu_*\) and the length of the list.

(2) A visit of a wild mark \(l\) at time \(i\ge1\) is inactive exactly when \(i>h_l\).
Since \(h_l\ge H\) for every wild mark, no wild visit before time \(H+1\) is inactive.
At time \(H+1\) the inactive wild visits are those of the wild marks of letter \(H\), and the first of them is \((H+1,l_0)\).
The visit \(\varsigma_0\) lies \(\nu_*\) steps before the tie power in the cyclic order of the list, and this determines the power \(l_0\).
The number of laps from \(\varsigma_0\) to \(\varsigma_{\nu_*}\) is then determined, and it equals \(k-H-1\).
Wild letters are at least \(H\) by the definition of \(H\), and at most \(k\) by the first paragraph.

(3) Consecutive stages satisfy \(I_{\varsigma'}=\mu_\varsigma I_\varsigma\), by the proof of Lemma~\ref{le:autotests}.
Multiplying over the stages of \(\mathcal J_\nu\) gives the product formula.
The visits \(\varsigma_0,\ldots,\varsigma_{\nu_*-1}\) are all the wild visits in \(\mathcal J\).
For a tame power the \(p\)-part of the exponent is \(1\).
So an inactive visit of a tame inner power has multiplier \(1\), and so has an outer stage when the outer power is tame.

(4) The multipliers are positive integers, and an active visit in \(\mathcal J_\nu\) contributes a factor \(n_l\ge2\) to \(r_\nu\).
So \(\mathcal J_\nu\) contains at most \(\lfloor\log_2r_\nu\rfloor\) active visits.
A visible mark has an active visit in \(\mathcal J\), and distinct marks have distinct visits, which gives the bound.
The order \(n_l\) of a visible mark divides the ratio \(r_\nu\) of a block \(\mathcal J_\nu\) that contains one of its active visits.
If the record is empty, then \(\nu_*=0\) and \(\mathcal J\) is empty.

(5) By (1) and (2), the inner visits in \(\mathcal J\) are at times at least \(1\) if the outer power is wild, and at least \(H+1\) if it is tame.
An active visit of \(l\) at time \(i\) has \(i\le h_l\).
\end{proof}

The next lemma bounds the orders of the wild cycles and removes the tame cycles that the record does not see.

\begin{lemma}\label{le:recordreduce}
Let a label \(\Lambda\) realize a setting and a record.
Replace the order of every wild cycle without a visible mark by the \(p\)-part of that order, and delete every tame cycle without a visible mark.
The result \(\Lambda^\circ\) is a label that realizes the same setting and record.
Its visible marks are those of \(\Lambda\), with the same letters, orders and visits.
Every tame cycle of \(\Lambda^\circ\) has a visible mark.
A wild cycle of \(\Lambda^\circ\) has order at most \(\max_\nu r_\nu\) if it has a visible mark, and order \(p^e\le p^E\) otherwise, where \(e\) is its listed valuation.
If \(\Lambda\) is not the normalized label, neither is \(\Lambda^\circ\).
\end{lemma}

\begin{proof}
The words of \(\Lambda^\circ\) are words of \(\Lambda\).
So they are primitive, no two of them are rotations of each other, and none is the constant word \(0\).
The new orders are powers of \(p\) with positive exponent, hence at least \(2\).
So \(\Lambda^\circ\) carries a decorated list.
Its outgoing streams are those of \(\Lambda\), so the remaining marks keep their relative order in a lap.
A wild cycle keeps the valuation of its order, and the remaining tame cycles are unchanged.
So the wild powers of \(\Lambda^\circ\), in the order of a lap and with their valuations, are the listed ones.
The letters are unchanged.
So every remaining visit keeps its status, and every remaining marked stage keeps its place relative to the tie.
The tie is therefore still a test stage after every marked stage, at the tie power and with level \(j\).
Hence \(\Lambda^\circ\) is a label with the given setting.

The arguments of Lemma~\ref{le:recordbounds}(1)--(2) apply to every label, and show that \(\varsigma_0\) depends only on the letters of the wild marks.
So the visits \(\varsigma_\nu\) are the same for \(\Lambda\) and \(\Lambda^\circ\), and they keep their statuses.
Their digits depend only on the status, the valuation and the tie power, so they are unchanged.
By Lemma~\ref{le:recordbounds}(3), a multiplier in \(\mathcal J\) could change only at an active visit of a wild cycle without a visible mark, or at a visit of a deleted tame cycle with multiplier different from \(1\).
Neither occurs, because these cycles have no active visit in \(\mathcal J\).
So every ratio is unchanged, and the record of \(\Lambda^\circ\) is the given one.
The visible marks are untouched.
A wild cycle with a visible mark has order at most \(\max_\nu r_\nu\) by Lemma~\ref{le:recordbounds}(4).

The normalized label is the zero-free label with \(m=1\), \(k=0\) and \(j=1\), by Theorem~\ref{th:rows}(3).
The labels \(\Lambda\) and \(\Lambda^\circ\) have the same index, tie time and level.
If \(\Lambda^\circ\) is normalized, the tie time is \(0\), and every letter of \(\Lambda\) is \(0\) by Lemma~\ref{le:recordbounds}(1).
Since the constant word \(0\) is excluded, \(\Lambda\) has no marks, and then \(\Lambda=\Lambda^\circ\).
\end{proof}

The remaining data of a label are its wild cycles and its tame cycles with a visible mark.
We first isolate the wild part.

\begin{definition}\label{de:skeleton}
Fix a setting and an accepted record with \(\nu_*\) entries.
A \emph{skeleton} is a finite set of primitive cyclic words, no two of which are rotations of each other and none equal to the constant word \(0\), each with an order divisible by \(p\), subject to one condition.
Order the positions of the words by their outgoing streams, and append the outer power if \(p\mid D\).
Then the valuations of the exponents of these powers, in this order, must be the listed valuations.
The positions are the \emph{wild marks}.
\end{definition}

For a skeleton, enumerate its wild visits starting with the first inactive one, and denote the first \(\nu_*+1\) of these by \(\varsigma_0<\cdots<\varsigma_{\nu_*}\).
Compute their stages, statuses and multipliers as for a label, and form \(\mathcal J\) and \(\mathcal J_\nu\) from these visits.
The visit \(\varsigma_{\nu_*}\) is the candidate tie, whose power, time and test conditions are checked in Proposition~\ref{pr:realize}.
Let \(\mathsf W_1<\cdots<\mathsf W_{M_{\rm w}}\) be the outgoing streams of the wild marks, in the lexicographic order of sequences of nonnegative integers.
For \(0\le g\le M_{\rm w}\) the \emph{gap} \(\mathsf G_g\) is the set of sequences \(\mathsf X\) with \(\mathsf W_g<\mathsf X<\mathsf W_{g+1}\), where the conditions involving \(\mathsf W_0\) and \(\mathsf W_{M_{\rm w}+1}\) are omitted.
For a gap \(\mathsf G_g\) and a time \(i\), the \emph{tame stage} \((i,\mathsf G_g)\) is placed in the lap of time \(i\) after the stages of the first \(g\) wild marks and before the stages of the other wild marks and the outer stage.
An \emph{edge} is a pair \(\mathsf e=(\mathsf G,h)\) of a gap and a letter.
For \(0\le\nu<\nu_*\) let \(\mathsf a_\nu(\mathsf e)\) be the number of times \(i\) with \(1\le i\le h\) such that \((i,\mathsf G)\in\mathcal J_\nu\).
The edge is \emph{visible} if some \(\mathsf a_\nu(\mathsf e)\) is positive, and \emph{admissible} if the tame stage \((h,\mathsf G)\) precedes \(\varsigma_{\nu_*}\).
A visible edge has \(h\ge1\).

Let a label realize the setting and the record.
Its wild cycles with their orders form a skeleton, the \emph{skeleton of the label}, and the visits \(\varsigma_\nu\) of the label are those of its skeleton.
A tame mark with letter \(h\) whose outgoing stream lies in \(\mathsf G\) has the \emph{edge} \((\mathsf G,h)\).
Its visits are placed in each lap as the tame stages \((i,\mathsf G)\).
So \(\mathsf a_\nu\) of its edge is the number of its active visits in \(\mathcal J_\nu\), the mark is visible exactly when its edge is visible, and its marked stage precedes the tie exactly when its edge is admissible.
By Lemma~\ref{le:recordbounds}(3),
\begin{equation}\label{eq:ratioproduct}
 r_\nu=\mu_{\varsigma_\nu}\prod_{\text{tame marks}}n_l^{\,\mathsf a_\nu(\mathsf e_l)},
\end{equation}
where \(\mathsf e_l\) is the edge of the tame mark \(l\), and only visible tame marks contribute.

\begin{lemma}\label{le:translate}
Let the outer power be tame, and let \(\Lambda\) realize a setting and a record, with every tame cycle containing a visible mark.
Let \(H\) be the least letter of a wild mark, and let \((k,l_*)\) be the tie.
Put \(\vartheta(h)=h-H+1\) for \(h\ge H\) and \(\vartheta(h)=0\) for \(h<H\), and apply \(\vartheta\) letterwise to words and streams.
Write \(\mathsf X_l\) for the outgoing stream of a mark \(l\).
\begin{enumerate}
\item For every mark \(l\) and every wild mark \(w\ne l\), \(\vartheta\mathsf X_l<\vartheta\mathsf X_w\) exactly when \(\mathsf X_l<\mathsf X_w\), and \(\vartheta\mathsf X_l\ne\vartheta\mathsf X_w\).
\item The translated wild cycles, with the same orders, form a skeleton, and its wild marks come in the same order as in \(\Lambda\).
Its least letter is \(1\), its first inactive wild visit is \((2,l_0)\), and its visit \(\varsigma_{\nu_*}\) is \((k-H+1,l_*)\).
This is a test stage that comes after every marked stage of a wild mark.
\item The shift \((i,l)\mapsto(i-H+1,l)\) carries the visits \(\varsigma_\nu\) of \(\Lambda\) to those of the translated skeleton, and it preserves their statuses and multipliers.
\item Let a tame mark of \(\Lambda\) have letter \(h\) and outgoing stream in the gap \(\mathsf G\).
Then its translated stream lies in the gap of the same index of the translated skeleton.
The translated edge \((\mathsf G,\vartheta(h))\) is admissible, and its numbers \(\mathsf a_\nu\) are the numbers of active visits of the mark in the blocks \(\mathcal J_\nu\) of \(\Lambda\).
\item The translated words of the tame cycles with no letter below \(H\) are primitive.
No two of them are rotations of each other, and none is a rotation of a translated wild word.
Every translated tame word has a letter at least \(2\).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The letters of a wild stream are at least \(H\), and \(\vartheta\) is strictly increasing on \([H,\infty)\).
If \(\mathsf X_l\ne\mathsf X_w\), let \(\iota\) be the first index at which they differ.
The earlier letters agree and remain equal after translation.
If the letter of \(\mathsf X_l\) at \(\iota\) is at least \(H\), translation preserves the strict comparison at \(\iota\).
If it is less than \(H\), it is less than the letter of \(\mathsf X_w\), and its image \(0\) is less than the image of that letter, which is at least \(1\).
So the translated streams first differ at \(\iota\), in the same direction.
Distinct marks have distinct outgoing streams, so \(\mathsf X_l\ne\mathsf X_w\) always holds.

(2) The letters of the wild words are at least \(H\), and \(\vartheta\) is injective there.
So the translated wild words are primitive, no two are rotations of each other, and their letters are at least \(1\).
The orders are unchanged, and by (1) applied to pairs of wild marks the order of the wild marks is unchanged.
So the translated wild cycles form a skeleton.
Its least letter is \(\vartheta(H)=1\).
By the argument of Lemma~\ref{le:recordbounds}(2), its first inactive wild visit is at time \(2\), at the first wild mark of translated letter \(1\).
The wild marks of translated letter \(1\) are those of letter \(H\), in the same order, so this visit is \((2,l_0)\).
The wild visits of \(\Lambda\) from \((H+1,l_0)\) and those of the skeleton from \((2,l_0)\) run through the same list lap by lap.
So the \(\nu_*\)-th of them is \((k-H+1,l_*)\).
In \(\Lambda\) the tie is a test stage, so \(k>h_{l_*}\), and hence \(k-H+1>\vartheta(h_{l_*})\).
For a wild mark \(w\) the marked stage \((h_w,w)\) precedes \((k,l_*)\), and since \(h_w\ge H\), the stage \((\vartheta(h_w),w)\) precedes \((k-H+1,l_*)\).

(3) The visits \(\varsigma_\nu\) of \(\Lambda\) have times at least \(H+1\), and by (2) the shift carries them to the visits of the skeleton.
For a wild mark \(w\) and \(i\ge H+1\), the visit at time \(i\) is inactive exactly when \(i>h_w\), that is, when \(i-H+1>\vartheta(h_w)\).
The multiplier of a wild visit is the order of its cycle if the visit is active, and the \(p\)-part of that order if it is inactive.
The outer power is tame, so no outer stage is a wild visit.

(4) The first statement is (1).
A visit \((i,l)\) of the mark at a time \(i\le H\) precedes \(\varsigma_0=(H+1,l_0)\) and is not in \(\mathcal J\).
For \(i\ge H+1\), the comparisons of \((i,l)\) with the wild stages depend on the times and on the gap.
They are preserved when all times are lowered by \(H-1\).
Hence \((i,l)\in\mathcal J_\nu\) exactly when the tame stage \((i-H+1,\mathsf G)\) of the skeleton lies in its block \(\mathcal J_\nu\).
If \(h\ge H\), the visit \((i,l)\) with \(i\ge H+1\) is active exactly when \(i-H+1\le\vartheta(h)\).
The tame stage at time \(1\) precedes the first inactive visit \((2,l_0)\) of the skeleton.
So the active visits of the mark in \(\mathcal J_\nu\) correspond to the times counted by \(\mathsf a_\nu(\mathsf G,\vartheta(h))\).
If \(h<H\), the mark has no active visit at a time \(i\ge H+1\), and \(\mathsf a_\nu(\mathsf G,0)=0\).
For admissibility, the marked stage \((h,l)\) precedes the tie in \(\Lambda\).
If \(h\ge H\), lowering the times by \(H-1\) shows that \((\vartheta(h),\mathsf G)\) precedes \((k-H+1,l_*)\).
If \(h<H\), the tame stage \((0,\mathsf G)\) precedes \((k-H+1,l_*)\), since \(k-H+1\ge2\).

(5) On words with all letters at least \(H\), translation is a letterwise injection.
It therefore preserves primitivity, and two such words are rotations of each other after translation exactly when they are before.
The wild words have all letters at least \(H\).
Every tame cycle has a visible mark, whose letter is at least \(H+1\) by Lemma~\ref{le:recordbounds}(5), and its translated letter is at least \(2\).
\end{proof}

The translation may change the increment at \(\varsigma_0\), since the stages before it change.
It does not change the ratios, which by Lemma~\ref{le:recordbounds}(3) are products of multipliers in \(\mathcal J\).

We now describe the tame cycles by walks between gaps.
For a word \(u=(u_1,\ldots,u_\kappa)\), the \emph{cycle} of \(u\) has positions \(1,\ldots,\kappa\), read modulo \(\kappa\).
The position \(\iota\) has letter \(u_\iota\) and predecessor \(\iota+1\).
Its outgoing stream is \(\mathsf X_\iota=(u_{\iota-1},u_{\iota-2},\ldots)\), and its incoming stream is \(\mathsf Y_\iota=(u_\iota,u_{\iota+1},\ldots)\).
Thus \(\mathsf X_{\iota+1}=u_\iota\mathsf X_\iota\), the sequence \(\mathsf X_\iota\) preceded by the letter \(u_\iota\).
In the convention of Definition~\ref{de:stages}, where the predecessor of a position is the previous one, the cycle of \(u\) is the cyclic word \((u_\kappa,\ldots,u_1)\).
Reversal preserves primitivity and the relation of being rotations of each other.
For a cycle of marks \(c_1,\ldots,c_\kappa\) of a label, with \(c_{\iota+1}\) the predecessor of \(c_\iota\), take \(u_\iota\) to be the letter of \(c_\iota\).
Then \(\mathsf X_\iota\) and \(\mathsf Y_\iota\) are the outgoing and incoming streams of \(c_\iota\), and \(u\) is the initial segment of length \(\kappa\) of the incoming stream of \(c_1\).
For a skeleton let \(\mathcal Q\) be the set of words \(u\) such that \(uuu\cdots\) is the incoming stream of a wild mark.
A wild mark whose cycle has length \(\kappa_w\) has incoming stream \(vvv\cdots\), where \(v\) is a word of length \(\kappa_w\) that is not a proper power.
So \(\mathcal Q\) is the finite union of the sets \(\{v^n:n\ge1\}\) over the wild marks.

\begin{definition}\label{de:gapgraph}
The \emph{gap graph} of a skeleton has the gaps as vertices.
For every admissible edge \(\mathsf e=(\mathsf G,h)\) it has an arrow labeled \(h\) from \(\mathsf G\) to the gap \(\mathsf e^+\) that contains \(h\mathsf X\) for every \(\mathsf X\in\mathsf G\), given by Lemma~\ref{le:gapgraph}(1).
The arrow is visible or invisible with its edge.
A \emph{cycle datum} \(\mathsf C\) is an order \(n\ge2\) prime to \(p\), together with admissible visible edges \(\mathsf e_1,\ldots,\mathsf e_{M_{\mathsf C}}\), \(M_{\mathsf C}\ge1\), in a cyclic order.
Its \emph{language} \(\mathcal M(\mathsf C)\) is the set of strings \(\mathsf e_1\mathsf w_1\mathsf e_2\mathsf w_2\cdots\mathsf e_{M_{\mathsf C}}\mathsf w_{M_{\mathsf C}}\) of admissible edges with three properties.
The string is a closed walk in the gap graph, every \(\mathsf w_i\) is a string of invisible edges, and the word of letters is not in \(\mathcal Q\).
\end{definition}

\begin{lemma}\label{le:gapgraph}
Fix a skeleton.
\begin{enumerate}
\item For a gap \(\mathsf G\) and a letter \(h\), all sequences \(h\mathsf X\) with \(\mathsf X\in\mathsf G\) lie in one gap.
In particular none of them is a wild stream.
\item Let \(u\) be a word.
Some outgoing stream \(\mathsf X_\iota\) of its cycle is a wild stream exactly when \(u\in\mathcal Q\).
\item Let \(u\notin\mathcal Q\) be a word of length \(\kappa\), and let \((\mathsf V_\iota,u_\iota)\), \(1\le\iota\le\kappa\), be edges with \(\mathsf V_{\iota+1}=(\mathsf V_\iota,u_\iota)^+\) for all \(\iota\), where \(\mathsf V_{\kappa+1}=\mathsf V_1\).
Then \(\mathsf X_\iota\in\mathsf V_\iota\) for every \(\iota\).
\item Let a label with this skeleton realize the setting and the record.
Let \(c_1,\ldots,c_\kappa\) be a tame cycle, with \(c_{\iota+1}\) the predecessor of \(c_\iota\).
Then the edges of \(c_1,\ldots,c_\kappa\) form a closed walk in the gap graph, and its word \(u\) is not in \(\mathcal Q\).
If \(c_1\) is visible, the walk lies in \(\mathcal M(\mathsf C)\), where \(\mathsf C\) is the order of the cycle with the edges of its visible marks in the order \(c_1,c_2,\ldots\).
\item Every language \(\mathcal M(\mathsf C)\) is regular over the finite alphabet of admissible edges.
One can decide whether it is empty or finite, and list it when it is finite.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let \(\mathsf X\in\mathsf G\), and compare \(h\mathsf X\) with a wild stream \(\mathsf W\).
Let \(w\) be the wild mark with stream \(\mathsf W\), and \(w'\) its successor on its cycle, which is a wild mark.
The outgoing stream of \(w\) is the letter of \(w'\) followed by the outgoing stream of \(w'\).
If \(h\) differs from the letter of \(w'\), the comparison is decided by \(h\).
If \(h\) equals it, \(h\mathsf X\) compares with \(\mathsf W\) as \(\mathsf X\) compares with the wild stream of \(w'\), and this is fixed by the gap \(\mathsf G\).
In both cases the comparison is strict and depends only on \(\mathsf G\) and \(h\).

(2) Extend the cycle of \(u\) to the two-sided periodic sequence \(s\) with \(s_n=u_{\iota+n}\), for a fixed position \(\iota\).
Its terms of negative index form \(\mathsf X_\iota\), and its terms of nonnegative index form \(\mathsf Y_\iota\).
A wild mark gives a two-sided periodic sequence in the same way.
Two periodic two-sided sequences that agree at all negative indices agree everywhere, since \(s_n=s_{n-N}\) for a common multiple \(N\) of their periods.
The same holds for nonnegative indices.
So \(\mathsf X_\iota\) is the outgoing stream of a wild mark \(w\) exactly when \(\mathsf Y_\iota\) is its incoming stream.
The incoming stream of the predecessor of a mark is the incoming stream of the mark without its first letter.
The sequence \(\mathsf Y_1=\mathsf Y_{\kappa+1}=uuu\cdots\) is obtained from \(\mathsf Y_\iota\) by deleting its first \(\kappa+1-\iota\) letters, where \(\kappa\) is the length of \(u\).
Hence, if \(\mathsf Y_\iota\) is the incoming stream of \(w\), then \(\mathsf Y_1\) is the incoming stream of a wild mark on the cycle of \(w\), and \(u\in\mathcal Q\).
Conversely, if \(u\in\mathcal Q\), then \(\mathsf Y_1\) is an incoming stream of a wild mark, and \(\mathsf X_1\) is its outgoing stream.

(3) By (2), no \(\mathsf X_\iota\) is a wild stream.
Fix \(\iota\) and a wild mark \(w\) with stream \(\mathsf W\).
We show that \(\mathsf X_\iota\) lies on the same side of \(\mathsf W\) as the gap \(\mathsf V_\iota\).
We use induction on the index of the first letter at which \(\mathsf X_\iota\) and \(\mathsf W\) differ, over all pairs \((\iota,w)\).
The first letter of \(\mathsf X_\iota=u_{\iota-1}\mathsf X_{\iota-1}\) is \(u_{\iota-1}\), and \(\mathsf V_\iota\) is the gap containing \(u_{\iota-1}\mathsf X\) for \(\mathsf X\in\mathsf V_{\iota-1}\).
If they differ at the first letter, the side of \(\mathsf W\) is decided by comparing \(u_{\iota-1}\) with the first letter of \(\mathsf W\), for \(\mathsf X_\iota\) and for the gap alike.
Otherwise \(u_{\iota-1}\) is the letter of the successor \(w'\) of \(w\), and \(\mathsf X_{\iota-1}\) first differs from the stream of \(w'\) one letter earlier.
By induction \(\mathsf X_{\iota-1}\) lies on the same side of the stream of \(w'\) as \(\mathsf V_{\iota-1}\).
By the proof of (1), \(\mathsf X_\iota\) and \(\mathsf V_\iota\) then lie on the same side of \(\mathsf W\).
A sequence that is not a wild stream lies in the gap determined by its comparisons with all wild streams, so \(\mathsf X_\iota\in\mathsf V_\iota\).

(4) Distinct marks have distinct outgoing streams, so no \(\mathsf X_\iota\) is a wild stream, and \(u\notin\mathcal Q\) by (2).
The predecessor \(c_{\iota+1}\) has outgoing stream \(u_\iota\mathsf X_\iota\), which lies in \((\mathsf V_\iota,u_\iota)^+\) by (1), where \(\mathsf V_\iota\) is the gap of \(\mathsf X_\iota\).
The marked stage of every mark precedes the tie, so every edge is admissible.
The invisible marks give invisible edges, so the walk has the form required in \(\mathcal M(\mathsf C)\).

(5) For gaps \(\mathsf G\) and \(\mathsf G'\), the strings of invisible admissible edges that form a walk from \(\mathsf G\) to \(\mathsf G'\) are accepted by the finite automaton whose states are the gaps.
So they form a regular language.
The closed walks of the form in Definition~\ref{de:gapgraph} are concatenations of the one-letter strings \(\mathsf e_i\) and of such walk languages between the target of \(\mathsf e_i\) and the source of \(\mathsf e_{i+1}\), cyclically.
So they form a regular language.
The set \(\mathcal Q\) is a finite union of languages \(\{v^n:n\ge1\}\), hence regular, and so is its complement relative to the words over the finite alphabet of admissible letters.
Its preimage under the map that sends a string of edges to its word of letters is regular.
The intersection of two regular languages is regular, and an automaton for it is constructed explicitly.
All comparisons of periodic streams needed here are decided by comparing their first \(\kappa\kappa'\) letters, where \(\kappa\) and \(\kappa'\) are periods.

Let a deterministic automaton with \(Z\) states accept \(\mathcal M(\mathsf C)\).
An accepted string of length at least \(Z\) passes a state twice.
Repeating the part between the two passages gives infinitely many accepted strings.
Conversely, if the language is infinite, take an accepted string of length at least \(Z\) of least length.
If its length were at least \(2Z\), some state would repeat among its first \(Z+1\) states.
Deleting the part between the two passages would give a shorter accepted string of length at least \(Z\).
So the language is infinite exactly when it contains a string with length in \([Z,2Z)\).
If it is finite, all its strings have length less than \(Z\), and they are listed by testing all such strings.
\end{proof}

\begin{lemma}\label{le:pump}
Fix a skeleton and a cycle datum \(\mathsf C\) with \(\mathcal M(\mathsf C)\) infinite.
\begin{enumerate}
\item For every \(N_1\), \(\mathcal M(\mathsf C)\) contains a walk whose word is primitive, of length greater than \(N_1\), and not the constant word \(0\).
\item Given finitely many cycle data \(\mathsf C_1,\ldots,\mathsf C_{n'}\) with infinite languages and an integer \(N_1\), there are walks \(\omega_i\in\mathcal M(\mathsf C_i)\) whose words are primitive and of pairwise distinct lengths greater than \(N_1\).
These words are pairwise not rotations of each other, and none is a rotation of a word of length at most \(N_1\).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let a deterministic automaton with \(Z\) states accept \(\mathcal M(\mathsf C)\), and take an accepted string of length at least \(Z\).
It passes a state twice, so it is \(xyz\) with \(y\) nonempty, and \(xy^\beta z\) is accepted for every \(\beta\ge0\).
Every string in \(\mathcal M(\mathsf C)\) contains exactly \(M_{\mathsf C}\) visible edges.
So \(y\) contains no visible edge, since otherwise \(xy^2z\) would contain more.
The string begins with the visible edge \(\mathsf e_1\), so \(y\) lies inside one of the strings \(\mathsf w_i\).
Let \(g_1,\ldots,g_{M_{\mathsf C}}\) be the lengths of \(\mathsf w_1,\ldots,\mathsf w_{M_{\mathsf C}}\) in \(xy^\beta z\).
As \(\beta\) grows, \(g_i\) grows without bound and the others stay fixed.
Fix \(\beta\) such that \(g_i\) is strictly larger than every other \(g_{i'}\), and the length is greater than \(N_1\).

Let \(u\) be the word of \(xy^\beta z\), of length \(\kappa\), and suppose that \(u=v^n\) with \(n\ge2\).
Put \(\kappa'=\kappa/n\).
Since \(u\notin\mathcal Q\), Lemma~\ref{le:gapgraph}(3) shows that the \(\iota\)-th edge of the walk is \((\mathsf G(\mathsf X_\iota),u_\iota)\), where \(\mathsf G(\mathsf X)\) denotes the gap of \(\mathsf X\).
The streams \(\mathsf X_\iota\) and the letters \(u_\iota\) depend only on \(\iota\) modulo \(\kappa'\).
So the cyclic string of edges is invariant under rotation by \(\kappa'\).
This rotation permutes the positions of the visible edges, and it fixes none of them, since \(\kappa'\) is not a multiple of \(\kappa\).
It carries the invisible string after a visible edge to the invisible string after the image of that edge, of the same length.
The uniquely longest string \(\mathsf w_i\) would be carried to a different string of the same length.
This contradiction shows that \(u\) is primitive.
The word contains the letter of \(\mathsf e_1\), which is at least \(1\) because \(\mathsf e_1\) is visible.

(2) Choose \(\omega_1\) by (1) with length greater than \(N_1\), then \(\omega_2\) with length greater than that of \(\omega_1\), and so on.
Rotation preserves length, so words of distinct lengths are not rotations of each other.
\end{proof}

\begin{proposition}\label{pr:realize}
There is an algorithm that decides, for a setting and an accepted record, whether some label realizes them, and that produces such a label when one exists.
\end{proposition}

\begin{proof}
Let \(\nu_*\) be the number of entries, \(r_{\max}=\max_\nu r_\nu\), with \(r_{\max}=1\) for the empty record, and \(B=\sum_\nu\lfloor\log_2r_\nu\rfloor\).
If the outer power is wild, let \(k_*\) be the time reached by advancing \(\nu_*\) wild visits from the outer visit at time \(0\).
If it is tame, let \(k_*\) be the time of the \(\nu_*\)-th wild visit after a first inactive visit at time \(2\), at the power determined in Lemma~\ref{le:recordbounds}(2).
A \emph{frame} consists of the following data.
\begin{itemize}
\item A skeleton with letters in \([0,k_*]\), in which the order of every cycle is at most \(\max(p^E,r_{\max})\).
\item At most \(B\) \emph{visible tame marks}, each given by an edge \((\mathsf G,h)\) of the skeleton with \(0\le h\le k_*\) and an order \(n\ge2\) prime to \(p\) with \(n\le r_{\max}\).
\item A partition of the visible tame marks into classes with a cyclic order on each class, such that the marks of a class have the same order.
Each class, with its order and its edges in the cyclic order, is a cycle datum.
\end{itemize}
The number of wild marks is the number of listed inner wild powers, which is at most \(E\).
All letters, orders and counts are bounded, and there are at most \(E+1\) gaps.
So there are finitely many frames, and they can be listed.
A frame \emph{passes} if the following checks succeed.
\begin{enumerate}
\item[(F1)] If the outer power is wild, the power \(\nu_*\) steps before the tie power in the cyclic order of the list is the outer power.
If it is tame, the least letter of the skeleton is \(1\), and the first wild mark of letter \(1\) is the power determined in Lemma~\ref{le:recordbounds}(2).
In both cases \(\varsigma_{\nu_*}\) is at the tie power at time \(k_*\), it is a test stage, every marked stage of a wild mark precedes it, and \(j\) is at most the valuation of the tie power.
\item[(F2)] The edge of every visible tame mark is admissible and visible.
\item[(F3)] For \(0\le\nu<\nu_*\), the visit \(\varsigma_\nu\) of the skeleton is active exactly when \(b_\nu=0\).
If it is inactive, \(b_\nu=p^e-1+c\,\mathbf 1_{\varsigma_\nu\ \text{at the tie power}}\), where \(e\) is its valuation.
Moreover \(r_\nu=\mu_{\varsigma_\nu}\prod n^{\mathsf a_\nu(\mathsf e)}\), over the visible tame marks with edge \(\mathsf e\) and order \(n\).
\item[(F4)] Every language \(\mathcal M(\mathsf C)\) of a class is nonempty.
One can choose a walk in each finite \(\mathcal M(\mathsf C)\) so that the chosen words are primitive and no two of them are rotations of each other.
\end{enumerate}
These checks are finite, by Lemma~\ref{le:gapgraph}(5) for (F4).
We show that some label realizes the setting and the record exactly when some frame passes.

Let a frame pass.
Choose walks in the finite languages as in (F4).
Then, by Lemma~\ref{le:pump}(2), choose walks in the infinite languages whose words are primitive, of pairwise distinct lengths, and longer than all words chosen before and all wild words.
Let \(\Lambda\) consist of the wild cycles of the skeleton with their orders, and, for each class, a tame cycle of the order of the class which is the cycle of the word of the chosen walk.
The words are primitive.
Two tame words are not rotations of each other, by (F4) or by their lengths.
No tame word is the constant word \(0\), since it contains the positive letter of a visible edge.
The words of the walks are not in \(\mathcal Q\), so by Lemma~\ref{le:gapgraph}(2) no tame mark has a wild outgoing stream.
Words that are rotations of each other have the same outgoing streams, so no tame word is a rotation of a wild word.
So \(\Lambda\) carries a decorated list, and distinct marks have distinct outgoing streams.
By Lemma~\ref{le:gapgraph}(3) every tame mark has its outgoing stream in the source gap of its edge in the walk.
So the wild marks keep the order of the skeleton, and each tame mark sits in a lap at the place of its gap.
Thus the wild powers of \(\Lambda\) and their valuations are the listed ones, and the other powers are tame.
By (F1), \(\varsigma_{\nu_*}\) is a test stage at the tie power that comes after every wild marked stage.
It comes after every tame marked stage, since all edges of the walks are admissible.
With the level \(j\) it is a valid tie, so \(\Lambda\) is a label with the given setting.
By the arguments of Lemma~\ref{le:recordbounds}(1)--(2), which apply to every label, the earliest inactive wild visit of \(\Lambda\) is that of the skeleton.
So the visits \(\varsigma_\nu\) of \(\Lambda\) are those of the skeleton, with the statuses and digits required by (F3).
The visible tame marks of \(\Lambda\) are the visible edges of the walks, that is, the visible tame marks of the frame.
By \eqref{eq:ratioproduct} and (F3), the ratios of \(\Lambda\) are the \(r_\nu\).
So \(\Lambda\) realizes the setting and the record.

Conversely, let a label realize the setting and the record, and let \(\Lambda^\circ\) be the label of Lemma~\ref{le:recordreduce}.
Suppose first that the outer power is wild.
The skeleton of \(\Lambda^\circ\), its visible tame marks with their edges and orders, and its tame cycles form a frame.
Indeed, letters are at most \(k_*\) by Lemma~\ref{le:recordbounds}(1), the orders are bounded by Lemma~\ref{le:recordreduce} and Lemma~\ref{le:recordbounds}(4), and so is the number of visible tame marks.
Checks (F1)--(F3) hold, because \(\Lambda^\circ\) is a label that realizes the setting and the record, by Lemma~\ref{le:recordbounds}(1),(3) and \eqref{eq:ratioproduct}.
Every tame cycle of \(\Lambda^\circ\) has a visible mark.
Started at a visible mark, it gives a walk in the language of its class, by Lemma~\ref{le:gapgraph}(4).
The words of \(\Lambda^\circ\) are primitive and no two are rotations of each other, so (F4) holds.

Suppose now that the outer power is tame, and apply Lemma~\ref{le:translate} to \(\Lambda^\circ\).
The translated skeleton, the translated edges \((\mathsf G,\vartheta(h))\) of the visible tame marks with their orders, and the classes of the tame cycles form a frame.
Indeed, translated letters are at most \(k-H+1\), which is \(k_*\) by Lemma~\ref{le:translate}(2).
Check (F1) is Lemma~\ref{le:translate}(2).
Check (F2) is Lemma~\ref{le:translate}(4).
Check (F3) follows from Lemma~\ref{le:translate}(3)--(4) and \eqref{eq:ratioproduct} for \(\Lambda^\circ\).
Translate a tame cycle of \(\Lambda^\circ\) and start it at a visible mark.
By Lemma~\ref{le:translate}(1),(4), the translated streams of its marks lie in the gaps of their translated edges and are not wild streams, and these edges are admissible, with the same visibility.
By Lemma~\ref{le:gapgraph}(1), consecutive gaps follow the arrows, and by Lemma~\ref{le:gapgraph}(2) the translated word is not in \(\mathcal Q\).
So the translated cycle gives a walk in the language of its class.
Suppose that the translated word has a letter \(0\), at an edge \((\mathsf G,0)\).
Every translated wild letter is at least \(1\), so \((\mathsf G,0)^+=\mathsf G_0\), the lowest gap, and \((\mathsf G_0,0)^+=\mathsf G_0\).
The edge \((\mathsf G_0,0)\) is invisible, since no time \(i\) satisfies \(1\le i\le0\).
It is admissible, since the tame stage at time \(0\) precedes \(\varsigma_{\nu_*}\), whose time is \(k_*\ge2\).
Inserting any number of copies of \((\mathsf G_0,0)\) after the edge \((\mathsf G,0)\) gives distinct closed walks of the required form.
Their words contain \(0\), while the words in \(\mathcal Q\) consist of translated wild letters, so they are not in \(\mathcal Q\).
So the language of a class is infinite whenever the translated word of its cycle contains \(0\), that is, whenever the cycle has a letter below \(H\).
The cycles of the finite languages therefore have no letter below \(H\).
By Lemma~\ref{le:translate}(5), their translated words are primitive and no two are rotations of each other.
So (F4) holds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:membership}(3)]
Let \(V\) be rational.
The settings are finitely many, and for each of them the search lists the finitely many accepted records.
Discard the pairs in which the outer power is wild, the record is empty, \(m=1\) and \(j=1\).
A label that realizes such a pair has its tie at \(\varsigma_0=(0,M+1)\) by Lemma~\ref{le:recordbounds}(1).
So all its letters are \(0\), it has no marks, and it is the normalized label.
A label that realizes any other pair is not normalized.
Indeed, either \(m\ne1\), or \(j\ne1\), or its tie time is positive.
The last case holds when the outer power is tame, since then the tie is not before time \(H+1\), and when the record is not empty.
For each remaining pair, Proposition~\ref{pr:realize} decides whether a label realizes it.

Let a label realize a remaining pair.
No inactive wild visit precedes \(\varsigma_0\), so the sum in \eqref{eq:valid} runs over the inactive visits among \(\varsigma_0,\ldots,\varsigma_{\nu_*-1}\).
Their coefficients are their digits, and the active visits have digit \(0\).
Since \(I_{\varsigma_\nu}/I=1/(r_\nu\cdots r_{\nu_*-1})\), the sum equals \(\sum_\nu b_\nu/(r_\nu\cdots r_{\nu_*-1})\).
The residuals of the record end at \(0\), which says that \(1-c\) equals this sum.
So \eqref{eq:valid} holds, and the label has \(m(E+A/L)=V\).
It is not normalized, so \(V\) occurs, by Theorem~\ref{th:rows}.
Conversely, let a label other than the normalized one have \(m(E+A/L)=V\).
Its setting is among those enumerated, and its record is accepted by the search.
The label realizes this pair, and the pair is not discarded, since the labels of discarded pairs are normalized.
So Proposition~\ref{pr:realize} finds a realizing label.
This proves Theorem~\ref{th:membership}(3).
\end{proof}
\section{Dynamics outside the normalized class}\label{se:dynout}

Sections~\ref{se:spectrum}--\ref{se:cascade} study the derivative of renormalization and the superstable cascade at a branch.
This section does the same at the profiles of Section~\ref{se:rows}.
For every fixed profile the Fredholm determinant of the derivative is given by an explicit convergent sum of minors, and a power of a profile adds explicit eigenvalues.
For the profiles with zero-free label, the expanding spectrum and the cascade of superstable parameters are determined exactly.
For profiles with critical points, the closest superstable parameters exist and are computable at every depth, they converge to zero in several sectors, and an explicit ternary profile shows that the ratios of consecutive gaps need not converge.

Fix \(p\), \(d\) and \(\sigma\).
For a profile \(G\) near a \(\sigma\)-fixed profile \(f\) put
\[
 R_\sigma(G)(t)=G(1)^{-1}\,G\big(G(\sigma G(1)^dt)^d\big).
\]
Its fixed points are the \(\sigma\)-fixed profiles, and \(R_\sigma=R\) for \(\sigma=(-1)^d\).
Let \(L_f\) be its derivative at \(f\), acting on \(\mathcal H=t\Cp\langle t\rangle\).
With \(q\) and \(r\) held fixed, put \(\mathcal R(G)=q^{-1}G(G(rt)^d)\) on \(\Cp\langle t\rangle\), the \emph{frozen return}, and let
\[
 T_fH=q^{-1}H(S)+dq^{-1}f'(S)U^{d-1}H(rt)
\]
be its derivative at \(f\).

\subsection{The derivative at a fixed profile}\label{su:fredout}

We use the determinant and spectral decompositions of \cite[Propositions~7 and~10--12]{Serre62} and evaluate the minors for this derivative.

\begin{theorem}\label{th:fredout}
Let \(f\) be a \(\sigma\)-fixed profile.
\begin{enumerate}
\item \(T_f\) and \(L_f\) are completely continuous, and \(\det(1-zT_f)=(1-z)\det(1-zL_f)\).
\item \(\det(1-zT_f)=\sum_I(-z)^{|I|}\det(\varphi_a(w_b))_{a,b\in I}\), over the finite subsets \(I\) of the rank-one terms \(w\otimes\varphi\) given by \(q^{-1}(S-1)^i\) paired with the Taylor coefficient of index \(i\) at \(1\), and \(dq^{-1}f'(S)U^{d-1}r^it^i\) paired with the Taylor coefficient of index \(i\) at \(0\), \(i\ge0\).
\item If \(f=F^m\) with \(F\) of order \(D=md\) and scale \(\mu\), then
\[
 \det(1-zL_f)=\det(1-zL_F)\prod_{i=0}^{m-2}\big(1-z\mu^{i-m}\big),
\]
where \(L_F\) is the derivative of \(R_\sigma\) at \(F\) in order \(D\).
\end{enumerate}
The nonzero eigenvalues are the reciprocals of the zeros of these entire functions, with multiplicities.
\end{theorem}

\begin{proof}
(1) The rank-one terms of (2) have norms at most \(|q|^{-1}s^i\) and \(|dq^{-1}|\,\|f'\|R^i\), so \(T_f\) is completely continuous.
Lemma~\ref{le:rankone} gives (2).
The frozen return commutes with \(G\mapsto lG(t/l^d)\), and \(f\) is fixed, so differentiating at \(l=1\) gives \(T_fV=V\) for \(V=f-dtf'\), with \(V(0)=1\).
Vary \(G=f+H\) with \(H(0)=0\) in \(R_\sigma\).
The denominator contributes \(-q^{-1}H(1)f\).
The inner argument changes by \(drq^{-1}H(1)t\), which contributes \(q^{-1}H(1)\,f'(S)\,dU^{d-1}\,r\,dtf'(rt)\cdot q^{-1}\), and this equals \(q^{-1}H(1)\,dtf'(t)\) by the differentiated equation \(f'(S)dU^{d-1}rf'(rt)=qf'(t)\).
So \(L_fH=T_fH-q^{-1}H(1)V\).
Since \((T_fH)(0)=q^{-1}H(1)\), the operator \(T_f\) is triangular for \(\Cp\langle t\rangle=\Cp V\oplus\mathcal H\), with \(1\) on \(\Cp V\) and \(L_f\) on the quotient, identified with \(\mathcal H\) by \(H\mapsto H-H(0)V\).
Multiplicativity of Fredholm determinants \cite[Prop.~7, Cor.~1]{Serre62} gives (1).

(3) The identity \(\mathcal R_d(G^m)=\mathcal R_D(G)^m\) of frozen returns, with the same \(r\), differentiated at \(F\), gives \(T_f(mF^{m-1}H)=mF^{m-1}T_FH\).
The image \(F^{m-1}\Cp\langle t\rangle\) is closed, by Weierstrass division, and the quotient is the finite-dimensional space of jets of order \(m-1\) times the multiplicities at the zeros of \(F\).
The second summand of \(T_f\) vanishes in the quotient, since \(f'(S)=m\mu^{m-1}F^{m-1}F'(S)\).
The first sends the jet at \(S(y)\) to the jet at \(y\), and \(S\) maps the zeros of \(F\) into themselves, since \(F(S)=\mu F\).
The only periodic zero is \(\alpha\), because \(S\) contracts.
Ordering the zeros by their distance from \(\alpha\) in the directed graph \(y\mapsto S(y)\), the operator is triangular, with zero diagonal blocks except at \(\alpha\), where it acts on \((t-\alpha)^i\), \(0\le i\le m-2\), with diagonal \(q^{-1}S'(\alpha)^i=\mu^{i-m}\).
Multiplicativity and (1) for \(f\) and \(F\) give the formula.
\end{proof}

\subsection{Profiles with zero-free label}\label{su:spectrumout}

In this section we write a zero-free label as \((m,\upsilon,j)\).
Thus \(\upsilon\) is the time of the tie, which is denoted \(k\) in Definition~\ref{de:label} and Theorem~\ref{th:zerofree}, and \(L_{\upsilon,j}\) is the size of an orbit.

The local analytic graph construction follows the ultrametric stable and unstable manifold methods of \cite{Glockner}.
The dimensions here come from the computed spectrum.

\begin{theorem}\label{th:spectrumout}
Let \(f=F^m\) have the zero-free label \((m,\upsilon,j)\), with \(D=md\), \(P=P_D\), \(b_0=p^{-1/L_{\upsilon,j}}\), \(Q_F=|D|b_0\) and \(R=Q_F^D\).
Then \(L_F\) has exactly \(\upsilon+2\) eigenvalues outside the closed unit disc, all simple, of norms
\[
 \frac1R,\qquad \frac{b_0}{Q_F},\qquad \frac{b_0^{P}}{Q_F},\ \ldots,\ \frac{b_0^{P^\upsilon}}{Q_F},
\]
in decreasing order, and no eigenvalue of norm one.
They lie in the coefficient field of \(F\).
Consequently \(L_f\) has exactly \(\upsilon+m+1\) eigenvalues outside the closed unit disc, counted with multiplicity, namely these and the \(m-1\) numbers \(\mu^{i-m}\), \(0\le i\le m-2\), and none of norm one.
There are local analytic stable and unstable graphs of \(R_\sigma\) at \(f\), of codimension and dimension \(\upsilon+m+1\).
\end{theorem}

For \(\upsilon=0\), \(j=1\) and \(m=1\) these are the two expanding eigenvalues of Theorem~\ref{th:spectrum}, of norms \(1/R=|\delta|\) and \(b_0/Q_F=1/|d|=|\lambda|\).

For the proof we use the notation of Section~\ref{su:delayed} at order \(D\): \(U_F=1+xt+V\), \(a_i=S^i(0)\), \(A_i=(S^i)'(0)\), \(\Delta_i=a_{i+1}-a_i\), and \(d_i=|\Delta_i|\).
By the proof of Lemma~\ref{le:tie}, \(d_i=b_0^{n_i-1}\) for \(0\le i\le \upsilon\), with \(n_i=1+P+\cdots+P^i\), so \(d_i/d_{i-1}=b_0^{P^i}\).
After the tie the increments are below the first shell, the ratios \(\Delta_{i+1}/(S'(a_i)\Delta_i)\) reduce to \(1\), and \(|\Delta_i/A_i|\to|\kappa(1)|=R/b_0\) by \eqref{eq:delayscalar}.
So \(d_i=Q_F^iR/b_0\) for \(i\ge \upsilon+1\).
Since \(F'\) has strictly dominant constant term, \(|S'|=Q_F\) on \(\mathbb D\), and \(|A_i|=Q_F^i\).
The bound \eqref{eq:Jbound} with \(p\mid D\) gives \(|S(y+w)-S(y)-S'(y)w|\le Q_F|w|^2/\rho_1\) for \(|w|<\rho_1\), so on every radius \(l<\rho_1\) the map \(S^n(a_0+w)-a_n\) has linear term of norm \(Q_F^nl\) and nonlinear part at most \(Q_F^nl^2/\rho_1\).

\begin{lemma}\label{le:gzero}
Put \(g_i=t^iF'(t)/F'(rt)\).
Then \(T_F=A+\sum_{i\ge0}r^{i-1}g_i\otimes\ell_i\), where \(AH=\mu^{-1}H(S)\) and \(\ell_iH=[t^i]H\).
Each \(g_i\) has norm one, and \(g_0=1-xt+E_0\) with \(\|E_0\|<b_0\) and \(E_0\) Lipschitz with constant less than \(b_0\).
\end{lemma}

\begin{proof}
The differentiated equation gives \(D\mu^{-1}F'(S)U_F^{D-1}=F'(t)/(rF'(rt))\), which gives the decomposition.
Since \(F'\) has strictly dominant constant term, so do \(F'(t)/F'(0)\) and \(F'(rt)/F'(0)\).
From \(\mu F'=F'(S)S'\),
\[
 \frac{F'(t)}{F'(0)}=\prod_{n\ge0}\frac{S'(S^n(t))}{S'(a_n)} .
\]
The first factor is \(U_F^{D-1}U_F'/x=1+(D-1)xt+O(\max(b_0^2,R/\rho_1))\), by \(\|V\|\le b_0R/\rho_1\) from Lemma~\ref{le:Vcontract}.
Since \(S'/S'(0)-1\) has Gauss norm at most \(b_0\), the factor of index \(n\ge1\) differs from \(1\) by at most \(b_0s^n\).
Also \(R/\rho_1<b_0\), and \(|Dx|<b_0\) because \(p\mid D\).
So \(F'(t)/F'(0)=1-xt+E\) with \(\|E\|<b_0\), and \(F'(rt)/F'(0)=1+O(b_0R)\).
The Lipschitz statement follows from the same bounds applied to the coefficients of degree at least two.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:spectrumout}]
The map \(A\) is triangular in the Taylor basis at \(\alpha\), with diagonal \(\mu^{i-1}\), so \(\det(1-zA)=\prod_{i\ge0}(1-z\mu^{i-1})\).
Put \(D_0=1-z/\mu\) and \(D_1=1-z\).
By Lemma~\ref{le:rankone} applied to \(1-zT_F=(1-zA)(1-z(1-zA)^{-1}\sum r^{i-1}g_i\otimes\ell_i)\),
\[
 \det(1-zL_F)=D_0\,\mathsf D(z)\prod_{i\ge2}\big(1-z\mu^{i-1}\big),\qquad
 \mathsf D=\sum_I(-z)^{|I|}\det\big(m_{ab}\big)_{a,b\in I},
\]
with \(m_{ab}=r^{a-1}\sum_{n\ge0}z^n\mu^{-n}[t^a]\,g_b(S^n(t))\).
The function \(D_0\mathsf D\) is analytic on \(|z|\le1\), since \(\det(1-zL_F)\) is entire and the last product is a unit there.
We compute its Gauss norm on \(|z|=\tau\le1\), for \(\tau=1\) in the sense of bounded coefficient sequences, where reduction commutes with products.
Put
\[
 M_\tau=\max\Big(1,\max_{1\le n\le \upsilon+1}b_0d_{n-1}(\tau/Q_F)^n\Big).
\]

\emph{Row bounds.}
After multiplication by \(D_0\), row \(0\) has the entries
\[
 r^{-1}\Big(g_b(a_0)+\sum_{n\ge1}(z/\mu)^n\big(g_b(a_n)-g_b(a_{n-1})\big)\Big).
\]
For \(b=0\) its norm is exactly \(M_\tau/R\), since \(|g_0(a_n)-g_0(a_{n-1})|=b_0d_{n-1}\) by Lemma~\ref{le:gzero}, and the terms with \(n>\upsilon+1\) are smaller: the ratio of the term \(n=\upsilon+2\) to the term \(\upsilon+1\) is \(\tau Q_F^\upsilon R/b_0^{n_\upsilon}<1\), and later ratios are \(\tau\).
For \(b\ge1\) the norm is at most \(M_\tau/(b_0R)\).
Row \(1\) has entries \(\sum_nz^n\mu^{-n}A_ng_b'(a_n)\), of norm at most \(1\), and at most \(b_0\) for \(b=0\).
For \(a\ge2\) choose \(R<l<\rho_1\).
The estimate for \(S^n\) on radius \(l\) gives \(|\mu^{-n}[t^a]g_b(S^n(t))|\le l^{2-a}/\rho_1\), so the entries of row \(a\) have norm at most \((R/\rho_1)(R/l)^{a-2}\), with an extra factor \(b_0\) for \(b=0\).

\emph{Minor bounds for \(R<\tau\le1\).}
The singleton \(\{0\}\) has norm \(\tau M_\tau/R\).
A minor without row \(0\) has norm at most \(\max(1,\tau/Q_F)\tau<\tau M_\tau/R\), since \(M_\tau\ge b_0\tau/Q_F\) and \(b_0/R>1\).
A minor containing row \(0\) and some row \(a\ge2\) has the factor \(R/\rho_1\), and if row \(0\) uses a column \(b\ne0\), another row uses column \(0\) and supplies the factor \(b_0\); so it is strictly smaller than \(\tau M_\tau/R\), and these bounds are summable.
For the minor \(\{0,1\}\) with \(\tau<1\), the extra factor \(\tau\) makes it strictly smaller.
For \(\tau=1\), add \(x\) times column \(1\) to column \(0\).
The new column comes from \(g_0+xg_1=1+E\) with \(\|E\|<b_0\) and \(E\) Lipschitz with constant less than \(b_0\).
Its row-\(0\) entry has norm less than \(M_1/R\), because \(M_1\ge b_0/Q_F>1\), and its row-\(1\) entry has norm less than \(b_0\).
So this minor is also strictly smaller than \(M_1/R\).
For \(\tau\le R\), \(D_0\) has constant reduction, \(M_\tau=1\), and only the constant term \(1\) and the singleton can reach the maximum, with a tie at \(\tau=R\).

So \(|D_0\mathsf D|_\tau=\max(1,\tau M_\tau/R)\) on \(0<\tau\le1\), and at \(\tau=1\) the normalized reduction is a single monomial of degree \(\upsilon+2\), coming from the singleton with \(n=\upsilon+1\).
Hence \(\det(1-zL_F)\) has exactly \(\upsilon+2\) zeros in \(|z|\le1\), none on \(|z|=1\), and by the Newton polygon their norms are the successive ratios of the coefficients \(1\), \(1/R\), \(b_0d_{n-1}/(RQ_F^n)\).
The reciprocals are \(1/R\), \(b_0/Q_F\) and \(d_{n-1}/(Q_Fd_{n-2})=b_0^{P^{n-1}}/Q_F\) for \(2\le n\le \upsilon+1\).
They decrease strictly: \(Q_F^{1-D}>b_0\), and \(b_0^{P^\upsilon}>Q_F\) because \(P^\upsilon/L_{\upsilon,j}<1\le E\).
Each is simple and unique of its norm, hence fixed by every automorphism fixing the coefficients of \(F\).
Theorem~\ref{th:fredout}(3) adds the jet eigenvalues, of norms \(Q_F^{i-m}>1\).

For the graphs, the Riesz decomposition \cite[Prop.~12]{Serre62} applied to the finitely many eigenvalues outside the unit disc gives \(\mathcal H=E_u\oplus E_s\), with \(E_u\) of dimension \(\upsilon+m+1\).
The spectral radius on \(E_s\) is less than \(1\), by the argument at the end of the proof of Theorem~\ref{th:spectrum}, and \(L_f^{-1}\) on \(E_u\) has spectral radius less than \(1\).
Choose \(c<1\) above both radii, and equip the two summands with the equivalent norms given by the respective weighted suprema.
The map \(R_\sigma\) is analytic near \(f\), since the inner series stays integral with variation less than \(1\) and the scale stays nonzero, and its nonlinear part has Lipschitz constant tending to zero on small balls.
The proof of Theorem~\ref{th:graphs}(1)--(2) then applies verbatim.
\end{proof}

\subsubsection*{Superstable cascades}

For profiles outside the normalized class we use the \emph{shell chart}
\[
 \phi_\sigma(0)=0,\qquad \phi_\sigma(z)=\sigma^{\lfloor v(z)/v(q)\rfloor}z^d\quad(z\ne0),
\]
and the spatial map \(\mathsf H_G=G\circ\phi_\sigma\) of a profile \(G\).
Then \(\phi_\sigma(qz)=r\phi_\sigma(z)\), \(\phi_\sigma(z)=z^d\) for \(0\le v(z)<v(q)\), and \(\phi_\sigma\) is locally analytic on \(\Cp^\times\).
It is strictly differentiable at \(0\) with derivative \(0\): if \(z,w\) have the same valuation the sign is constant near them unless \(v(z)\) is a multiple of \(v(q)\), and in all cases \(|\phi_\sigma(z)-\phi_\sigma(w)|\le\max(|z|,|w|)^{d-1}|z-w|\), using \(|z-w|=\max(|z|,|w|)\) when the valuations differ.
For \(\sigma=1\) it is the ordinary map \(z\mapsto z^d\).
If \(G(r\phi_\sigma(z))\) is a unit, then
\begin{equation}\label{eq:shellreturn}
 \mathsf H_G\big(\mathsf H_G(qz)\big)=G\big(G(r\phi_\sigma(z))^d\big)=q\,\mathsf H_{\mathcal R(G)}(z) .
\end{equation}
So for \(G_0=f+ct\) and \(G_{i+1}=\mathcal R(G_i)\), as long as the units condition holds, \(\mathsf H_{G_0}^{2^n}(q^nz)=q^n\mathsf H_{G_n}(z)\), and \(0\) is periodic of exact period \(2^{n+1}\) exactly when \(G_{n+1}(0)=0\) and \(G_i(0)\ne0\) for \(i\le n\).

\begin{theorem}\label{th:cascadeout}
Let \(f=F^m\) have a zero-free label, let \(\delta\) be the eigenvalue of \(L_f\) of norm \(1/R\), and consider \(f+ct\) with the shell chart.
At depth \(0\) the only superstable parameter of period \(2\) in \(|c|\le Q\) is \(c=-q\).
For every \(n\ge1\), the closed disc \(|c|\le Q|m|R^n\) contains exactly \(m\) distinct parameters at which \(0\) is periodic of exact period \(2^{n+1}\), all on its boundary circle and all simple zeros of the return.
For any choice of one such parameter \(c_n\) at each depth,
\[
 \frac{c_n-c_{n+1}}{c_{n+1}-c_{n+2}}\longrightarrow\delta .
\]
The cycles are superattracting.
For \(m=1\) the parameters lie in the coefficient field.
\end{theorem}

For the square in Theorem~\ref{th:test}, with \(d=m=2\), \(Q_F=2^{-3}\), \(Q=2^{-6}\) and \(R=2^{-12}\), there are two simple centers of valuation \(19\) at depth one.
So uniqueness, as in Theorem~\ref{th:cascade}, fails for powers.
For \(\sigma=(-1)^d\) and odd \(d\), the even fold of Section~\ref{se:cascade} also realizes the cascade at odd \(p\), where the relevant units reduce to \(1\).
At \(p=2\) it does too, because the orbit units are separated from their negatives, as checked in the proof.

\begin{proof}
Let \(X\) be the union of the closed discs of radius \(R\) about the points \(a_i\), \(i\ge0\); only finitely many are distinct, since \(a_i\to\alpha\).
Then \(S(X)\subset X\) and \(rX\subset X\).
On each of these discs \(F\) has linear coefficient of norm \(b_0/R\) and nonlinear part at most \(b_0R/\rho_1\) on radius \(R\).
Indeed by \(F(S^N)=\mu^NF\) and the estimate for \(S^N\) on radius \(R<\rho_1\), the nonlinear part of \(F\circ S^N\) is controlled by the linear coefficient of \(F\) at \(S^N(a_i)\) times the nonlinear part of \(S^N\), plus the higher Taylor terms of \(F\) at \(S^N(a_i)\), which tend to zero after division by \(\mu^N\).
The same holds on every smaller radius \(\ell\), with relative bound \(\ell/\rho_1\).
Since \(F(a_i)=\mu^i\), \(\|F\|_X=1\).

\emph{The frozen return on \(X\).}
Write \(\mathcal R(f+H)=f+\mathcal T(H)\) for functions \(H\) on \(X\) with \(\|H\|_X=h\le|m|R\).
The changed inner map \(S_H=(f+H)(rt)^d\) differs from \(S\) by at most \(|d|h\) and has nonlinear part in \(H\) at most \(|d|h^2/\rho_1\), by \(|\binom di/d|\le\rho_1^{1-i}\).
Expanding \(F(S_H)/\mu=F+Z\) on the target discs gives \(\|Z\|\le h/(|m|R)\) and the linear part
\[
 Z_{\rm lin}=\frac{F'(t)H(rt)}{mrF'(rt)F(rt)^{m-1}},
\]
with remainder at most \(h^2/(|m|R\rho_1)\).
Then \(\mathcal T(H)=(F+Z)^m-F^m+q^{-1}H(S_H)\), and for \(h\le|m|R^2\)
\[
 \|\mathcal T(H)\|\le h/R,\qquad \|\mathcal T(H)-T_fH\|\le\frac hR\cdot\frac h{|m|R\rho_1} ,
\]
using \(|\binom mi|\le|m|\rho_1^{1-i}\) and \(|q^{-1}(H(S_H)-H(S))|\le|d|h^2/(RQ)\le h^2/(|m|R^2\rho_1)\), since \(|D|R\rho_1\le Q\).
These estimates hold over parameter Tate algebras, and the same telescoping gives the Lipschitz constant \(1/R\) for \(\mathcal T\) on the smaller ball.

\emph{The fast direction on \(X\).}
With \(v=f'(t)/f'(rt)=(F(t)/F(rt))^{m-1}F'(t)/F'(rt)\), the operator \(J_*=rT_f\) on functions on \(X\) is integral and differs by less than \(1\) from \(H\mapsto vH(rt)\), since the first summand of \(T_f\) has norm at most \(R/Q<1\) after multiplication by \(r\).
Its square differs by less than \(1\) from \(H\mapsto vH(0)\), because \(r^2X\) lies in the disc of radius \(R^2\) about \(0\) and \(v(rt)=1+O(b_0)\).
On the closed unit ball of functions with value \(1\) at \(0\), the square normalized by its value at \(0\) is a contraction, since its rank-one leading part is constant on this slice.
So the square has an invariant line with unit eigenvalue, also invariant under \(J_*\) by uniqueness, and the square contracts the quotient.
Solving the off-diagonal part by a geometric series, \((J_*/\epsilon)^n\) converges in operator norm to a rank-one projection, where \(\epsilon\) is the unit eigenvalue.
The eigenvector of \(T_f\) for \(\delta\) restricts to a nonzero function on \(X\) by the identity theorem, so \(\epsilon=r\delta\).

\emph{The parameter.}
Fix \(n\ge1\), put \(c=mqr\delta^{1-n}w\) with \(|w|\le1\), and \(G_j=\mathcal R^j(f+ct)=f+H_j\).
Then \(|c|\le Q|m|R^n\), with equality for \(|w|=1\).
At the first step the outer perturbation is \(cS_H/q\) and the inner one uses \(H_0(rt)=crt\), so \(\|H_1\|\le|m|R^n\) and \(H_1/(mr\delta^{1-n})\) reduces to \(w\) on \(X\).
Inductively \(\|H_j\|\le|m|R^{n+1-j}\) for \(1\le j\le n\), and \(H_j(0)/(mr\delta^{j-n})\) reduces to \(w\), using \(rT_fH(0)=H(0)+rq^{-1}H(1)\) and the strict nonlinear bound.
For each fixed \(i\ge0\), \(H_{n-i}\) converges as \(n\to\infty\), in the norm of \(X\) and the parameter: replace the first \(n-L'\) steps by linear ones, for \(L'>i\); the normalized errors are at most \(R^{L'+1}/\rho_1\), the normalized linear iterates converge by the projection, and the last \(L'-i\) steps multiply absolute errors by at most \(R^{i-L'}\).

\emph{The return.}
Put \(z_0=0\) and \(z_{l+1}=G_{n-l}(rz_l)^d\) for \(0\le l\le n\).
Each \(z_l\) lies in the disc of radius \(R\) about \(a_l\), since \(|d|\|H_{n-l}\|\le R\) and \(S\) contracts these discs.
Put \(Y_l=F(z_l)/\mu^l\).
Then \(Y_0=1\), \(Y_1\) reduces to \(1+w\) by the formula for \(Z_{\rm lin}\), the increments \(Y_{l+1}-Y_l\) have norm at most \((R/Q_F)^l\) for \(1\le l<n\), and at most \(Q(R/Q_F)^n\) at \(l=n\).
So \(Y_{n+1}\) reduces to \(1+w\) and converges as \(n\to\infty\), uniformly on \(|w|\le1\).
Unwinding the definitions,
\[
 G_{n+1}(0)=\frac{(f+ct)(z_{n+1})}{q^{n+1}}=Y_{n+1}^m+\frac{cz_{n+1}}{q^{n+1}},
\]
where \(z_{n+1}\) is a unit and the last term has norm \(|m|(R/Q)^n<1\).
As a function of \(w\), \(G_{n+1}(0)\) reduces to \((1+w)^m\), so by Lemma~\ref{le:units} it has exactly \(m\) zeros in \(|w|\le1\), counted with multiplicity, all on \(|w|=1\).
At each zero \(|Y_{n+1}|^m=|m|(R/Q)^n\).
Since \(R/Q=Q_F^{m(d-1)}\), and \(Q_F\le|D|b_0<|m|\) when \(p\mid m\), we have \((R/Q)^n<|m|^{m-1}\), hence \(|m||Y_{n+1}|^{m-1}>|m|(R/Q)^n\).
The derivative of \(Y_{n+1}\) in \(w\) has norm one, since it reduces to \(1+w\), so the derivative of \(Y_{n+1}^m\) has norm \(|m||Y_{n+1}|^{m-1}\), while the derivative of the last term has norm at most \(|m|(R/Q)^n\).
So the zeros are simple.
As \(n\to\infty\) all zeros converge to the unique zero of the limit of \(Y_{n+1}\), which reduces to \(1+w\) and is an isometry of \(\mathbb D\).
Since \(c_n=mqr\delta^{1-n}w_n\) with \(w_n\to w_\infty\), the ratios of consecutive differences tend to \(\delta\).

\emph{Spatial realization.}
The values \(G_j(r\phi_\sigma(z))\) needed in \eqref{eq:shellreturn} are within \(R\) of \(U(a_i)\), so they are units, and the identity holds for \(j\le n\).
Moreover \(G_j(0)=1+H_j(0)\) has norm one for \(j\le n\), so the period is exactly \(2^{n+1}\).
The derivative of \(\mathsf H\) at \(0\) is zero and the other maps along the cycle are locally analytic, so the cycle is superattracting.
For the even fold at \(p=2\) and odd \(d\), the required units are \(U_F(a_i)^m\) up to \(R<1/2\); for \(i<\upsilon\) the \(m\)-th powers of their ratios differ from \(1\) by \((b_0d_i)^{P}=b_0^{Pn_i}>1/2\), as \(Pn_i<L_{\upsilon,j}\) and \(v_2(m)=v_2(D)\), and for \(i\ge \upsilon\) their \(m\)-th powers differ from \(1\) by at most \(d_{\upsilon+1}<1/2\), so no two are negatives of each other, and a sign section separating them exists.
For \(m=1\) the zero is unique, hence fixed by every automorphism fixing \(f\).
At depth \(0\), \(G_1(0)=(q+c)/q\) vanishes only at \(c=-q\).
\end{proof}

\subsection{Profiles with critical points}\label{su:critcascade}

Let \(f\) be any \(\sigma\)-fixed profile and \(F_c=f+ct\).
Put \(z_0=0\), \(x_i=\sigma^{v_2(i)}z_i^d\) for \(i\ge1\), \(x_0=0\), and \(z_{i+1}=F_c(x_i)\), so \(z_1=1\) and \(z_2=q+c\).
At \(c=0\), \(x_{2i}=rx_i\) and \(x_{2i+1}=S(x_i)\), and \(z_{2^l(2i'+1)}=q^lf(rx_{i'})\), so \(|z_i(0)|=Q^{v_2(i)}\) for \(i\ge1\) and \(f(rx_{i'})\) reduces to \(1\).
For \(i\ge2\) let \(b_i\) be the radius at which the Gauss variation \(\|z_i-z_i(0)\|_\rho\) of \(z_i\) in \(c\) reaches \(1\), and for \(n\ge1\) let \(h_n\) be the radius at which the variation of \(z_{2^n}\) reaches \(Q^n\).

\begin{theorem}\label{th:critcascade}
\begin{enumerate}
\item The radii \(b_i\) decrease strictly from \(b_2=1\), and \(h_n\) decreases strictly from \(h_1=Q\).
On \(|c|\le h_n\), every \(z_i\) with \(0<i<2^n\) has constant norm \(Q^{v_2(i)}\) and the leading residue of \(z_i(0)\).
The function \(z_{2^n}\) has zeros on \(|c|=h_n\) and none in \(|c|<h_n\).
At each such zero, \(0\) is a superattracting periodic point of exact period \(2^n\) of the map \(F_c\circ\phi_\sigma\).
\item For the profiles of a label, \(h_n\), the number of zeros of \(z_{2^n}\) on \(|c|=h_n\) with multiplicity, and its normalized reduction there are computable for each \(n\).
\item The radii \(h_n\) tend to zero in each of the following cases.
If \(m>1\), with
\[
 h_n\le\max\big(Q^n,\ |d|\,|m|\,\|F'\|\,Q^{n(m-1)/m}\big).
\]
If \(m=1\) and some mark has order at least \(3\).
If \(m=1\) and there is a single mark, of order \(2\) and positive letter.
In the cases certified by Propositions~\ref{pr:dominance} and~\ref{pr:graphtest}.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) On \(|c|\le b_i\), \(z_i-z_i(0)\) has Gauss norm \(1\) and nonconstant reduction, so does \(x_i\), and Lemma~\ref{le:compose}(2) gives \(\|f(x_i)\|=\|f\|>1\) by Lemma~\ref{le:weakbasic}.
The term \(cx_i\) has norm at most \(b_i\le1\).
So the variation of \(z_{i+1}\) exceeds \(1\) on radius \(b_i\), and \(b_{i+1}<b_i\).
For \(J=2^n\), \(h_n<b_J\), and by Lemma~\ref{le:units} \(z_J\) has a zero on \(|c|=h_n\) and none inside.
If \(b_{2J}\le h_n\), then \(h_{n+1}<b_{2J}\le h_n\).
Otherwise all inputs up to time \(2J\) are integral on \(|c|\le h_n\).
There \(z_{J+1}-z_1=F_c(x_J)-F_c(0)\) is divisible by \(z_J^d\), and \(z_{J+i+1}-z_{i+1}\) is \(z_{J+i}-z_i\) times an analytic divided difference, because \(v_2(J+i)=v_2(i)\) for \(0<i<J\) and so the signs agree.
So \(z_{2J}=z_J(1+z_J^{d-1}L)\) with \(L\) analytic.
The factor equals \(q\) at \(c=0\) and \(1\) at a zero of \(z_J\) on \(|c|=h_n\), so its variation on radius \(h_n\) exceeds \(|q|\), and it has a zero in \(|c|<h_n\).
So \(h_{n+1}<h_n\).

On \(|c|\le h_{n+1}\), \(z_{2J}-z_J\) has norm \(Q^n\) with strictly dominant constant term, and each \(z_{J+i}-z_i\), \(0\le i\le J\), divides it, so each is a unit of constant norm.
For \(0<i<2^n\) write \(i=2^l+i'\) with \(0\le i'<2^l\), \(l<n\).
If \(i'=0\), \(z_i\) has no zero in \(|c|<h_l\), and \(h_n<h_l\).
Otherwise \(z_i-z_{i'}\) has constant norm \(|z_i(0)-z_{i'}(0)|<|z_{i'}(0)|\), since \(i\) and \(i'\) have the same \(2\)-adic valuation and both unperturbed values are \(q^{v_2(i)}\) times units reducing to \(1\).
Induction on \(i\) gives the norms and residues.
In particular \(v(z_i)=v_2(i)v(q)\), so \(\phi_\sigma(z_i)=x_i\), and the orbit of \(0\) under \(F_c\circ\phi_\sigma\) is \((z_i)\).
At a zero of \(z_J\) on \(|c|=h_n\) the earlier \(z_i\) are nonzero, so the period is exactly \(2^n\).
The cycle is superattracting because \(\phi_\sigma\) has derivative \(0\) at \(0\) and is locally analytic at the other points.

(2) Choose rational radii \(t\) with \(h_n<t<b_J\) by testing strict inequalities between variations, which terminates because such \(t\) form an open interval.
At such \(t\), all compositions are integral, and an error \(\epsilon\) at one step costs at most \(\|f\|\epsilon\) at the next, so \(z_J\) is computable on radius \(t\) to any Gauss precision.
Approximate it by a polynomial with error less than \(Q^n\).
With \(a_\iota=[c^\iota]z_J\), \(h_n=\min_{\iota>0,\,|a_\iota|t^\iota\ge Q^n}(Q^n/|a_\iota|)^{1/\iota}\), the number of zeros on the circle is the largest \(\iota\) with \(|a_\iota|h_n^\iota=Q^n\), and the reduction is read off from these terms.

(3) Let \(m>1\) and \(J=2^n\), \(n\ge2\).
The unperturbed input \(x=x_{J-1}(0)\) is a unit with \(F(x)^m=q^n\), so \(|f'(x)|\le|m|\|F'\|Q^{n(m-1)/m}\).
On \(|c|\le h_n\) the coefficient bounds give \(|z_J'(0)|\le Q^n/h_n\) and \(|x_{J-1}'(0)|\le|d|/h_n\).
Differentiating \(z_J=f(x_{J-1})+cx_{J-1}\) at \(c=0\) and using \(|x|=1\) gives the bound for \(h_n\).

Let \(m=1\) and let \(c_l\) be a mark of order \(e_0\ge3\); then \(w=rc_l\) is a critical point of \(f\) of order \(e_0\).
It has a periodic address in \(A_0(t)=rt\) and \(A_1=S\), outermost first, containing both letters.
For large \(n\) let \(0<i<J\) have binary digits, least significant first, equal to the first \(n\) letters of this address.
Then \(x_i(0)\) and \(x_{J+i}(0)\) are within \(\lambda_0^n\) of \(w\), where \(\lambda_0=\max(R,s)\).
On \(|c|\le h_{n+1}\), the function \(\mathcal D(c)=(f(x_{J+i})-f(x_i))/(x_{J+i}-x_i)+c\) divides \(z_{J+i+1}-z_{i+1}\), so it is a unit.
Its constant term has norm at most \(\|f\|\lambda_0^{n(e_0-1)}\), since the Taylor series of \(f\) at \(w\) has no terms of degree \(1,\ldots,e_0-1\).
The coefficient of \(c\) is \(1\) plus the derivatives of the divided difference times the derivatives of the inputs, bounded by \(\|f\|\lambda_0^{n(e_0-2)}/h_{n+1}\).
If this is less than \(1\), the unit property gives \(h_{n+1}<\|f\|\lambda_0^{n(e_0-1)}\).
In all cases \(h_{n+1}\le\|f\|\lambda_0^{n(e_0-2)}\to0\).
The remaining cases are Propositions~\ref{pr:onemark}, \ref{pr:dominance} and~\ref{pr:graphtest} below.
\end{proof}

For \(\sigma=-1\) and odd \(d\), the even fold of Section~\ref{se:cascade} is another possible spatial realization.

\begin{proposition}\label{pr:evensection}
Let \(\sigma=-1\), \(d\) odd, and let \(c\) be a zero of \(z_{2^n}\) on \(|c|=h_n\).
An even sign section \(e\) with \(e(0)=0\), \(e(qz)=-q\,e(z)\), locally constant sign away from \(0\), realizing the prescribed signed inputs \(e(z_i)^d=\sigma^{v_2(i)}z_i^d\), so that \(F_c(e(z)^d)\) realizes the orbit \((z_i)\), exists if and only if the finite set \(\{q^{-v_2(i)}z_i(c):0<i<2^n\}\) of units is disjoint from its negative.
At odd \(p\) this always holds.
\end{proposition}

\begin{proof}
The section must be the identity on the orbit after scaling back each value by \(q^{v_2(i)}\), which gives necessity for realizing those signs.
Equality only of the spatial output values does not by itself imply equality of inputs, since \(F_c\) need not be injective on the relevant disc.
Conversely, separate the finite set from its negative by residue classes of high precision, fine enough also to separate every unit of the set from its negative.
Choose one class from each opposite pair, containing the required classes, map it identically and reflect its negative.
Make analogous choices on representatives of the other valuation shells modulo \(v(q)\), and extend by \(e(qz)=-qe(z)\).
At odd \(p\) the units reduce to \(1\), so no unit of the set is the negative of another.
\end{proof}

\subsubsection*{The frozen response}

For \(m=1\) put \(A_0(t)=rt\), \(A_1=S\), and \(X_i=A_{i_0}\circ\cdots\circ A_{i_{n-1}}\) for \(0\le i<2^n\) with binary digits \(i_0,\ldots,i_{n-1}\), least significant first.
Dividing \(T_fH\) by \(f'\) and using \(qf'=f'(S)S'\) and \(f'(t)=dq^{-1}f'(S)U^{d-1}rf'(rt)\) gives \((T_fH)/f'=\sum_{\epsilon=0,1}(H/f')(A_\epsilon)/A_\epsilon'\).
Iterating, and using \(z_{2^n}=q^n\mathcal R^n(f+ct)(0)\) from \eqref{eq:shellreturn} near \(c=0\),
\begin{equation}\label{eq:response}
 \frac{z_{2^n}'(0)}{q^n}=(T_f^n\,\mathrm{id})(0)=f'(0)\sum_{i=1}^{2^n-1}\frac{X_i(0)}{(f\circ X_i)'(0)} .
\end{equation}
No denominator vanishes: \(f'(0)\ne0\), and \(f'(y)\ne0\) implies \(f'(S(y))\ne0\), \(S'(y)\ne0\) and \(f'(ry)\ne0\) by the two identities.
By the coefficient bound \(|z_{2^n}'(0)|h_n\le Q^n\), unbounded norms of \((T_f^n\mathrm{id})(0)\) along a subsequence force \(h_n\to0\), since \(h_n\) decreases.
If \(h_n\) does not tend to zero, then the whole sequence \(T_f^n\mathrm{id}\) is bounded in the Gauss norm.
Indeed, on a fixed disc \(|c|\le\rho<h_n\) the block of \(2^n\) steps from time \(2^nk'\) to \(2^n(k'+1)\) has input of norm \(R^n|t|\) and output of norm \(Q^n|z_{k'+1}(0)|\), with \(t=x_{k'}(0)\); differentiating in \(c\) gives \(|(T_f^n\mathrm{id})(t)|\le\rho^{-1}\max(1,\|f'\|)\) at all \(t=x_{k'}(0)\), including \(t=r^l\).
Unbounded Gauss norms are impossible.
Indeed, choose successive record norms, normalize a record and its predecessor by the same scalar of the record norm, and use the complete continuity of \(T_f\) over the finite coefficient field to extract a norm-one limit of the normalized records.
The pointwise bounds at every \(r^l\) force this limit to vanish there, which is impossible.

\begin{proposition}\label{pr:onemark}
Let \(m=1\), with a single mark \(c\), of order \(2\) and letter \(h\ge1\).
Then \(h_n\to0\).
\end{proposition}

\begin{proof}
Write \(P=P_1\) in \eqref{eq:normalform}, \(u=v(q)\), \(R_0=du=v(r)\), \(x=v(P(c)-P(\alpha))\), \(a=v(2d)+v(y)\), so \(u=a+x\) by \eqref{eq:Qproduct}, and \(x_i=v(P(a_i)-P(c))\) for \(i<h\), with \(0=x_0\le x_i<x\).
Put \(C_*=R_0+\sum_{i<h}(a+x_i)\) and \(\Delta=2C_*-(h+1)R_0\).
For a word \(W\) in \(A_0,A_1\) of length \(b\) put \(L_0(W)=v(W'(0))-bR_0\) and \(L_1(W)=L_0(W)+v(P(W(0))-P(c))\), and \(\mathsf T_\iota=S^\iota A_0\).
By \eqref{eq:chartshift}, \(v(P(\mathsf T_\iota(z))-P(c))\) is \(x_\iota\) for \(\iota<h\), \(C_*+v(P(z)-P(c))\) for \(\iota=h\), and \(x\) for \(\iota>h\), and \(v(S'(z))=a+v(P(z)-P(c))\).
The chain rule gives
\[
 L_1(\mathsf T_\iota V)=\begin{cases}L_0(V)+\sum_{i<\iota}(a+x_i-R_0)+x_\iota,&\iota<h,\\ L_1(V)+\Delta-(\iota-h)(R_0-u),&\iota\ge h.\end{cases}
\]
For \(0<\iota<h\) the added quantity is negative, since \(R_0-u\ge u>x_\iota\), and for \(\iota=0\) it is \(0\), with \(L_0\le L_1\).
A terminal block \(S^\iota\) has the same normalized cost as \(\mathsf T_\iota\).

In \eqref{eq:response} write \(X_i=S^\iota A_0W\); then \(f\circ X_i=q^\iota U_F\circ W\), and the valuation of the term \(i\), minus \(nR_0\) and with sign reversed, is
\[
 v(y)+v(2)-R_0-\iota(R_0-u)+L_1(W)-v(X_i(0)) .
\]
For \(\iota\ge1\) the last term is \(0\), and for \(\iota=0\) it is at least \(R_0\).
If \(\Delta>0\), at lengths \(n=1+l(h+1)\) the maximum is attained only at \(\iota=1\), \(W=\mathsf T_h^{\,l-1}S^h\), with value \(v(y)+v(2)-2R_0+u+l\Delta\).
Indeed a word of length \(l(h+1)-1\) has at most \(l\) blocks \(\mathsf T_\iota\) with \(\iota\ge h\), equality in the bound \(l\Delta\) forces this word, \(\iota=0\) loses at least \(u\), and \(\iota\ge2\) loses at least \(R_0-u\).
If \(\Delta<0\), only \(W=A_0^b\) gives \(L_1(W)=0\), and the maximum is attained only at \(\iota=1\).
If \(\Delta=0\), the tied terms at these lengths correspond to the words \(\mathsf T_h^{\,\kappa}\) followed by zeros, \(0\le\kappa\le l\).
Extending an index by high zero digits multiplies the derivative by \(r\) and does not change the value, so after removing a common factor the tied terms are partial sums of a fixed sequence of units, and two consecutive partial sums cannot both reduce to zero.
In all cases, along a subsequence, the sum in \eqref{eq:response} has norm at least \(p^{nR_0}\) times a constant, while \(Q^n=p^{-nu}\) and \(R_0>u\).
\end{proof}

\begin{proposition}\label{pr:dominance}
Let \(m=1\) with \(M\) marks, all of order \(2\), and let \(H=\max_lh_l\ge1\).
Put \(a=v(dy)+Mv(2)\), \(u=v(q)\), \(R_0=du\), let \(b_{\iota l}\) be the valuation of the centered input of the power \(l\) on \(\mathsf T_\iota(\mathbb D)\), and put \(w_\iota=R_0+\iota a+\sum_{i\le\iota}\sum_lb_{il}\) and \(P_*=w_H/(H+1)\).
If \(P_*>R_0\) and \(w_\iota/(\iota+1)<P_*\) for \(0\le\iota<H\), then \(h_n\to0\).
\end{proposition}

\begin{proof}
Put \(L(W)=v(W'(0))-|W|R_0+\sum_lv(P_l(W(0))-P_l(c_l))\).
By the chain rule and \eqref{eq:chartshift}, \(L(\mathsf T_\iota V)\le w_\iota-(\iota+1)R_0+L(V)\), with equality for \(\iota\ge H\), because the terms of \(L(V)\) used are those of the predecessors of marks arriving by time \(\iota\), and the omitted valuations are nonnegative.
For \(\iota>H\) the mean condition holds automatically, since \(w_\iota-w_H=(\iota-H)u\) and \(u<P_*\).
So a word of length \(b\) has \(L(W)\le L(\mathrm{id})+(b+1)(P_*-R_0)\), with equality only for repeated \(\mathsf T_H\) ending just before a final zero.
Put \(D_*=P_*-R_0\).
If \(D_*>u\), take \(n=l(H+1)\), \(\iota=0\) and this word; every \(\iota\ge1\) loses at least \(\iota D_*+\iota(R_0-u)>R_0\), which exceeds the input penalty \(R_0\) of \(\iota=0\).
If \(D_*\le u\), take \(n=1+l(H+1)\) and \(\iota=1\); \(\iota=0\) gains at most \(D_*\le u\) and cannot reach equality since \(H+1\nmid n\), and larger \(\iota\) lose.
The word of all ones loses for large \(l\).
So the maximal term in \eqref{eq:response} is unique on a subsequence, and its norm grows as in Proposition~\ref{pr:onemark}.
\end{proof}

\begin{proposition}\label{pr:graphtest}
Let \(m=1\) and \(M\ge1\), with marks of order \(2\) indexed as in Definition~\ref{de:stages}, \(p_l=P_l-P_l(c_l)\), \(D_\beta=\prod_{l>\beta}p_l\) for \(0\le\beta\le M\), and \(K_n(t)=(T_f^n\mathrm{id})(rt)\).
There is a finite weighted directed graph on the states \(0,\ldots,M\) and a terminating procedure that either certifies that, for infinitely many \(n\), one state carries a unique term of maximal norm in the expansion of \(K_n\) below, or stops without conclusion.
In the first case \(h_n\to0\).
\end{proposition}

\begin{proof}
Expanding \(T_f\) by the number of consecutive substitutions of \(S\) before the next \(A_0\), and using the chain rule for \(f(S)=qf\),
\[
 K_n=q^{-n}\mathsf T_n+\sum_{\iota<n}\mathcal L_\iota K_{n-\iota-1},\qquad
 \mathcal L_\iota V(t)=\frac{f'(rt)}{\mathsf T_\iota'(t)\,f'(r\mathsf T_\iota(t))}\,V(\mathsf T_\iota(t)) .
\]
By \eqref{eq:normalform}, \(f'(rt)\) is a scalar times \(\prod_lp_l(t)\) times a unit with constant reduction, and each \(S'\) contributes a scalar of valuation \(a\), the same product and a unit.
By Lemma~\ref{le:separation}, \(p_l(\mathsf T_i)\) is a scalar times a unit for \(i\ne h_l\), and by \eqref{eq:chartshift} it is a scalar times \(p_{\pi(l)}\) for \(i=h_l\).
So a term of the form (scalar)\(\cdot D_\beta\cdot\)(unit) is sent by \(\mathcal L_\iota\) to a term of the same form in the state \(F_\iota(\beta)=\#\{l:h_l<\iota\}+\#\{l\le\beta:h_l=\iota\}\), with the log-norm increased by \(W_{\iota\beta}=R_0+\iota a+\sum_{i<\iota}\sum_lb_{il}+\sum_{l\le\beta}b_{\iota l}\), because the surviving denominator factors are the first \(F_\iota(\beta)\) ones by the order of the marks.
Let \(H=\max_lh_l\), \(a=v(dy)+Mv(2)\), \(u=v(q)\), \(R_0=v(r)=du\), and let \(b_{\iota l}\) be as in Proposition~\ref{pr:dominance}, computed in the Gauss valuation at a marked stage.
For a positive-duration source \(q^{-i}\mathsf T_i\) use state \(M\), score \(iu\) and count one.
For duration zero, that is the source \(rt\), use state \(M\), score \(-R_0\), count one and an extra factor \(t\).
At a step with \(\iota=0\) the extra factor gains valuation \(R_0\), so subtract \(R_0\) from the ordinary score increment and keep the factor \(t\).
At \(\iota>0\) the extra factor becomes a unit of constant reduction, with no score change, and thereafter the term is ordinary.
The reductions of the \(D_\beta\) have the distinct degrees \(2^M-2^\beta\).
Thus if one ordinary state attaining the maximum has a single maximal term and all extra-factor terms are strictly below the maximum, that term survives.

Keep the greatest score in each state and count the paths attaining it, adding counts on ties and capping at two.
Discard extra-factor paths strictly dominated by an ordinary score in the same state, since their future increments are no larger.
For delays \(\iota\le H\), use the \(H+1\) short transitions of duration \(\iota+1\).
The transition with \(\iota=H+1\) enters a waiting vertex in duration \(H+2\) with weight \(W_{H+1,\beta}\), and consumes the extra factor if present.
At the waiting vertex, each further delay costs one step and adds \(u\), with an exit of duration zero and weight zero into \(M\).
This represents each long transition exactly once, because the post-mark valuations are constant and \(a+\sum_lb_{\iota l}=u\) for \(\iota>H\).
Store the last \(H+2\) rows and the current waiting score and count.

Every ordinary reachable state returns to \(M\) by a long transition.
Also \(F_0(\beta)<\beta\) for \(\beta>0\): equality would make the first \(\beta\) marks a union of cycles of zero letters, which primitivity excludes.
Thus state \(0\) is reachable and has a loop of duration one and weight \(R_0>u\).
A path through state \(0\), followed by a return to \(M\), eventually beats every new positive-duration source at \(M\), uniformly for all subsequent times by adding more loops.
Keep the finitely many earlier sources.
A persisting extra factor can take only zero-letter steps, so eventually it is in state \(0\) with bounded score, since the net increment there is \(R_0-R_0=0\).
It is then strictly dominated.
Apply the repetition check after these two conditions have been certified and the old rows have left the finite memory.

Let \(P_{\max}\ge R_0\) be the largest ratio of gain to duration of a simple cycle in the reachable ordinary graph including the waiting vertex.
Cycle removal bounds every ordinary score by \(nP_{\max}+O(1)\).
For each reachable state, follow a fixed path through state \(0\) to a maximizing cycle, make as many circuits as possible, and continue to that state, using a bounded number of duration-one loops at state \(0\) to fill the residue.
This gives the lower bound \(nP_{\max}-O(1)\) in that state, including the waiting vertex.
Hence the scores in the stored rows, after subtracting the present maximum, lie in a bounded subset of a fixed discrete group.
These normalized rows and capped counts evolve deterministically and so eventually repeat.
Test the recurrent rows for an ordinary maximizing state with count one.
On a positive test the corresponding norms of \(K_n\) grow without bound, since \(P_{\max}>0\).
Therefore the unscaled iterates are unbounded, and the necessary boundedness condition above gives \(h_n\to0\).
Otherwise the procedure stops without a conclusion about \(h_n\).
\end{proof}

\subsection{Gap ratios need not converge}\label{su:gapcounter}

\begin{lemma}\label{le:winning}
Let \(m=1\), \(J=2^n\), and let \(\tau<1\) be a radius on which \(f\) has variation \(1\).
For \(0\le i<J\) put \(X_i\) as above, now as functions of a variable \(t\) on \(|t|\le\tau\), with \(Z_{i+1}=f(X_i)\).
Then \(X_0=r^nt\), \(Z_J=q^nf(t)\) and \(X_i=\sigma^{v_2(i)}Z_i^d\) for \(0<i<J\).
For \(1\le i<J\) let \(\mathsf d_i\) be the valuation of the variation radius of \(Z_{i+1}\) on \(|t|\le\tau\) minus \(v(X_i(0))\).
If the maximum of the \(\mathsf d_i\) is attained only at \(i_*\) and is positive, then \(h_n=p^{-\mathsf d_{i_*}}\).
If moreover \(Z_{i_*+1}\) and \(Z_J\) have the same degree on \(|t|\le\tau\), the closest superstable parameter of period \(2^n\) is unique and simple.
\end{lemma}

\begin{proof}
If \(X_{i-1}=S^jA_0W\) with \(j=v_2(i)\), incrementing the low digits gives \(X_i=r^jS(W)\), and \(Z_i=q^jf(rW)\), so \(X_i=\sigma^jZ_i^d\).
For \(1\le i<J\), \(Z_i\) has constant norm and leading residue, since \(f(A_0W)\) reduces to \(1\).
On the parameter disc \(|c|\le p^{-\mathsf d_{i_*}}\) compare the actual orbit \(z_i\) with the tubes \(Z_i(\{|t|\le\tau\})\).
At each time the map \(z\mapsto f(\sigma^{v_2(i)}z^d)\) sends the tube of \(Z_i\) onto that of \(Z_{i+1}\), and after translation and rescaling it is integral with nonconstant reduction.
The additive term \(cx_i\) has norm at most the variation radius of \(Z_{i+1}\), with equality only at \(i_*\).
So before \(i_*\) the actual displacements are strictly smaller than the tube radii, at \(i_*\) the normalized displacement reduces to a nonzero linear monomial in \(c\), and afterwards it is propagated by compositions with nonconstant reductions and no constant terms.
At time \(J\) the tube has radius \(Q^n\), so the variation of \(z_J\) reaches \(Q^n\) exactly at radius \(p^{-\mathsf d_{i_*}}\).
If the degrees agree, every later transition has degree one, so the reduction of \(z_J\) at that radius is linear.
\end{proof}

\begin{theorem}\label{th:gapcounter}
Let \(p=d=3\), \(m=1\), \(\sigma=-1\), and let \(f\) be one of the \(14\) profiles of Example~\ref{ex:ternary}.
For every \(n\ge1\) there is a unique closest superstable parameter \(c_n\) of period \(2^n\) for \(f+ct\) in the shell chart, it is simple, and
\[
 14\,v(c_1)=18,\qquad 14\,v(c_{2l})=138l-54,\qquad 14\,v(c_{2l+1})=138l+18\qquad(l\ge1).
\]
Consequently the valuations of \((c_n-c_{n+1})/(c_{n+1}-c_{n+2})\) alternate between \(-36/7\) and \(-33/7\), and these ratios converge neither to a nonzero limit nor to zero.
\end{theorem}

\begin{proof}
Write \(v'=14v\), also on radii.
By Example~\ref{ex:ternary} and Theorem~\ref{th:rowdata}, \(v'(q)=18\), \(v'(r)=54\), \(v'(y)=1\) and \(\log_3\|f\|=131/14\).
The mark \(c_*\) satisfies \(c_*=\mathsf T_1(c_*)\), and \(\mathsf T_1=SA_0\) is a similarity of valuation \(54+15=69\) on \(\mathbb D\), by strict linear dominance, so \(v'(c_*-1)=69\) since \(S(0)=1\).
In the normal form \(U_F=f(rt)=1+y(P_2-P_2(0))\), and the linear and quadratic coefficients of \(U_F\) have valuation \(1\) in \(v'\), because the reduction of \(P_2\) is a square centered at a unit and the residue characteristic is three.

Take \(v'(\tau)=107/2\).
The terms of degrees \(1\) and \(2\) of \(f\) have valuations \(1-54\) and \(1-108\), so on radius \(\tau\) they contribute \(1/2\) and \(0\), and every degree \(k'\ge3\) contributes at least \(107k'/2-131>0\).
So \(f\) has variation \(1\) and degree \(2\) on \(|t|\le\tau\), and \(Z_J=q^nf\) has variation \(Q^n\) and degree \(2\).
In Lemma~\ref{le:winning}, the linear coefficient gives \(\mathsf d_i\le54n+s_i+107/2\) with \(s_i=v'((f\circ X_i)'(0))-v'(X_i(0))-54n\).
By the computation in the proof of Proposition~\ref{pr:onemark}, with \(h=1\), \(C_*=69\), \(\Delta=30\) and \(R_0-u=36\), for \(X_i=S^jA_0W\),
\[
 s_i=-53-36j+L_1(W)-v'(X_i(0)) .
\]
A block \(\mathsf T_\iota\) with \(\iota\ge1\) adds \(30-36(\iota-1)\) to \(L_1\), a block \(A_0\) adds at most \(0\), and each block of gain \(30\) uses two digits.
For \(n=2l\), the maximum \(-107+30l\) is attained only at \(j=0\), \(W=(SA_0)^{l-1}S\), with input penalty \(54\); every other word with \(j=0\) loses a block of gain \(30\) or has a longer block, and \(j\ge1\) allows at most \(l-1\) such blocks, giving at most \(-119+30l\).
For \(n=2l+1\), the maximum \(-89+30l\) is attained only at \(j=1\) with the same \(W\); \(j=0\) gives at most \(-107+30l\), and \(j\ge2\) loses at least \(36\).
The word of all ones has \(s_i=-53-36n\).
All margins exceed \(1/2\).

At the winning word, \(S=U_F^3\) maps the disc of radius \(\tau\) onto the disc about \(1\) of radius \(137/2\) with degree one, since the linear term of \(U_F-1\) has valuation \(109/2\) there and cubing a unit adds \(14\) with strict linear dominance.
Applying \((SA_0)^{l-1}\) adds \(69(l-1)\), giving the disc of radius \(69l-1/2\) about \(c_*\), as the center differs from \(c_*\) at valuation \(69l\).
There the centered square gives \(U_F\) variation \(1+2(69l-1/2)=138l\) and degree \(2\).
Since \(f\circ X_i=q^jU_F\circ W\), the winner has \(\mathsf d_i=138l-54\) for even \(n\) and \(138l+18\) for odd \(n\), exactly \(1/2\) below the upper bound, and every other \(\mathsf d_i\) is strictly smaller.
The winning image and \(Z_J\) both have degree \(2\), so Lemma~\ref{le:winning} and Theorem~\ref{th:critcascade}(1) give the unique simple closest center with these valuations.
For \(n=1\), \(c_1=-q\).
The valuations increase strictly, so \(v(c_n-c_{n+1})=v(c_n)\), which gives the ratios.
\end{proof}

The centers themselves converge to zero here, at the rate of a geometric sequence of ratio of valuation \(69/7\) per two steps, but the closest-center gaps have no limiting ratio.
This contrasts with Theorem~\ref{th:cascadeout}, where the ratios tend to the fast eigenvalue.
\section{Scale fields after powering}\label{se:arithout}\label{su:powerfields}

This section studies an arithmetic question left by the classification of Section~\ref{se:rows}: the field of the scale \(q=\mu^m\) of a power.
Theorem~\ref{th:rows} computes the field of \(\mu\), but powering may lower the degree.

Let \(f=F^m\) have a zero-free label \((m,k,j)\), so that \(\Qp(\mu)\) is totally ramified of degree \(L=L_{k,j}\) by Theorem~\ref{th:zerofree}.
Put \(y=\beta_0z\) with \(\beta_0^L=p\), and let \(\mathcal W\) be the monic polynomial of degree \(L\) obtained from the residual of \eqref{eq:delayscalar} by the preparation in the proof of Lemma~\ref{le:laurentcount}.
Its roots are the units \(z\) of the \(L\) profiles, and its constant term is a unit.
Let \(\mathsf C\) be its companion matrix and \(\mu(z)=\sum_i\mu_iz^i\) the scale as a Laurent series on the circle.
Since \(\mathsf C\) and \(\mathsf C^{-1}\) are integral, \(\mathsf N=\sum_i\mu_i\mathsf C^i\) converges, and we put \(\mathsf P(X)=\det(X-\mathsf N)\).

\begin{theorem}\label{th:powerfields}
\begin{enumerate}
\item \(\mathsf P\) is the minimal polynomial of \(\mu\) over \(\Qp\), and for every \(m\ge1\)
\[
 [\Qp(\mu^m):\Qp]=\frac{L^2}{\sum_{\omega^m=1}\deg\gcd\big(\mathsf P(X),\mathsf P(\omega X)\big)} .
\]
\item If \(k=0\), then \(\Qp(\mu^m)=\Qp(\mu)\) for every \(m\ge1\).
\item If \(p\) is odd, no two distinct conjugates of \(\mu\) have a quotient of \(p\)-power order.
Writing \(m=p^am'\) with \(p\nmid m'\), and \(g_a\) for the greatest common divisor of the exponents with nonzero coefficient in \(\det(X-\mathsf N^{p^a})\), we have \([\Qp(\mu^m):\Qp]=L/\gcd(g_a,m')\).
In particular the degree is \(L\) when \(\gcd(m',L)=1\).
\end{enumerate}
For a label with marks, if \(\gcd(mA,L)=1\) with \(A\) as in Lemma~\ref{le:autotests}, then \(\Qp(q)\) has degree \(L\).
For instance \(p=d=5\), \(m=1\), one mark of order \(3\) and letter \(1\), with the outer tie at time \(1\) and level \(1\), has \(x_1=5\), \(A=11\), \(a=16\), \(L=64\), \(v(q)=75/64\), and \([\Qp(q):\Qp]=64\).
\end{theorem}

\begin{proof}
(1) The eigenvalues of \(\mathsf C\) are the \(L\) simple roots of \(\mathcal W\), and diagonalizing \(\mathsf C\) over a splitting field evaluates \(\mathsf N\) at them, which gives the \(L\) conjugate scales.
So \(\mathsf P\) has these roots and is rational, hence it is the minimal polynomial.
The sum counts the ordered pairs of conjugates with equal \(m\)-th powers, since each such pair has exactly one ratio \(\omega\).
By Galois transitivity the fibers of \(\mu'\mapsto\mu'^m\) on the conjugates have a common size \(e'\), so the sum is \(Le'\) and the degree is \(L/e'\).

(2) Let \(k=0\), and put \(h=1/(p-1)\).
If \(p=2\) and \(j=1\), then \(L=1\) and the field is \(\mathbb Q_2\), so there is nothing to prove; we assume from now on that \((p,j)\ne(2,1)\).
The first post-tie displacement has norm \(|D|R\), so \(Z_1=U_F(1)\) satisfies \(v(Z_1^D-1)=v(D)+H\) with \(H=v(r)\), and \(\zeta=Z_1\exp(-\log(Z_1^D)/D)\) is a primitive \(p^j\)-th root of unity in \(\Qp(\mu)\), which is therefore \(\Qp(\zeta)\).
Put \(T=\zeta^{-1}\), \(t_0=1-T\) and \(\mathsf u=\mu/D\).
Iterating \eqref{eq:Jbound} on all radii below \(\rho_1\) shows that the Taylor coefficients of degree \(i\ge1\) of \(F\) at \(0\) and at \(1\), on radius \(R\), are at most \(b_0(R/\rho_1)^{i-1}\).
From \(F'(1)=\mu/(Dr)\) and \(F(Z_1^D)=\mu^2\) we get \(Z_1^D-1=Dr(\mu-1)+O(|D|R^2/\rho_1)\), hence \(Z_1=\zeta(1+r(\mu-1))+O(R^2/\rho_1)\).
On the closed disc of radius \(|D|R\) about \(1\), the variation of \(S'\) from \(S'(\alpha)=\mu\) has norm at most \(|\mu|R/\rho_1\), by the estimate for the nonlinear coefficients of \(U_F\) and the binomial bound in \eqref{eq:Jbound}.
With \(S(\alpha)=\alpha\) this gives \((1-\mu)(\alpha-1)=Z_1^D-1+O(|D|R^2/\rho_1)\), and hence \(\alpha=1-Dr+O(|D|R^2/\rho_1)\).
Put \(\mathsf B=F''/F'\), of norm at most \(b_0\) by Lemma~\ref{le:gzero}.
Logarithmic differentiation of \(F'(S)S'=\mu F'\) gives \(\mathsf B=S''/S'+S'\,\mathsf B\circ S\), and on the disc of radius \(|D|R\) about \(1\), \(S''/S'=(D-1)x/Z_1+O(R/\rho_1)\) and \(S'=\mu(1+O(R/\rho_1))\) by the relative derivative estimate above.
So \(\mathsf B(1)=(D-1)x/(Z_1(1-\mu))+O(R/\rho_1)\) and \(\mathsf B(0)=(D-1)x/(1-\mu)+O(R/\rho_1)\), using \(Dx/Z_1=\mu+O(R/\rho_1)\).
The quadratic coefficient of \(U_F\) is \(v_2=rx\mathsf B(0)/2\), so \(U_F'(\alpha)=Z_1-1+v_2+O(R^2/\rho_1^2)\) and \(U_F(\alpha)=Z_1-xDr+O(R^2/\rho_1^2)\).
Since \(\mathsf u=\alpha U_F'(\alpha)/U_F(\alpha)\), with \(xT=t_0+O(R/\rho_1)\) and \(Z_1^{-1}=T(1-r(\mu-1))+O(R^2/\rho_1)\), the linear terms \(rT\mu-Drt_0+Drt_0^2\) cancel and
\[
 \mathsf u=t_0\big(1+r\,\mathsf c(T)\big)+O(R^2/\rho_1^2),\qquad
 \mathsf c(T)=-\frac T{1-T}+\frac{(D-1)(1-T)}{2T(1-D+DT)} .
\]
Suppose a nonidentity conjugation \(\tau\) has \(\tau(\mu)^m=\mu^m\), so that \(\eta=\tau(\mathsf u)/\mathsf u\) is a root of unity, and let \(\varrho_0=\tau(t_0)/t_0\).
Then \(v(\eta/\varrho_0-1)\ge H-h\).
The tame part of \(\eta\) is killed by the \((p-1)\)-st power, since this cyclotomic local field is totally ramified with residue field \(\mathbb F_p\).
Its remaining root of unity has order dividing \(p^j\), since a primitive root of higher order would have degree greater than \(L\).
Thus \(\eta^{p-1}\) is a global cyclotomic integer, and the cross-multiplied difference is in \(\mathbb Z[\zeta]\).
The element \(\tau(t_0)^{p-1}-\eta^{p-1}t_0^{p-1}\) of the ring of integers of \(\mathbb Q(\zeta)\) has all complex absolute values at most \(2^p\).
If it were nonzero, its norm would give it valuation at most \(p\log_p2\), because \(p\) is totally ramified in \(\mathbb Q(\zeta)\); but its valuation is at least \(H-h>p\log_p2\), since \(D\ge p\) for odd \(p\) and \(D\ge4\) for \(p=2\), \(j\ge2\).
So \(\varrho_0^{p-1}\) is a root of unity, and since \(|1-T^i|=|1-T|\) in \(\mathbb C\) only for \(i\equiv\pm1\), \(\tau\) is the inversion, \(\varrho_0=-T^{-1}\), and \(\eta=\varrho_0\), the discrepancy having distance from \(1\) of valuation greater than \(h\).
Then \(\tau(r)/r=(-1)^D\), and \(\tau(\mathsf u)/\mathsf u=\varrho_0\) forces \((-1)^D\mathsf c(T^{-1})-\mathsf c(T)=O(R/(\rho_1^2|t_0|))\).
For odd \(D\), \(\mathsf c(T)+\mathsf c(T^{-1})\) is a unit, since its first summands add up to \(1\).
For even \(D\),
\[
 \mathsf c(T^{-1})-\mathsf c(T)=-\frac{1+T}{1-T}+\frac{(D-1)(T^{-1}-T)(1-2D+D(T+T^{-1}))}{2(1-D+DT)(1-D+DT^{-1})} .
\]
For odd \(p\) the first term dominates, of valuation \(-1/L\); for \(p=2\), \(j>2\), the second dominates, of valuation \(2/L-1\); for \(p=2\), \(j=2\), the expression equals \(-TD/(1-2D+2D^2)\), of valuation \(v(D)\).
In each case it exceeds the error, because \(H-2h-v(t_0)>v(D)\).
So no such \(\tau\) exists.

(3) Center at \(\alpha\) and put \(w_i=1-a_i/\alpha\), so \(w_0=1\) and \(w_{i+1}=1-(1-\mathsf uw_i(1+e_i))^D\) with \(|e_i|\le R/\rho_1\), using \(S'(\alpha)=D\mathsf u\).
Up to the tie \(|\mathsf uw_i|=b_0^{n_i}\), and at the tie \(\mathsf uw_k\) is within relative valuation greater than \(h\) of \(1-\xi\) for a primitive \(p^j\)-th root \(\xi\), because \(|w_{k+1}|=Q_F^{k+1}R/b_0\).
Suppose \(\tau(\mathsf u)=\eta\mathsf u\) with \(\eta\) of order \(p^l>1\), so \(v(\eta-1)=h_l\).
At each step before the tie the dominant term of \(1-(1-Y)^D\) is the unique term of degree \(P\), and if \(Y'/Y-1\) has valuation \(h_l\), the outputs differ relatively at valuation greater than \(h_l\), since powering by \(P\) raises any positive valuation and the other terms are smaller.
Reintroducing \(\eta\), the relative difference of \(\tau(\mathsf uw_k)\) and \(\mathsf uw_k\) has valuation exactly \(h_l\).
Two distinct primitive \(p^j\)-th roots \(\xi,\xi'\) give \(v((1-\xi')/(1-\xi)-1)=h_i-h_j\) for some \(i<j\), and \(h_i-h_j=h_l\) would give \(p^{j-i}-1=p^{j-l}\) after multiplying by \(\varphi(p^j)\), which is impossible for odd \(p\); equal roots contradict the error bound.
So \(\mu^{p^a}\) has \(L\) distinct conjugates and \(\Qp(\mu^{p^a})=\Qp(\mu)\).
Over the maximal unramified extension, which is linearly disjoint from the totally ramified \(\Qp(\mu)\), the polynomial \(\mathsf P_a=\det(X-\mathsf N^{p^a})\) stays irreducible, so a common root of \(\mathsf P_a(X)\) and \(\mathsf P_a(\omega X)\), for a root of unity \(\omega\) of order prime to \(p\), forces the two polynomials to be proportional, hence equal, which means \(\omega^i=1\) for every exponent \(i\) in the support.
Counting as in (1) gives \(L/\gcd(g_a,m')\).

For a label with marks, \(v(q)=m(E+A/L)\) by Lemma~\ref{le:autotests}(2), which has denominator \(L\) when \(\gcd(mA,L)=1\), so \(\Qp(q)\) has ramification index at least \(L\), and it lies in the coefficient field of degree \(L\).
The example is the stage computation of Definition~\ref{de:stages}.
\end{proof}

The formula in (1) uses exact \(p\)-adic coefficients and does not give a bound on the precision needed to decide the vanishing of the coefficients of \(\mathsf P_a\).
\section{Open problems}\label{se:open}

We list what the methods of this paper leave open.

\begin{enumerate}
\item \emph{The standalone scalar at \((d,p)=(2,3)\).}
Does \(E=C/(2u)\) belong to \(\mathbb Z_3\langle a\rangle\)?
Equivalently, is its reduction modulo \(3^r\) a polynomial for every \(r\ge1\)?
If some reduction has infinitely many nonzero coefficients, \(E\) has radius \(1\) and diverges everywhere on the unit circle.
If every reduction is a polynomial, \(E\) converges on the closed unit disc.
An exact computer calculation of \eqref{eq:phirec} through order \(512\) gives \([a^{512}]E\equiv2\pmod3\).
If \(E\) is restricted, this implies that both \(E\) and \(E-a\) have at least \(512\) unit-circle zeros counted with multiplicity.
Neither the residue nor this conditional observation enters a proof in this paper.
Corollary~\ref{co:ternarycutoff} determines the first discrepancy modulo \(3\) between separately normalized scalars at every dyadic cutoff.
Theorem~\ref{th:class} excludes normalized fixed profiles at tame primes in either case.

\item \emph{Critical parameter cascades.}
Fix a profile \(f=F^m\) with \(f(f(rt)^d)=qf(t)\), \(r=\sigma q^d\), and consider \(f+ct\) in the signed shell chart.
At each depth \(n\ge1\) there is a closest circle of superstable parameters of exact period \(2^n\).
Its radius \(h_n\) decreases strictly, and for effective row data its radius, prepared degree and leading residual polynomial are computable at every finite depth (Theorem~\ref{th:critcascade}).
Does \(h_n\) tend to zero for every critical extracted profile?
It does in the powered case \(m>1\), in the presence of a mixed cyclic mark of local order at least three, for one square mark of positive arriving letter, and in the several-square-mark sectors certified by the dominance and recurrent graph tests (Theorem~\ref{th:critcascade}(3) and Propositions~\ref{pr:onemark}, \ref{pr:dominance} and~\ref{pr:graphtest}).
The zero-free cases are covered by the separate cascade theorem (Theorem~\ref{th:cascadeout}).
No universal limit for the closest-center gap ratio exists: the explicit ternary cubic square-mark branch has one simple closest center at each depth and the valuations of consecutive-gap ratios alternate between \(-36/7\) and \(-33/7\) from depth two (Theorem~\ref{th:gapcounter}).
For odd \(d\) at \(p=2\), can the prescribed signed inputs always be realized by an even sign section with the stipulated scaling, in addition to its realization in the signed shell chart (Proposition~\ref{pr:evensection})?
The residual zero-limit question is \(m=1\) with square marks beyond the proved tests.

\item \emph{Exceptional prefixes in marked fields.}
On a normalized branch at odd \(p\), let \(q^ry\) be a nonzero coordinate of the marked critical orbit, repelling cycles, or normalized center cycles.
All nonzero critical coordinates other than \(1\), all marked repelling coordinates, and all center times whose odd part exceeds one have full field at \(p\ge7\) and at \(p=5\) with odd \(d\).
A pure positive center return at time \(2^r\) with \(w=n-r+1\) has full field for \(p\ge5\) and \(v_p(w)<v_p(d)\).
Beyond this range the inversion exclusions and the three necessary odd-prime-order valuation ties delimit the remaining cases, and a finite filter gives a computable superset of the exceptional prefixes \(0\le r\le N_0\) of size \(O_{p,d}\big((N_0+1)^{\log_p(2)/k}\big)\) (Theorem~\ref{th:fullfield}).
For each normalized branch at odd \(p\) and each fixed prefix \(r\), at most \(p-1\) positive small-tail lengths can make any individual logarithm coordinate vanish, across all actual critical, repelling and perturbed center continuations.
At most one positive small-tail length at that prefix can yield a proper field among these marked families (Proposition~\ref{pr:longgaps}).
At each remaining tied length and actual address, which tied individual coordinates vanish exactly?
For proper descent, which actual coordinates \(q^ry\) satisfy, for some stabilizer order \(b>1\) dividing \(p-1\), all three conditions \(b\mid r\), \(r\,t(u_q)+t(y)=0\) in \(\mathbb F_p\), and \(r(\sigma-1)L(u_q)+(\sigma-1)L(y)=0\) for a generator \(\sigma\) of that subgroup (Theorem~\ref{th:fieldformula})?
The question includes the surviving unit tails and pure positive center returns subject to the existing exclusions.
In the small-tail ternary sextic case the proper-field test reduces to \(r=-L^-(y)/L^-(u_q)\) and even \(r\).
The quotient has valuation \(9s-8\), so the torsion condition is automatic upon equality.
On the critical continuation \(1\) this asks whether \(J_s\) is a positive even integer (Proposition~\ref{pr:ternaryquotient}).
The separate even-coordinate zero test lies at \(v_3(r)=9s\).
The coordinate \(0\) has no factorization \(q^ry\) with \(y\) a unit, so it is outside the test.
Positive pure critical returns, center parameters, and marked repeller starting points already generate the field by Theorem~\ref{th:markedfields}.
\end{enumerate}

\section*{Use of AI}
The author posed the problem, directed the work and is responsible for the
results. The project used Claude Opus 5.5, Claude Sonnet 5.5, Claude Haiku 5.5
and Claude Fable 5.2 from Anthropic in Claude Code. It also used GPT-6.2 Sol and GPT-6.3 Astra from OpenAI in Codex.

\makeatletter
\let\@biblabel\@defaultbiblabelstyle
\makeatother
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}